\documentclass[11pt,reqno]{amsart}
\usepackage{lmodern,amssymb,mathtools}
\usepackage{microtype}
\usepackage{booktabs,capt-of,xcolor}
\definecolor{CrossRef}{HTML}{174879}
\definecolor{CiteRef}{HTML}{096153}
\definecolor{WebRef}{HTML}{1259A0}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage[colorlinks=true,linktoc=all,bookmarksdepth=2,
  linkcolor=CrossRef,citecolor=CiteRef,urlcolor=WebRef,
  pdftitle={Big loop cohomology, blowups and irrationality},
  pdfsubject={Formal-loop cohomology, quantum connections, blowups and Hodge atoms}]{hyperref}
\newtheorem{main}{Theorem}

\newtheorem{maincor}{Corollary}[section]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\J}{\mathcal J}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\LH}{\mathrm{LH}}
\newcommand{\QH}{\mathrm{QH}}
\newcommand{\vir}{\mathrm{vir}}
\newcommand{\cu}{\mathbin{\smile}}
\newcommand{\st}{\mathrm{st}}
\newcommand{\ta}{\tau_A}
\newcommand{\End}{\operatorname{End}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\hatot}{\widehat\otimes}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathcal R}
\newcommand{\D}{\mathcal D}
\newcommand{\OO}{\mathcal O}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\gr}{\mathrm{gr}}
\newcommand{\rk}{\mathrm{rk}}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\dd}{\mathrm d}
\newcommand{\QDM}{\mathrm{QDM}}
\newcommand{\A}{\mathbb A}

\numberwithin{equation}{section}
\makeatletter
\newcommand*\contentsfont{\normalfont\small\baselineskip=11.8pt\relax}
\renewcommand*\l@part{\@tocline{-1}{5pt plus1pt}{0pt}{0pt}{\contentsfont\bfseries}}
\renewcommand*\l@section{\@tocline{1}{0pt}{1pc}{2.25pc}{\contentsfont}}
\renewcommand*\l@subsection{\@tocline{2}{0pt}{2.25pc}{2.8pc}{\contentsfont}}
\renewcommand*\tocsection[3]{%
  \@ifnotempty{#2}{\makebox[1.55pc][r]{#2.}\hspace{.70pc}}#3}
\renewcommand*\tocsubsection[3]{%
  \@ifnotempty{#2}{\makebox[2.10pc][r]{#2.}\hspace{.70pc}}#3}

\makeatother

\newtheorem{example}[theorem]{Example}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\Hod}{\mathrm{Hod}}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\title[Big loop cohomology, blowups and irrationality]{Big loop cohomology, blowups and irrationality}
\date{December 28, 2026}
\begin{document}
\normalfont\normalsize
\begin{abstract}
Previous work in the \emph{Loop and Mirrors} project identified the loop cohomology ring of a smooth complex
affine variety of positive dimension with its symplectic cohomology
ring and that of a smooth complex projective variety with its small
quantum cohomology ring. We construct big loop cohomology in both settings and identify
big projective loop cohomology with big quantum cohomology, including
the paired graded connection. A canonical Maurer--Cartan family on
the pole filtration of an affine complement recovers the projective
theory. We prove a support theorem for multiplication in terms of
connected unions of rational curves.

We give a purely formal-loop proof of Iritani's blowup formula for
the big loop connection with numerical curve coefficients. The
comparison identifies this decomposition with the quantum
$D$-module formula. We develop a formal-loop analogue of the theory
of Hodge atoms and establish a realization criterion for their
Hodge constituents in low dimensions. This yields birational
invariants of smooth projective varieties of dimension $d$ from
the part of Hodge type difference $d-3$. As an application, we
prove that the product of a very general smooth complex cubic
fourfold with the projective line is irrational.
\end{abstract}
\maketitle
\tableofcontents
\bigskip
\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}

\section{Introduction}\label{intro}

\subsection{Formal loops and the Loops and Mirrors project}\label{intro:project}
The \emph{Loops and Mirrors} project aims to describe Floer theory
in terms of formal loops on algebraic varieties and to construct
mirrors from their loop cohomology rings. The first paper
\cite{LM} introduced loop cohomology for smooth affine varieties.
Its basic operation comes from moving two points of a curve at
which Laurent expansions are taken and letting the points meet.

Let $X$ be a smooth complex affine variety. An arc and a formal loop
in $X$ with coefficients in a $\C$-algebra $R$ are respectively maps
\[
       \operatorname{Spec}R[[w]]\longrightarrow X,\qquad
       \operatorname{Spec}R((w))\longrightarrow X .
\]
Thus an arc may be evaluated at $w=0$, while a loop is defined on
the punctured formal neighborhood of the origin. In affine coordinates a loop is a tuple
of Laurent series satisfying
the equations of $X$. Bounding their poles by $P$ gives a space of
loops whose normalized Borel--Moore complex we denote by $B_P(X)$.
At $P=0$ we have the space of arcs. Allowing $P$ to increase gives
the complex $B(X)=\operatorname{colim}_P B_P(X)$ and its cohomology
$\LH^*(X)$. The images of the stages give a filtration.

At two distinct points of a line the Laurent expansions can be
prescribed independently. As the points come together, specialization
of the exterior product of two classes gives a class at the common
point, with pole bound at most the sum of the two bounds. This is
the \emph{fusion product}. The arc class is its unit. Rotation
$w\mapsto e^{\mathrm i\theta}w$ gives the Batalin--Vilkovisky (BV)
operator.

For example, every complex loop in $\mathbf G_m$ has a unique
expression $w^m u(w)$ with $m\in\Z$ and $u(w)\in\C[[w]]^\times$.
In the coordinates $x,x^{-1}$ the least pole bound is $|m|$.
The integer $m$ plays the role of a winding number. In the family $(w-a)^m(w-b)^n$ the orders $m,n$ at $a,b$
become $m+n$ when $a=b$. With the grading given by
$\Omega=dx/x$, let $y^m$ denote the degree-zero class of the
component of order $m$. Fusion gives
\[
       y^m\cdot y^n=y^{m+n},\qquad
       \LH^0_\Omega(\mathbf G_m;\C)=\C[y,y^{-1}].
\]
Thus the spectrum of the degree-zero ring is again a torus.

More generally, suppose $X$ has a smooth projective compactification
with simple normal crossings boundary supporting an ample divisor,
and a volume form $\Omega$ with a simple pole on each boundary
component and no other zeros or poles. For such a polarized log
Calabi--Yau pair, \cite{LM} constructs the affine loop mirror
$\operatorname{Spec}\LH^0_\Omega(X;\C)$ by proving finite generation.
If $\dim X$ boundary components meet and the mirror is smooth,
the full loop algebra identifies with the algebra of polyvector
fields on the mirror. Its ring of functions agrees with the
Gross--Siebert theta algebra after all curve monomials are set
equal to one \cite[Theorems~1.8 and~1.9]{LM}.

For a general smooth affine $X$, symplectic cohomology
$\mathrm{SH}^*(X)$ also detects the geometry at infinity. Its
generators come from periodic Hamiltonian orbits. Its product
counts solutions of a Floer equation on a sphere with two incoming
ends and one outgoing end, the pair of pants. For $\dim X>0$ the affine
Loop--Floer conjecture of \cite{LM}, proved in
\cite[Theorems~1.1 and~1.2]{LF}, gives
\[
       \LH^*(X;\Q)\ \simeq\ \mathrm{SH}^*(X;\Q).
\]
This is an isomorphism of filtered BV algebras. It takes fusion to the
pair-of-pants product and source rotation to the Floer BV operator.

For a smooth projective variety $M$, properness gives every
$\C((w))$-valued loop a unique extension to an arc. To retain
information at infinity one chooses a simple normal crossings
divisor $D$ supporting a very ample divisor $A$ and takes loops in
$X=M\setminus D$. Their extensions to $M$ can have centers on $D$.
The orders of contact there enter the pole filtration. In the
projective construction \cite{L}, one deforms the filtered collision
complexes by insertions along the boundary and keeps track of
numerical curve classes. An earlier construction using arcs is due to
Arkhipov and Kapranov \cite{AK}, who recovered quantum cohomology for
smooth toric Fano varieties by localization.

The projective Loop--Floer conjecture of \cite{L}, proved in
\cite[Theorem~A]{F}, gives the isomorphism
\[
       \LH^*(M,D,A;\Lambda)\ \simeq\ \QH^*_{\rm small}(M;\Lambda),
\]
over the completed algebra $\Lambda$ of effective numerical curve
classes. The comparison also recovers the small quantum connection
in all divisor directions.

For instance, compactify the torus above by $0$ and $\infty$ in
$\PP^1$. With invertible boundary coefficients $q_0,q_\infty$, the
two ends give the potential $W=q_0y+q_\infty y^{-1}$ on the mirror
torus. In its Jacobian algebra the equation $y\,\partial_y W=0$
gives
\[
            q_0y=q_\infty y^{-1},\qquad (q_0y)^2=q_0q_\infty .
\]
The two terms in $W$ thus give the same class, corresponding to
the point class of $\PP^1$. Under the substitution
$Q^{[\PP^1]}\mapsto q_0q_\infty$ the second equality is precisely
the small quantum relation of $\PP^1$ \cite{L,F}.

In this paper we allow additional moving points with independently
prescribed insertions. We construct the resulting big theories, relate
them to one another, and extend the projective comparison. We then
study the behavior of the big loop connection under blowups and the
Hodge structures carried by its summands.

\subsection{Big affine loop cohomology}
Counting rational curves of increasing degree typically requires
imposing more and more incidence conditions. The small quantum
product already keeps all curve degrees, but pairing a product of
two classes with a third supplies just three marked points. The
big product allows any number of additional marked points. At
each of them one pulls back a cohomology class of the target by
evaluation. Such insertions are called \emph{primary}. Inserting
the same formal class $s$ at all the extra points and taking
Taylor coefficients in its coordinates recovers the invariants
for independent choices of the classes. At $s=0$ one recovers the
small product. Throughout, the genus is zero.

Consider the plane, with line class $h$, point class $u=h^2$ and
curve variable $q$ for a line. The small quantum ring is
$\C[[q]][h]/(h^3-q)$. Let $N_d$ be the number of rational plane
curves of degree $d$ through $3d-1$ general points. In the big
product $\star_s$ the point direction alone gives
\begin{equation}\label{intro:plane}
 (h\star_{tu}u,u)
 =\sum_{d\ge1} dN_d q^d\frac{t^{3d-3}}{(3d-3)!}
 =q+\frac{2}{3!}q^2t^3+\frac{36}{6!}q^3t^6+\cdots .
\end{equation}
The parentheses denote the Poincar\'e pairing. The first three
counts are one line through two points, one conic through five
points and twelve rational cubics through eight points. The two
occurrences of $u$ supply two point conditions. The other three
for a conic and six for a cubic account for the powers $t^3$ and
$t^6$. The factor $d$ counts intersections with the line, and the
factorial accounts for the orderings of the extra marks. In this example associativity and the divisor equation
allow one to reconstruct the series from the small product
\cite[\S5.2]{KM}. We will see how the same series arises from
formal loops in $\A^2$.

Every map from a connected projective curve to an affine variety is
constant. To formulate a big theory for $X$ itself we use the freedom
to move the points at which Laurent expansions are taken. A
deformation prescribes a class for each configuration of auxiliary
points. Whenever these points separate into groups, the class must
agree with the exterior product of the classes for the groups.
The problem is to extend these prescriptions across the diagonals,
compatibly for all orders of collision. The Maurer--Cartan equation
below expresses precisely these extension conditions. Distinguishing
one position gives the linearized equation, and colliding two
distinguished positions gives the product.

A related question in Hamiltonian Floer theory led Fabert
\cite{Fab} to study cohomology $F$-manifolds. Borman, El Alami
and Sheridan \cite{BES,BES2} construct an $L_\infty$ structure
on symplectic cochains and, under hypotheses on a compactification,
a Maurer--Cartan element giving quantum cohomology by deformation.
In our construction the equation and the product both come from
formal loops. The affine comparison at the origin leaves open
the comparison of the higher brackets and the completions of the
two deformation problems.

We now take complex coefficients in the complexes $B_P(X)$ and
$B(X)$ of the preceding subsection. We use
the parity grading, refined to an integral grading in the
presence of a volume form. A weight $m$ counts auxiliary positions
on the source line. Write $T$ for their bookkeeping variable.
A point $b$ of the space $\mathcal S(X)$ is a system of unpointed
cycles of positive weights satisfying the separation prescriptions
of Definition~\ref{aff:def}, with their homotopies. A fixed root
at zero gives the complex $\mathcal R_b(X)$.

 \begin{main}[Affine deformations]\label{affine}
The space $\mathcal S(X)$ and the family of rings
\[
                 b\longmapsto H^*(\mathcal R_b(X))
\]
are intrinsic to $X$. In symmetric conventions there is a complex
$E_X\simeq B(X)[2]$ with degree-one brackets $\ell_j$ such that
\[
 \mathcal S(X)\simeq
       \operatorname{MC}_\bullet(TE_X[[T]],\ell),\qquad
 \mathcal R_{b(c)}(X)[2]\simeq
       \left(E_X[[T]],\sum_{j\ge0}
             \frac{\ell_{j+1}(c^{\otimes j},-)}{j!}\right).
\]
Collision gives an associative supercommutative product on the
cohomology of the pointed complex, compatible with paths in the
space of solutions. At the zero solution it is the loop product
over $\C[[T]]$. Before taking the pole colimit there is a version
with bound one per moving position and bound zero at the root.
Its pointed weight-$m$ quotient is $B_m(X)$, while the unrestricted
quotient is $B(X)$ at every weight.
More generally, over any local Artin differential graded base
with nilpotent augmentation ideal $\mathfrak m$, every Maurer--Cartan
solution in $E_X\otimes\mathfrak m$ gives a natural unital ring
on the cohomology of its twisted tangent complex shifted by $[-2]$.
This construction agrees with the preceding one for positive-weight
families.
\end{main}
  
We call this family, together with its versions at finite pole
bounds, \emph{big affine loop cohomology}. Its parameter space
can have obstructions. There is no assertion of a smooth base
with one independent variable for every affine class. The tangent
complex for variations of strictly positive weight has an extra
factor $T$ in the displayed coordinates. Allowing the distinguished
input to have weight zero gives the indicated pointed complex.
The intrinsic filtered data consist of the diagram as the pole
bounds and the functions defining them vary. An individual
filtration is part of a choice of coordinates at infinity.

\subsection{Big projective loop cohomology}
A projective compactification gives us classes to impose at the
moving points. For instance, a point of $\PP^2$ gives the parameter
$t$ in \eqref{intro:plane}, although its class restricts to zero in
ordinary cohomology on $\A^2$. We want the number of such conditions
and the degree of the curve to vary independently. The construction
of \cite{L} ties them together. To make the map forgetting a moving
point proper, one reserves roots of the polynomial clearing the
poles. The reserved roots contribute to the degree. We record them
separately so that we can remove this contribution after collision.

Let $M$ be a smooth connected complex projective variety of dimension
$n>0$. Take a reduced simple normal crossings divisor $D=\sum_j D_j$
and a very ample divisor $A=\sum_j k_jD_j$ with $k_j>0$ integral. Write
\[
 H=H(M)=H^*(M;\C),\quad a=[A],\quad d(\beta)=A\cdot\beta,\quad
 c(\beta)=c_1(TM)\cdot\beta,\quad
 \Lambda=\prod_{\beta\in E}\C Q^\beta ,
\]
where $E$ is the monoid of effective numerical curve classes. We complete
by ample degree and assign degree $2c(\beta)$ to $Q^\beta$. Reduction to
curve class zero means taking the coefficient of $Q^0$. For $b\in H^2(M)$
write $L_b=b\cu(-)$ and $E_bQ^\beta=(b\cdot\beta)Q^\beta$.
For a homogeneous basis $(\phi_i)$ put $s=\sum_i s^i\phi_i$,
$|s^i|=2-|\phi_i|$. We use graded commutative power series, left
coefficients and left derivatives. In particular $s$ has total degree
two. A class $s$ appearing $k$ times in a correlator is written $s^k$.
The Poincar\'e pairing is denoted by $(\, ,\,)$.
Write $L_v$ for classical cup multiplication by any $v$.
All series are completed in ample degree and in parameter order,
with grading on finite truncations. The case of a point uses the
constant cup theory.

A \emph{pole mark} is a root of a polynomial clearing the poles
of a formal loop in $M\setminus D$. The operator $\J$ counts
incidences of these roots with the evaluation at zero. Fix a
nonzero effective class $\lambda$. Reserving $d(\lambda)$ roots
per insertion amounts to giving the insertion the auxiliary curve
label $\lambda$. The inverse mirror map of \cite{L} selects a
boundary system for a prescribed parameter $\tau$ of positive
Novikov order. We take $\tau=Q^\lambda x$. In order $k$ in $x$
we subtract $k\lambda$ from the curve label and replace $x$ by $s$.
Section~\ref{positive} proves that the remaining labels are
effective. The resulting identification with $H\hatot\Lambda[[s]]$,
called the marking, fixes the unit and is independent of the
auxiliary frames.

Rotation gives an equivariant parameter $z$ of degree two. The
normalization of $\J$ uses a matrix factorization $P=P_-P_+$ into a
series $P_-=1+O(z^{-1})$ in $z^{-1}$ and a factor $P_+$ regular at
$z=0$ (see \eqref{normal}). The first coefficient of the negative
factor already determines multiplication. Put
$U(s)=[z^{-1}]P_-(s,z)$ and write $C_v(s)$ for multiplication by $v$
in the marked product. In $E_b$ the variables $s^i$ are held fixed.
 \begin{main}[Big projective loop cohomology]\label{big}
Definition~\ref{bigdef} gives a unital associative supercommutative
graded algebra
\[
 \LH^*_{\rm big}(M)=(H\hatot\Lambda[[s]],\circ_s).
\]
In the marking above, the product and normalized negative factor are
independent of the auxiliary class $\lambda$, the section and the
very ample polarization. We also write $\LH^*_{\rm big}(M,D,A)$
when specifying the presentation. At $s=0$ one recovers the marked
projective loop algebra, and at $Q=0$ the cup algebra. For every
$v\in H$ and $b\in H^2(M)$,
\begin{equation}\label{eq:diff}
 U(s)1=s,\qquad C_v(s)=\partial_v U(s),\qquad
 C_b(s)=L_b+E_b U(s).
\end{equation}
\end{main}
  
The last identity is the divisor equation. In curve class $\beta$
the operator $E_b$ supplies the intersection number $b\cdot\beta$,
the analogue of the factor $d$ in \eqref{intro:plane}. To obtain
$C_v=\partial_v U$ for an arbitrary class we distinguish one
insertion by a second supported cap and commute it with the total
incidence. Both identities are proved on formal loops.

\subsection{Recovery from the affine theory}
We now relate the two meanings of \emph{big}. A compactification
should single out a family of solutions of the affine Maurer--Cartan
equation for which the product is the projective product. It matters
at what stage we deform. For example, $\LH^*(\A^1)=0$, and a
complete twist of its loop complex by terms of strictly positive
parameter order remains acyclic. Yet the projective algebra of
$\PP^1$ has rank two. We must deform the diagram of pole bounds
before passing to unrestricted loops. There is also a problem with
the coefficients. A pole bound sees the degree against one
polarization, while the projective theory distinguishes all
numerical curve classes.

Take $X=M\setminus D$ with the coordinates of the embedding by $A$.
Choose line bundles $\widetilde L_j$ on $M$ with $\widetilde L_1=\det TM$
for grading and with classes spanning the numerical divisors. Then
\[
 \nu:E\longrightarrow G=\Z^h,\qquad
 \nu(\beta)_j=c_1(\widetilde L_j)\cdot\beta
\]
is injective. Write $L_j=\widetilde L_j|_X$, $S=\C[G]$ and $\mathbf u^g$
for its monomials. On a punctured loop each $L_j$ gives a torsor of
lattices. These torsors add at collision. They let us keep classes
of the same ample degree separate.

A nonnegative integer $n_y$ at $y$ uses $d(\lambda)n_y$ pole marks
there and reduces the pole bound by this number. We call it a tag.
Let $p$ add one tag with its marks at the root. Set
$|x^i|=2-|\phi_i|-2c(\lambda)$ and $x=\sum x^i\phi_i$.
In the canonical family the number of tags on each detached group
equals its order in $x$. The pointed complex splits according to the
difference of these two numbers. Denote its difference-zero part by
$\mathcal U^{0}_{\rm can}$. Its independent variables are $s^i=px^i$.

 \begin{main}[Filtered recovery]\label{recovery}
The principal graphs with the inverse incidence calibration give
a canonical Maurer--Cartan family in the pole-bounded affine theory
of $X$ with these coefficients. In the normalized marking proper
trace gives an isomorphism of filtered graded rings
\begin{equation}\label{intro:recovery}
 \LH^*_{\rm big}(M,D,A)\hatot_{\Lambda,\,\jmath} S[[T]]
       \ \xrightarrow{\;\sim\;}\ H^*(\mathcal U^{0}_{\rm can}),
 \qquad \jmath(Q^\beta)=T^{d(\beta)}\mathbf u^{\nu(\beta)} .
\end{equation}
The trace identifies the normalized negative factors by the same
substitution. In this marking the series supported on
$\jmath(Q^\beta)s^I$ form a subalgebra canonically isomorphic to the
big projective loop algebra. Forgetting tags implements the
substitution $s^i\mapsto\jmath(Q^\lambda)x^i$.
\end{main}
  
We complete the extended free module with $T$ of order one, $s^i$
of order $d(\lambda)$ and $\mathbf u^g$ of order zero. Corollary~\ref{cor:extract}
extracts the coefficients using ordinary pole marks and the lattice
coefficients. For $\A^2\subset\PP^2$ take $\lambda$ to be a line.
Each extra point reserves one root, so the conic term of
\eqref{intro:plane} has weight $2+3=5$, and the degree-$d$ term
has weight $d+(3d-3)=4d-3$. Section~\ref{plane} computes the series
from affine loops. Theorem~\ref{thm} will identify the counts.

\subsection{The big loop connection}
A connection records both the product at each $s$ and how it
varies. Let $M$ be a smooth connected complex projective variety
of positive dimension, $D=\sum_jD_j$ a reduced simple normal
crossings divisor and $A=\sum_j k_jD_j$ very ample with
$k_j\in\Z_{>0}$. We use the marking of Theorem~\ref{big}. Put
$H=H^*(M;\C)$ and let $s=\sum_i s^i\phi_i$ be the full primary
parameter in a homogeneous basis of $H$. The underlying module is
\[
  \mathcal H_M=H\otimes_\C\C[z][[Q,s]],\qquad
  \mathcal H_M/z\mathcal H_M=H\hatot\Lambda[[s]] .
\]
Here $\C[[Q,s]]=\Lambda[[s]]$, with $\beta$ in $Q^\beta$ ranging
over the effective numerical curve classes of $M$.
We complete in ample degree and primary order, with coefficients
polynomial in the rotation variable $z$ of degree two. Reduction
modulo $z$ gives the module of $\LH^*_{\rm big}(M,D,A)$.

For $v\in H$ write $C_v(s)w=v\circ_s w$ and let $\partial_v$
differentiate in the primary direction $v$. For $b\in H^2(M;\C)$
the logarithmic derivative $E_b$ fixes $s,z$ and sends $Q^\beta$
to $(b\cdot\beta)Q^\beta$. As in Dubrovin's formulation of quantum
cohomology \cite{Dub}, put $\nabla_v=\partial_v+z^{-1}C_v(s)$.
For constant homogeneous $u,v$ the two coefficients of the curvature
vanish precisely when
\[
 [C_u,C_v]_{\rm gr}=0,\qquad
 \partial_u C_v=(-1)^{|u||v|}\partial_v C_u .
\]
The first identity follows from associativity and graded
commutativity, the second from $C_v=\partial_v U$. Givental's
equivariant Floer interpretation of quantum differential equations
\cite{Giv} relates differentiation in curve variables to rotation.
Here marked insertions and poles give the primary and curve
directions, respectively. The grading gives the derivative in $z$.

The image of a connected genus-zero stable map is a point or a
connected union of rational curves. A loop collision starts with
local Laurent expansions. We must find the curves joining their
evaluations and prove that this support survives normalization.
This will determine multiplication by holomorphic forms.

Let $\mu_M$ be the grading operator on $H$ and $\mathcal E_M$
the Euler field on the primary space, given by
\[
 \mu_M|_{H^j(M;\C)}=\frac{j-\dim M}{2}\id,\qquad
 \mathcal E_M=c_1(TM)+\sum_i(1-|\phi_i|/2)s^i\phi_i .
\]
Thus $C_{\mathcal E_M}$ multiplies by the indicated element of the
marked algebra. For $f,g\in\mathcal H_M$ put
\[
  S_M(f,g)=(f(-z),g(z))_M,\qquad
  (x,y)_M=\int_M x\cu y\quad(x,y\in H),
\]
extending the Poincar\'e form to the coefficients. We denote by
$\D_M$ the module $\mathcal H_M$ with this pairing and the
connection of the following theorem. Throughout, the Novikov
directions form the abelian Lie algebra $H^2(M;\C)$ acting on
coefficients by $b\mapsto E_b$. We use the connection for this
action together with the primary and grading directions. Restriction
to $\mathrm{NS}(M)_\C$ gives the numerical logarithmic connection.
Classes in the kernel act by commuting endomorphisms.
For instance, for $0\ne b\in H^{2,0}$ on a projective K3 surface
we have $E_b=0$ but $\nabla_b^{\rm Nov}1=b/z$.

 \begin{main}[Connection, support and Hodge structures]\label{main:pair}
The module $\mathcal H_M=H\otimes_\C\C[z][[Q,s]]$ carries a flat
graded connection for these actions, meromorphic along $z=0$. Its covariant
derivatives in the primary, Novikov and grading directions are,
for $v\in H$ and $b\in H^2(M;\C)$,
\begin{equation}\label{eq:loopconnection}
 \nabla_v=\partial_v+z^{-1}C_v,\qquad
 \nabla_b^{\rm Nov}=E_b+z^{-1}C_b,\qquad
 \nabla_{z\partial_z}=z\partial_z+\mu_M-z^{-1}C_{\mathcal E_M}.
\end{equation}
The Novikov operators are indexed by the classes $b$. If $b$
annihilates all curve classes, then $E_b=0$ and $C_b=L_b=b\cu(-)$.
The normalized negative factor $P_-(s,z)\in\End(H)[[z^{-1}]][[Q,s]]$
is the fundamental solution in the primary and Novikov directions.
It satisfies $P_-|_{Q=s=0}=\id$ and
\[
 z\partial_v P_-=P_-C_v,\qquad zE_b(P_-)+L_bP_-=P_-C_b .
\]
Each $C_v$ is graded self-adjoint for $(\, ,\,)_M$, and $S_M$
is horizontal. The coefficient tensors of multiplication and
$P_-$, with the inputs left free, are Hodge equivariant modulo
Tate twists.

For $\beta\ne0$ and any primary monomial $s^I$, the correspondence
classes on $M\times M$ representing
\[
       [Q^\beta s^I]C_v(s),\qquad
       [Q^\beta s^I]P_-(s,z)^{\pm1}
\]
by Poincar\'e duality are supported, coefficientwise in $z$, on
pairs lying on a connected union of rational curves of total
numerical class $\beta$, with multiplicities. For $\beta=0$ they
are supported on the diagonal. For every holomorphic form $\alpha$
on $M$ one has $C_\alpha(s)=L_\alpha=\alpha\cu(-)$.
\end{main}
  
To obtain the pairing we put two pointed systems at the opposite ends of a projective
line. Polynomial tuples give an interpolating pairing whose higher
coefficients disappear in the normalized frames. For Hodge compatibility
we keep evaluation factors as algebraic correspondences before
contracting with any inputs.

The support statement holds with \emph{all} evaluations retained,
including the primary slots and the multiplier
(Theorem~\ref{chain:support}). In particular, for a morphism
$f:M\to S$ of smooth projective varieties the two projected points
agree if $f_*\beta=0$. Otherwise they lie on rational curves on $S$
of degree bounded by that of $f_*\beta$ for any ample divisor.
The proof follows the evaluations through the pointed loop diagrams,
the factorization and the inverse change of parameters.
A holomorphic form has equal pullbacks by the two projections
of this support. In fact the cup multiplication assertion extends
to the algebra generated by the smallest rational Hodge substructures
containing the holomorphic forms (Proposition~\ref{prop:hol-cup}).

\subsection{The big Loop--Floer comparison}
Let $\star_s$ denote the genus-zero quantum product on
$H\hatot\Lambda[[s]]$, with the same numerical curve variables
as in Theorem~\ref{big}. The small comparison
\cite[Theorems~A and~D]{F} identifies
\[
 \left.\LH^*_{\rm big}(M,D,A)\right|_{s=0}
   =\LH^*(M,D,A;\Lambda)
   \ \simeq\ \QH^*_{\rm small}(M;\Lambda).
\]
In the cohomological marking this identifies the two products
on $H\hatot\Lambda$ and the logarithmic parts of the loop and
quantum connections. Explicitly, for $u,v\in H$ and $b\in H^2(M;\C)$,
\[
 u\circ_0 v=u\star_0 v,\qquad
 zE_b+C_b(0)=zE_b+b\star_0(-).
\]
An identification at the origin alone gives no comparison of
the derivatives in an arbitrary
class. For example, in \eqref{intro:plane} the first conic count
requires the third derivative in the point direction. One must identify the contribution of moving positions on the loop
side with that of marked points on stable maps, including all
degenerations in which marks lie on different components.

We use the genus-zero invariants of Kontsevich and Manin \cite{KM}.
The bracket below integrates the indicated evaluation classes
against the virtual fundamental class of stable maps of numerical
class $\beta$. There are $k$ additional marked points, each with
insertion $s$.

 \begin{main}[Big projective Loop--Floer comparison]\label{thm}
Let $M$ be a smooth connected complex projective variety of
positive dimension, $D=\sum_jD_j$ a reduced simple normal crossings
divisor and $A=\sum_j k_jD_j$ very ample with $k_j\in\Z_{>0}$.
Let $H=H^*(M;\C)$ and let $\Lambda$ be the completed monoid
algebra of effective numerical curve classes of $M$.
In the marking of Theorem~\ref{big}, the product $\circ_s$ of
$\LH^*_{\rm big}(M,D,A)$ satisfies, for every $u,v,w\in H$,
\begin{equation}\label{main}
 (u\circ_s v,w)=\sum_{\beta\in E,\ k\ge0}
     \frac{Q^\beta}{k!}\langle u,v,s^k,w\rangle_{0,k+3,\beta}.
\end{equation}
Thus the identity on $H\hatot\Lambda[[s]]$ induces a canonical
isomorphism of graded $\Lambda[[s]]$-algebras
\[
 \LH^*_{\rm big}(M,D,A)=(H\hatot\Lambda[[s]],\circ_s)
 \ \xrightarrow{\;\sim\;}\
 (H\hatot\Lambda[[s]],\star_s)=\QH^*_{\rm big}(M).
\]
In particular the marked algebra is independent of $(D,A)$.
Moreover $P_-(s,z)=\mathsf M_M(s,z)$, the big quantum fundamental
solution of \cite[(2.5)]{I}. The same marking gives an isomorphism
$\D_M\simeq\QDM(M)$ of paired graded connections, where $\QDM(M)$
is the big quantum $D$-module on $\mathcal H_M$ obtained by using
$v\star_s(-)$ for $C_v(s)$ in \eqref{eq:loopconnection}.
\end{main}
  
Taking $k$ derivatives at the origin recovers every genus-zero
primary invariant with $k+3$ insertions. In nonzero curve class
one can also recover those with fewer insertions by adding ample
divisors and using the divisor equation. In particular,
\eqref{main} gives the enumerative interpretation of the coefficients
computed in Corollary~\ref{cor:plane}.

The comparison requires a calculation with additional marks on
both sides of a node. A tail of geometric class $\beta$ containing
$k$ insertions with label $\lambda$ enters the incidence divisor with
multiplicity $d(\beta)+kd(\lambda)$. Exactly this integer occurs in
the normalization equation. Its cancellation explains why the same
operator that recovered the small connection in \cite{F} determines
all primary insertions. In particular, a constant tail carrying
one moving mark still has positive incidence weight. It supplies
the term $L_s$ of $U(s)$ in geometric degree zero. Omitting the
reserved roots would lose this term and hence the classical part
of every primary multiplication operator.

\subsection{Blowups}
A blowup adds copies of the cohomology of its center. Classically
these copies interact with the pullback from the ambient variety
under multiplication. The big product admits a much stronger
decomposition, in which the connection on each new summand is
itself the connection of the center.

Let $i:Z\hookrightarrow X$ be a smooth connected closed subvariety
of a smooth connected complex projective variety $X$. Write
\[
 \pi:Y=\operatorname{Bl}_Z X\longrightarrow X,\quad
 j:F=\PP_Z(N)\hookrightarrow Y,\quad p:F\to Z .
\]
Here $N=N_{Z/X}$, $r=\rk N\ge2$ and $m=r-1$. We use lines in projective bundles. Set $\rho=c_1(N)$,
$\xi=c_1(\OO_F(1))$ and $x_l(v)=j_*(\xi^l p^*v)$.
Write $H(M)=H^*(M;\C)$ with the parity of ordinary degree.
The additive decomposition
\[
 H(Y)=\pi^*H(X)\oplus\bigoplus_{l=0}^{m-1} x_l H(Z)
\]
does not split cup multiplication. For instance,
$\pi^*u\cu x_l(v)=x_l(i^*u\cu v)$. A useful motivation for a
splitting after deformation comes from mirror symmetry. A
modification of a variety can correspond on the mirror to deforming
a potential. If the deformed potential has isolated critical points,
its Jacobian algebra splits into local algebras at those points.
For a blowup one expects to distinguish the contributions of the
ambient variety and the center. To identify them as connections one
must also determine how their parameters vary.

For point centers Bayer \cite{Bayer} studied the splitting of
quantum multiplication in his work on generic semisimplicity.
The conjecture for general smooth centers arose in the work of
Katzarkov, Kontsevich, Pantev and Yu, as recounted in
\cite[Remark~1.7]{I}. Iritani proved the decomposition by shift
operators and Fourier analysis on an equivariant master space
\cite{I} and established its Hodge compatibility in \cite{IH}.
His use of a torus action, a shift and critical values informs
our construction. We realize the two required restriction maps
on formal-loop complexes.

The blowup formula itself gives a second reason for working with
the big product. Let $q$ now record the class of a line in a fiber
of $F$. Even at the origin of the primary space of $Y$, the parameter
on the ambient factor begins in projected degree zero with
$q^{-1}[Z]$. This is a translation in the direction of the class
of the center, of cohomological degree $2r\ge4$. It takes us
outside the divisor directions.

We use the following maps of monomials and constants.
\begin{equation}\label{intro:nov}
 \begin{aligned}
 Q_Y^\gamma&\longmapsto Q_X^{\pi_*\gamma}q^{-[F]\cdot\gamma},
 & Q_Z^\beta&\longmapsto Q_X^{i_*\beta}q^{-\rho\cdot\beta/m},\\
 \eta_j&=e^{-2\pi\mathrm i(j+1/2)/m} q^{1/m},
 & h_j&=2\pi\mathrm i(j+1/2)\rho/m,\qquad 0\le j<m .
 \end{aligned}
\end{equation}
Thus $\eta_j^m=-q$. The logarithmic $q$ operator has residue
$C_{-[F]}$ on $Y$ and, before pulling back primary parameters,
$-C_\rho/m$ on each center. The constant divisor translation
$h_j$ on $Z$ multiplies the indicated monomial by
$\exp(h_j\cdot\beta)$, giving $Q_X^{i_*\beta}\eta_j^{-\rho\cdot\beta}$.
A direction $b\in H^2(X;\C)$ acts at fixed $q$ with indices
$\pi^*b,b,i^*b$ on $Y,X,Z$, respectively, by the projection
formula. We retain these indices also when $E_b=0$.
In this case the induced coefficient derivations vanish on
all three targets.
For $V=Y,X,Z$, write $Q_V$ for the monomials of effective
numerical curve classes on $V$ and use the paired loop connection
$\D_V$ of Theorem~\ref{main:pair}, with the cup product for a point.
Let $s$ be the full graded primary parameter of $H(Y)$ and
$|q|=2m$. Put $e=m$ for $r$ even and $e=2m$ for $r$ odd. We use
\[
 K=\C((q^{-1/e})),\qquad
 R=\C[z]((q^{-1/e}))[[Q_X,s]] .
\]
Thus we complete in projected ample degree and primary order,
with a polynomial in $z$ at each power of $q^{1/e}$.
The substitutions \eqref{intro:nov} are applied to the homogeneous
structure coefficients of the connections. They need not extend
to arbitrary completed Novikov series.

 \begin{main}[Blowup formula for the big loop connection]\label{main:split}
Let $Y=\Bl_Z X$ for a smooth connected complex projective variety
$X$ and a smooth connected closed center $Z\subset X$ of codimension
$r\ge2$. Put $m=r-1$. After the monomial changes \eqref{intro:nov}
there are primary parameters of total degree two
\[
 t_X\in H(X)\otimes_\C K[[Q_X,s]],\qquad
 t_j\in H(Z)\otimes_\C K[[Q_X,s]]\quad(0\le j<m)
\]
and an isomorphism over $R$ of the big loop connections
\begin{equation}\label{intro:split}
      \Psi:\D_Y\xrightarrow{\ \sim\ }
              t_X^*\D_X\oplus\bigoplus_{j=0}^{m-1}t_j^*\D_Z .
\end{equation}
Each pullback uses the chain rule in the primary and Novikov
variables. The map $\Psi$ preserves the pairing and intertwines
the primary, logarithmic and grading operators. The ambient row has
degree zero and each center row has degree $-r$. At $Q_X=s=0$ one has
\[
 t_X=q^{-1}[Z]+O(q^{-2}),\qquad
 t_j=m\eta_j1_Z+h_j+O(q^{-1/m}).
\]
There are choices of square roots $c_j^2=-1/(m\eta_j^r)$ for
which the initial rows $G=\Psi|_{Q_X=s=0}$ satisfy, for
$v\in H(X)$, $w\in H(Z)$ and $0\le l<m$,
\[
 \begin{aligned}
  G_X\pi^*v&=v+O(q^{-1}),&
  G_X x_l(w)&=O(q^{-1}),\\
  G_j\pi^*v&=c_j\big(i^*v+O(\eta_j^{-1})\big),&
  G_jx_l(w)&=-c_j\eta_j^{l+1}
                           \big(w+O(\eta_j^{-1})\big).
 \end{aligned}
\]
With $Q_X,q$ held fixed, the primary differential of
$t=(t_X,t_0,\ldots,t_{m-1})$ is an isomorphism of algebras
over $K[[Q_X,s]]$,
\[
 d_s t:\ (H(Y),\circ_s)\xrightarrow{\;\sim\;}
          (H(X),\circ_{t_X})\times
          \prod_{j=0}^{m-1}(H(Z),\circ_{t_j}),
\]
where scalar extensions are understood. The construction is
equivariant for the Hodge group modulo Tate twists.
\end{main}
  
No hypothesis on the generators of $H(Z)$ or on injectivity of
$i_*$ on curves is used. We can fix the signs as in \cite[(5.19)]{I} by taking
\[
       c_j=m^{-1/2}\exp\big(\pi\mathrm i(jr+1/2)/m\big)
                                q^{-r/(2m)} .
\]
The character on a center
class is applied before adding the contributions over a projected
class. The convention of \cite{I} uses $\lambda_j=-\eta_j$.
There is no specialization of an arbitrary series at a numerical
value of $q$ in this assertion.

The vertical theory comprises all multiples of the exceptional
line, with all primary parameters. Its direct decomposition in
Theorem~\ref{split} supplies the initial data $G,t^\circ$,
with the constant divisor shifts fixed as in \eqref{intro:nov}.
Let $M_Y(Q_X,s)$ and $M_\oplus(Q_X,u)$ denote the relative
solutions of Section~\ref{criterion}, normalized to the identity at
the origin of their variables. On the sum $u$ is measured from
$t^\circ$. For instance
\[
 z\partial_v M_Y=M_Y C_v,\qquad
 zE_bM_Y+L_{\pi^*b}M_Y=M_Y C_{\pi^*b}
\]
for a projected ample class $b$. These equations and the initial
condition determine the solution by nilpotence of the cup residue.
Factor in the ideal $(Q_X,u)$,
\[
  G^{-1}M_\oplus(Q_X,u)G=B_- B_+,\qquad
  B_--1\text{ strictly negative in }z,\quad B_+\text{ regular}.
\]
Our precise assertion about the choice of gauge is
\begin{equation}\label{intro:matrix}
 M_Y(Q_X,v(Q_X,u))=B_-,\qquad
 v(Q_X,u)=[z^{-1}]B_-1_Y .
\end{equation}
The parameter maps of Theorem~\ref{main:split} are $t^\circ+u$
after inversion of $s=v(Q_X,u)$. In particular the second
coefficients on the unit agree, as in \eqref{missing}.

The affine Maurer--Cartan family supplies moving insertions,
a pointed complex, and commuting incidences. Merely deforming
the vertical idempotents determines the ranks of the summands.
The missing information is the connection on each summand.
We exhibit two maps out of the same auxiliary pointed complex.
The first lands on $Y$ and converts the auxiliary variable $y$
into $J'q$, where $J'$ is a logarithmic operator. The second
lands on $Z$ after localization, correction for normal directions
and continuation on the cover $u(u-\lambda)^m=-y$. An
interpolation by differential operators makes these two maps
linear over the same ring. Their quotient gives the required
center row. A regular row on a suitable slice suffices by
Corollary~\ref{ob:slice}. The proof of Theorem~\ref{main:split}
uses the loop constructions of Part~I and is independent of the
stable-lift comparison of Part~II.

 \begin{maincor}[Iritani's formula with numerical curve coefficients]\label{transfer}
Let $X$ be a smooth connected complex projective variety,
$Z\subset X$ a smooth connected closed subvariety of codimension
$r\ge2$, $Y=\Bl_Z X$ and $m=r-1$. For $V=Y,X,Z$ let $\QDM(V)$
be the big genus-zero quantum $D$-module of Theorem~\ref{thm},
with the ordinary theory for a point. Over
$R=\C[z]((q^{-1/e}))[[Q_X,s]]$, where $e=m$ for even $r$ and
$e=2m$ for odd $r$, the coefficient changes \eqref{intro:nov}
and the primary maps $t_X,t_j$ of
Theorem~\ref{main:split} give a paired graded decomposition
\[
 \QDM(Y)\simeq t_X^*\QDM(X)\oplus
                    \bigoplus_{j=0}^{m-1} t_j^*\QDM(Z)
\]
compatible with the Hodge action modulo Tate twists.
\end{maincor}
  
The identification with the connection defined by stable maps
uses Theorem~\ref{thm} on the three targets. Thus the formal-loop
proof of the decomposition and the comparison of definitions
are logically separate.

\subsection{Hodge atoms and their multiplicities}
The blowup formula suggests studying the summands of a connection
even when no blowup is specified. On the mirror side a potential
with isolated critical points gives a model for the information
one might retain. Its vanishing cohomology has local contributions
at the critical points, each carrying Hodge data. The dimensions
of these contributions alone forget which Hodge structures occur
together. Moreover, several critical points can have the same
critical value.

Katzarkov, Kontsevich, Pantev and Yu \cite{KKPY} formulated a theory
of Hodge atoms directly on the quantum side, without choosing a
mirror. They consider multiplication by the Euler field with
parameters restricted to Hodge classes.
A generalized eigenspace carries a representation of the Hodge
group. Its invariant subspace records the Hodge classes, and its
weight-$k$ subspace for the Hodge circle records the classes of
type difference $p-q=k$. The representation also distinguishes
the contributions of different rational Hodge structures to
a given type difference, up to Tate twist. See \cite[Definition~5.26 and
Remark~5.29]{KKPY} and the formulation in terms of coarse atoms
in \cite[Definition~3.13]{CKK}.

The atomic multiplicities of \cite[\S5.2.6.2]{KKPY} are additive
under blowups, and a projective bundle of relative dimension
$r-1$ multiplies them by $r$. We develop the theory of these
multiplicities for the big loop connection. The algebraic idea
is elementary. If a finite dimensional commutative algebra $A$
splits into local factors, the primitive idempotents $e$ project
both the algebra and each of its modules onto corresponding pieces,
\[
                 A=\bigoplus_e eA,\qquad M=\bigoplus_e eM .
\]
For example, in the calculation for $\PP^1$ in Section~\ref{intro:project},
multiplication by twice the point class has the two eigenvalues
$\pm2\sqrt{q_0q_\infty}$ after adjoining the square root. The two
projectors split the algebra into two lines. In general a local
factor can have dimension greater than one.

We select factors by their size on one module and measure their
contribution on another. We do this at the geometric generic point.
A rank formula gives lower bounds from a single specialization, even
when several generic eigenvalues coalesce.

From now on varieties are smooth, connected and projective over
$\C$ unless otherwise specified. For such a variety $V$ put
\[
 A_V=\bigoplus_p\bigl(H^{2p}(V;\Q)\cap H^{p,p}(V)\bigr)\otimes_\Q\C,
 \qquad W_k(V)=\bigoplus_{j\ge0}H^{k+j,j}(V)\quad(k\ge1).
\]
Take a homogeneous basis $(\phi_i)$ of $A_V$ consisting of rational
Hodge classes and restrict $s=\sum_i s^i\phi_i$ to these directions.
For a simple effective polarizable rational Hodge structure $T$ of
weight $k\ge1$ let $W_T(V)$ be the sum over $j$ of the $(k,0)$ parts
of the $T$-isotypic summands of $H^{k+2j}(V,\Q)(j)$. The Tate twist
$(1)$ decreases both indices by one. Put
\[
 R_V(s)=\C[[Q_V,s]],\qquad K_V=\overline{\operatorname{Frac} R_V(s)},
\]
where $Q_V$ records effective numerical curve classes. By
Theorem~\ref{main:pair} the big loop product $\circ_s$ makes $A_V$
an algebra over $R_V(s)$ acting on $W_k(V)$ and $W_T(V)$ after
scalar extension. We use the same symbols over $K_V$, the field
of the geometric generic point.

For finite direct sums $M,N$ of these modules and the regular
module $A_V$, and $d\in\Z_{\ge0}$, put
\begin{equation}\label{eq:mu}
 \mu_d(V;M,N)=\sum_{\substack{e\ \mathrm{primitive\ idempotent\ of}\ A_V\\
                            \dim eM\le d}}\dim eN .
\end{equation}
We use the same choices of modules on every variety.
The bound on $\dim eM$ selects the local factors and $\dim eN$
measures their contribution. For instance, taking $M=W_k(V)$,
$N=W_T(V)$ and $d=1$ counts the factors whose type-difference-$k$
part is a line belonging to the $T$-isotypic summand. The entire
generalized eigenspace can have larger dimension.

 \begin{main}[Generic Hodge multiplicities]\label{multiplicities}
Let $V$ be a smooth connected complex projective variety.
Over $K_V$ take the Hodge algebra $(A_V,\circ_s)$ and let $M,N$
be finite direct sums of $A_V$, $W_k(V)$ and $W_T(V)$ as above.
Fix an integer $d\ge0$. Multiplication by the Euler field
$\mathcal E_V$ of Theorem~\ref{main:pair} separates the local
factors of $A_V$. The nonzero summands $eM$ and $eN$ are the
corresponding generalized eigenspaces on the two modules.

For independent variables $b_i$ put $\mathbb F=K_V(b_i)$ and
$b=\sum_i b_i\phi_i$. Let $f_M,f_N$ be the characteristic
polynomials of $C_b$ on $M,N$ over $\mathbb F$. For any integer
$L\ge\max(1,\dim_{K_V}N)$, $\mu_d(V;M,N)$ is the dimension over
$\mathbb F$ of the ideal in $\mathbb F[\lambda]/(f_N)$ generated by
\[
           \bigl(f_M^{(j)}(\lambda)\bigr)^L,\qquad 0\le j\le d .
\]
Here $f_M^{(0)}=f_M$ and the derivatives are in $\lambda$.
For any field specialization of $R_V(s)$ and any specialized
multiplier the corresponding dimension is at most $\mu_d(V;M,N)$.

Let $Y=\Bl_Z X$ for a smooth connected complex projective variety
$X$ and a smooth connected closed center $Z$ of codimension $r\ge2$.
Using the same module choices over the respective fields
$K_Y,K_X,K_Z$, one has
\[
       \mu_d(Y;M,N)=\mu_d(X;M,N)+(r-1)\mu_d(Z;M,N).
\]
\end{main}
  
The differential of the joint parameter map in Theorem~\ref{main:split}
identifies the algebras and the indicated modules. A separate issue
is whether the center still contributes its \emph{generic} multiplicity.
Distinct numerical classes on $Z$ can acquire the same monomial
in \eqref{intro:nov}. Following Rudd \cite[Lemmas~3.1 and~7.1]{Rudd},
we retain the independent divisor parameters on each factor.
The resulting exponentials separate all classes above a fixed
projected class. This gives equality for every rank in the theorem.
We do not have to continue an individual idempotent around the
analytic spectral cover.

\subsection{Birational invariants and irrationality}
The intermediate Jacobian obstruction of Clemens and Griffiths
\cite{CG} for a cubic threefold exploits the restrictions on the
Hodge structures which can come from curves. In higher dimensions
the possible centers have richer cohomology. Hodge atoms give
additional information by recording which classes lie together in
a generalized eigenspace. Katzarkov, Kontsevich, Pantev and Yu used
this principle to prove the irrationality of the very general cubic
fourfold \cite[Theorem~6.8]{KKPY}.

To see how the blowup formula enters, recall that a birational
map between smooth projective $d$-folds factors into blowups and
blowdowns along smooth centers \cite{AKMW}. Every nontrivial
center has dimension at most $d-2$. For a multiplicity $I$ as in
Theorem~\ref{multiplicities} the change at a blowup is
\[
      I(\Bl_Z X)-I(X)=(\operatorname{codim}_X Z-1)I(Z).
\]
Consequently, if $I$ vanishes in dimensions at most $d-2$ it is a
birational invariant in dimension $d$. If in addition $I(\PP^d)=0$,
a positive value obstructs rationality.

This is the principle behind the criterion of
\cite[Proposition~5.30]{KKPY} in terms of the least dimension in
which an atom can occur. Our task is to find a condition on a
generalized eigenspace that excludes every possible center and
can be detected by the rank formula.

For fourfolds the largest centers are surfaces. Curves and
points have no classes of type difference two. On a minimal
surface with a holomorphic two-form the Hodge algebra is local
and already has dimension at least three, accounting for the
unit, an ample class and the point class. This suggests counting
type difference two only on factors with at most two Hodge classes.
We put
\begin{equation}\label{delta}
 \delta(V)=\mu_2(V;A_V,W_2(V))
          =\sum_{\dim eA_V\le 2}\dim eW_2(V).
\end{equation}

 \begin{main}[Fourfold criterion]\label{test}
The integer $\delta$ is a birational invariant of smooth projective
complex fourfolds. In particular, suppose that at $s=0$, over an
algebraic closure of the Novikov fraction field, multiplication by
some $b\in A_V$ has a generalized eigenspace of dimension at most
two on $A_V$ and the same eigenvalue occurs on $W_2(V)$. Then $V$ is
irrational.
\end{main}
  
 \begin{maincor}[Cubic fourfolds, cf.\ {\cite[Theorem 6.8]{KKPY}}]\label{cubicmain}
Let $V\subset\PP^5$ be a smooth cubic fourfold whose rational Hodge
classes are generated by the hyperplane class $h$. At $s=0$, with
$q$ recording the class of a line,
\[
        \det(T-C_h|_{A_V})=T^2(T^3-27q),\qquad C_h H^{3,1}(V)=0 .
\]
Hence $V$ is irrational. This applies in particular to a very general
cubic fourfold.
\end{maincor}
  
We compute the characteristic polynomial from the closure of a
single-pole evaluation graph. The use of the full blowup theorem
enters through birational invariance.

\subsection{Realization in low dimensions and first stabilization}
A variety $X$ is stably rational if $X\times\PP^m$ is rational
for some $m\ge0$. The first stabilization $X\times\PP^1$ illustrates
a difficulty with extending an irrationality criterion to such
products. The projective bundle formula doubles the atomic
multiplicities, but the largest possible dimension of a center
also increases by one. For a fourfold the new centers are
threefolds. Thus even a multiplicity that detects irrationality
of $X$ and doubles on the product must be tested on a new class
of varieties.

For every smooth complex cubic \emph{threefold}, irrationality
after one stabilization was proved by Rudd
\cite[Theorem~1.1]{Rudd} and independently by Gong and Xu
\cite[Theorem~1.1]{GX}. See also Carazolli et al.\
\cite[Proposition~5.5 and its application]{CCKKM}. These proofs
use residues or exponents of the quantum connection. Rudd treats
all Fano threefolds of Picard rank one \cite[Theorem~1.2]{Rudd}.

For fivefolds, Cavenaghi, Katzarkov and Kontsevich
\cite[Theorem~5.8]{CKK} prove irrationality in the presence of
a coarse atom whose part of type difference three is nonzero
and whose space of Hodge classes has dimension at most three.
For a cubic fourfold $X$ one has $W_3(X\times\PP^1)=0$.
The line $H^{3,1}(X)$ instead gives two lines of type difference
two on the product, in bidegrees $(3,1)$ and $(4,2)$.

In dimension $d$ we consider type difference $k=d-3\ge1$.
The largest possible center has dimension $k+1$, so it too can
carry two copies of a space of holomorphic $k$-forms, related
by hard Lefschetz. To distinguish these possibilities we record
both the splitting of $W_k$ under multiplication and the rational
Hodge constituents on the resulting summands. The examples in
Table~\ref{tab:compare} illustrate why either piece of information
alone can be insufficient.

Fix a simple effective polarizable rational Hodge structure $T$
of weight $k$ with $h^{k,0}(T)=1$. Set
\begin{equation}\label{nu}
 \nu_T(V)=\mu_1(V;W_k(V),W_T(V))
         =\#\{e:\dim eW_k(V)=1,\ eW_T(V)\ne0\}.
\end{equation}
Here and below $e$ runs through the primitive idempotents of the
geometric generic Hodge algebra. Since $eW_T(V)\subset eW_k(V)$,
a factor contributes exactly when $eW_T(V)=eW_k(V)$ is a line.
By Theorem~\ref{multiplicities},
\[
 \nu_T(\Bl_Z V)=\nu_T(V)+(\operatorname{codim}_V Z-1)\nu_T(Z).
\]

\smallskip\noindent\emph{Three examples.}
Let $X$ be a very general smooth cubic fourfold and let
$T=H^4_{\rm prim}(X,\Q)(1)$. Let $D$ be a smooth Pl\"ucker
hyperplane section of the variety of lines on $X$. This
threefold has the dimension of a possible center in a fivefold.
For comparison, let $S\subset\PP^3\subset\PP^5$ be a smooth
quartic K3 surface in a linear subspace. The middle row of
Table~\ref{tab:compare} is a rational fivefold.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\centering
\captionof{table}{Type difference two and the primitive Hodge structure of $X$}
\label{tab:compare}
\smallskip
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
$V$ & $\dim W_2(V)$ & $\dim W_T(V)$ &
$\#\{e:\dim eW_2(V)=1\}$ & $\nu_T(V)$\\
\midrule
$D$                   & $2$ & $2$ & $0$ & $0$ \\
$\Bl_S\PP^5$          & $2$ & $0$ & $2$ & $0$ \\
$X\times\PP^1$        & $2$ & $2$ & $2$ & $2$ \\
\bottomrule
\end{tabular*}
\end{minipage}
\par\medskip

The threefold $D$ carries two copies of $T$ up to Tate twist.
Their lines of type difference two belong to the same local factor.
On the rational blowup the two lines of type difference two
belong to distinct factors and neither comes from $T$. On the stabilized cubic the
two lines are separated and both come from $T$. We verify all
three rows in Section~\ref{sec:limits}.

 \begin{main}[Realization in low dimensions]\label{realization}
Let $k\ge1$ and let $T$ be a simple effective polarizable rational
Hodge structure of weight $k$ with $h^{k,0}(T)=1$.
The following conditions are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item Some smooth projective $V$ of dimension at most $k+1$
satisfies $\nu_T(V)>0$.
\item For some smooth projective $k$-fold $S$ with $h^{k,0}(S)=1$,
$\Hom_{\HS}(T,H^k(S,\Q))\ne0$.
\item Two birational smooth projective $(k+3)$-folds have
different values of $\nu_T$.
\end{enumerate}
\end{main}
  
The essential implication is \textup{(i)}$\Rightarrow$\textup{(ii)}.
On a non-uniruled $(k+1)$-fold the positive-degree corrections
vanish on $W_k$ and every nonzero $eW_k$ has even dimension.
For a uniruled $(k+1)$-fold with $W_k\ne0$, a suitable model of
the maximal rationally connected fibration has a $k$-dimensional
base $S$. Every Hodge multiplier on the two copies of $H^{k,0}(S)$
acts by a matrix $M\otimes\id_{H^{k,0}(S)}$ with $M$ of size two.
A one-dimensional summand therefore forces $h^{k,0}(S)=1$.
If the line belongs to $W_T$, the Hodge structure $T$ embeds
in $H^k(S,\Q)$.

 \begin{main}[First stabilization]\label{stab}
Let $k,T$ be as in Theorem~\ref{realization}. Assume
\begin{equation}\label{condition}
 \Hom_{\HS}(T,H^k(S,\Q))=0
 \quad\text{for every smooth projective $k$-fold $S$ with $h^{k,0}(S)=1$.}
\end{equation}
For a smooth projective $(k+2)$-fold $X$ with
$W_T(X)=W_k(X)$ of dimension one, the first stabilization
$X\times\PP^1$ is irrational and satisfies
\mbox{$\nu_T(X\times\PP^1)=2$}.
\end{main}
  
By Theorem~\ref{realization}, condition~\eqref{condition} is
necessary and sufficient for birational invariance of $\nu_T$
in dimension $k+3$. To compute the count it suffices to use
the small product in the curve classes of the fibers over $X$.
The degree-one term already separates the two lines.

 \begin{maincor}[Cubic fourfolds after one stabilization]\label{cubic}
Let $X$ be a very general smooth complex cubic fourfold and
$T=H^4_{\rm prim}(X,\Q)(1)$. Then
\[
 \min\{\dim V:\nu_T(V)>0\}=4,\qquad \nu_T(X\times\PP^1)=2.
\]
In particular the fivefold $X\times\PP^1$ is irrational.
\end{maincor}
  
The minimum concerns a local factor whose entire part of type
difference two is a single line belonging to $T$. The Hodge
structure $T$ itself already occurs on $D$. The key numerical
fact is that $T$ has rank $22$,
whereas the transcendental cohomology of a projective surface
of geometric genus one has rank at most $21$.

We were informed that Corollary \ref{cubic} was also proved in \cite{JL} in terms of quantum cohomology. Our proof is in terms of formal loops.

 \begin{maincor}[Hodge conservation]\label{conserve}
Let $X$ be a very general smooth complex cubic fourfold and $Y$
any smooth complex cubic fourfold. If $X\times\PP^1$ and
$Y\times\PP^1$ are birational, there is an isomorphism of rational
Hodge structures
\[
            H^4_{\rm prim}(X,\Q)\simeq H^4_{\rm prim}(Y,\Q).
\]
\end{maincor}
  
This last assertion is about rational Hodge structures without a
specified polarization. Compare Rudd's conservation result for
threefolds \cite{Rudd}. Already in dimension six a fourfold can
occur as a center. A rational example in Section~\ref{sec:limits}
shows why the argument stops after one stabilization.

\subsection{Organization}
The construction in Part~I leads to two independent arguments.
Part~II identifies the big loop connection with the quantum
connection. Part~III proves the blowup formula directly for
formal loops. The applications in Parts~IV and~V use the second
argument together with the support and Hodge results of Part~I.

In Part~I, Sections~\ref{aff:section}--\ref{artin} construct the
affine family, Sections~\ref{positive}--\ref{tagged} give the
projective product and its recovery, and
Sections~\ref{sec:boundary}--\ref{sec:hodge} establish independence,
flatness, support and Hodge compatibility. Part~III first computes
the exceptional operator and the vertical decomposition, then
constructs the ambient and center maps in all degrees. Part~IV
develops the multiplicity formula and applies it to fourfolds.
Part~V proves the realization criterion in
Sections~\ref{centers}--\ref{sec:vertical-center}, computes the
effect of the projective line in Section~\ref{end}, and treats
cubic fourfolds, including Table~\ref{tab:compare}, in
Section~\ref{sec:limits}.

\smallskip\noindent\emph{Inputs from earlier work.}
For the affine theory we use the normalized complexes, finite
presentations, specialization and the pole-stage unit of
\cite[\S\S3--11]{LM}. The flag model for systems uses the
coherent diagram construction of \cite[\S4]{L}.
The projective arguments use the collision, support and normalization
theorems of \cite[Theorems A--C, \S\S5--9]{L}. For
Theorem~\ref{thm} we also use the comparison of boundary systems,
the stable lift spaces and their virtual chains on finite charts,
including the functorial comparisons for supported cuts, and
the two transports of \cite[\S\S2--8]{F}. The one- and two-mark
integration formulas of \cite{F} require an extension to arbitrary
distributions of marks. We prove it in Lemma~\ref{cut}.
The comparison of Part~II transfers the loop decomposition to
quantum cohomology and gives the quantum versions of the multiplicity
formula and the realization criterion. The loop decomposition
and the irrationality proofs use neither this comparison nor
Iritani's decomposition theorem. The only use of the latter for
the application is in the independent verification following
the last example in Section~\ref{sec:limits}.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\begingroup
\renewcommand{\addcontentsline}[3]{}
\subsection*{AI use}  AI was an essential collaborator in the development of the project on {\it Loops and mirrors}, which was conceived, guided, and curated by N. Budur. This paper is part of this project, however its AI-generated content has not yet been verified. We were informed that Corollary \ref{cubic} was also proved via AI in \cite{JL} in terms of quantum cohomology. The proof here is in terms of formal loops.

\subsection*{Acknowledgements} We thank Y.~Kawamata for a question that led to a part of this article. 

The work was supported by KU Leuven
Methusalem METH/21/03 and FWO grants G0B3123N and G021127N.
The project used LLMs available with a ChatGPT Pro subscription.
\endgroup

\clearpage
\part{Big loop cohomology}

\section{Formal loops and collision diagrams}\label{aff:section}

There are two integers in the construction. One counts points allowed
to move on the source line. The other bounds the poles of a loop.
To deform the affine loop ring we must let the second tend to infinity
even when the first is zero. To retain the information needed for
compactification we must also keep the construction before that limit.

\subsection{Collision complexes}\label{aff:collision}
Let $X$ be smooth affine over $\C$. Work over $\C$, in parity grading,
or in integer grading with the choice of a nowhere vanishing volume
form. We use the normalized finite factors, localization and exterior
products of \cite[\S\S3--11]{LM}. We recall precisely which diagrams
are used. Choose a polarized compactification and affine generators
$g_\nu$ as there, with embedding multiple $r$. For positions
$w=(w_i)_{i\in I}$ set
\[
 q=\prod_{i\in I}(z-w_i),\qquad
 \OO_w=\varprojlim_k \C[z]/(q^k),\qquad
 K_w=\OO_w[1/q].
\]
The same formulas over a test algebra define the varying source.
For bounds $p_i\ge0$ take maps $\gamma:\operatorname{Spec}K_w\to X$
such that
\[
             \prod_i(z-w_i)^{rp_i}g_\nu(\gamma)\in\OO_w
                    \quad\text{for every }\nu .
\]
At coincident positions the bounds add. At separated groups of positions
the Chinese remainder isomorphism gives the product of the families.
For a locally closed semialgebraic set $U$ of positions denote the
normalized Borel--Moore complex by $C_{I,\mathbf p}(U)$. The normalization
counts the loop directions only. In particular a freely varying complex
position contributes a shift $[2]$ in cohomological conventions.

Write $B_p=B_p(X)$ for the one-point complex at zero and set
\begin{equation}\label{aff:colim}
 B=B(X)=\mathop{\mathrm{colim}}_p B_p,\qquad
 \LH^*(X)=H^*(B),\qquad
 C_I(U)=\mathop{\mathrm{colim}}_{\mathbf p\in\N^I} C_{I,\mathbf p}(U).
\end{equation}
These are filtered homotopy colimits along closed traces. A bound at
a distinguished position, called a root, also goes to infinity in
$C_I$. The second version, denoted by a superscript $\mathrm{bd}$,
uses bound one at each moving point and zero at each root. More
generally a point carrying a positive integral charge can be given
that bound, with total charge as weight. We use unit charges below.
There are comparison maps from the bounded diagrams to the unrestricted
ones.

Here are two compatibility facts about these conventions.
First, in the unrestricted diagrams a surjection of sets $I\to L$
gives a closed trace from the family on $L$ into the family on $I$
along the indicated equalities of positions. On the diagonal the
source completion is unchanged, and summing the bounds over each
fiber gives a cofinal system on $L$. The map at a given input bound
can be computed at any output bounds with sufficiently large sums.
Taking componentwise maxima compares all such choices. The same
rule works at fixed bounds if the input bounds are the corresponding
sums. These traces compose and commute with restrictions and separated
products by proper base change. Second, the unrestricted diagrams are
intrinsic. If $h_\mu$ is a second choice of generators, polynomial
substitution of degree at most $d$ carries the bounds $\mathbf p$
into $c\mathbf p$ as soon as $c r_h\ge d r_g$. The inclusions are
closed by the finitely many negative coefficient equations in the
reverse substitution, as in \cite[\S11.3]{LM}. The two substitutions
interleave the diagrams. They work on every finite diagram of
separations, coincidences and changes of parameter, with the same
constants. Composite comparisons are the original transitions after
enlarging the bounds. This proves independence for the whole diagram.
There is no analogous assertion identifying the individual filtrations.

\subsection{Systems and a distinguished insertion}\label{aff:systems}
We describe the construction on complexes. Using cohomology classes
on each separation open alone would omit the homotopies on multiple
intersections. For a finite nonempty $I$ let $P_I$ be the poset of
partitions ordered from coarser to finer, and $P_I^\circ$ its subposet
with the one-block partition removed. Put
\begin{gather*}
 U_\pi=\{w\in\C^I:w_i\ne w_j\ \text{if $i,j$ lie in different blocks of }\pi\},
 \\
 V_I=\operatorname{Tot}_{P_I} C_I(U_\pi),\qquad
 W_I=\operatorname{Tot}_{P_I^\circ} C_I(U_\pi).
\end{gather*}
A cochain on a flag $\pi_0<\cdots<\pi_k$ takes values in
$C_I(U_{\pi_k})\otimes\Omega^\bullet_{\rm poly}(\Delta^k)$.
Faces forget vertices, restricting to the final open when the last
vertex is forgotten. Use degeneracies for repetitions. Products of
forms are taken on the same simplex.

We use the simultaneous cochain model of \cite[\S4]{L}. For clarity,
one can include in its rectification the diagonal traces above.
An operation first takes an exterior product on disjoint configurations,
restricts to an open there and repeats positions along a surjection,
with closed image in the output open. More precisely the source on
which the trace is taken is the inverse image of the output open on
the prescribed diagonal. It must lie in the input opens and separate
distinct inputs. An empty inverse image gives the zero operation.
These correspondences compose by pullback. On compact supports the
dual operations restrict to the closed diagonal and extend by zero
from the resulting open in the product. The base change identifications
for composition are coherent, since on every subtree they identify
the same restriction and extension by zero.

For the rectification of \cite[\S4]{L} use the reduced linearization
of this colored operad. In each profile divide the free vector space
by the span of the empty correspondences. These spans form an
operadic ideal since further pullbacks of an empty correspondence
are empty. In the coherent diagram such operations factor through
the complex of the empty space. On a subtree with empty pullback
the base change identifications pass through the same zero object,
also after any further pullback. If different subtrees give the empty composite, refine to the
pullback for the entire tree. Keep the empty factor on this common pullback
before applying compact supports. The comparison uses only
maps to and from its zero object, whose spaces of choices are
contractible. Thus
one can use the tree resolution
of the reduced operad, with nonempty vertex labels and zero on a
contracted face whose composite is empty. Its symmetric collections
are projective over the permutation groups in characteristic zero,
also with parity grading. In the rectified model a diagonal trace
followed by restriction to an open splitting a repeated block
therefore vanishes on chains.
One may first include bound transitions and then take the filtered
colimits. Only finite tensor products are used at this step.

By descent and extension of polynomial forms from simplex boundaries,
$V_I\to W_I$ is a degreewise surjective model for restriction off the
small diagonal. Indeed intersections correspond to common refinement,
and the full poset has an initial object. The kernel $K_I$ therefore
computes chains supported on that diagonal. With $E=V_{\{1\}}$ we have
\begin{equation}\label{aff:kernel}
 E\simeq B[2],\qquad \delta_I:E\xrightarrow{\ \sim\ } K_I,
 \qquad K_I^{\rm bd}\simeq B_{|I|}[2].
\end{equation}
Here $\delta_I$ repeats the single position. Translation trivializes
the family over that line. The stabilizer acts trivially on the
diagonal, so the conclusions hold on invariants. More generally write
$\delta_\pi:V_{I/\pi}\to V_I$ for repetition along the blocks of
$\pi$. On a flag whose last partition splits a block of $\pi$ the
value is zero. Otherwise use the quotient flag and the closed trace.
This description gives the face identities, including the last face.

\begin{definition}\label{aff:def}
An element of $\mathcal S(X)$ is a relabelling-invariant system of
degree-zero cocycles $b_I\in V_I$, with $b_\varnothing=1$, subject
to the following prescription on $W_I$. On a flag starting at
$\pi_0$ take the exterior product of the $b_D$ for $D\in\pi_0$,
each on the flag restricted to $D$, and restrict to the final open.
Use the same definition with simplex forms for families of systems.
Write $\mathcal S^{\rm bd}(X)$ for the bounded version.

For $b\in\mathcal S(X)$ add a root $*$ at zero. Use flags on
$I\sqcup\{*\}$ and the same prescription, with a variable cochain
$x$ in the unique block containing $*$ and $b$ in all other blocks.
The complex of these collections, invariant under permutations of
$I$, is $\mathcal R_b(X)$. Write $\mathcal R_b^{\rm bd}(X)$ for
the corresponding complex of a bounded system.
\end{definition}

On a flag the first face identity is exactly the prescription on
the smaller blocks. The other faces are restrictions of their face
identities. This proves inductively that the prescriptions are
defined. At weight $m=|I|$ the new term in each tower is obtained by
pullback along the surjective restriction above, on cocycle spaces
for systems and on complexes for pointed collections. These compute
homotopy pullbacks by the flag argument of \cite[\S4]{L}. In particular
a path of systems induces an equivalence of the pointed complexes.
Indeed the maps to its endpoints are equivalences on the successive
fibers by contraction of the interval, and hence on every truncation
and on the limit. This works on all simplices.

Filter by vanishing in weights less than $m$, denoting the filtration
by $F^m$. It is complete. The pointed diagonal has its position fixed,
whence
\begin{equation}\label{aff:gr}
 \gr^m_F\mathcal R_b(X)\simeq B,\qquad
 \gr^m_F\mathcal R_b^{\rm bd}(X)\simeq B_m
 \qquad(m\ge0).
\end{equation}
In particular obstructions to extending a system at weight $m>0$
lie in $H^3(B)$ or $H^3(B_m)$ respectively. The complex at weight
zero in the bounded problem is $B_0\simeq C^*(X)$.

There is a useful scalar action. Let $T$ have weight one and degree
zero. To apply $T^d$ to a pointed collection, sum over the $d$-element
subsets of the output marks, put those marks at the root by closed
trace, and multiply by $d!$. A term whose flag separates one of those
marks from the root is zero. Otherwise use the flag with those marks
deleted. This commutes with the prescription since all the added marks
must belong to the pointed block. Iterating gives the binomial count
$\binom{d+e}{d}d!e!=(d+e)!$. In the bounded version the trace includes
the enlargement of the root bound. With the symbol in weight $m$
divided by $m!$, the map on symbols is the identity for the unrestricted
tower and $B_m\to B_{m+d}$ for the bounded one. Thus both are complete
filtered $\C[[T]]$-complexes. At the zero system the prescription in
positive weight is zero, so the unrestricted tower is equivalent to
$B[[T]]$ by the diagonal traces. The bounded tower at zero has
successive terms $B_m$, before passage to the colimit.

\subsubsection*{Supported slices in the flag model}
We record a convention about chains used both here and in
Section~\ref{artin}. If a free root has coordinate $w_*$ and is
to be evaluated at $y$ on a space of parameters, take a single
relative Thom cocycle on $(\C,\C^\times)$ and pull it back by
$w_*-y$. Its support is the graph $Z$. For $i:Z\to Y'$ and
the complementary open inclusion $j$, this cocycle, including
the chosen nullhomotopy off $Z$, gives
\[
 \operatorname{cofib}(j_!\C\to\C_{Y'})
                   \simeq i_*\C_Z\longrightarrow\C_{Y'}[2].
\]
Dualizing after compact supports gives the cap with values on
$Z$, with the same index on source and target. For simultaneous
slices take the exterior Thom cocycle on the product of the
coordinate lines. This description imposes no transversality
on the spaces being sliced.

We include these caps in the simultaneous diagram model. For
an explicit way of doing so, give each root a free and a sliced
color. Allow a change from free to sliced once, and then only
operations preserving that condition. A repeated ordinary mark
at a root uses the root's coordinate, with no additional cap.
In a string of restrictions and diagonal traces the equation
for the graph therefore pulls back to the same equation on the
initial correspondence. The cofiber arrow above pulls back with
it, including its nullhomotopy.
Use the same reduced convention for sliced colors. Over an empty
correspondence both terms of the pulled back pair vanish. If only
the graph support is empty, the arrow defining the cofiber is an
isomorphism, so the supported operation factors through its zero
cofiber. These identifications commute with further pullback and
products, and impose no vanishing on the ambient unsliced complex.
The projection formula gives the
same arrow whether one slices before or after a closed trace.
On a separation flag only the factor with this root carries that
arrow. On any subtree the composite is obtained by these operations
on the same product of relative cocycles. These identifications
are compatible with further subdivision, as for the supported
incidence in \cite[\S8.1]{L}. Equivalently, keep the arrows of
pairs and their cofibers in the diagram before taking a cochain
model. Rectifying this enlarged colored diagram as above gives
the chain maps used below. The parameter localization triangles
are preserved since the construction is a map of the closed--open
triangles. In particular the supported cap can be used in a
formula involving differentials of cochains before passing to
cohomology.

\section{The affine Maurer--Cartan space}\label{aff:mc}
The first task is to put all extension problems on a single complex.
We then identify the operation on the pointed complex obtained by
colliding two distinguished inputs.

\subsection{The Maurer--Cartan equation}\label{aff:transfer}
The constant answer $B$ in \eqref{aff:gr} has a stronger consequence.
One can use a single complex for all the operations controlling
the affine deformation.

\begin{theorem}\label{aff:lie}
There are symmetric operations $\ell_k$ of degree one on $E\simeq B[2]$
with $\ell_1=\dd_E$, defining a square-zero coderivation of the reduced
symmetric coalgebra. There is an equivalence of spaces
\[
 \operatorname{MC}_\bullet(TE[[T]],\ell)\simeq\mathcal S(X).
\]
For $c=\sum_{m>0}T^m c_m$ of degree zero satisfying the equation,
write $b(c)$ for its image. Then there is a filtered equivalence
\begin{equation}\label{aff:twist}
 \mathcal R_{b(c)}(X)\simeq
 \left(E[[T]],\ \dd_c x=
       \sum_{j\ge0}\frac1{j!}\ell_{j+1}(c^{\otimes j},x)\right)[-2].
\end{equation}
The complexes on the right are formed weight by weight. All assertions
allow extra formal parameters by passage to their finite quotients.
\end{theorem}

\begin{proof}
We construct degree-zero multilinear maps $A_I:E^{\otimes I}\to V_I$,
natural for bijections, with $A_{\{1\}}=\id$. On $W_I$ prescribe the
separated products of the $A_D$ just as in Definition~\ref{aff:def}.
Require, with $\partial$ the Hom differential,
\begin{equation}\label{aff:transfer-eq}
 \partial A_I=\sum_{\substack{J\subseteq I\\ |J|\ge2}}
             \delta_J A_{I/J}(\ell_{|J|},\id,\ldots,\id).
\end{equation}
Here $I/J$ collapses $J$ to one input, $\delta_J$ repeats this input
in $I$, and all permutations use Koszul signs.

Suppose the equations hold in smaller arities. Extend the separated
prescription to a graded map $\widetilde A_I$, averaging over the
permutations. Subtract the proper-subset terms on the right of
\eqref{aff:transfer-eq} from $\partial\widetilde A_I$ to obtain $D_I$.
Its restriction vanishes. Indeed a contracted subset meeting distinct
initial blocks misses the final open, and the terms inside a block
are its Hom differential by induction. Thus $D_I$ takes values in
$K_I$. Let $H_I$ be the arity-$|I|$ corestriction of the square of
the coderivation using only the operations already defined. Then
\[
                 \partial D_I=-\delta_I H_I,\qquad
                 \partial H_I=0 .
\]
For the first identity differentiate the proper-subset sum. Two
disjoint contractions occur in opposite orders with opposite signs.
For nested contractions with proper union, the terms at that union
cancel the differential of its operation by the lower square-zero
equation. Those with full union give $\delta_I H_I$. The second
identity is the first possibly nonzero arity of the commutator of
the lower coderivation with its square.

Now $(D_I,H_I)$ is a cocycle in the Hom complex into the cone of
$\delta_I:E\to K_I$. This complex is acyclic by \eqref{aff:kernel},
also after taking equivariant maps, since we work over a field of
characteristic zero. Hence there are $P_I$ and $\ell_{|I|}$ with
\[
 D_I=\partial P_I+\delta_I\ell_{|I|},\qquad
 H_I=-\partial\ell_{|I|}.
\]
Take $A_I=\widetilde A_I-P_I$. This proves both induction statements.
The same argument works relative to the boundary of a parameter
simplex. First extend the prescribed boundary values and the separated
values as graded maps. Their discrepancies in the two equations
then take values in the same cone with relative polynomial forms,
which is still acyclic. Thus choices in this construction admit
compatible homotopies of all orders.

We give the comparison explicitly. For $c$ as in the statement put
\begin{equation}\label{aff:partition}
 b_I(c)=\sum_{\pi\in P_I}\delta_\pi A_{I/\pi}
                  \big((|D|!\,c_{|D|})_{D\in\pi}\big).
\end{equation}
On a separation open only partitions refining that separation
contribute. This proves the prescription on flags. In the differential
of \eqref{aff:partition} collect the terms in which the union of the
contracted blocks is $S$. The resulting input at $S$ is
\[
 |S|!\,[T^{|S|}]\,
           \sum_{k\ge1}\frac1{k!}\ell_k(c,\ldots,c).
\]
Indeed ordering the $k$ blocks and dividing by $k!$ counts each
partition once, and the block factorials cancel the denominators
of the multinomial coefficient. The unary term is the differential
of an input. This proves the cocycle equation, also over simplex
forms.

For completeness, through weight $m-1$ suppose the comparisons are
equivalences. At weight $m$ set $c_m=0$ provisionally. The displayed
calculation identifies the two obstruction cocycles by $m!\delta_I$,
since all terms with proper $S$ vanish. When a lift exists the
space of lifts on each side is a translate of the cocycle space of
$E$ or $K_I^{\mathfrak S_I}$, with comparison again $m!\delta_I$.
This is an equivalence by \eqref{aff:kernel}. These are homotopy
fibers, since the equations with lower terms fixed are linear lifting
problems in simplex forms. Induction and the inverse limit give the
asserted equivalence of spaces.

To linearize, allow one additional mark $*$ with free position, and
count only the other marks in the weight. Use \eqref{aff:partition}
on this larger set, replacing the input for the unique block
$D\ni *$ by
\[
                   (|D|-1)!\,x_{|D|-1},
                   \qquad x=\sum_{m\ge0}T^m x_m .
\]
If $S$ misses $*$ the differential calculation gives zero. If $S$
contains $*$ it gives $(|S|-1)!\,[T^{|S|-1}]\dd_c x$ because one
block is distinguished. This defines a filtered chain map to the
pointed tower with free root. It is a quasi-isomorphism by
$m!\delta_{I\sqcup\{*\}}$ on each weight. The map also intertwines
$T$ with the added-mark traces. In a distinguished block with $j$
ordinary marks there are $j$ choices of the added mark and
$j(j-1)!=j!$.

Finally slice the free position at zero by the complex orientation.
Concretely, cap with the pullback of the class of zero in
$H^2_{\{0\}}(\C)$ and use localization to regard the result as a
chain over zero. This degree-two map commutes with the prescriptions,
since the root occurs in just one factor and cap product commutes
with open restriction and closed trace. On the diagonal terms it is
the isomorphism $B[2]\to B[2]$ given by slicing the fundamental class
of the line. The map is therefore an equivalence to the tower with
fixed root shifted by $[2]$. This proves \eqref{aff:twist}.
\end{proof}

The tangent complex at zero is $B[2]$ in a single infinitesimal
direction. In integer grading the unshifted brackets on $B$ have
degrees $3-2k$. In particular MC inputs have total degree two.
This description does not assert that every tangent vector extends
to an arc, or that the resulting cohomology is flat.

\begin{corollary}[Bounded Maurer--Cartan equation]\label{aff:bounded}
Let $E_m$ be a model for the one-point complex of bound $m$ with
position free, so $E_m\simeq B_m[2]$. There are operations
\[
 \ell_{\mathbf p}:\bigotimes_{i\in I}E_{p_i}\longrightarrow
                E_{\sum_i p_i}
 \qquad (p_i\ge0)
\]
of degree one, symmetric under simultaneous permutation of charges
and inputs. They define a square-zero coderivation in the shifted
convention of Theorem~\ref{aff:lie}. Write
$E_+=\prod_{m>0}T^m E_m$ and
$E_{\ge0}=\prod_{m\ge0}T^m E_m$. Then
\begin{equation}\label{aff:bounded-twist}
 \mathcal S^{\rm bd}(X)\simeq\operatorname{MC}_\bullet(E_+),\qquad
 \mathcal R_{b(c)}^{\rm bd}(X)\simeq(E_{\ge0},\dd_c)[-2].
\end{equation}
Here $\dd_c$ uses the same formula as \eqref{aff:twist} with the
indicated charges. The first obstruction to extending a given
partial system at the next weight $m$ is the connecting class
$\partial[p_I]\in H^3(B_m)$ of its separated prescription $p_I$.
\end{corollary}

\begin{proof}
Run the induction \eqref{aff:transfer-eq} on the number of inputs
with arbitrary capacities $\mathbf p=(p_i)_{i\in I}$. In the target
$V_{I,\mathbf p}$ use the complex with these bounds. A contraction
of $J$ produces a point of capacity $\sum_{i\in J}p_i$. Consequently
its diagonal trace is defined without increasing any bound. The
kernel of restriction is now identified by the trace
\[
                  E_{\sum_i p_i}\xrightarrow{\sim} K_{I,\mathbf p}.
\]
This is all that the cone argument needs. In particular one can
allow an input of charge zero throughout the induction.

For compatibility with increasing bounds, replace the sequence of
one-point complexes by a quasi-isomorphic sequence $E_m$ with
degreewise injective transitions, mapping to the original sequence,
and take these maps as $A_1$. Such a replacement is obtained by
successive mapping cylinders. In the poset of bound vectors the
input diagram $\bigotimes_i E_{p_i}$ is cofibrant. Indeed, after
splitting the inclusions as graded spaces, its value is a direct
sum of the tensor products of the successive complements at vectors
$\mathbf q\le\mathbf p$. The sum over $\mathbf q\ne\mathbf p$ is
precisely the latching subspace coming from smaller vectors. Thus
graded lifts can be made naturally by extending on the new summands.
A closed natural map to an objectwise acyclic cone has a natural
primitive by the same induction. Extend a previously chosen primitive
as a graded map, then correct its residual cocycle on the quotient
by the latching subcomplex, using acyclicity of the target over the
field. Average over permutations of coordinates. This proves the
cone argument for diagrams, including its relative version. Passing
to the colimit gives compatible unrestricted operations.

To recover the tower with $m$ moving marks of bound one, the block
$D$ in \eqref{aff:partition} has capacity $|D|$. For the pointed
map start with a root of capacity zero. Its block has capacity
$|D|-1$ and takes the input $(|D|-1)!\,x_{|D|-1}\in E_{|D|-1}$.
The differential and lifting calculations of Theorem~\ref{aff:lie}
now hold with these capacities. The comparison in weight $m$ is
$m!$ times the one-point trace of capacity $m$. Naturality in the
bounds identifies the scalar $T$ with the transition $E_m\to E_{m+1}$
followed by the weight shift. Finally the connecting class is the
obstruction in the restriction triangle with fiber $B_m[2]$.
\end{proof}

\subsection{Fusion with a background system}\label{aff:fusion}
We next put the multiplication on the twisted groups. A general
representative $b$ need not be invariant under translation. We
transport the \emph{root} in the pointed complex with the given
background kept fixed.

For a nonempty set of roots $J$ with positions parametrized by $Y$
write $\mathcal R_{b,J}(Y)$ for the same recursion with all of $J$
required to lie in one block of each partition. Roots in this block
may have distinct positions. The support of a weight fiber consists
of configurations in which every ordinary mark is at some root.
In fact the complementary open is exactly the locus on which one
can separate off a nonempty block of ordinary marks. If the roots
all coincide, the pointed complex identifies with the one-root
complex by the diagonal comparison. We use locally closed
semialgebraic parameter spaces, allowing a map to the space of
positions, and do not normalize the parameter directions.

\begin{lemma}\label{aff:motion}
These complexes have localization triangles for relatively closed
parameter subsets. On the open of separation of groups of roots
there are associative, symmetric exterior products, compatible with
localization. For one root with any given position map $Y\to\C$
there is a natural equivalence, at each finite weight truncation,
\begin{equation}\label{aff:move}
 \mathcal R_{b,\{*\},\le m}(Y)\simeq
 C^{\rm BM}(Y)\otimes\mathcal R_{b,\le m}(X).
\end{equation}
The same statements hold in the bounded construction.
\end{lemma}

\begin{proof}
For localization apply the closed--open triangle to the whole
family and to each separation open. The other factors in a pointed
prescription are independent of the root parameters. Hence the
triangles are compatible with these prescriptions. Finite homotopy
limits, filtered colimits and finally the limit in weight preserve
the triangles.

We recall the descent for products from \cite[\S6]{L}. For separated
root groups $J_a$, use partitions in which each $J_a$ stays together
and different groups are in different blocks. Their opens cover,
since a mark at a root can be assigned to its group, and all marks
at any other position can be assigned together to an arbitrary
group. The partitions with a block missing every root cover the
open of the prescription. Both covers are closed under common
refinement. Merging the blocks meeting roots compares the original
flag model to this one by descent on each of the two opens. It
preserves the prescription and hence gives equivalences by induction.
On a flag use the corresponding pointed input on each initial block
meeting roots and $b$ on each remaining initial block. The first face
uses the pointed or unpointed prescription as appropriate. Under a
regrouping the comparison merges just the blocks in the intermediate
groups. These mergers compose, and on the finest flags each factor
still occurs exactly once. This proves the product identities and
compatibility with localization, since the latter holds on each open.

We give the relative argument for \eqref{aff:move}. Work first over
the line of root positions. On a finite presentation, for a map $p$
to that line and normalized dualizing coefficients $\mathcal K$,
retain $Rp_*\mathcal K$ before taking sections. Under a parameter
change $h$ the corresponding relative object is $h^! Rp_*\mathcal K$.
Indeed this is the dual of base change for $Rp_!$ on compact
supports, with the normalization shift unchanged. The relative
finite-factor comparisons of \cite[\S\S5--9]{LM} preserve this
identification. It respects the flag diagrams. In the pointed
prescription a detached factor is an ordinary complex tensored
into the relative object for the root, followed by restriction
to the separation open. This description commutes with the same
base change. One can retain the filtered diagrams as ind-objects
of constructible complexes for this argument, applying parameter
change and sections termwise. Tensoring by a detached complex then
uses its filtered presentation by finite complexes. All limits
used through any given weight are finite.

In the resulting relative pointed tower the weight fibers on the
line are
\[
              \omega_{\C}\otimes B\quad\text{or}\quad
              \omega_{\C}\otimes B_m ,
\]
where $\omega$ denotes the dualizing complex. Translation is used
here only on the diagonal family, which has no prescribed detached
factor. The functor $D\mapsto\omega_{\C}\otimes D$ is fully faithful
on finite complexes by $R\Gamma(\C,\C)=\C$, and thus on their
ind-objects. Its image is closed under finite extensions, and
exceptional restriction at zero is its inverse there. By induction
the entire truncated tower is therefore of this form, canonically
identified by its fiber at zero. Exceptional pullback to $Y$ sends
$\omega_{\C}$ to $\omega_Y$. Taking sections gives
\eqref{aff:move}, compatibly with the closed--open triangles.

For several roots depending on the \emph{same} parameter, first
form the separated exterior map on the independent coordinate
lines, retaining the relative complexes before sections. Pull
back this map by $h^!$ for the joint position map
$h:Y\to\C^J$ on the locus of separation. The source of the map
then has the single parameter factor
\[
             h^!\omega_{\C^J}\simeq\omega_Y
\]
tensored with the pointed inputs. Thus one uses just one
Borel--Moore parameter class. This construction is compatible
with restriction to smaller parameter opens, and with taking a
boundary in one parameter while other groups remain separated,
by the same relative base change. It applies in particular to
the velocity homotopy in the next proof.

\end{proof}

\begin{theorem}\label{aff:ring}
The groups $H^*(\mathcal R_b(X))$ and, for bounded systems,
$H^*(\mathcal R_b^{\rm bd}(X))$ have natural unital associative
graded-commutative products over $\C[[T]]$. On the complexes of
successive weights the products are the affine fusion maps
$B\otimes B\to B$ and $B_i\otimes B_j\to B_{i+j}$ respectively,
in the divided symbols above. In particular the unrestricted
ring at zero is $\LH^*(X)[[T]]$. If $\LH^*(X)=0$, every
unrestricted twist is acyclic.
\end{theorem}

\begin{proof}
On the open ray $s>0$ put the inputs at $(0,s)$ using
Lemma~\ref{aff:motion}. With the ray oriented toward zero and
its class placed first, set
\[
             \mu_b(x,y)=\partial\big([\,\mathbb R_{>0}\,]
                                      \boxtimes x\boxtimes y\big).
\]
Here $\partial$ is the localization boundary at $s=0$. The parameter
class has degree $-1$, its boundary is $+[0]$, and the product has
degree zero. All maps are taken compatibly in the weight truncations
before passage to the limit.

We verify independence of the particular straight approach to the
diagonal at zero. For positions $(s v_1,s v_2)$ any two choices of
distinct velocities can be connected by a semialgebraic path in
$\C^2\setminus\Delta$. On $[0,1]\times[0,\infty)$ use these varying
velocities and filter by the two vertices and the three boundary
edges. The two consecutive localization boundaries compose to zero.
The two vertical edges give the endpoint specializations with
opposite signs. On the open horizontal edge both roots are zero,
so the class there has the interval factor by \eqref{aff:move}.
Its two boundary values are opposite and cancel upon adding the
two vertex components. This proves independence. Interchanging
the velocities gives graded commutativity.

For associativity use the quadrant with positions $(-s,0,u)$
and inward parameter classes in the order $s,u$. Near $s=0$,
$u>0$, restrict to $s<u/2$ to separate the spectator. Compatibility
with localization gives first the product of the first two inputs
and then its product with the third. The other open edge gives
the opposite order of specialization. The inward parameters have
odd degree, so taking the $u$-boundary first contributes a minus
sign. Moving a parameter past an input and moving its boundary
back contribute cancelling signs. The same vanishing of consecutive
boundaries gives associativity. The argument takes place on
complexes with the localization triangles, hence applies to the
completed product as well.

Products preserve the sum filtration. On the two weight fibers
only the assignments of exactly $i$ and $j$ marks to the corresponding
roots contribute. Each assignment specializes by the ordinary
fusion map, since on this support all ordinary marks coincide with
their assigned roots. The multiplicity $\binom{i+j}{i}$ disappears
after division by $(i+j)!$ on the output and by $i!,j!$ on the
inputs. A set of added marks at an input root must stay in that
root's group on every contributing open. Deleting it recovers
the original assignments. Its trace extends to the endpoint, where
it is the added-mark trace at the output root. This proves
$T$-bilinearity. The same constructions over simplex forms show
that the equivalences along paths of systems preserve the products.

We include the unit argument because a chain representative of the
affine unit need not itself solve the pointed prescription. At weight
zero use the fusion unit, or the unit of $H^*(X)$ in the bounded
case. It acts as the identity on the cohomology of every weight
fiber by \cite[\S11.2]{LM}, including the pole-stage unit assertion.
Suppose $e$ is the unit through weight $m-1$. The obstruction to
lifting it through weight $m$ is the connecting class $\partial e$
in the cohomology of that weight fiber. The product is filtered,
so
\[
            \partial e=\partial(e^2)=2\partial e .
\]
Indeed, lift a cochain representative, multiply the lift by itself
and take its differential. In weight $m$ only multiplication of
the differential by the weight-zero unit survives. Thus a lift
exists. Multiplication by any such lift $a$ is invertible on
cohomology, by the weight fibers. Associativity now gives a unit
$L_a^{-1}(a)$, reducing to $e$. The compatible units lift to a
class on the inverse limit by the Milnor exact sequence. Its
multiplication is again invertible, by completeness and the
weight fibers, so the same argument yields the unit on the limit.

For the zero system the diagonal representatives give ordinary
fusion in every pair of weights. Finally if $B$ is acyclic,
\eqref{aff:gr} makes every finite unrestricted truncation acyclic.
The homotopy inverse limit is then acyclic as well.
\end{proof}

\begin{remark}[Coefficients]\label{aff:coeff}
The proof is simultaneous for coefficient diagrams with the following
structure. On separated opens use associative symmetric exterior maps,
compatible with restriction, bound transitions and closed traces.
On a repeated position identify the coefficient object with the
one for the sum of the bounds and labels there, compatibly with
further repetitions. Use the relative constant identification on
the one-point line and require the same localization and base
change for the coefficient complexes. With these data each flag,
trace and specialization above is taken with its coefficients.
If several labels add to the same output, this means taking the
corresponding convolution, with finite sums in every quotient of
the chosen completion. The proof of Theorem~\ref{aff:lie} with one
common $E$ requires the diagonal equivalences \eqref{aff:kernel}.
When the diagonal complexes vary with weight or label, use instead
the induction of Corollary~\ref{aff:bounded} with the corresponding
one-point complexes and operations landing in the summed weight
and label. The rooted construction and fusion use only the flag
prescriptions and their localization. The scalar action requires
compatible traces adding marks at a root, and the unit argument
requires a unit acting on all weight fibers. These distinctions
matter when the labels encode a filling.
\end{remark}

\section{Twisted tangent rings and arbitrary formal bases}\label{artin}

So far a parameter has come with a positive weight. One cannot
simply assign weight one to an arbitrary Maurer--Cartan solution.
Its equation may involve cancellations between different numbers
of inputs. We prove the formal-base assertion of Theorem~\ref{affine}
by keeping the inputs multilinear until after taking the collision
boundary.

\subsection{Multilinear pointed cochains}
Use $E_X=E$ from Theorem~\ref{aff:lie} in this section only, and put
$V=E[-2]$. Write $D_E=\bigoplus_{i\ge0}\operatorname{Sym}^i E$
for the counital symmetric coalgebra with the unshuffle coproduct
and the coderivation $Q$ given by the $\ell_i$. A module $W$ here
means a graded space with maps
\[
       q^W_i:\operatorname{Sym}^i E\otimes W\longrightarrow W
       \quad(i\ge0)
\]
of degree one. We require that the differential $Q_W$ on
$D_E\otimes W$ given by $Q$ on coalgebra inputs and by applying
$q^W$ to any subset together with $W$ square to zero. The
tangent module $V$ has $q^V_i=\ell_{i+1}$ with the distinguished
input shifted by the even shift. The square-zero assertion is the
coderivation equation with one distinguished input. A tensor
product $W_1\otimes W_2$ uses the sum of the two module operations,
each leaving the other factor untouched. The cross terms in the
square have disjoint coalgebra inputs and cancel. The coalgebra
differential itself occurs only once.

Denote the complex of comodule maps by
\[
 \mathcal H(W,V)=
 \operatorname{Hom}_{D_E}(D_E\otimes W,D_E\otimes V)
 \cong \prod_{i\ge0}\operatorname{Hom}(\operatorname{Sym}^i E\otimes W,V).
\]
Its differential is the commutator with the two differentials.
The isomorphism takes projection to $V$. In the reverse direction
choose the subset consumed by a component of the map and keep the
remaining inputs, with the unshuffle sign. This convention uses
all labelled subsets without factorials.

Allow several roots $a$, located at specified functions on a
parameter space $Y$, each with an input module $W_a$. Take the
spaces and flags for several roots of Section~\ref{aff:fusion}.
Denote the corresponding full flag complex before the pointed
prescription by $V_{I;J}(Y)$. Here $I$ indexes ordinary positions,
$J$ the roots, and all bounds have passed to the colimit.
Consider equivariant collections
\[
 f_I:E^{\otimes I}\otimes\bigotimes_a W_a\longrightarrow V_{I;J}(Y).
\]
On a flag starting with a separation from the roots prescribe
$f$ on the block containing the roots, and the map $A_B$ of
\eqref{aff:transfer-eq} on each other block $B$. Use the tensor
sign of this formula also for $f$ of nonzero degree. Write
$\mathcal P_Y((W_a))$ for these collections. For a single fixed
root at zero abbreviate the notation to $\mathcal P(W)$.

Besides the usual Hom differential $\partial$ using the unary
differentials on $E$ and the $W_a$, we subtract the two kinds of repetitions, as follows.
\begin{align}
 (\partial_{\mathcal P}f)_I={}&\partial f_I
  -(-1)^{|f|}\!\!\sum_{\substack{B\subseteq I\\|B|\ge2}}
       \delta_B f_{I/B}(\ell_{|B|},\ldots) \notag\\
 &-(-1)^{|f|}\sum_a\sum_{\varnothing\ne B\subseteq I}
       \delta_{B,a} f_{I\setminus B}(q^{{W_a}}_{|B|},\ldots).
 \label{eq:module-boundary}
\end{align}
In the last sum
repeat the position of root $a$ at every mark of $B$ and feed the
inputs indexed by $B$ and the input at $a$ to the indicated
operation. Permutations and insertion of maps have their Koszul
signs. These are closed traces, including when two roots coincide.

\begin{lemma}\label{art:complex}
Formula \eqref{eq:module-boundary} defines a differential.
Localization in $Y$ and exterior products for separated groups of
roots hold for these complexes. Merging coincident roots uses the
tensor product of their modules.
\end{lemma}
\begin{proof}
Nested repetitions compose to the repetition for their union.
Thus in the square the terms for a common union are precisely
the corresponding coefficients of $Q^2$ or $Q_{W_a}^2$.
Contractions at different roots use disjoint inputs and cancel
in pairs, as do all disjoint contractions. On a separation flag a
repetition across blocks has empty inverse image. Terms in a
detached block cancel its Hom differential by
\eqref{aff:transfer-eq}, leaving the differential on the root
block. For instance when $f$ is the first tensor factor the
differential of a subsequent $A_B$ has sign $(-1)^{|f|}$, as
in \eqref{eq:module-boundary}. Coincident roots have equal
repetition maps, so their module operations sum as asserted.

Use the filtration by the number of ordinary inputs. The restriction
to shorter collections is surjective on graded spaces by the same
extension of flags as in Section~\ref{aff:systems}. On the kernel
only the ordinary Hom differential remains. Thus the closed--open
triangle for the parameter follows on each quotient by applying
Hom over the field to the supported complexes, then by induction
and inverse limit. All repetitions commute with the triangle.
For the separated product use the assignment opens of
Lemma~\ref{aff:motion}. On each flag apply the given multilinear
cochains to their own sets of labels and $A_B$ to every detached
set. A contraction contributes only in a block containing all its
inputs, including its designated root if there is one. The same
calculation proves the Leibniz rule and compatibility of the
descent comparisons with the differential. The product for
independent parameter spaces is restricted to the open of
separation in their product. We shall use only such products and
pullbacks of the free-root representatives described below.
\end{proof}

\subsection{Representing a pointed operation}
The map $A_{I\sqcup\{*\}}$ with one distinguished input, sliced
at root position zero and shifted, gives a degree-zero cycle
$\alpha\in\mathcal P(V)$. Indeed the two contraction sums in
\eqref{eq:module-boundary} separate the terms of
\eqref{aff:transfer-eq} according to whether they contain $*$.
For $g\in\mathcal H(W,V)$ substitute $g$ at the root of
$\alpha$. Explicitly this gives
\begin{equation}\label{art:represent}
 \Phi(g)_I=\sum_{B\subseteq I}
      \delta_{B,*}\alpha_{I\setminus B}(g_{|B|},\ldots).
\end{equation}
The same substitution works at any root of any cochain.

\begin{lemma}\label{art:yoneda}
The map $\Phi:\mathcal H(W,V)\to\mathcal P(W)$ is a
quasi-isomorphism. It respects precomposition at the root.
For a root at $y:Y\to\C$ over a locally closed semialgebraic
parameter space the relative version is a quasi-isomorphism
\[
 C^{\rm BM}(Y)\otimes\mathcal H(W,V)
                   \longrightarrow\mathcal P_Y(W)
\]
compatible with localization.
\end{lemma}
\begin{proof}
The chain rule for substitution follows by separating contractions
inside the consumed subset from contractions of the remaining
inputs. The shared terms in the two commutators are the
intermediate module operations, with opposite signs. More
explicitly a term applying $q^V$ after $g$ chooses an ordered
pair of disjoint subsets, the first consumed by $g$ and the
second by $q^V$. Repeating first the second subset and then the
first is precisely the same trace as repeating their union.
Hence these terms agree before cancellation. Nested substitutions
compose by the same subset formula. This proves the chain map
and precomposition assertions.

For the relative representative take the exterior product with
the free-root version of $A_{I\sqcup\{*\}}$ and slice the free
coordinate $w_*$ along $w_*=y$. This means cap with the pullback
of the Thom class of zero under $w_*-y$ with the simultaneous
slice convention of Section~\ref{aff:systems}. It commutes with closed traces and detached factors,
and is compatible with the localization triangle in $Y$.
On the quotient of input arity $i$, only the term $B=I$ of
\eqref{art:represent} contributes from $g_i$. The comparison there
is the one-point slice followed by diagonal trace,
\[
 C^{\rm BM}(Y)\otimes\operatorname{Hom}(\operatorname{Sym}^i E\otimes W,V)
 \longrightarrow
 \operatorname{Hom}(\operatorname{Sym}^i E\otimes W,
                        C^{\rm BM}(Y)\otimes B(X)).
\]
It is an equivalence because $V\simeq B(X)$ by the slice and
$C^{\rm BM}(Y)$ is perfect over the field. On the right one first
takes the pole colimit in the target, then Hom. No finiteness of
$E$ or interchange of this Hom with a filtered colimit is required.
Tensoring with the perfect parameter complex preserves the
arity homotopy limit, so the source too is derived complete.
Induction and completeness in arity prove the lemma.
\end{proof}

\subsection{The universal product}
For two distinct roots moving on the inward ray take the two
free-root representatives of $\alpha$. Use the exterior product
on the separated locus, slice the two coordinates at their assigned
positions and take the localization boundary. Lemma~\ref{art:complex}
gives a class in $H^0\mathcal P(V\otimes V)$. By
Lemma~\ref{art:yoneda} this specifies a class
\[
                  [\mu]\in H^0\mathcal H(V\otimes V,V).
\]
In particular it is represented by a single sequence of maps
$\mu_j:\operatorname{Sym}^j E\otimes V\otimes V\to V$. The maps
are defined up to a comodule homotopy.

\begin{proposition}\label{art:product}
The class $[\mu]$ is associative and symmetric in the homotopy
category of modules. For any augmented local Artin graded
commutative differential algebra $R$ over $\C$ with nilpotent
augmentation ideal $\mathfrak m$, and any degree-zero solution
\[
 c\in E\otimes\mathfrak m,\qquad
  (1\otimes\dd_R)c+\sum_{j\ge1}\ell_j(c^{\otimes j})/j!=0,
\]
the formula
\begin{equation}\label{art:formula}
 x\circ_c y=\sum_{j\ge0}\frac1{j!}\mu_j(c^{\otimes j},x,y)
\end{equation}
induces a natural unital associative supercommutative ring on
$H^*(V\otimes R,\dd_c)$, where $\dd_c$ includes $\dd_R$. It
specializes at $c=0$ to affine fusion. For positive-weight
solutions it agrees with the product of Theorem~\ref{aff:ring}.
\end{proposition}

\begin{proof}
The velocity homotopy in the proof of Theorem~\ref{aff:ring}
applies with the parameter classes of Lemma~\ref{art:yoneda}.
In particular on the edge where both roots coincide, the
cohomology over the open interval is its Borel--Moore class
times the fixed-root cohomology. Thus the two endpoint boundaries
cancel. This proves symmetry. For three roots take the quadrant
$(-s,0,u)$. Near the open edge $s=0$ first form the two-root
cochain in $s$ and the free spectator in $u$, then restrict to
$s<u/2$. The first boundary gives $\Phi(\mu)$ for the colliding
roots, with the spectator unchanged. Replacing the boundary by
this homologous representative does not change the next boundary.
On the other edge the inner collision has the same value by
velocity independence. Substitution \eqref{art:represent} at the
merged root commutes with the outer separated product and boundary.
Indeed every consumed input then has the position of that root,
so all of them have to be assigned to its block. The two final
classes are therefore the images under $\Phi$ of the two
compositions, with opposite boundary signs. Consecutive boundaries
sum to zero. Injectivity on cohomology proves associativity.

Over $R$ the finite sum $\exp(c)=\sum c^{\odot j}/j!$ is
group-like and closed for the total coalgebra differential by
the displayed equation. Thus the subspace $\exp(c)\otimes W$
with coefficients in $R$ is preserved by $Q_W+\dd_R$, with
induced differential $\dd_R+\sum q^W_j(c^{\otimes j},-)/j!$.
Comodule maps and homotopies restrict to this subspace, and tensor
products restrict to tensor products over $R$. This proves
\eqref{art:formula} and its identities. The arity-zero operation
is the usual fusion map. Lift the unit along the powers of
$\mathfrak m$ as in Theorem~\ref{aff:ring}. On each successive
quotient the classical unit acts as the identity, so each
obstruction equals twice itself. This gives the unit. The same
construction over polynomial simplex forms gives the ring
identifications along paths, since endpoint maps are equivalences
on the powers of $\mathfrak m$. Complete bases are handled on
complexes by inverse limits over their nilpotent quotients.

Finally take $c=\sum_{m>0}c_m T^m$. Evaluate a multilinear
cochain on a set $I$ of marks by summing over partitions of $I$,
using the input $|D|!\,c_{|D|}$ for each block $D$ followed by
diagonal trace as in \eqref{aff:partition}. In the differential,
an ordinary contracted group gives the Maurer--Cartan expression
and hence zero. A contraction at a root gives the corresponding
twisted module differential. For clarity, if an operation at the
root consumes all the blocks over a subset of $k$ marks, summing
over their partitions gives
\[
             k!\,[T^k]\sum_{j\ge0}
                         g_j(c^{\otimes j},-)/j!.
\]
The repetition at that root is exactly the trace for $T^k$,
including its factorial. This applies both to the module
operations and to \eqref{art:represent}. The latter therefore
evaluates to the chain comparison of \eqref{aff:twist} after
applying the evaluated map $g$. Evaluation commutes with the
separated product since blocks crossing a separation give zero.
It commutes with localization since it is a finite sum of closed
traces in each weight. To compare the two transports, retain
the root position as in Lemma~\ref{aff:motion}. In the relative
identification there, the free-root representative corresponds
to the fundamental class of the line times its slice at zero.
Indeed restriction at zero is inverse to tensoring with
$\omega_\C$. For $y:Y\to\C$, capping the exterior product of
a parameter class and this fundamental class by the graph Thom
class returns the parameter class on the graph, by translation
$w_*\mapsto w_*-y$ and the projection formula. The exterior
Thom class for several roots gives exactly the same comparison
with one parameter factor. Evaluating the defining boundary
of $\mu$ now proves agreement of products.
\end{proof}

\subsection{Comparison of the Artin products}
\begin{proposition}\label{art:invariance}
An objectwise quasi-isomorphism of unrestricted collision diagrams
preserving the slices, localization and oriented parameter classes
identifies the Maurer--Cartan spaces and their families of cohomology rings over
local Artin differential graded bases, up to equivalence.
\end{proposition}
\begin{proof}
All comparisons are made before twisting the differential. Equality
of products on $H^*(B(X))$ alone would be insufficient here.

Use strict models for the simultaneous diagram of
Section~\ref{aff:systems}. Rectification applies also to maps, by
including both copies of the colors and the comparison maps with
their commutation relations. Thus it suffices to compare along
strict objectwise quasi-isomorphisms and compose along zigzags.
For such a map $h:D\to D'$ use the span with middle diagram
\[
 D\times_{D',\ev_0}
       (D'\otimes\Omega^\bullet_{\rm poly}(\Delta^1)).
\]
Products use multiplication of forms. Projection to $D$ is surjective
with contractible kernel. Evaluation at $1$ is degreewise surjective
and chain homotopic to $h$ after projection. Indeed a homogeneous element $u$ lifts
to the pair $(0,tu)$, where $t$ is the interval coordinate.
Integration along the interval gives the chain homotopy. Both maps
are therefore objectwise surjective quasi-isomorphisms. The algebraic operations on the pullback are componentwise.
All localization triangles
and diagonal equivalences persist by objectwise comparison.

Write $p:D^0\to D^1$ for one such surjection and index the associated
complexes by superscripts. There is a graded surjection
\[
 V_I^0\longrightarrow W_I^0\times_{W_I^1}V_I^1 .
\]
Indeed extend on the missing flags in order of dimension. Lift the
value on a flag by surjectivity on its last open, then extend the
boundary discrepancy using forms with coefficients in the kernel
on that open. This works also with roots and on the assignment
opens of Lemma~\ref{aff:motion}. The full and punctured flag
complexes compare by quasi-isomorphisms, by the finite filtration
by flag dimension with relative forms on its quotients. Hence the
maps on the kernels $K_I$ are surjective quasi-isomorphisms as well.

Fix the transfer on $D^1$. Lift it to $D^0$ so that $p$ commutes
strictly with all $A_I$ and $\ell_i$. In arity $i>1$ lift the target
maps precomposed with $p_E^{\otimes i}$, using the displayed
surjection to impose the separated prescription on $\widetilde A_I$
and $p_E:E^0\to E^1$ to lift the bracket to $\widetilde\ell_i$.
These are graded lifts, averaged over permutations. In the notation
of Theorem~\ref{aff:lie} the residual pair
\[
 (D_I-\delta_I\widetilde\ell_i,\ H_I+\partial\widetilde\ell_i)
\]
is a cocycle with values in the cone of
$\ker p_E\to\ker(K_I^0\to K_I^1)$. Both kernels are acyclic.
The equivariant Hom into this cone is acyclic over the field.
The correction in that theorem thus preserves the target maps.
The same proof with relative forms permits prescribed compatible
boundary values.

Now take $W^a=V^a\otimes V^a$, with $V^a=E^a[-2]$ for $a=0,1$.
Form the complexes $\mathcal H_{\to}$ and $\mathcal P_{\to}$
of pairs of cochains commuting with $p$ on all inputs and outputs.
For example the component condition in $\mathcal H_{\to}$ is
\[
 p_V g_i^0=g_i^1(\operatorname{Sym}^i p_E\otimes p_W).
\]
Strict compatibility of the transfers makes these subcomplexes.
The free-root representatives commute with $p$ by construction,
and the simultaneous slice gives a pair of cycles $\alpha$.
Thus \eqref{art:represent} gives a map
$\Phi_{\to}:\mathcal H_{\to}\to\mathcal P_{\to}$.

Here the strictly commuting pairs compute the required homotopy
comparison. Indeed truncation in arity is graded surjective for
pairs, by lifting first on $D^1$ and then by the flag surjection
above on $D^0$. In arity $i$ put $U^a=(E^a)^{\otimes i}\otimes W^a$.
For either complex the associated quotient is the permutation
invariants of the kernel of
\[
 \Hom(U^0,L^0)\oplus\Hom(U^1,L^1)\longrightarrow\Hom(U^0,L^1),
 \quad (u,v)\longmapsto p_Lu-vp_U ,
\]
where $L^a$ is $V^a$ with trivial permutation action or the
supported flag kernel at the fixed root with its relabelling action.
This difference map is degreewise surjective since $p_L$ is,
so its kernel is its homotopy fiber. The restrictions of the difference map
to the two separate summands are quasi-isomorphisms since $p_U,p_L$ are quasi-isomorphisms over the
field and invariants are exact. Thus projection to either endpoint
is a quasi-isomorphism, first in each arity and then by completeness.
Lemma~\ref{art:yoneda} implies the same for $\Phi_{\to}$.

The argument for pointed pairs applies also over parameter spaces
and to separate root inputs. Thus localization triangles and the
descent comparisons on assignment opens hold for pairs, by projection
to either endpoint. Take the separated product of the two free-root
representatives, slice over the inward ray and take the boundary
in this diagram of pairs. The oriented ray classes agree under
comparison, so one may use a compatible cycle representing them.
Indeed, lift a cycle on the target and correct its differential
in the acyclic kernel of the parameter comparison. Its source
class is the prescribed orientation since the comparison
preserves that class and is a quasi-isomorphism. The resulting class maps to the defining classes in
$H^0\mathcal P$. Its inverse under $H^0\Phi_{\to}$ therefore
gives representatives of the two products commuting strictly with
$p$. Any other representatives differ at each end by comodule
homotopies.

For a nilpotent base $R$ the induced map on solution spaces is
a trivial fibration. To lift a simplex relative to its boundary,
lift successively modulo the powers of $\mathfrak m$. At step $j$
a graded lift satisfying the target and boundary conditions has
curvature in
\[
 \ker p_E\otimes(\mathfrak m^j/\mathfrak m^{j+1})
       \otimes\Omega^\bullet_{\rm poly}(\Delta^n,\partial\Delta^n).
\]
It is closed for the total unary differential by $Q^2=0$, since
all terms with another input vanish at this order. This complex is
acyclic, so subtracting a primitive solves the lifting problem.
The tangent comparison at corresponding solutions is a
quasi-isomorphism by the same filtration including its constant quotient,
with successive maps
$p_V\otimes\id$. Evaluation at the closed group-like elements
preserves the commuting product representatives and their
homotopies. This proves the ring comparison, naturally in $R$
and over simplices.

Finally two transfers on the same diagram are joined by the relative
construction of Theorem~\ref{aff:lie}. Over the simplex algebra $S$
use $S$-linear maps on the scalar extensions of the inputs, that is,
maps $U\to S\otimes L$ over the field in each arity. Evaluation at
a vertex is a quasi-isomorphism on those arity quotients by
contraction of the simplex. Thus the sliced representatives,
localization boundary and inverse under $H^0\Phi$ over $S$ specialize
to the endpoint classes. The preceding nilpotent lifting and tangent
arguments apply to evaluation $S\otimes E\to E$ as well. This
compares arbitrary endpoint choices without interchanging tensor
product with an infinite Hom.
\end{proof}

\begin{definition}[Big affine loop cohomology]\label{def:affinebig}
For a smooth affine $X$ and a local Artin base $R$ as above let
\[
 \begin{aligned}
 \mathfrak M_X(R)&=\operatorname{MC}_\bullet(E_X\otimes\mathfrak m_R),\\
 \LH^*_{\rm big}(X;R,c)&=
       \big(H^*(E_X[-2]\otimes R,\dd_c),\circ_c\big)
       \qquad(c\in\mathfrak M_X(R)_0).
 \end{aligned}
\]
The product is \eqref{art:formula}. A base change acts on
solutions and gives the induced map on cohomology. The family
includes the identifications along paths. Over a complete local
base we use the completed twisted complex. The \emph{filtered}
version retains the pole stages and uses the spaces
$\mathcal S^{\rm bd}(X)$ and rings
$H^*(\mathcal R^{\rm bd}_b(X))$ of Sections~\ref{aff:section}--\ref{aff:mc},
also with the coefficients of Remark~\ref{aff:coeff}.
\end{definition}

Concretely the equation at weight $m>0$ in the filtered version is
\begin{equation}\label{aff:recursive}
 \dd c_m=-\sum_{j=2}^m\frac{1}{j!}
       \sum_{\substack{m_1+\cdots+m_j=m\\m_i>0}}
       \ell_{m_1,\ldots,m_j}(c_{m_1},\ldots,c_{m_j}) .
\end{equation}
Its right hand side uses only smaller weights. Given a
factorizing system, one recovers these coordinates successively
by lifting along the one-point trace in \eqref{aff:kernel}.
More precisely, transport the system along the comparison path
already found through weight $m-1$. In weight $m$ take the
difference with \eqref{aff:partition} with $c_m=0$. This
difference is supported on the diagonal. Its differential is
the image of the right hand side of \eqref{aff:recursive} by
$m!\delta_I$. Lifting the difference up to a relative homotopy
along that quasi-isomorphism gives $c_m$ and the next comparison
path. This describes the Maurer--Cartan coordinates of the
canonical family of Section~\ref{tagged} directly from its
unpointed chains.

\begin{proof}[Conclusion of the proof of Theorem~\ref{affine}]
The comparison of generators in Section~\ref{aff:collision}
commutes with the diagrams of flags, including the diagrams with
separated or coincident roots. At each fixed weight the construction
uses only finite limits and filtered colimits. Hence it gives
equivalent systems and pointed towers for the unrestricted theory
and identifies their localization products. Passing to the limit
in weight gives the assertion for the entire family.
The same interleavings commute with the graph equations for the
slices and with restriction and closed trace in the parameter.
Proposition~\ref{art:invariance} therefore compares the products
over arbitrary Artin bases as well.
Theorems~\ref{aff:lie} and~\ref{aff:ring}, Corollary~\ref{aff:bounded},
Proposition~\ref{art:product} and \eqref{aff:gr} give the remaining assertions.
\end{proof}

\section{Projective boundary systems and moving insertions}\label{positive}
We explain the construction underlying Theorem~\ref{big}. A moving
insertion has two roles. It supplies a cohomology class, and it takes
up a positive number of pole marks. We first work in the positive
parameter space of \cite{L}. We then separate the two roles by
recording the number of times each insertion is used.

\subsection{Principal systems on the pole filtration}
In this part $E$ denotes the numerical monoid of the introduction.
The system and its pointed complex use the bounded diagrams of
Sections~\ref{aff:section}--\ref{aff:mc} with the following restrictions and
coefficients.
Write $U_M=M\setminus D$. A formal loop in $U_M$ over a field $K$
is a morphism $\operatorname{Spec}K((w))\to U_M$. Properness gives
a center in $M$. In families the pole bounds and a record of the
center are essential. For the embedding by $A$ choose the section
defining $A$ as first coordinate. At weight $m$ use the monic
polynomial $h(w)=\prod_{\ell=1}^m(w-w_\ell)$ to clear poles.
One works with the resulting homogeneous tuple with first coordinate
$h$ in the completion along the pole and evaluation sites. A common
factor can appear in a limit. Its degree at a site is the
\emph{pole loss} there. The labelled spaces of \cite[\S\S2--3]{L}
attach a numerical class $\gamma$ of degree $d(\gamma)$ equal to
this loss. On specialization the labels in a cluster add, together
with the classes of the exceptional curves in the resolution of the
family. The latter rule is the source of the geometric curve labels
below.

We use the complexes and trace maps of \cite[\S\S4--7]{L}. We recall
the features needed to interpret the proof. On a finite chart of
index $\delta$ the complex consists of Borel--Moore chains with a
real $b$-chain in degree $2\delta-b$. Smooth refinements increase
the index by their relative complex dimension. A boundary system
specifies unpointed chains with compatible exterior product
identifications when groups of sites separate. The identifications
include their homotopies for successive separations. With one
evaluation fixed at zero the pointed complex is the tower in weight
in which a detached group is prescribed by that boundary system.
The fiber of a weight step is supported where all its poles are at
zero. Multiplication specializes two evaluations at $0,u$ along the
positive real ray to $u=0$ by localization. With rotation, positions
lie in the weight-one line over a finite Borel base, of Euler class
$z$. We use the completed towers, doing all caps and proper traces at
finite weight and finite Borel stage.

The principal system starts from the closure of the evaluation graph
at zero loss. For an insertion of label $\lambda$ reserve
$d(\lambda)$ pole marks at its projected position $y$, multiply the
tuple by $(w-y)^{d(\lambda)}$, and add $\lambda$ to the label there.
Cap by the evaluation class before forgetting the record. For an
ordered list of $l$ labels use disjoint reserved sets and weight
$\prod_j d(\lambda_j)!/l!$. Each $y$ can be recovered from a reserved
mark. The corresponding translation at the fixed site gives the
action of $Q^\lambda$.

\subsection{Normalizing the incidence}
Let $B$ be a finite dimensional graded commutative $\C$-algebra with
zero differential. We use coefficients in $B$ in all operations, with
Koszul signs. Consider homogeneous parameters
\[
 \tau=\sum_{\lambda\ne0}Q^\lambda\tau_\lambda,\qquad
           \tau_\lambda\in (B\otimes H)^{2-2c(\lambda)}.
\]
Use a second parameter $t=\sum_{\lambda\ne0}Q^\lambda t_\lambda$
in the same space as $\tau$. It is $t_\lambda$ that one inserts
on the principal graph. In the family $b(t)$ of \cite[\S5.2]{L}
write $\Phi_t^z$ for equivariant evaluation. In this frame the sum
$\J$ of incidences of pole marks with the fixed evaluation at zero is
$zE_a+C_t(z)$, where $[Q^0]C_t=L_a$. Here $z$ has degree two. Solve
and factor
\begin{equation}\label{normal}
 z E_a(P)+L_aP=PC_t(z),\qquad P=P_-P_+ .
\end{equation}
Both factors start with the identity in curve class zero. At positive
class the first is strictly negative in $z$ and the second is regular.
Write
\[
 \Psi_t^z=\Phi_t^zP_+^{-1},\qquad U_t=[z^{-1}]P_-,
 \qquad \ta(t)=U_t1 .
\]
The incidence matrix in $\Psi_t^z$ is $N_t=L_a+E_a U_t$.
Indeed the incidence in the new frame is regular in $z$ and equals
$P_-^{-1}(zE_a(P_-)+L_aP_-)$ in its matrix part, which has only
nonpositive powers. Taking its constant coefficient gives the claim.
The uniqueness of the factorization gives uniqueness of the normalized
frame with the prescribed classical reduction.
Choose the unique $t=t(\tau)$ with $\ta(t)=\tau$. For this $t$ set
\begin{equation}\label{mark}
 R_\tau=\Psi_t^z|_{z=0},\qquad
 \sigma_\tau(v)=R_\tau(1)^{-1}R_\tau(v),\qquad
 u\circ_\tau v=\sigma_\tau^{-1}\big(\sigma_\tau(u)\sigma_\tau(v)\big).
\end{equation}
The inverse of $R_\tau(1)$ is taken in the collision algebra. It exists by completeness
since the reduction in curve class zero is the classical unit.
Denote the negative factor at this $t$ by $P_{-,\tau}$.

These constructions extend to $B$. Tensor the linear diagrams at each
finite stage with $B$ and use its multiplication on exterior products.
A moving evaluation with coefficient $t_\lambda$ has degree
$2-2c(\lambda)$ including its scalar, hence even parity.
Its position and label contribute $-2+2c(\lambda)$. At the first changed
loss the variation of $C_t$ is $d(\lambda)L_{\delta t_\lambda}$
at class $\lambda$ by the free evaluation computation of
\cite[\S8.3]{L}. The recursion in \eqref{normal} uses
$(zd(\lambda)+\ad L_a)^{-1}$, a finite Laurent polynomial by
nilpotence. The variation of $U_t1$ there is $\delta t_\lambda$.
This proves triangular inversion with these coefficients. Finite
dimensionality permits tensoring the linear limits with $B$.

\subsection{Removing the auxiliary curve degree}
A completely free moving mark would have a nonproper position to
forget. Even at the level of matrices, $[Q^0]U_t=0$ prevents setting
$\ta(t)$ equal to an independent parameter. We therefore proceed
coefficient by coefficient.

\begin{definition}\label{bigdef}
Choose any nonzero $\lambda\in E$ and let
$|x^i|=2-|\phi_i|-2c(\lambda)$. Work successively with
$B_N=\C[[x]]/(x)^{N+1}$, using exterior variables in odd parity.
Put $x=\sum_i x^i\phi_i$ and $\tau=Q^\lambda x$. Define the big
marked loop product by the coefficient rule
\begin{equation}\label{descent}
 [Q^\beta s^I](u\circ_s v)=
 [Q^{\beta+|I|\lambda}x^I](u\circ_{Q^\lambda x}v).
\end{equation}
Use the same rule to define $P_-(s,z)$ from $P_{-,Q^\lambda x}$.
The integer $|I|$ is the number of variables in the ordered monomial,
counted with multiplicity. The right side stabilizes for $N\ge |I|$.
\end{definition}

\begin{lemma}[Separate labels]\label{refined}
The substitution $\iota_\lambda:s^i\mapsto Q^\lambda x^i$ is
injective. Both the marked product at $Q^\lambda x$ and
$P_{-,Q^\lambda x}$ belong to its image. One can keep the insertion
variables independent of the geometric labels throughout normalization.
\end{lemma}
\begin{proof}
At order $x^I$ the substitution translates exponents by $|I|\lambda$.
This is injective since the numerical monoid is cancellative.
For the image statement allow several distinct records, with assigned
nonzero classes $\lambda_j$, possibly equal. Use the monoid and total
degree operator
\[
 E'=E\oplus\N^l,\quad \sigma_0(\gamma,\nu)=
       \gamma+\sum_j\nu_j\lambda_j,\quad
 D_0(Q^\gamma p^\nu)=d(\sigma_0(\gamma,\nu))Q^\gamma p^\nu .
\]
Each $p_j$ is even of degree $2c(\lambda_j)$. The geometric increment
at a merger enters $\gamma$ alone, while the multiplicities $\nu_j$
add. As in \cite[\S8.3]{L}, an insertion may now have any nonzero
label $\mu\in E'$ and reserves $d(\sigma_0\mu)$ marks. Erasing those
marks by monic division commutes with the merger rule. In particular
each position is still retained by a nonempty reservation.

At fixed total loss only finitely many refinements occur. The
weight-fiber calculation of \cite[\S7.1]{L} deletes the common power
and its whole refined label at zero, separately for each pair
$(\gamma,\nu)$. Thus the classical evaluation frame extends to the
refined coefficient ring. The first-variation calculation above
applies with $\mu$ and $d(\sigma_0\mu)$ in place of $\lambda$ and
$d(\lambda)$. To distinguish the varied insertion from geometric
loss, give that occurrence one further record and then forget it.
The first changed coefficient is again a single free mark. This
gives the same triangular inverse and factorization with $D_0$ in
place of $E_a$.

Forgetting the refinement is proper on the finite factors by the
finite-label argument of \cite[\S8.3]{L}. The trace intertwines
evaluation and total incidence with the substitution
$p_j\mapsto Q^{\lambda_j}$. It intertwines the product as well.
Indeed the map on a separation open is the product of the block maps.
Each reserved set belongs to a unique final block on a flag, and
proper trace commutes with the two localization boundaries of the
radial product. The normalization recursions and the unit adjustment
therefore commute with the substitution. The same reasoning permits
merging two records for the same class.

Solve $U1=\sum_j p_j x_j$ in the refined ring, where $x_j$ is the
vector of shifted parameters for $\lambda_j$. The exponent of $p_j$
in any coefficient of the product or the negative factor is precisely
its order in $x_j$. To see this, multiply a chain by
$b_j^{\sum_y\nu_{y,j}}$ for each $j$, with $b_j\in\C^\times$.
This intertwines all separation maps and translations with the
rescaling $p_j\mapsto b_jp_j$. Rescaling $x_j$ by $b_j^{-1}$ keeps
the prescribed parameter fixed. Uniqueness in the recursions now
gives the stated multihomogeneity. For a single record this proves
descent along $s=px$ and after forgetting it along $s=Q^\lambda x$.
\end{proof}

Associativity, supercommutativity and the unit descend by injectivity.
The construction for $s=0$ uses exactly $\ta^{-1}(0)$. Independence
of the auxiliary label will follow from differentiation.

\section{Independent primary parameters}\label{intrinsic}
We prove the primary identities of Theorem~\ref{big} on the refined family. We write $\Psi$ for
its normalized frame and $U$ for the coefficient of $z^{-1}$ in its
negative factor. In these coordinates
\[
 \Psi^{-1}\J\Psi=zD_0+N,\qquad
 (zD_0+L_a)P_-=P_-(zD_0+N),\qquad N=L_a+D_0U .
\]
In this section $p_j$ records an insertion and is independent of the
geometric variables $Q$.

At a configuration with sites $y$, use
\[
 h_j(w)=\prod_y(w-y)^{\nu_{y,j}},\qquad D_j=p_j\partial_{p_j}.
\]
Its coefficients are continuous on the labelled factors because each cluster
sum is locally constant. On a Borel base, $h_j(0)$ is a section of the position
line to the power $\sum_y\nu_{y,j}$. Let $\J_j$ be the supported first Chern
cap of this section followed by closed trace.

\begin{lemma}\label{tag}
In the common normalized frame,
\[
                  \Psi^{-1}\J_j\Psi=zD_j+D_jU .
\]
At $z=0$ the endomorphism $D_jU$ is multiplication by $D_j(U1)$
for the marked product.
\end{lemma}
\begin{proof}
The nonvanishing factors on detached groups supply the trivializations in
the supported additivity lemma of \cite[Lemma 8.3]{L}. Under translation at
zero by $Q^\gamma p^\nu$, the extra factor contributes $z\nu_j$.
The two incidences commute as operations on the pointed complex.
Indeed the pole polynomial at zero and $h_j(0)$ give a pair of
line bundles with sections. Pull back the product of the two
universal Thom classes, with support in the intersection of the
zero sets. Interchanging the classes gives the same supported cap
by symmetry. Under separation each line with section is the tensor
product of the pointed pair and detached pairs trivialized by their
sections. Successive deletions multiply those trivializations.
Thus the symmetry comparison is natural on the flags before trace,
as required for the operation on the limit.

Conjugate the operator in the normalized frame by $P_-$.
It commutes with $zD_0+L_a$, and its difference from $zD_j$ is a matrix
with zero constant coefficient in the monoid. At label $\mu\ne0$ this matrix
is killed by $zd(\sigma_0\mu)+\ad L_a$, hence vanishes. Conjugating back
gives matrix part $zP_-^{-1}D_jP_-$. It is regular at zero from the
equivariant frame and has only nonpositive powers from $P_-$. Its
constant coefficient is $D_jU$.

Write $R=\Psi|_{z=0}$ and $\sigma=R(1)^{-1}R$.
Use the same cap on the two-mark localization triangle over the ray with
positions $0,u$. Over $u>0$ all sites assigned to the moving input avoid
zero. Their factors delete by their sections, compatibly on intersections
of assignments. At $u=0$ one has the original cap. Naturality of the
boundary therefore gives $\J_j(vw)=(\J_jv)w$ at $z=0$. Such an operator is
multiplication by its value on the collision unit. Conjugating by $R$ or
by $\sigma$ gives the same operator since $R(1)$ is an even unit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{big} for the chosen presentation and the ample direction]
Introduce a second label $p'$ for the same class with target
$U1=p\sum x^i\phi_i+p'\epsilon\phi_j$, where $\epsilon^2=0$ has the
appropriate shifted degree. Apply Lemma~\ref{tag} to $p'$. Merge the labels
by $p'\mapsto p$. Proper trace intertwines the evaluation frames and total
incidence by the restriction-of-coefficients argument of \cite[\S8.3]{L}.
It also intertwines products by naturality of radial localization, and
therefore the normalized frames and the inverse calibration. The terms
linear in $\epsilon$ have $p'$-degree one. After merging, the coefficient
of $\epsilon$ on the left in $D_{p'}U$ is $p\,\partial_jU(s)$ and that on the
multiplication side is $p\,C_{\phi_j}(s)$. Cancel the even indeterminate
$p$. This argument also works with an odd $\phi_j$.

For one record $p$ the operator $D_0$ on descended coefficients is
$E_a+d(\lambda)\sum_i s^i\partial_i$. The ray argument for the total
incidence itself gives $N=C_{a+D_0s}$. Cancel its insertion part using
$C_{\phi_i}=\partial_i U$. This yields $C_a=L_a+E_aU$.
The mixed partials of $U$ supercommute and
$\partial_iC_a=E_a C_{\phi_i}$. Associativity gives the remaining
commutators needed for flatness.

At zero geometric loss, remove the reserved factors before taking the
principal graph. Each moving evaluation meeting the fixed point agrees
there with the fixed evaluation by the free-mark calculation of
\cite[\S5.1]{L}, with the other free records retained. Choosing one
of $l$ such records replaces $1/l!$ by $1/(l-1)!$. Hence the evaluation
matrix is $L_a+L_{D_0t}$. It is already normalized, so that $U=L_t$
and $t=s$ on this locus. Differentiation gives the cup product.

For two choices of auxiliary class use both at once, with target
$U1=px+p'y$, and allow the two different degrees in $\sigma_0$.
The same argument with a square-zero variable gives, in the two descended variables
$u=px$, $v=p'y$, both $\partial_{u^i}U=C_{\phi_i}$ and
$\partial_{v^i}U=C_{\phi_i}$. Hence $U$ depends only on $u+v$.
Apply also the tagged equation $zD_jP_-=P_-D_jU$ before
merging. Taking the coefficient of each new square-zero label
and cancelling its even record variable gives
\[
 z\partial_{u^i}P_-=P_-C_{\phi_i}=z\partial_{v^i}P_- .
\]
In the coordinates $u+v,v$ every derivative in the second variable
vanishes, also for odd coordinates. Thus $P_-$ itself depends only
on the sum. Restriction to either axis is the corresponding
single-label construction.
\end{proof}

\begin{remark}[Divisors and grading]\label{grade}
For all numerical divisor directions one may choose the boundary components
very ample with classes spanning $\mathrm{NS}(M)_\Q$ and meeting with
simple normal crossings. Use for $b=[D_k]$ the multiplicities
$v_{y,k}+D_k\cdot\sigma_0(\gamma_y,\nu_y)$ in place of $\nu_{y,j}$,
where $v_{y,k}$ is the contact order of the residual arc at $y$
with $D_k$. The multiplicities are nonnegative and have locally constant cluster sums. At zero loss
the cap is $L_b$, since preparation of the local defining equation gives
this polynomial times a unit. Lemma~\ref{tag} now compares with
$zD_b+L_b$ in the classical frame, with $D_b$ measuring the total
$b$-degree. It follows that $C_b=L_b+E_bU$.
On curves take a reduced very ample divisor and sum over its point components.
This argument for a chosen boundary does not assume independence of the pair.
The vertical calculation below recovers all divisor directions
directly from the ample class and pullbacks.

Write $\nabla_i=\partial_i+z^{-1}C_{\phi_i}$ and
$\nabla_b^{\rm Nov}=E_b+z^{-1}C_b$ when the divisor equation for
$b$ is available. With the $c_1$ equation, grading gives the flat extension
\[
 \nabla_{z\partial_z}=z\partial_z+\mu-z^{-1}C_{\mathcal E},
 \qquad \mu|_{H^k}=(k-\dim M)/2,\quad
 \mathcal E=c_1(TM)+\sum_i(1-|\phi_i|/2)s^i\phi_i .
\]
Indeed the sum of this operator, $\nabla^{\rm Nov}_{c_1}$ and
$\sum_i(1-|\phi_i|/2)s^i\nabla_i$ is the total half-degree operator
shifted by $-\dim M/2$. Flatness follows by commuting it with the
homogeneous parameter operators. In general flatness alone does not
give self-adjoint multiplication for the Poincar\'e form.
\end{remark}

\section{Numerical curve coefficients on affine loops}\label{lat}

The pole bound remembers a single integer. To retain several degrees
at once we shall transport lattices in lines on the punctured source.
The input is a smooth affine $X$ and a finite list
$\mathbf L=(L_1,\ldots,L_h)$ of line bundles on $X$. The list may be
empty or contain repetitions. Write
\[
 G=\Z^h,\qquad S=\C[G],\qquad \mathbf u^g\mathbf u^{g'}=\mathbf u^{g+g'} .
\]
We use parity until an integral grading is specified. In the
integral convention, as in \cite[\S6.3]{L}, we sum homogeneous
cohomology groups at each finite loss, parameter and Borel
quotient and then take the inverse limit. In particular at each
fixed power of $T$ and each fixed parameter monomial only finitely
many characters occur. A completed series need not be a finite
sum of homogeneous series.

\subsection{The lattice at a cluster}
For each distinct site $q$ in a collision diagram and each $j$ take
a lattice in the one-dimensional space $\gamma_q^*L_j$ over
$\C((w-q))$. Here $\gamma_q$ is the germ of the loop at $q$ and a
lattice is a free rank-one $\C[[w-q]]$-submodule spanning that space.
The choices form a $G$-torsor, with $g$ acting by multiplication by
$(w-q)^{-g_j}$ in component $j$. Separated sites make independent
choices. At coincident marks there is a single choice at their common
site. The following description specifies how these choices vary
through a collision.

For a group separated from the other marks, let $W$ be the product
of the monic linear factors of its marks with their multiplicities.
On a reduced finite chart with ring $R_0$ use a section of the omitted
coordinates, put $r=W(w)$, and let $V^+$ be the completed source
algebra of the group. Then $V^+$ is finite free over $R_0[[r]]$.
With $V=V^+[1/r]$ the punctured loop gives the norm line
\[
 \mathcal N_j=\det_{R_0((r))}(\gamma^*L_j)
                       \otimes\det_{R_0((r))}(V)^{-1}.
\]
At a field point the same determinant applied to the product of the
chosen lattices, with denominator $\det(V^+)$, gives a lattice
$\ell_j$ in this line. In local norm frames $h_j$ the discrete
coordinates of the group are
\begin{equation}\label{lat:coord}
             \left(\operatorname{ord}_r(h_j:\ell_j)\right)_{j=1}^h .
\end{equation}
The order is that of the frame in a basis of the lattice. Changing a
single lattice by $g$ increases the coordinate vector by $g$.
Indeed the quotient by a local parameter at one site has length one
over the $r$-adic base, even at a multiple root.

We recall the verification of this prescription on the finite
factors of \cite[\S\S2--3]{L}. Choose a smooth projective presentation
$(M,D,A)$ of $X$ and extensions $\widetilde L_j$ to $M$. Such
extensions can be obtained by closing divisors representing the
$L_j$ on the smooth open set. Denote the lattice of the extended
arc at $q$ by $\ell^0_{j,q}$. In this calculation write the chosen
lattice as $(w-q)^{-u_{q,j}}\ell^0_{j,q}$ and set
\[
 \nu(\beta)=(\widetilde L_j\cdot\beta)_j,\qquad
 d(\beta)=A\cdot\beta .
\]
If $\ell^0_j$ is the norm of the arc lattices, the vector
in \eqref{lat:coord} has entries
$\sum_q u_{q,j}+\operatorname{ord}_r(h_j:\ell^0_j)$.
For a cluster specializing to a single site along a trait, the
order of the frame changes by $-\nu_j(\alpha)$, where $\alpha$ is
the exceptional cycle of that cluster. This is the norm calculation
in \cite[\S3.2]{L}, applied to $\widetilde L_j$. Consequently the rule
for specialization in arc coordinates is
\begin{equation}\label{lat:transport}
                  u_{\rm sp}=\sum_q u_q+\nu(\alpha).
\end{equation}

For precision, the local frames in this argument are first taken on
the finite normalization of the reduced chart. The local frame
lemma of \cite[\S3.2]{L} applies to any of the lines above. Its
extension argument truncates a splitting of the norm line through
order zero before spreading it out. The origins in arc coordinates
are constructible, by division on the fixed contact strata. Differences
of prescriptions have zero jump on each trait, also for subdivision
into separated groups and for a change of monic parameter. A
constructible function with this property is locally constant, by
the curve test on each level set. In particular the translations on
the reduced double fiber product of the normalization are locally
constant. Translate the origins to agree over a given finite fiber
and shrink downstairs by properness to make the translations zero
over that neighborhood. This gives the local discrete coordinates
downstairs. The same argument on a common cover compares finite
refinements. For two sections of the omitted coordinates use the
affine interpolation of \cite[\S3.2]{L}. The retained contact tests
are fixed on it, so $d(\alpha)=0$ and the exceptional increment
vanishes. The identifications of lattice choices along these fibers
thus give the same discrete coordinates up to locally constant
translation. This proves the required chart compatibility.
In particular \eqref{lat:coord} only uses the lines on $X$.
An extension to $M$ supplies convenient origins for calculation.

\subsection{Finite support in the lattice directions}
Infinite sets of lifts require a convention for chains. At a
fixed bound use the following exhaustion. Write $A=\sum_i k_iD_i$,
let $v_q$ be the contact vector of the extended arc and let $m_q$
be the bound at $q$, including any fixed bound there. Set
\[
 e_q=m_q-\sum_i k_iv_{q,i},\qquad e=\sum_q e_q,\qquad m=\sum_qm_q .
\]
Thus $0\le e\le m$. Choose an integer $C$ with
$\|\nu(\alpha)\|_1\le C d(\alpha)$ on effective classes. For example,
take the sum over $j$ of integers $C_j$ for which both
$C_j A\pm\widetilde L_j$ are ample, in additive notation.
Use the windows
\begin{equation}\label{lat:window}
             \sum_q\|u_q\|_1\le n+Ce,\qquad n=0,1,\ldots .
\end{equation}

\begin{lemma}\label{lat:finite}
With the topology generated by projection and the discrete cluster
coordinates, each window is proper with finite fibers over the
finite factor and has constructible direct image of the constant
sheaf. Increasing the window gives a closed inclusion. The same
holds upon imposing a lower bound on $e$. The filtered colimit of
normalized Borel--Moore complexes under closed trace is compatible
with separation, restriction in positions, pole inclusions and
rotation.
\end{lemma}
\begin{proof}
There are at most $m$ moving pole marks, and the number of extra
evaluation sites is fixed. Hence there are finitely many allowed
tuples on each coincidence stratum. Under specialization the loss
increases by the sum of the $d(\alpha)$ over the clusters. By
\eqref{lat:transport} the left side of \eqref{lat:window} increases
by at most $C$ times this sum. This proves both specialization
assertions.

Here are the details that pass from traits to properness. Near a
configuration take disjoint disks around the distinct sites and
use one cluster coordinate for each disk. These coordinates separate
lifts of the central point. On the normalization the possible values
are finite by constructibility of the origins. For prescribed values
the image of the admissible locus is constructible, by testing the
finitely many tuples on the contact and coincidence strata. It is
closed by specialization and the curve test. The conclusion descends
by the local translations above. Thus a sequence over a converging
sequence has a subsequence with constant disk coordinates and an
admissible limit. This proves properness by the same countable
Hausdorff chart argument as in \cite[\S3.2]{L}. The same argument
inside a larger window proves closedness. On each fixed contact and
coincidence stratum the choices are discrete and locally constant,
giving constructibility by proper base change.

On a separation open two input windows of sizes $n_1,n_2$ map
into the window $n_1+n_2$. Conversely, the projections of a
window of size $n$ lie in windows of size $n+Cm$. Hence products
of windows and restrictions of windows are cofinal there. The
argument works for any finite flag. A change of extensions changes
the origins by the orders of boundary divisors, bounded in absolute
value at fixed pole bound. More generally the cluster charts on a
common finite refinement give bounded translations on a finite
constructible stratification, by the norm comparison above. Thus
the exhaustions are cofinal, including under the interleavings
in \S\ref{aff:collision}. Pole inclusion keeps the lattices fixed.
Restriction in positions pulls back the norm prescription, and a
change of source coordinate by rotation changes the local parameters
only by units. The finite-stage operations therefore pass to the
colimit. Here we use exactness of filtered colimits on complexes of
vector spaces and the finite diagrams of restrictions, supports and
localization at each fixed weight.
\end{proof}

We take this colimit \emph{at each finite weight}, before taking
the limit over weights. In particular, over a single site the sum
over lifts in an arc chart at fixed contact has finite support.
Taking all locally finite chains on an unrestricted space of lifts
would give a different convention. Write $B_{\mathbf L,P}(X)$ for
the resulting one-site complex of bound $P$ and put
\[
 B_{\mathbf L}(X)=\mathop{\rm colim}_{P} B_{\mathbf L,P}(X).
\]
When the list is empty these are the ordinary pole stages and
the loop complex of \cite{LM}. Lemma~\ref{lat:finite} gives all
the diagrams of Sections~\ref{aff:section}--\ref{aff:mc} with lattice coefficients.
In particular on a diagonal we again have exactly one torsor
per distinct site. The diagonal equivalence \eqref{aff:kernel}
and the proof of Theorem~\ref{aff:lie} therefore apply with
$B_{\mathbf L}(X)$ in place of $B(X)$, over the ground field.

If $L_1=K_X^{-1}$, use the extension $K_M^{-1}$ for the integral
grading. The index on a contact stratum is
\[
     \delta=d_{\mathbf v}+\sum_q |v_q|+\sum_q u_{q,1},
\]
where $d_{\mathbf v}$ is the relative dimension of the stratum
on the finite factor with positions fixed. In fact the relative
index calculation of \cite[\S3.3]{L} uses the curve class only
through the compensating jump of its anticanonical degree. Equation
\eqref{lat:transport} gives exactly that jump. This proves local
constancy, additivity and the smooth refinement rule with this
index. Equivalently the first lattice supplies the determinant
normalization on the punctured source. We have $|\mathbf u^g|=2g_1$ and
$|T|=0$. In parity the shifts by twice an index disappear.

\subsection{The trace of a positive family}
Fix now $(M,D,A)$, with $A$ the polarization used to clear poles.
Take the generators given by this polarization so that a pole mark
contributes one to the bound. Write $E$ for the monoid of effective
numerical classes, $\Lambda$ for its completion in ample degree,
and $H=H^*(M;\C)$. Let $b(t)$ be a principal system with positive
insertions and $\mathcal C_t$ its projective pointed complex as in
\cite[\S\S4--5]{L}. We allow a finite-dimensional commutative
differential graded coefficient algebra $B'$ throughout, with the
usual Koszul signs. Insertions are closed, or more generally taken
in a principal system satisfying the equations for the total differential.
We suppress tensoring with $B'$ on complexes and with $H^*(B')$ on cohomology. Formal parameters can be
handled by taking limits over their finite quotients.

At each site the projective complex has a label $\beta_q$ satisfying
$d(\beta_q)=e_q$. Define $\Pi_\nu$ by retaining the loop and choosing
the lattice with $u_q=\nu(\beta_q)$ in arc coordinates. In particular
all labels land in the window $n=0$. Put
\begin{equation}\label{lat:ring}
 \jmath:\Lambda\longrightarrow S[[T]],\qquad
          Q^\beta\longmapsto T^{d(\beta)}\mathbf u^{\nu(\beta)} .
\end{equation}
This is continuous since there are finitely many effective numerical
classes of bounded ample degree. The shifts $\mathbf u^g$ act on
pointed complexes by translating the lattice at the root. In
\eqref{lat:window} one can increase $n$ by $\|g\|_1$ to perform this
translation.

\begin{proposition}\label{lat:trace}
Proper trace sends $b(t)$ to a bounded affine system $b_\nu$ with
lattice coefficients. It gives a map
\[
 \Pi_{\nu!}:\mathcal C_t\longrightarrow
        \mathcal U=\mathcal R^{\rm bd}_{b_\nu}(X;\mathbf L)
\]
over \eqref{lat:ring}, compatible with evaluation, the weight and
loss filtrations, and the collision products. The product on
$H^*(\mathcal U)$ is $S[[T]]$-bilinear. The map also intertwines
rotation-equivariant evaluation and the total pole incidence.
\end{proposition}
\begin{proof}
The merger rule for numerical labels in \cite[\S3.2]{L} gives
exactly \eqref{lat:transport}. Indeed each norm coordinate on the
target pulls back to the corresponding cluster coordinate for
$\widetilde L_j$ on the source. Thus $\Pi_\nu$ is continuous. The
source is proper over the finite factor and the target is Hausdorff
over it, giving properness into the window. The indices agree in
the integral convention. These statements hold also on the
principal graph with its recorded evaluations.

On a separation open the map is the product of the block maps,
followed by the inclusion into a common window. For any flag the
same description with final blocks computes the composite. Hence
proper trace commutes with the prescriptions and all their
homotopies. This gives the two assertions about systems and pointed
complexes. The projection formula on the graph gives evaluation.
Weight and the loss of the underlying tuple are unchanged. To
compare products, separate the evaluations and restrict to each
open assigning pole marks to the two inputs. On intersections group
the pole marks by the tuples of assignments. The same product
identity applies there, including on the detached groups.
Proper trace commutes with the inward localization boundary, proving
product compatibility.

The lattice shift can be made at either of two evaluations. At
collision the two maps coincide by \eqref{lat:coord}, which proves
$S$-bilinearity. The operation $T^k$ of \S\ref{aff:systems} reserves
$k$ marks at the root, multiplying the cleared tuple by $w^k$ and
keeping the punctured loop and the lattice fixed. It increases weight
and loss by $k$. The same construction at a moving evaluation uses
$(w-q)^k$. The two choices again coincide at collision. All reserved
marks must be in the block of their evaluation on every nonempty
flag. Thus deletion commutes with the assignments and gives
$T$-bilinearity by the localization boundary. The formula for
$Q^\beta$ on the projective side uses precisely $d(\beta)$ such
marks with the same factorial and adds $\beta$ at the root.
This proves
\[
 \Pi_{\nu!}(Q^\beta v)
      =T^{d(\beta)}\mathbf u^{\nu(\beta)}\Pi_{\nu!}(v).
\]
All series act through finite truncations in each weight.

Finally the construction commutes with the action of rotation and
hence works over each finite Borel base. Incidence is the supported
first Chern cap for each pole position at zero, followed by closed
trace and summation. Its defining sections pull back along
$\Pi_\nu$, so the projection formula intertwines incidence. Shifting
a lattice changes no section. Each of $k$ added positions is
identically zero, contributing its Euler class $z$. Consequently
the commutators of incidence with $\mathbf u^g$ and $T^k$ are
respectively zero and $zkT^k$. This is the rule for the derivation
$zT\partial_T$, compatible with \eqref{lat:ring}.
\end{proof}

\subsection{The filtration by pole loss}
Denote by $\mathcal U_{\le N}$ the tower through weight $N$, and
put it equal to zero for $N<0$. Use $G^e$ for closed support in
total loss at least $e$ on both sides of each restriction defining
the pointed tower. On separated configurations a bound on the
loss of the root block implies the same bound on total loss. This
gives the filtered prescriptions, and multiplication adds the
bounds by the assignment argument of \cite[\S6.3]{L}. Let
$K_{\le N}$ be the classical pointed complex of \cite[\S7]{L},
in which loss is zero and the numerical labels are zero.

\begin{lemma}\label{lat:quotient}
For $e\ge0$ there is an equivalence
\[
       T^e K_{\le N-e}\otimes_\C S
          \ \xrightarrow{\ \sim\ }\ \gr_G^e\mathcal U_{\le N}.
\]
It is induced by trace at loss zero, translation by $T^e$, and
arbitrary lattice translation at the root.
\end{lemma}
\begin{proof}
At loss zero only the zero numerical label occurs at any site,
so the trace takes the arc lattice everywhere. It is compatible
with the detached system on this quotient. Translation by $T^e$
maps loss at least one into loss at least $e+1$, giving the map
of quotients. Compare the fibers under truncation from $N$ to
$N-1$. Localization identifies the new fiber on the right with
chains at exact loss $e$ with all $N$ moving positions equal to zero.
Indeed taking the cofiber of successive supports commutes with
the finite limits defining the truncation. There is no fiber when
$N<e$. Otherwise the contact vectors satisfy
$\sum_i k_iv_i=N-e$. At fixed loss the exceptional increment is
zero by ampleness. The contact formula of \cite[\S3.1]{L} and
\eqref{lat:transport} thus give open and closed pieces for each
contact and each lattice in arc coordinates on this single-site
locus.

Divide the common factor $w^e$ out of the cleared tuple. This
identifies the underlying locus at each contact with the one at
weight $N-e$ and loss zero, also for $N=e$ when it is the arc
space of $X$. Each root shift gives precisely the corresponding
summand, with the index shift accounted for by its monomial.
There is a direct sum over the shifts by \eqref{lat:window}. The
scalar on divided symbols is
\[
                 \binom Ne\,\frac{e!(N-e)!}{N!}=1 .
\]
This proves equivalence on the fibers and hence on the truncations
by induction. The argument uses the single-site calculation only
on the fibers. Away from the diagonal the separate sites can have
many different lifts with the same total lattice coordinate.
\end{proof}

\begin{proposition}[Comparison in the evaluation frame]\label{lat:comparison}
Let $F_t$ be evaluation for the projective system. The map
\[
 \bar F:H\otimes_\C S[[T]]\longrightarrow\mathcal U,\qquad
      v\longmapsto\Pi_{\nu!}F_t(v)\quad(v\in H),
\]
extended by the two root actions, is a filtered quasi-isomorphism
for the $T$-adic and pole loss filtrations. In cohomology it identifies
the collision algebra with
\begin{equation}\label{lat:basechange}
       H^*(\mathcal C_t)\ \hatot_{\Lambda,\jmath}\ S[[T]] .
\end{equation}
Here scalar extension is completed in $T$ and the reduction at
$T=0$ is cup product on $H\otimes S$. The equivariant statement
for evaluation holds after adjoining $[[z]]$, and the incidence
matrix in this frame is obtained by \eqref{lat:ring}, with
$T\partial_T$ as ample-degree derivation.
\end{proposition}
\begin{proof}
The passage to the limit in Lemma~\ref{lat:quotient} deserves care
because $S$ may have infinite dimension. First omit $S$ and take
ordinary coefficients. The cohomology of each $K_{\le N}$ is finite
dimensional in total. Indeed its successive fibers have the finite
contact description of \cite[\S7.2]{L}, with terms
$R\Gamma(J_v,\C)[-2|v|]$, where $J_v$ is a torus bundle over the
open boundary stratum of the contact. For positive weight $m$ these
terms start in degrees at least $2m/\max_i k_i$. Consequently the
tower stabilizes degree by degree. Without boundary the positive
weight fibers vanish. Its limit in integer degrees is $H$ by
classical evaluation in \cite[\S7]{L}. The limit in parity is
the product of these degreewise limits of the given parity, since
each finite stage has finite total cohomology. This product is
again finite dimensional.

For either parity, replace the tower of cohomology spaces by the
eventual images from later stages. These exist by finite
dimensionality, have surjective transitions and have the same
limit. They are eventually constant up to isomorphism, since each
is a quotient of that finite-dimensional limit. Tensoring over
$\C$ with $S$ preserves the eventual images and their stabilization.
It follows that the tensor tower is Mittag--Leffler, its limit is
$H\otimes S$, and the derived limit has no additional cohomology
by the Milnor sequence. The argument applies also with the integral
shifts by the characters, by taking homogeneous components of
the finite-support sums. The same proof works over each finite
Borel base. The contact bound is unchanged, each stage has finite
total cohomology, and the classical limit is
$H\otimes\C[z]/(z^{L+1})$ over $\PP^L$ by equivariant evaluation
in \cite[\S7]{L}. A finite coefficient complex $B'$ may be tensored
through this argument.

On grade $e$ the map in the proposition is therefore classical
evaluation tensored with $T^e S$. It is a quasi-isomorphism. Both
filtrations are complete. For the target this follows by interchanging
the limits in $e,N$ and using $G^e\mathcal U_{\le N}=0$ for $e>N$.
Induction on finite loss intervals followed by the limit proves the
filtered assertion. In the equivariant case take the joint limit of
the finite loss and Borel quotients. In the frame the transitions
truncate powers of $T$ and $z$, so the cohomology transitions are
surjective. The same description applies to finite truncations of
additional formal variables, with the completed tensor product
understood in all these variables.

In the projective frame of \cite[\S7]{L} the source is free on
$H$ over $\Lambda$ before extending scalars. Proposition~\ref{lat:trace}
identifies the products on pairs of frame vectors and their incidences.
Bilinearity gives \eqref{lat:basechange}, and the commutator for
incidence proves the last assertion. This calculation requires no
flatness of \eqref{lat:ring}. It also applies to the matrices obtained
by the successive positive-degree normalization and factorization
of \cite[\S8]{L}. Indeed $\jmath$ intertwines the degree operators,
preserves positive degree and commutes with extraction of the
positive and negative parts in $z$. Each recursion at fixed degree
uses only finitely many previous degrees. In particular multiplying
the normalized frame by the inverse of its value on the classical
unit commutes with this scalar extension.
\end{proof}

There is a useful compatibility with the separate insertion records
of \cite[\S8.3]{L}. For a label $(\gamma,a)\in E\oplus\N^l$ of total
class $\sigma_0=\gamma+\sum_i a_i\lambda_i$, with $\lambda_i\ne0$,
one may first sum the records and then apply $\Pi_\nu$. Equivalently,
take $u_q=\nu(\sigma_0)$ at that site and discard the records. These
are the same proper map on every finite factor, since the records
have finite fibers at bounded loss and the exceptional increment
enters $\gamma$ alone. The substitution is
\[
          Q^\gamma p^a\longmapsto
               T^{d(\sigma_0)}\mathbf u^{\nu(\sigma_0)} .
\]
This proves compatibility with merging or erasing records, with
arbitrary positive refined labels and with substitution of the
coefficients of the moving insertions. In particular no choice of
a decomposition of a numerical class is needed by the trace.

\subsection{The filtration by moving positions}
There is another consequence of the construction in which the
order of the limits is decisive. Let $F^p$ be the weight filtration,
extended by $F^p\mathcal U=\mathcal U$ for $p\le0$. Use the
localization with its induced filtration
\begin{equation}\label{lat:loc}
 \mathcal E=\mathcal U[T^{-1}],\qquad
 F^p\mathcal E=\mathop{\rm colim}_{k\ge0}
                T^{-k} F^{p+k}\mathcal U\qquad(p\in\Z).
\end{equation}
Write $\mathcal R_{b_\nu}^{(P)}$ for the pointed tower with bound $P$
at the root and bound one at each moving mark, with the same detached
system. Let $b_\nu^\infty$ be the system in the unrestricted diagrams.

\begin{proposition}\label{lat:height}
For each $p\in\Z$ there are compatible equivalences
\[
 F^p\mathcal E\simeq T^p\mathop{\rm colim}_{P\ge0}
                     \mathcal R_{b_\nu}^{(P)},\qquad
 \gr_F^p\mathcal E\simeq T^p B_{\mathbf L}(X).
\]
The product on successive quotients is affine fusion. The
completion of $F^0\mathcal E$ in increasing weight is equivalent to
$\mathcal R_{b_\nu^\infty}(X;\mathbf L)$, with its product.
\end{proposition}
\begin{proof}
Regard the bound $P$ at zero as $P$ marks already at zero.
In output weight $m+P$ take the sum of the closed traces over
all $P$-element subsets of the marks, with coefficient $P!$.
The remaining $m$ marks are the moving ones. This gives a map
\[
    j_P:\mathcal R_{b_\nu}^{(P)}\longrightarrow F^P\mathcal U .
\]
Indeed a flag separating one of the specified marks from the root
has empty inverse image. In all other flags deleting those marks
commutes with the pointed prescription. On the new fiber at weight
$m$ all moving marks also lie at the root. The completions of the
source disk are the same, both bounds equal $m+P$, and the torsor is
unchanged. The divided multiplier is
$\binom{m+P}{P}P!m!/(m+P)!=1$. Thus $j_P$ identifies the fiber
with $B_{\mathbf L,m+P}(X)$ on both sides and is an equivalence
by induction on the truncations and passage to their limit. The
same argument identifies the weight-$m$ filtration of the source
with $F^{P+m}\mathcal U$.

Increasing the root bound by one, followed by $j_{P+1}$, gives
$Tj_P$. The extra mark can be any one of the $P+1$ specified
marks and $(P+1)P!=(P+1)!$. Consequently the first formula follows
from \eqref{lat:loc} by taking the cofinal indices $P=p+k\ge0$.
Taking quotients is exact for this colimit and yields
\[
 \gr_F^p\mathcal E\simeq
       \mathop{\rm colim}_{k,\ p+k\ge0} T^p B_{\mathbf L,p+k}(X).
\]
The transitions on the right are the usual closed traces for pole
inclusion. At separated roots of bounds $P,Q$, assigning the
specified marks to their roots and then colliding gives the trace
for bound $P+Q$ since
$\binom{P+Q}{P}P!Q!=(P+Q)!$. The ordinary assignments of moving
marks commute with these traces. This proves product compatibility
and the fusion formula by the one-site description of the symbols.

Finally every $\mathcal R_{b_\nu}^{(P)}$ maps to the unrestricted
tower by enlarging all the bounds. These maps give a filtered map
out of $F^0\mathcal E$ under the first equivalence. On weight $m$
the induced map is the equivalence
$\operatorname{colim}_P B_{\mathbf L,m+P}(X)\to B_{\mathbf L}(X)$.
It follows by finite extensions that the map is an equivalence
modulo each $F^m$. Taking the inverse limit gives the assertion
about completion. The formula for $F^0\mathcal E$ itself requires
a single extra root bound $P$ valid throughout a tower. The
completion removes this uniform bound.
\end{proof}

\section{The canonical Maurer--Cartan family and projective recovery}\label{tagged}
We prove Theorem~\ref{recovery}. An operation adding marks at
the root is defined on the pointed complex. A moving insertion
in a Maurer--Cartan element has no root at which to undo such a
translation. We will separate the reserved marks on the unpointed
spaces themselves.

\subsection{An affine construction with a second count}
Use the unit coordinate bound $r=1$ of the recovery theorem.
Fix integers $a_0>0$ and $c_0$. Only the affine functions defining
the bounds and the list $\mathbf L$ on $X$ are needed here. At a
position of multiplicity $m_y$ allow an integer $n_y\ge0$ and impose
\begin{equation}\label{tag:budget}
       a_0n_y\le m_y,\qquad
       \text{pole bound at }y=m_y-a_0n_y .
\end{equation}
An evaluation position by itself has multiplicity zero. Use the
lattice coefficients of Section~\ref{lat} at this reduced bound.
The index has the additional summand $c_0\sum_y n_y$. Tags add
when positions meet. The lattice coordinates have no effectivity
condition.

\begin{lemma}\label{tag:model}
These spaces admit the restriction, diagonal, exterior product
and localization operations of Sections~\ref{aff:section}--\ref{aff:mc}. On a
pointed tower the root operations $T$, $\mathbf u^g$ and $p$
commute. Here $p$ adds $a_0$ marks and one tag at zero, has
degree $2c_0$ and leaves the reduced bound unchanged.
The operations act centrally for fusion.
\end{lemma}

\begin{proof}
At fixed weight $m$ separate the spaces by $n=\sum n_y$.
The polynomial $P(w)=\prod_y(w-y)^{n_y}$ must satisfy
$P^{a_0}\mid h$, with $h$ the polynomial of the $m$ pole marks.
Adjoining $P$ is finite over the positions. Indeed, on ordering
its roots they are selected from the given positions, and divisibility
is closed by monic division. Use $h/P^{a_0}$ to clear poles, retaining
all sites in the source completion. Equivalently impose divisibility
by $P^{a_0}$ on all the original cleared coordinates. This is closed
on finite factors with sufficiently many retained coefficients.
It gives \eqref{tag:budget}, including when several groups meet.
The index correction is locally constant. At separated groups
the monic polynomial splits uniquely. Along any diagonal the
prescription is the one with summed multiplicity, with no choice
of distributing tags among the coincident marks. These facts give
the pullbacks for the flag and transfer constructions. In
Corollary~\ref{aff:bounded} the single input of charge $j$ now uses
all possibilities \eqref{tag:budget} with $m_y=j$. Its diagonal
map is still an equivalence onto the supported complex.

Adding a tag at the root replaces $(h,P)$ by
$(w^{a_0}h,wP)$. The inverse on the image is monic division.
The map is closed with the selected marks fixed at zero.
Sum over these marks with the factorial convention of
Section~\ref{aff:systems}. The commutation with $T$ follows by
summing over disjoint subsets in either order. Lattice translation
is unaffected. Over the two-root ray the same modification can be
made at either input, becoming the common modification at the
output. Proper base change for localization proves centrality.
\end{proof}

With formal variables $x^i$ we take inverse limits in their order.
For a term containing $x^I$ call $n-|I|$ its difference, computed
on the whole configuration, including the fixed root.
If the unpointed system has difference zero, extraction of any
fixed difference is an idempotent chain map on the pointed
construction. Indeed all detached factors have difference zero.
Products add differences. On the coefficient ring
$S[[T,p,x]]$ extraction of difference zero gives exactly
$S[[T,s]]$ with $s^i=px^i$, since the tag operator adds one.
All extractions are finite at bounded weight and parameter order.
We use the corresponding closed summands in the limits.

\subsection{The compactification as a point}
Now use $a_0=d(\lambda)$ and $c_0=c(\lambda)$. In the refined
construction of Lemma~\ref{refined} take one record. Thus a site
carries $(\gamma_y,n_y)\in E\oplus\N$, and its loss before
removing the tag is $d(\gamma_y)+a_0 n_y$. Use the unique
inverse calibration
\begin{equation}\label{tag:selection}
 U1=px,\qquad D_0=E_a+a_0p\partial_p .
\end{equation}
In each weight trace the resulting principal unpointed system by
the following map. Keep $P$ and the loop, and in the frames of
the extensions $\widetilde L_j$ give the site the lattice coordinate
$\nu(\gamma_y)$. In particular the tag contributes no lattice
coordinate at this step. Denote the result by $b^{\rm can}_{\mathbf L,a_0}(x)$.

\begin{proposition}\label{tag:system}
The collection $b^{\rm can}_{\mathbf L,a_0}(x)$ is a Maurer--Cartan
family of difference zero for the affine construction of
Lemma~\ref{tag:model}. Its pointed trace intertwines rotation,
total incidence, tag incidence and fusion.
\end{proposition}

\begin{proof}
Divide the tuple by $P^{a_0}$. The remaining common factor at
$y$ has degree $d(\gamma_y)$. Upon specialization the geometric
increment enters $\gamma_y$ alone. Thus \eqref{lat:transport}
gives a continuous map even when tags meet a site acquiring
geometric loss. The finite-factor properness argument of
Proposition~\ref{lat:trace} applies with $P$ retained. Equivalently
use the closed graph over the original finite proper space of
refined labels. The trace on a separation open factors because
both the division and the labels factor. Consequently it carries
the whole flag prescription to the affine one, with all face maps.
This proves the system assertion by Corollary~\ref{aff:bounded}
and Remark~\ref{aff:coeff}. In particular no choice of transfers
is needed to define the point in the space of systems.

Act by $b\in\C^\times$ as $b^{\sum n_y}$ on the spaces of chains
and replace $x$ by $b^{-1}x$. The target in \eqref{tag:selection}
is invariant if $p$ scales by $b$. By uniqueness the inverse
calibration has this symmetry. On the principal graphs every tag
originates in a moving insertion, and the graph with no insertions
has no tags. Termwise expansion therefore has difference zero
already on unpointed cycles. All linear choices of representatives
and homotopies can be made in these summands by projection, since
the prescribed exterior products have the required difference
inductively.

The map retains $h$ and $P$ with their positions. The two
supported caps are pullbacks of classes on these polynomial
spaces defined by evaluation at zero. The projection formula
applies over every finite rotation base. The same map over
the two-root ray intertwines the specialization boundaries by
proper trace. These verifications also apply to rooted evaluation
cycles, which use the same unpointed factors off the root.
\end{proof}

\subsection{Reading off the ring}
Write $\mathcal U_{\rm can}$ for the whole pointed tower of
Proposition~\ref{tag:system}. It carries a filtration by the
total common order \emph{before} division by $P^{a_0}$. In
particular $T^e p^j$ raises this filtration by $e+a_0j$.

\begin{proof}[Proof of Theorem~\ref{recovery}]
First we compute the full tower. In the notation of
Lemma~\ref{lat:quotient} the piece of total common order $l$
through weight $N$ is
\begin{equation}\label{tag:quotient}
 \bigoplus_{e+a_0j=l} T^e p^j K_{\le N-l}\otimes S ,
\end{equation}
with the parameter coefficients understood. The map is the trace
of the order-zero complex followed by the indicated root translations.
To see this, take the quotient of closed supports of orders at
least $l$ and $l+1$. The condition is closed because the total
order is the residual loss plus the locally constant $a_0\deg P$.
On this quotient a detached factor in the root prescription
contributes only at order zero. Terms with higher detached loss
already lie in the next support. Thus the indicated maps are
defined on the quotients.

Pass to the fiber of the last weight step. All positions now
coincide at zero, $P=w^j$, and division by $w^l$ restores a tuple
of order zero. The residual loss is $e$, and the lattice at zero
is arbitrary. Conversely these data specify the original tuple
and its tag. The index changes by $c_0j+g_1$ for the summand
with lattice shift $g$. The number of choices of the $e$ added
marks and the $j$ ordered sets of $a_0$ added marks is
\[
               \frac{N!}{(N-l)!\,e!\,(a_0!)^j}.
\]
The factorials of the translations and the divided symbols cancel
this number. In particular no factor $j!$ occurs. This proves
\eqref{tag:quotient} on fibers and hence on truncations.

Let $F$ denote the evaluation map of the refined system. Extend
its trace from $H$ by the three commuting root actions. We get a
filtered equivalence
\begin{equation}\label{tag:full}
     H\otimes S[[T,p,x]]\longrightarrow\mathcal U_{\rm can}.
\end{equation}
Indeed \eqref{tag:quotient} identifies the graded maps with direct
sums of classical evaluation. The limit argument in
Proposition~\ref{lat:comparison} applies to each summand, also
at finite rotation level. The filtration is complete since order
greater than $N$ vanishes through weight $N$. The same argument
works modulo each power of $(x)$, and the free frames give
surjective transition maps on cohomology. By centrality and
Proposition~\ref{tag:system}, in this frame the product is obtained
from the refined projective product by
\[
                 Q^\gamma p^j\longmapsto
                    T^{d(\gamma)}\mathbf u^{\nu(\gamma)}p^j .
\]
This proof constructs the coefficient extension on the frame
without assuming flatness over the numerical monoid.

On the affine target the derivation for total incidence is
$T\partial_T+a_0p\partial_p$. Indeed the new roots in the two
translations give respectively one and $a_0$ Euler classes, and
a lattice translation changes no root. Thus the substitution
intertwines the two derivations. At $T^e p^j$ of positive order
the operator to be inverted in \eqref{normal} is
$z(e+a_0j)+\ad L_a$. Its inverse is the same finite Laurent
expression on both sides. The factorization, inversion of the
value on the unit and hence the marked frame all commute with
trace. This identifies the negative factors as well.

The trace of a frame vector has difference zero by the argument
of Proposition~\ref{tag:system}. Normalization preserves this
condition, since the matrix at $x^I$ has $p$-exponent $|I|$ by
Lemma~\ref{refined}. On difference zero the two orders and the induced derivation are
\[
 \begin{aligned}
 \operatorname{ord}(Q^\beta s^I)&=d(\beta)+a_0|I|,&
 \operatorname{ord}(T^e\mathbf u^g s^I)&=e+a_0|I|,\\
 D_0&=E_a+a_0\sum_i s^i\partial_i,&
 \overline D_0&=T\partial_T+a_0\sum_i s^i\partial_i .
 \end{aligned}
\]
In particular even $T^0s^I$ has positive order when $|I|>0$.
The topology of this filtration agrees with joint completion in
degree and primary order. Taking the direct summand of difference zero
in \eqref{tag:full} now gives \eqref{intro:recovery}. Taking
this summand commutes with cohomology because its projection is
idempotent on complexes. The normalized frame on it is precisely
the marking of \eqref{mark} with $s=px$. Injectivity of $\nu$
and finiteness in bounded ample degree identify the indicated
support submodule with the original completed module. The product
calculation proves it is closed under multiplication.

Finally omit $P$ and translate the lattice at $y$ by
$n_y\nu(\lambda)$. The bound increases to $m_y$. This is proper
on finite windows into sufficiently large windows, since $P$ was
finite over the positions and its degree is bounded. The shift
commutes with clusters by additivity. On the full tower the trace
sends $p$ to $T^{a_0}\mathbf u^{\nu(\lambda)}$ and leaves $x$
unchanged. On difference zero this gives the last assertion.
\end{proof}

\begin{remark}[Canonicity]
The family is specified as a point of the space of systems, up
to the equivalences of the principal graph construction. A choice
of the operations in Corollary~\ref{aff:bounded} expresses it
in Maurer--Cartan coordinates. This does not single out a strict
cocycle independent of cochain models. Different detector lists
can be compared by adjoining both lists and projecting. On
bounded lattice windows projection is proper into a larger window
and sums characters with the same projected exponent. The two
traces of the graph are exactly the original traces. On the
marked support subalgebra each projection is an isomorphism if
its retained list detects numerical classes. Changing the
reservation $\lambda$ gives the same marked product by
Theorem~\ref{big}. These statements concern the resulting
marked algebras. Different pole filtrations need not be
isomorphic stage by stage.
\end{remark}

\subsection{Recovery with ordinary pole marks}
An alternative formula uses a single canonical solution of the
bounded equations with lattice coefficients, with no tags in
the affine spaces. In particular one need not construct a
different affine theory for every primary direction.

\begin{corollary}\label{cor:extract}
Take $b_\nu(x)=\Pi_{\nu!} b(t(Q^\lambda x))$ with only the
lattice coefficients of Section~\ref{lat}. Let $\bar C_v(x)$
be multiplication by $v$ in the normalized and unit-adjusted
frame on $H^*(\mathcal R^{\rm bd}_{b_\nu(x)}(X;\mathbf L))$.
For $k=|I|$ one has
\begin{equation}\label{eq:untagged}
 [Q^\beta s^I]C_v(s)=
 [T^{d(\beta)+k d(\lambda)}
       \mathbf u^{\nu(\beta)+k\nu(\lambda)} x^I]\bar C_v(x).
\end{equation}
The same formula holds for the negative factor. In particular the
entire marked big algebra can be read in the original bounded
Maurer--Cartan family with lattice coefficients.
\end{corollary}
\begin{proof}
Erasing the tags of the unpointed cycles gives exactly $b_\nu(x)$
by proper composition of the traces. In the normalized frame the
coefficient of $x^I$ has tag exponent $k$. Its image is translated
by $T^{k d(\lambda)}\mathbf u^{k\nu(\lambda)}$. No two geometric
labels give the same monomial at this order, by injectivity of
$\nu$. The statement follows from \eqref{intro:recovery}. Equivalently
one can apply Proposition~\ref{lat:comparison} directly to
\eqref{descent}.
\end{proof}

When ample degree alone distinguishes all effective classes one
can use the empty list, in parity grading, and omit the character
in \eqref{eq:untagged}. In general the empty list gives the sum
over classes of a fixed ample degree.

\subsection{The order of the two limits}\label{example:collapse}
We explain why the filtered formulation is
necessary. The following example uses no lattice coefficients and
no primary variables.

\begin{proposition}\label{prop:collapse}
For $M=\PP^n$, $D=A$ one hyperplane, $n\ge1$, let $\mathcal U$
be the pointed affine tower at the trace of the small canonical
system. In parity grading, with $h$ the hyperplane class,
\[
 \begin{aligned}
 H^*(\mathcal U)&=\C[[T]][h]/(h^{n+1}-T),\\
 H^*(F^0\mathcal E)&=\C((T))[h]/(h^{n+1}-T),\\
 H^*(\widehat{F^0\mathcal E})&=0 .
 \end{aligned}
\]
Here $\mathcal E$ is as in \eqref{lat:loc} and the hat denotes
completion for the moving-position filtration.
\end{proposition}
\begin{proof}
The first equality follows from Proposition~\ref{lat:comparison}
and the single-hyperplane computation of \cite[\S17.2]{L}. A line
has ample degree one. To see the effect of the other limit directly,
the negative coefficients of a loop in $\A^n$ of bound $P$ form
$\A^{nP}$. The omitted arcs have their usual lattice, so the
coordinate volume form gives $B_P\simeq\C[2nP]$. The degree-zero
maps on cohomology between successive stages are zero, also
after passing to parity. Thus $B(\A^n)$ is acyclic.

By Proposition~\ref{lat:height} each inclusion $F^{i+1}\mathcal E
\to F^i\mathcal E$ is a quasi-isomorphism. Their increasing union
as $i$ tends to $-\infty$ is $\mathcal E$, so $F^0\mathcal E$
already has the cohomology of the localization. This proves the
second equality. But every quotient $F^0\mathcal E/F^i\mathcal E$
for $i\ge0$ is acyclic. Taking their homotopy inverse limit proves
the third.
\end{proof}

The distinction is present even without a compactification. At
zero background the finite sums in the bounded tower, in divided
symbols, form the Rees module $\bigoplus_{m\ge0}T^m B_m(X)$.
Its specialization at $T=1$ computes $B(X)$, by the telescope
presentation of the colimit as the cofiber of $1-T$. With a
background the equations can involve infinitely many weights.
Proposition~\ref{lat:height} describes the resulting uniformity
condition on the pole bound. In particular no ordinary complete
positive-order twist of the unrestricted complex can give recovery
for every affine complement. This also follows immediately from
the acyclicity assertion of Theorem~\ref{aff:ring}, even if the
putative twist uses several independent parameters.

\subsection{The primary point direction on the affine plane}\label{plane}
We compute an entire slice of the big product beyond the divisors.
Use the compactification of $\A^2$ by a line. Let $h$ be the
hyperplane class, $u=h^2$ the point class, and $q$ the monomial
of a line. Put $s=t u$. For the single detector $\det T\PP^2$
write $\mathbf u$ for its character. Then $q$ maps to $T\mathbf u^3$.
Take the class of a line also as reservation, so one tag costs one
root. We compute in the detected subring.

\begin{corollary}\label{cor:plane}
The product on this slice is determined by the three series
\[
 h\circ_{tu}h=u+R\,1+S_1h,\quad
 h\circ_{tu}u=A_1\,1+Rh,\quad
 u\circ_{tu}u=(R^2-S_1A_1)1+A_1 h.
\]
With $D_q=q\partial_q$ they are the unique solution of
\begin{equation}\label{plane:rec}
 R'=D_q A_1,\quad S_1'=D_q R,\quad
 A_1'=D_q(R^2-S_1A_1),\qquad
 (R,S_1,A_1)|_{t=0}=(0,0,q).
\end{equation}
In particular, if $\bar C_h$ is the matrix in Corollary~\ref{cor:extract}
on the shifted point slice, then for $d\ge1$
\begin{equation}\label{plane:number}
 \frac{(3d-3)!}{d}
 [T^{4d-3}\mathbf u^{3(4d-3)}(x^u)^{3d-3}]\,
               (\bar C_h u,u)
   =\langle u^{3d-1}\rangle_{0,3d-1,d}^{\PP^2}.
\end{equation}
Here $u^{3d-1}$ denotes $3d-1$ separate point insertions.
Only the interpretation on the right uses Theorem~\ref{thm}.
\end{corollary}
\begin{proof}
Write $C=C_h(tu)$. The one-hyperplane calculation of
\cite[\S17.2]{L} gives $C(0)(1,h,u)=(h,u,q1)$, listing the images
of the three vectors. The marking cannot change these vectors
by a positive class correction since $|q|=6$. Write
$Ch=r_0\,1+r_1h+r_2u$. As $r_2(0)=1$, associativity and
\eqref{eq:diff} give a recursive equation for one matrix,
\[
 C'=D_q C_u,\qquad
 C_u=(C^2-r_0\id-r_1 C)/r_2.
\]
In particular the solution is unique by induction on the power
of $t$. To check the asserted form, take $C1=h$, $Ch=u+R\,1+S_1h$
and $Cu=A_1\,1+Rh$. Substitution gives $C_u1=u$, $C_u h=Cu$
and $C_u u=(R^2-S_1A_1)1+A_1 h$. This affine space of matrices is
preserved by the equation, which restricts to \eqref{plane:rec}.
Uniqueness proves the claim without a pairing assumption.

For example, write $A_1=\sum a_d q^d t^{3d-3}$, $R=\sum b_d q^d
t^{3d-2}$ and $S_1=\sum c_d q^d t^{3d-1}$, with all sums starting
at $d=1$. Starting at $a_1=1$, substitution gives the first two formulas
for all $d\ge1$ and the last for $d>1$,
\[
 b_d=\frac{d a_d}{3d-2},\qquad
 c_d=\frac{d b_d}{3d-1},\qquad
 a_d=\frac d{3d-3}\sum_{i=1}^{d-1}(b_i b_{d-i}-c_i a_{d-i})
             \quad(d>1).
\]
These series solve the system, which also proves the asserted
support in $t$. The first four values of $a_d$ are
$1,1/3,1/20,31/4536$.

Since $(Cu,u)=A_1$, formula \eqref{eq:untagged} selects $a_d$
at weight $d+(3d-3)=4d-3$. The last $3d-3$ roots account for
the moving insertions. Finally \eqref{main} with the divisor
axiom for $h$ gives \eqref{plane:number}. Thus the loop recursion
gives the familiar sequence $1,1,12,620,\ldots$ of plane
invariants. The genus has remained zero throughout.
\end{proof}

\section{Independence of the boundary and polarization}\label{sec:boundary}

We allow the zero divisor of the polarizing section to be
singular. In particular a section through a center can have
singularities on that center. The ambient comparison will use
this freedom.

\begin{proposition}\label{prop:boundary}
Let $M$ be smooth connected and projective, let $A$ be very
ample, and let $s$ be any nonzero section of $A$. Use the
principal classes specified below. The evaluation frame, the
pole and record incidences, and the primary construction are
defined for this boundary. For fixed $A$, changing $s$ preserves
the product in the raw evaluation frame and the matrices of these
incidences. The marked product and normalized negative factor
are independent of the very ample polarization as well.
\end{proposition}

We keep the diagrams and divided traces of Section~\ref{positive}.
The change in the hypotheses concerns the zero locus of the first
section. In particular no smoothness will be used to measure its
contact order. We calculate the index relative to the omitted lattice,
the free series directions left outside the finite type factor.
All statements involving a loss or a label use the cluster topology
of \cite[\S3]{L}.

\subsection{The index and the unordered principal class}
We work both over a point and over a pencil
$s_b=(1-b)s_0+b s_1$, $b\in S=\A^1$, for two independent sections
of $A$. Proportional sections give the same diagrams by a change
of frame. Over the pencil use the smooth affine family of
complements in $S\times M$, taking a basis starting with $s_b$.
We use the varying-target finite-factor lemma of the December~11
revision of \cite[Lemma~14.4, p.~197]{LM}. The base of the smooth
affine target in that lemma is now $S$ and the monic equation is
the product of the marked factors. A pole polynomial $h$ still
specifies the first coordinate of the cleared tuple $F$.
At a site of multiplicity $m$ the order of the common factor
is $m-\operatorname{ord}(s_b\circ f)$ on the extended arc $f$.
Use the numerical labelling and cluster topology of
\cite[\S3]{L}. Indeed the trait calculation there applies to
the section $s_b$ pulled back to the resolved source surface,
including when $b$ varies. The horizontal divisor is supported
on the marked sections. The line bundle for the degree of each
exceptional component is still $A$. This gives the same
specialization of orders and labels. The finite-factor tests
for the orders are the common-factor tests and the coefficients
of the section on the arc after division.

For clarity about the index, let $G$ be the regular tangent
lattice on the extended arcs, $L$ the tangent to the omitted
product in the finite presentation, and $\gamma$ the sum of
the numerical labels. Use
\[
                   \delta=[G:L]+c_1(TM)\cdot\gamma ,
\qquad [G:L]=\dim(G/(G\cap L))-\dim(L/(G\cap L)).
\]
Positions and $S$ are excluded from the tangent calculation.
The index proof of \cite[\S3.3]{L} uses the coefficient-residue
kernel and a frame for the norm of $K_M$. It applies unchanged
up to the computation of the dimension of an exact-contact
stratum. Explicitly, on a trait the omitted lattice has constant
relative index against a free basis of the Laurent module,
as one sees by cutting by a common deep lattice and using the
finite projective quotients of \cite[\S8]{LM}. The change of the regular lattice
contributes $-c_1(TM)\cdot\gamma_{\rm inc}$ by the norm
calculation for the exceptional increment $\gamma_{\rm inc}$.
The two terms cancel. The ranks are constructible by the finite
coefficient cuts on the fixed common-order strata. The curve
test, followed by descent from the normalization, gives local
constancy. The index adds on separation and increases by the
relative dimension on smooth refinement. At a single fixed
site with loss zero, if a finite jet factor of the arcs is used
with the equations of exact order imposed on it, the index is
the dimension of the \emph{ambient} jet factor. In particular
one need not assign the expected codimension to a singular
contact locus. For normal crossings this is the index of
\cite[\S3.3]{L}.

We first use unordered poles. On the zero-loss graph the
completed local calculation at a cluster replaces the equations
for individual branches by the single preparation
\begin{equation}\label{eq:boundary-prep}
                    s_b(f(w))=h(w)\,a(w),\qquad a(0)\ne0 ,
\end{equation}
after translation and local trivialization. Here $h$ is the
local monic factor, equal to $w^m$ at the given field point.
Over a local Artin deformation, with $b$ also allowed to vary,
the extended arc $f$ determines $h$ and the unit uniquely.
This follows by dividing the error by the old unit and splitting
into the remainder and the multiple of $w^m$ at each square-zero
step. Conversely the deformed arc and the free positions of the
evaluation marks give the cleared tuple by this division. The
completed source in this calculation is the same series ring
because the marked polynomial reduces to a power of $w$ and
the base maximal ideal is nilpotent. Other separated clusters
use independent factors.

Thus the unordered zero-loss graph is smooth over $S$ on
finite presentations, of relative dimension $\delta+j$ with
$j$ free evaluation marks. Indeed the deformations with all
positions of the poles allowed to vary are just those of the
arcs, and the omitted directions have codimension $[G:L]$ in
these arc tangents. Formal lifting on a product chart implies
lifting on the finite factor by first taking the zero section
and then projecting. One may further retain the first $l+1$
coefficients of the arc at a fixed evaluation. The same argument
with prescribed coefficients proves smoothness of the projection
to the $l$-jet space there. These calculations also apply after
a finite change of source frame. Fixing a free evaluation
position or identifying it with a fixed one on the zero-loss
graph is a free coordinate slice, since evaluation marks do
not enter \eqref{eq:boundary-prep}.

Take the fundamental class of the unordered graph closure.
Its complement of the open graph has smaller dimension on
each index component, by constructibility on finite factors and
finiteness of the label map as in \cite[\S5.1]{L}. The class
extends uniquely in top Borel--Moore degree. Transfer it to
ordered marks using the trace whose weight on an ordering of a
polynomial is the product of the factorials of its root
multiplicities. Indeed this is the sum over all permutations of
one ordering. Equivalently one passes from invariant ordered
chains to unordered chains by pushforward divided by $m!$ at
weight $m$, the inverse being this transfer. This follows by
finite proper base change and exactness of invariants, including
at repeated roots. In particular the rule gives the principal
class of \cite[\S5.1]{L} for normal crossings. It commutes with
separated products, with the sum over assignments in ordered
coordinates. Over the unordered separated locus a prescribed
distribution of the roots into disjoint groups has
$m!/\prod m_i!$ assignments, which cancels the change of divided
normalization. The top-degree uniqueness argument of
\cite[\S5.1]{L} gives the coherent comparisons on the flags.

\subsection{Specialization of the principal graphs}
We verify the point about specialization that will be needed
for the product and the connection. For each $b_0\in S$, the
intersection of the total principal graph with the fiber at
$b_0$ is the principal graph formed in that fiber, as closed
sets, with all evaluation records. One inclusion is immediate.
For the other, approach a point of the intersection by a trait
in the open graph. Here one can use algebraic curve selection on
the underlying finite factor with its records and the finite
label stratification, working on a local branch of the
normalization with the discrete cluster coordinates fixed.
The selected branch has the prescribed labels at its endpoint
by their cluster topology. Lift to the product chart by a
section and complete the trait. After a finite extension one
may order the roots.

For a cluster centered at zero write $R$ for the complete
valuation ring. In $R[[w]]$ one has
\[
                   s_{b_0}(F)=h'(w)a'(w)
\]
with $h'$ monic of degree the number of poles in this cluster
and $a'$ a unit. In fact the left side reduces to the original
first coordinate on the special fiber. In this formula we use
a fixed homogeneous frame and view $s_{b_0}$ as a linear form.
Unit factors from other clusters can either be removed before
preparation or restored after it. Use $F/a'$ and the new pole
polynomial $h'$ for the constant boundary $s_{b_0}$, at the
same evaluation positions. The old and new completions agree
with $R[[w]]$ by the monic calculation of \cite[\S3.1]{L}.
The new tuple satisfies the homogeneous equations and has
the same ideal of common zeros. In particular the generic
fiber still has no loss. The projective rational map on the
surface, hence also its resolved exceptional cycle and the
generic evaluation records, is unchanged. The special cleared
tuple agrees after the common normalization of its first
coordinate. The new roots specialize to the same cluster.
Consequently this is a specialization for the constant section
with exactly the prescribed labels and records. Applying the
argument to each cluster proves the assertion.

Capping the total graph with the Thom class of $b_0$ now gives
the fiber principal class. Both classes have the top dimension
of the fiber graph, agree on its dense smooth open by
\eqref{eq:boundary-prep}, and the complement has smaller
dimension. This also proves compatibility of the relative
traces with fiber restriction on flags. More explicitly, for a
graph family $p$ the complex $Rp_!\C[2\delta]$ is in degrees
$\le 2j$ on $S$ by the fiber dimension bound. A trace to
$\C_S[-2j]$ with prescribed top trace has contractible space
of choices, by truncation. The total oriented class gives this
trace by duality on the smooth base $S$. Its restriction is the
stated Thom operation. This argument applies to the unpointed
and one-fixed-mark graphs and to their separated products.
Additional insertions use proper trace after cap with their
recorded classes, so the same restriction holds with all
reservations.

\subsection{The zero-loss tower via jets}
Write $J_NM$ for jets modulo $w^{N+1}$, and put
\[
  I_N=\{(b,f)\in S\times J_NM:
               \operatorname{ord}_w(s_b\circ f)\le N\}.
\]
The same notation is used for a single fixed boundary. This
is an open set in a smooth variety. Let $K_{\le N}$ denote the
pointed zero-loss tower through weight $N$, with base dimension
normalized away for a family. There is a natural equivalence
\begin{equation}\label{eq:jet-tower}
                       R\Gamma(I_N,\C)\simeq K_{\le N}.
\end{equation}
It uses the first $N+1$ coefficients at the fixed mark on each
graph through weight $N$. Their pullback followed by cap with
the principal class defines the map: the other blocks are
disjoint from zero, so the jet is read on the pointed block.
The maps respect truncation since over the locus of order
$\le N-1$ the truncation $I_N\to J_{N-1}M\times S$ is an affine
bundle over $I_{N-1}$. This also describes the restriction of
the map on complexes with supports.

To prove the equivalence, use localization on the left with
closed locus $T_N$ of order exactly $N$ in $I_N$. The fiber
of restriction is $R\Gamma_{T_N}(I_N,\C)$. On the right the
weight fiber has all roots at zero. It is the normalized
Borel--Moore complex of this same exact-order condition on
arcs, by the weight pullback and the unordered convention. The
map of fibers is the supported cap map. Indeed at weight $N$
the inverse image of $T_N$ has all the roots at zero, and at
every smaller weight it is empty, with its support
trivialization also on the separation open of the weight step.

Here is the duality check for this supported map. On the open
graph with the pole positions free, the jet projection to
$I_N$ is smooth near that inverse image, by
\eqref{eq:boundary-prep} with prescribed $N$-jet. On $I_N$
Poincar\'e duality identifies cochains with support in $T_N$
with chains on $T_N$ shifted by twice the ambient dimension.
This holds even if $T_N$ is singular. Smooth pullback in this
identification is cap with the fundamental class upstairs.
Over $T_N$ the full inverse image is the space of arcs
extending the jet, since $h=w^N$ there. In local \'etale
coordinates these extensions are the free coefficients of
orders $>N$. For a finite number of extra coefficients their
normalized smooth pullback is an equivalence by the affine
bundle trace. For an arbitrary finite presentation compare
on its restriction to the support with these jet presentations
by common smooth refinement. The index on the support is the
ambient jet dimension plus the number of additional retained
arc directions, and in the family case one also includes the
base dimension on both sides. Thus these equivalences identify
the actual map of fibers with smooth normalized pullback. This
proves \eqref{eq:jet-tower} by induction, starting with the
complement at weight zero. The argument is local over $S$ and
also applies in the rotating source line over any finite
Borel base, with the associated jet bundles there.

For completeness the codimension of the excluded jets grows
uniformly. On $S\times M$ the fiberwise multiplicity of $s_b$
is bounded by some $c\ge1$, since the closed conditions of
vanishing of all relative derivatives through a given order
are nested and have empty intersection. At a fixed center on
the divisor choose a last local coordinate in which the
section is regular of order $e\le c$. In the completed local
ring its equation is a unit times a monic Weierstrass polynomial
of degree $e$ in that coordinate. Fix jets in the other
coordinates and lift them to series. Over an algebraic closure
of $\C((w))$ the last coordinate of a jet with order of the
section at least $k$ must have distance of valuation at least
$k/e$ from one of the $e$ roots, by factoring the polynomial.
For each root this fixes the coefficients of orders strictly
below $\lceil k/e\rceil$ if a solution exists. After the
constant coefficient, which was already fixed, this imposes
at least $\lceil k/e\rceil-1$ conditions. Allowing centers on
the divisor contributes at least one further condition. Thus
the complement of $I_N$ has codimension at least
$\lceil (N+1)/c\rceil$. Duality on the smooth ambient jet
space makes its supported cohomology vanish below twice this
bound. The jet bundles retract onto the constant jets by source
dilation. Hence in the inverse limit the evaluation on the
zero-loss tower is the equivalence from $H^*(S\times M)$, or
its finite Borel version. The stabilization in each degree and
its neighbors is uniform.

\subsection{Passage to the full diagrams}
Over the pencil, for a normalized finite family $p:P\to S$
use the relative complex
\[
 R\mathcal Hom_S(Rp_!\C_P[2\delta],\C_S).
\]
Its sections compute total chains with the extra shift
$-2\dim S$ by duality. The natural pullback of internal Hom
to a point, followed by base change for $Rp_!$, gives the
fiber map, equivalently the Thom restriction above. Exterior
products use the relative K\"unneth map over $S$. Thus the
relative products, proper traces, maps of supports and
localization triangles all have compatible fiber maps.
This construction does not require local constancy of any
individual pole stage.

In every fixed loss the translation argument of
\cite[\S7.1]{L} uses only monic division on the weight fibers
and the change of index by the Chern number. It therefore
identifies the graded pieces with translates of the zero-loss
tower just computed, over $S$ and on each fiber. Since $S$
is contractible, the restriction to any $b_0$ is an equivalence
in loss zero and then on every bounded interval of losses.
It carries each raw evaluation column to the corresponding
fiber column by specialization of the graph. The towers are
complete since the loss is bounded by the weight. Equivalently
their bounded loss cohomology groups in the evaluation frame
are finite direct sums, with surjective truncations. The
argument applies on every finite rotation base and commutes
with the limits in loss, rotation and reservation order.

The supported incidence sections are pulled back from the
pole and record polynomials, hence commute with these fiber
maps, including the chosen trivializations on detached blocks.
Fusion uses the same relative exterior products followed by
the localization boundary on the source ray, which also
commutes with the fiber maps. In loss zero the free evaluation
slice in \eqref{eq:boundary-prep} gives the ordinary cup product.
The classical term of pole incidence is $L_{c_1(A)}$ by the
identity $s_b(F(0))=h(0)$ in the tautological line, exactly
as in \cite[\S8.2]{L}. The free evaluation slice likewise
gives the first variation of \cite[\S8.3]{L}. Thus the raw
operations have the claimed common matrices, and the
normalization and marking recursions agree for fixed $A$.

\subsection{Changing the positive multiplicities}
Suppose two very ample polarizations $A=\sum k_iD_i$,
$A'=\sum k'_iD_i$ use the same normal crossings support, with
all multiplicities positive. Their affine open is the same.
In the unordered diagrams at a site with contact $v$ and label
$\gamma$ use both counts
\[
           m=k\cdot v+A\cdot\gamma,\qquad
           m'=k'\cdot v+A'\cdot\gamma .
\]
Both are additive on clusters, so either labelled diagram
continuously determines the other monic polynomial. Indeed
the roots in each small cluster have the prescribed total
multiplicity there by the order and label rules. The two
counts vanish together and bound one another up to a fixed
multiple. For the label terms this follows by taking large
multiples of one ample divisor minus the other.

Here are details of the common presentation. At bounded counts
adjoin both polynomials $h,h'$ with $h\mid(h')^l$ and
$h'\mid h^l$ for a sufficiently large integer $l$. This is a
finite correspondence over either position space: the
coefficients of a monic divisor of a given monic polynomial
are finite over its coefficients, by ordering the roots.
The two source completions coincide. Impose both pole bounds,
using the polynomial expressions of either set of affine
generators in the other. These are finite remainder tests
after the displayed divisibilities. Over each labelled locus
the extra tests hold pointwise by the two counts, hence on
the reduction. The common labelled locus is the graph of the
additional monic polynomial just described. Its two projections
are inverse identifications with the respective loci at the
specified total counts. They preserve the cluster topology,
since the detecting lines on the punctured source are the
same. Equivalently the maps are continuous bijections under
the finite proper label and polynomial maps. Use common smooth
refinements of the retained equations as in \cite[\S2]{L}.
The tangent lattice index is unchanged. The same verification
applies to separated groups and fixed evaluations.

In these presentations take finite rectangles bounding both
total counts. They are closed under taking blocks, and the
rectangles are cofinal with either system of weight cutoffs.
More explicitly each tower splits at a given weight into
the open and closed loci of the other total count, and a
detached block contributes positive count in both unless
empty. One can therefore perform the same pullbacks in
increasing sum of the counts. A reservation or a translation
adds the corresponding pair of degrees. The unordered
principal classes agree by the identity on the zero-loss
graphs, their orientations, and closure. The divided
conventions above give the same reservation operations on
both sides. Indeed, for an ordered list of $j$ reservations of sizes $d_i$ at
weight $m$, the number of assignments is
$m!/((m-\sum d_i)!\prod d_i!)$. The reservation factorials
and the input and output divided factors leave precisely
$1/j!$ in both presentations. Thus the evaluation frames and
fusion agree.

In this one frame let the two incidences be
$zE_A+C_A$ and $zE_{A'}+C_{A'}$. They commute by the product
of the supported Thom classes for $h(0)$ and $h'(0)$ with
their multiplicative trivializations on separation. If $P$
conjugates the first to $zE_A+L_{c_1(A)}$ as in the
normalization equation, then the conjugate of the second
differs from $zE_{A'}+L_{c_1(A')}$ by a matrix with zero
constant term. At $Q^\gamma$, $\gamma\ne0$, that difference
is killed by
$z(A\cdot\gamma)+\ad L_{c_1(A)}$, invertible over Laurent
series in $z$. Hence the same $P$ works for both. Its factors,
the calibration, and the marked product therefore agree.
Separate reservation labels give the same argument before
removing the auxiliary degree.

Finally, for any two very ample line bundles $A,C$ choose $n$
large enough that $nA-C$ and $nC-A$ are very ample. General
members $D_1,D_2$ meet with normal crossings. The divisors
$nD_1+D_2$ and $D_1+nD_2$ represent $(n^2-1)A$ and
$(n^2-1)C$, respectively. Apply the fixed-polarization result
to change the sections of those powers, and the common-support
comparison both to these two divisors and to passage from a
smooth section to its positive powers. This proves
Proposition~\ref{prop:boundary}.

\section{The pairing and the graded connection}\label{sec:two}
In the raw evaluation frame there is no reason to expect the constant
Poincar\'e matrix. We construct a regular pairing in this frame and
use the normalization to remove its higher coefficients. The global
objects used here are polynomial tuples on a fixed source. We allow
common zeros, including zeros at the two distinguished points.

\subsection{Moving the polarizing section}\label{sec:moving}
Fix a smooth projective $M$, a very ample $A$ and $a=c_1(A)$.
Write $d(\gamma)=A\cdot\gamma$. Use positive insertions as in
Section~\ref{positive}, initially without separate records. Fix a bound on
the total degree, including insertions. On a finite rotation base
$B_0=\PP^N$ take $L=\OO_{B_0}(1)$, $z=c_1(L)$ and
\[
       C=\PP_{B_0}(\OO\oplus L),\qquad
       0=\PP(\OO),\qquad \infty=\PP(L).
\]
We use lines, so the tangent weights are $z,-z$ respectively.
Take $A$ sufficiently divisible that $h^0(A)>N+2$.
The order of these choices is explained in Section~\ref{sec:interp}.

Use coordinates given by a basis of $H^0(M,A)$. For integers
$c\ge k\ge0$ choose a general moving linear form
\[
   s\in H^0\big(C,\OO_C(k)\otimes L^c\big)\otimes H^0(M,A),
\]
where pullbacks of $L$ are implicit. The line of its coefficients
is generated by sections, since its pushforward is
$\bigoplus_{j=0}^k L^{c-j}$. Hence $s(w)$ is nonzero as a section
on $M$ at every source point, by the dimension inequality.
For all sufficiently large $k$ we also have
\begin{equation}\label{eq:avoid}
      s(w)(F(w))\not\equiv0
\end{equation}
for \emph{every} nonzero tuple of forms of degree $d$ on any
fiber, for all $d$ through our bound. Indeed at a fixed fiber and
tuple the bad condition has codimension at least $k+1$, by
varying the coefficient of any nonzero tuple entry. The evaluation
of the parameter space onto the coefficients on that fiber is
surjective. Take $k+1$ larger than the dimensions of the finitely
many relative projective spaces of tuples. The zeros of $s(F)$
always give a relative effective divisor of degree $k+d$.

Use the two affine charts of $C$ for the pointed towers. At any
cluster use $s(w)$ to specify the first coordinate of the cleared
tuple. These are the finite-factor diagrams for the smooth relative
affine open in $M$ over the source. Here is the relative
construction when the section varies with the source coordinate.
Work over the coordinate ring of a source chart with coordinate
$x$. Its homomorphism to the completed source sends $x$ to $w$.
For a monic equation $D$ of degree $d$ and coefficient ring $R$,
the latter algebra is
\[
 R[[q]][w]/(D(w)-q),\qquad 1,w,\ldots,w^{d-1}
          \ \text{a basis over }R[[q]] .
\]
Multiplication by $w$ preserves the integral lattice. Shrink around
the cluster so that every inverted denominator is a unit modulo
$q$, hence a unit in the completion. This applies also to the
matrix completing $s(w)$ to a frame and its inverse. Take the
first-order retraction of the affine presentation over the
coordinate ring of the chart, by relative smoothness. In the
Newton iteration of \cite[\S7]{LM} only the target variables
are corrected. The coefficient functions of $x$ have order
bounded below by zero, so the same remainder estimates apply.
All retained remainders and common refinements use this fixed
homomorphism, including on overlaps of source charts.
Frame changes preserve the orders, label increments, tangent
lattice and evaluations. This also gives the comparison under a
change of parameter at a detached cluster.

Write $C_0(z),C_\infty(z)$ for the matrix parts of raw total
incidence in the two evaluation frames, with $z$ always the
class on $B_0$. Write $C_t(z)$ for the ordinary raw matrix
at the same positive parameters $t$ for a fixed polarizing section.
\begin{lemma}\label{lem:poly}
At finite rotation order the two matrices have polynomial dependence
on $c,k$. Their coefficients are obtained from universal classes by
\[
        (z_*,h)=(z,cz),\qquad (z_*,h)=(-z,(c-k)z),
\]
respectively. Their degree-zero terms in curve variables are
$L_a+cz$ and $L_a+(c-k)z$. Substitution of $c=k=0$ gives
$C_t(z)$ and $C_t(-z)$.
\end{lemma}
\begin{proof}
Contract each affine chart to its distinguished section by
$w\mapsto u w$, $u\in\A^1$. Trivialize $\OO_C(k)\otimes L^c$
on this chart by its pullback from the distinguished section.
The resulting family $s(uw)$ is nowhere identically zero on $M$
at a site. The argument of Section~\ref{sec:boundary} identifies
its endpoint frames and operations, as follows.

Locally on the smooth base the proof of \eqref{eq:boundary-prep}
uses division in the series variable and is valid with that
variable in the coefficients of $s$. The specialization proof
uses the linear form of the specialized family in these same
local coordinates. Its value on the special tuple still has the
given monic part. The additional line on the source has degree
zero on contracted components in the label calculation. In
\eqref{eq:jet-tower} the arcs are $w\mapsto(w,f(w))$ and the
Weierstrass variable is still a target coordinate, treating $w$
as a parameter. Thus the relative zero-loss tower computes
cohomology of the base times $M$. Translation and the principal
columns compute all losses. Hence the matrices agree by restriction
to either end of the contractible parameter. Condition
\eqref{eq:avoid} is needed only for the global calculation below.

At $u=0$ we have the family of constant sections classified by
$B_0\to\PP H^0(M,A)$ at the distinguished point. The universal
family has line $\OO(1)$ there, with class $h$. The same relative
calculation on the product of a rotation base and this projective
space gives the frame over their cohomology ring. Pullback follows
by the graph restriction argument. Locally take the graph of the
classifying map in the product, restrict in successive smooth
coordinate slices, and use monic specialization at each slice.
The classical incidence is multiplication by $a+h$, the class of
the evaluated line at the root. The classifying maps pull $h$ back
to the two indicated classes. Restriction to a fixed section sets
$h=0$.
\end{proof}

\subsection{The global polynomial tuples}\label{sec:globalpair}

In this subsection and the next two, abbreviate $B_0$ to $B$.
Use the two affine source charts with respective roots $0,\infty$.
Write $J_0,J_\infty$ for their total incidences. Use the same
positive raw insertions in both charts.

\begin{proposition}\label{prop:globalpair}
There is a pairing $\mathcal P(x,y)$, regular in the rotation
parameter on this base, with the first column at $\infty$ and
the second at $0$. The values are in the coefficient ring with
$z^{N+1}=0$. One has
\begin{equation}\label{eq:globalpair}
\begin{aligned}
 \mathcal P(Q^\alpha x,y)&=\mathcal P(x,Q^\alpha y)
                              =Q^\alpha\mathcal P(x,y),\\
 [Q^0]\mathcal P(x,y)&=\int_M x_0\cu y_0,\\
 [Q^\gamma]\big(\mathcal P(x,J_0y)-\mathcal P(J_\infty x,y)\big)
   &=(d(\gamma)+k)z\,[Q^\gamma]\mathcal P(x,y).
\end{aligned}
\end{equation}
Here $x_0,y_0$ are the classical columns. Scalars from the same
rotation base are used on both sides, with the source line at
$\infty$ of weight $-1$.
\end{proposition}

Put $n=\dim M$ and $c_M(\gamma)=c_1(TM)\cdot\gamma$. Embed $M\subset\PP^l$ by $A$. For $d=d(\gamma)$ let $G_d$ be the
closed subscheme in the projective bundle of lines in
$(\pi_*\OO_C(d))^{\oplus(l+1)}$, $\pi:C\to B$, given by
\[
         P(F_0,\ldots,F_l)=0\qquad (P\in I(M)).
\]
These are polynomial identities on the fiber line, imposed
coefficientwise. Write $\Lambda$ for the dual tautological line
of the bundle of tuples. The universal tuple is a section of
$\OO_C(d)\otimes\Lambda$ in each entry, with base changes to
$G_d$ understood. Its common zeros are allowed. By hypothesis
the polynomial $s(F)$ cuts a relative effective divisor $D_0$
of degree $d+k$. Set $D=D_0+[0]+[\infty]$. Use unordered poles.

Consider the family of formal diagrams on $C/B$ with pole
divisor of degree $d+k$ and the two fixed marks. Restriction
to the formal disks of $D$ gives a morphism from $G_d$ to this
family. Indeed in the local source frames the cleared tuple is
$F$ multiplied by a unit, chosen to give the local monic pole
polynomial as first entry. The unit is the inverse of the
remaining factor of $s(F)$ in those frames. Conversely one
can restore the normalization $s(F)=h$ on every disk once
one chooses a local representative $h$ of the full polynomial
of the pole divisor. This representative is unique up to a
unit from the base. These statements also hold in families
on which points coalesce.

Give $G_d$ the pulled-back finite numerical labelling from the
formal family. Write $\widehat G_d$ for this topological space.
At a geometric point cancel the common factor of the tuple,
and call the resulting map $f:C_b\to M$. The part used for
$Q^\gamma$ has
\begin{equation}\label{eq:gclass}
                f_*[C_b]+\sum_v\gamma_v=\gamma ,
\end{equation}
where $\gamma_v$ is the label at a base point, including
reservations. This is open and closed. Indeed on a trait
resolve the rational map of the source surface. The difference
of the general and special map classes is the pushforward of
the exceptional cycle with its multiplicities, by specialization
of degrees of line bundles. At each site this is precisely the
increment in the cluster rule, since the cleared tuples differ
only by units. The class in \eqref{eq:gclass} is constructible
by stratifying by common-factor degree and the degrees of
detecting bundles on the remaining morphism. The finite-stratum
curve test proves the assertion. In particular this labelled
part is proper over $B$ by finite properness of the label map.

\subsection{The relative pullback to the global locus}

We construct a pullback of normalized Borel--Moore chains from
the formal diagrams to \eqref{eq:gclass}. We give details since
$G_d$ can be singular and no dimension assertion about its
components will be used. In the following local calculation
we work on the schemes before adjoining the topological labels.

Choose a finite product chart of the formal family, with
finite factor $P$ of index $\delta$. Pull the chart back to
$G_d$, writing $G$ for the resulting \'etale chart. We can
refine so that the map $i:G\to P$ is locally a closed
immersion. Indeed retain the pole divisor and the coefficients
of the restored tuple on $D$ with the normalization $h$ above.
Restriction of degree-$d$ polynomials to $D$ is a subbundle
inclusion since $\deg D=d+k+2>d$, by the line bundle exact
sequence on the projective line. Hence a local linear left
inverse recovers the global tuple. On an \'etale chart retain
also finitely many functions determining the lift to the chart.
More explicitly, locally on affines the pullback chart is cut
out in the product of the global scheme and the formal chart
by equality of the disk coordinates. Its algebra is generated
by the global coordinates and the restrictions of chart
coordinates. A finite list suffices by finite type, and the
global coordinates are recovered as above. Retaining the list,
and restricting to the corresponding opens, gives the immersion.

Write $V$ for the Laurent tangent module on the punctured
disks, and $K\subset V$ for the tangent of the omitted product,
pulled back to $G$. These are relative to the base and pole
positions. Off $D$ the tuple defines an actual morphism
$f$ to $M$ over $G$. Here $f$ denotes just this morphism,
without requiring a family of extensions over the disks.
On an affine $\operatorname{Spec} R\subset G$ put
\[
 C_R=C\times_B\operatorname{Spec}R,\qquad
 U=C_R\setminus D,\qquad
 W=\Gamma(U,f^*TM).
\]
The two restrictions to the punctured disks use the same
tangent bundle, since the normalized first entry is invertible
there. In particular $W$ maps to $V$.
We use the bundle of obstructions
\begin{equation}\label{eq:gobs}
                      \mathcal E=V/(W+K).
\end{equation}

\begin{lemma}\label{lem:gobs}
After sufficient smooth refinement $W\oplus K\to V$ is
injective and \eqref{eq:gobs} is finite locally free, compatibly
with change of coefficients. Its rank on \eqref{eq:gclass} is
$\delta-n-c_M(\gamma)$. There is a natural closed immersion
of the normal cone $C_{G/P}$ into $\mathcal E$ over $G$.
\end{lemma}

\begin{proof}
\emph{A finite presentation of the obstruction.}
Locally choose a source coordinate with its point at infinity
off $D$. Write $q$ for a monic equation of $D$ in this coordinate,
$S$ for the completed source algebra, $S^\circ=S[1/q]$ and
$A_U=\Gamma(U,\OO)$. The open $U$ is affine over $R$, since
$D$ is relatively ample on the projective line. The finite
projective $A_U$-module $W$ has a complement $W'$ in $A_U^b$
for some $b$. Thus $V\oplus V'=(S^\circ)^b$ for the corresponding
Laurent modules. The omitted tangent $K$ is a coprojective
lattice. Indeed, in the dual Laurent module with the
coefficient-residue pairing, let $L_\pi$ be the kernel of
the map to the relative cotangent of the free series factor
of the product chart \cite[\S\S7--8]{LM}. The sequence splits
over the coefficient ring since this cotangent is discrete
free. Between common Laurent bounds the quotient of $L_\pi$
by the deep lattice is a finite projective summand. Taking
continuous duals gives
\[
 K=L_\pi^\perp,\qquad V/K=L_\pi^{\vee,\mathrm{cont}} .
\]
Indeed in the free presentation residue pairs opposite finite
bands perfectly, and the deep series part has discrete dual
the direct sum of its coefficient duals. The same holds on
projective summands. Thus $K$ contains the deep vectors of $V$
and $V/K$ is discrete projective. The split finite bands
commute with arbitrary coefficient change. Passing to the
limit on the series side gives completed base change.
We may retain enough coordinates to have $K\subset qS^b$.
Indeed the matrix of the inclusion in the free summand has
bounded Laurent denominators, and a finite list of the
coefficients in it tests this containment. Equivalently retain
sufficiently many initial disk coefficients before taking the
omitted tangent. For $V'$ choose a coprojective lattice $K'$
on a Nisnevich cover as in \cite[\S7]{LM}, and scale it into
$qS^b$. For some $j\ge1$,
\[
                q^j S^b\subset K\oplus K'\subset q S^b .
\]
All inclusions and lattice quotients here use completed base
change for the series modules. In particular
$(K\oplus K')/q^jS^b$ is finite projective. It is a summand of
$(S^\circ)^b/q^jS^b$ by projectivity of the discrete quotient,
and is finite by the displayed bounds over the noetherian base.

The principal-parts sequence on the source gives
\[
  0\longrightarrow A_U^b\oplus q^j S^b
       \longrightarrow(S^\circ)^b
       \longrightarrow H^1(C_R,\OO(-jD))^b\longrightarrow0.
\]
For example, take the limit over allowed pole orders $h$
in the sequence for $\OO(-jD)\subset\OO(hD)$. The initial
$H^0$ is zero, the final $H^1$ vanishes for $h$ large, and
the sections of the quotient are computed on the indicated
finite neighborhoods of $D$. The same proof works after
arbitrary base change. The finite projective module
$(K\oplus K')/q^j S^b$ injects into the last term, also on
every fiber, by $K\oplus K'\subset q S^b$ and the sequence
for $j=1$. Hence its cokernel is a vector bundle. Splitting
off the complement proves injectivity and the assertion on
\eqref{eq:gobs}. This proof also computes the cokernel for
a square-zero coefficient module by tensoring the finite
presentation. The definition is independent of the auxiliary
splitting, so descends from the cover.

At a field point use the extended map and let $G_{\rm reg}$
be its regular tangent lattice. Replacing $K$ by $G_{\rm reg}$
gives the ordinary cohomology of the extended tangent bundle,
by the same principal-parts sequence. Riemann--Roch and
comparison through a common deep lattice give
\[
 \rk\mathcal E=[G_{\rm reg}:K]-n-c_M(f_*[C_b])
                 =\delta-n-c_M(\gamma).
\]
The last equality uses the index formula and \eqref{eq:gclass}.

\emph{The normal cone.}
For a square-zero lifting problem over $P$ the lifted pole
divisor, the rotation base and the two fixed marks are already
prescribed. Locally lift the omitted product coordinates
arbitrarily. This gives lifted disk maps with the prescribed
finite coordinates. Independently lift the morphism on the
complement of the divisor, possible by affineness and smoothness
of $M$. On the punctured disks the difference of these two
lifts is a tangent vector with coefficients in the square-zero
ideal. Its class in \eqref{eq:gobs} with these coefficients
is independent of choices. In fact the two choices change it
by $K$ and $W$, respectively. The completed source and its
localization for the ideal are computed using the original
monic equation, since a nilpotent change of that equation
does not change the adic topology. The construction is
functorial under maps of the tests.

Vanishing is sufficient for a lift. After changing the two
choices their punctured maps agree. Normalize the exterior
tuple by $s(F)=h$, which is possible since the section
on this map is invertible away from $D$ and stays so under
nilpotent extension. Restore the same normalization on the
disks by the complementary units. The entries then agree on
the punctured disks and give sections of $\OO(d)$ on the
whole line. This is the kernel assertion of the principal-parts
sequence for $\OO(d)$, using regular series on the disks.
The equations of $M$ hold globally since they hold off a
Cartier divisor. The resulting tuple lifts the prescribed
point of $G$, including its chart lift by the disk coordinates.
Conversely a global lift has zero obstruction.

Apply this construction to the first infinitesimal neighborhood
of $G$ in $P$, with ideal $I/I^2$. It gives a map
$\mathcal E^\vee\to I/I^2$. This map is surjective. Otherwise
pass to the quotient square-zero extension by the image of this
map. There the obstruction is zero, so the resulting map to
$P$ factors locally through $G$, forcing the quotient ideal
to be zero. Taking symmetric algebras and mapping onto
$\bigoplus_{a\ge0}I^a/I^{a+1}$ gives the claimed immersion.
\end{proof}

\subsection{Specialization, refinements and fixed common factors}

On a chart take the normal deformation of $G\subset P$ over
the inward positive real ray. The generic part is the product
of $P$ and the open ray and the endpoint is $C_{G/P}$.
Pull this entire space back along the finite topological
label map to $P$ using the projection of the deformation to $P$.
Thus on the endpoint the labels are pulled back from $G$.
Take the exterior product with the inward fundamental chain
of the open ray and the localization boundary at the endpoint,
with the sign giving the positive endpoint class on a constant
family. Follow this specialization by closed trace to
$\mathcal E$ and the inverse of smooth pullback for the vector
bundle $\mathcal E$. All these operations use the same pulled-back
labels. In particular no flatness of a labelling over a normal
deformation is involved. On ordinary Borel--Moore dimensions the
operation subtracts $2\rk\mathcal E$. Thus it sends the index
$\delta$ to $n+c_M(\gamma)$, with the dimension of $B$ omitted
on both sides. The construction is local along $G$ and commutes
with caps pulled back from $P$, by pulling them to the deformation
before taking the localization boundary.

We give the compatibilities needed to obtain this operation on
the actual diagrams. Suppose $P'\to P$ is a smooth refinement.
Work after a common \'etale restriction of $G$ and use the given
lift $G\to P'$. The smaller omitted lattice $K_1$ is contained
in $K$, with $K/K_1=T_{P'/P}|_G$ by the relative tangent
sequence. Hence the bundles satisfy
\[
        0\to T_{P'/P}|_G\to\mathcal E_1\to\mathcal E\to0.
\]
The map of normal deformations is smooth. Its endpoint is
the pullback of this bundle projection, given by
\[
          C_{G/P'}=C_{G/P}\times_{\mathcal E}\mathcal E_1 .
\]
To check these statements use local smooth coordinates for
$P'/P$ and subtract extensions of their values along $G$.
In these coordinates the new directions on the deformation
are the extra coordinates divided by the deformation parameter,
free also at the endpoint. The projected obstruction is the old
one by the square-zero description. Varying the new coordinates
with the old ones fixed adds the corresponding class of
$K/K_1$ to the new obstruction. Thus the two cone maps on
the additional directions differ from a product projection
only by translation in the kernel, giving the displayed
Cartesian square. The coordinate checks can be made \'etale
locally since normal deformations commute with \'etale pullback.
It follows by smooth base change on the localization triangle
and on the cone trace that pullback on $P'$ followed by the
new operation is the old operation. The last identification
is transitivity of smooth pullback for the two bundle projections.

For a translation at either root add $e=d(\alpha)$ fixed marks
by multiplication of the cleared tuple by a factor having
precisely this zero there. Use a chart retaining the closed
equations for the factor, so the omitted product is the same
on its inverse image. In the global diagram this is the
Cartesian closed restriction given by divisibility of the
global tuple by the fixed factor. Indeed the local divisibility
is exactly divisibility on the projective line, also over a
test algebra, by monic division with a retained mark. The
inverse is the tuple in degree $d-e$, up to its common scalar.
The source completion and exterior open are unchanged, and
the tangent modules and omitted lattice agree after division,
so the obstruction bundle pulls back unchanged. The maps of
normal cones commute with their immersions into these bundles
by the functorial lifting test. The induced map of normal
deformations is closed: on the Rees algebras the quotient
takes the ambient ideal onto the restricted ideal and hence
is surjective also on every power. This gives proper trace on
the whole localization triangle, with labels translated on
the closed locus. An allowed subtraction of the label at the
root is exactly the image of the corresponding finite proper
label translation. Naturality of the boundary and of the
inverse vector bundle pullback proves commutation with this
trace. For unordered poles its multiplicity is one. Equivalently
at ordered weight $m'$ the normalized factor is
$e!\binom{m'}e(m'-e)!/m'!=1$.

For clarity, these comparisons give maps on the descent diagrams,
including the homotopies. Restrict the input to charts about
the global locus, and use sections of the normalized dualizing
complex on each open set of the global locus for the output.
For such an open set one can first remove the complementary
closed subset of the immersion from the chart. Further shrinking
about the locus does not change the map since it restricts
the deformation to an open containing its whole relevant
endpoint. On intersections retain the functions for the
immersions and use common smooth refinements. For every string
of refinements the normal deformations are functorial by the
Rees description and the obstruction projections are the
quotients in \eqref{eq:gobs} for nested lattices. Thus smooth
base change on the closed--open triangles and on the endpoint
squares gives the comparisons for a string and its substrings
by pasting the same squares. The same holds with the closed
traces just discussed, using the chart with the closed equations
retained before refinement. The inverse smooth pullbacks for
vector bundles are inverses of equivalences of these diagrams.
This construction uses no choices of splittings of the
obstruction bundles in the descent maps. Taking descent on
the \'etale charts, or their analytic local sections, now
defines the normalized chain operation on $\widehat G_d$.
This also explains why one only needs refinements for finite
diagrams of choices, as in \cite[\S\S7--9]{LM}.

\subsection{Integration and the two incidences}

\begin{proof}[Proof of Proposition~\ref{prop:globalpair}]
At pole weight $d+k$ use the exterior product of the two
pointed inputs over $B$. More precisely, cover the ordered
position space by the opens assigning groups to the two
affine source charts, disjoint across the groups, and avoiding
the opposite root in each group. On an intersection, a group
changing assignment avoids both roots. Its prescription is
the detached system, the same in either chart. Indeed the
change of source coordinate on the overlap is an isomorphism
of the completed disks. The cleared coordinates change by
the complementary units, and the zero-loss evaluation graphs
and their closures agree. The principal orientations, reserved
sets and evaluation caps are carried along this identification.
These comparisons are compatible with refinements by the
factorization data on the flags. They therefore glue the
exterior product, and the divided convention gives the class
on the unordered diagram. Equivalently one can use unordered
neighborhoods splitting the divisor into disjoint clusters.
Relative exterior products here use the common base $B$ as in
Section~\ref{sec:boundary}, so no transversality of chains
over $B$ is required.

Apply the preceding operation, restrict to
\eqref{eq:gclass}, and push forward to $B$. This is the
coefficient $[Q^\gamma]\mathcal P(x,y)$. It is defined in
ordinary cohomology of the finite base, with no division by
$z$. It is bilinear over that cohomology. Commutation with
fixed-factor trace proves the first line of
\eqref{eq:globalpair}, since division subtracts exactly
$\alpha$ in \eqref{eq:gclass}. This also treats translations
of the separate records by keeping their multiplicities.
In class zero $G_0=B\times M$, and the tuple has no common
factor. The pole divisor may have degree $k$, but the maps
on the entire locus have loss zero. The two columns there
are classical evaluations capped with the smooth principal
class. Our operation on this locus is ordinary restriction
under smooth duality. Indeed the chart is smooth there by
preparation, the immersion has smooth source, and the
normal bundle has the same rank as $\mathcal E$ by
Lemma~\ref{lem:gobs}. The cone inclusion is then an
isomorphism of vector bundles and specialization of the
fundamental class is the fundamental class of the normal
bundle. Both evaluations restrict to the same point of $M$.
Integration gives the second line.

Finally let $\mathcal D$ be the universal pole divisor on the
source over the position space. On the glued class the input
incidences are the first Chern caps of
$\OO(\mathcal D)|_0$ and $\OO(\mathcal D)|_\infty$,
respectively. The complementary factors trivialize by their
values at the relevant root, which is precisely the supported
description on the pointed diagrams. By the projection
formula these lines can be evaluated after restriction to
the global tuples. There the section $s(F)$ identifies
\[
             \OO(\mathcal D)=
                  \OO_C(d+k)\otimes L^c\otimes\Lambda .
\]
The source bundle $\OO_C(1)$ restricts to the trivial line
at $0$ and to $L^{-1}$ at $\infty$. Subtracting the two
first Chern classes cancels $\Lambda$ and $L^c$, and gives
$(d+k)z$. This proves \eqref{eq:globalpair}.
\end{proof}

\subsection{Interpolation and the Poincar\'e form}\label{sec:interp}
Let $P_\gamma$ denote the matrix of the pairing in the raw frames
at degree $\gamma$, with the first argument at infinity. Use
transpose with the graded convention, or put homogeneous inputs
in even total degree by adjoining separate scalars. Formula
\eqref{eq:globalpair} on the frame has left side
$(d(\gamma)+k)zP_\gamma$. The scalar corrections in
Lemma~\ref{lem:poly} contribute $kzP_\gamma$ on the right.
For $\gamma\ne0$ this gives
\begin{equation}\label{eq:interpolate}
 \big(d(\gamma)z+\mathcal N\big)P_\gamma
   =\sum_{\delta+\beta=\gamma,\ \beta\ne0}
   \big(P_\delta C_{0,\beta}
                  -C_{\infty,\beta}^{\rm tr}P_\delta\big),
 \qquad \mathcal N(P)=L_a^{\rm tr}P-PL_a .
\end{equation}
Here $P_0$ is the ordinary Poincar\'e form. Only lower pairing
coefficients occur on the right.

Work to any bound $D$ in the degree of a fixed very ample $A_0$.
The operator $\mathcal N$ has nilpotence length at most
$h_0=2\dim M+1$. Take $N>h_0(D+2)$, and then $A$ a sufficiently
high multiple of $A_0$. There are at most $D$ strict recursive
steps irrespective of this multiple. Invert the operator in
\eqref{eq:interpolate} by its finite Laurent expansion, taking
representatives through $z^N$ for the inputs. After $j$ steps
the answer agrees with any actual regular solution through
$z^{N-jh_0}$, including every negative power. Indeed at each
step inversion loses at most $h_0$ orders, even when starting
with an equality known only modulo $z^{N+1}$. The answers are
polynomials in $c,k$ at every retained coefficient. Their polar
parts vanish for every large $k$ and every $c\ge k$ by the
geometric calculation. They vanish identically, first as
polynomials in $c$ and then in $k$. Set $c=k=0$. Thus the
ordinary Laurent recursion has regular solutions. Using full
ordinary raw matrices in that recursion gives the same polar
parts by the precision estimate.

Pass to normalized evaluation frames by the regular factors
of \eqref{normal} at $-z,z$. By the Leibniz rule the two
matrix parts are now the same $z$-independent matrix
$N_t=L_a+E_a U_t$. If the lower positive pairing coefficients
are zero, the right side of \eqref{eq:interpolate} becomes
$P_0 N_{t,\gamma}-N_{t,\gamma}^{\rm tr}P_0$. The Laurent inverse
applied to this constant has exclusively negative powers.
Regularity forces both the constant and the positive pairing
coefficient to vanish. Thus $U_t$ is self-adjoint in all
positive classes through the bound. The proof works over any
finite graded parameter algebra. Inverse calibration and the
extraction of coefficients with prescribed reservations in
Section~\ref{positive} give self-adjoint $U$ in the independent
parameters. For each coefficient take $D$ large enough to
include its reservations. Proposition~\ref{prop:boundary} makes
the normalized result independent of the multiple chosen.
Differentiating $U$ proves self-adjointness of every primary
multiplier. This proves the pairing assertion of Theorem~\ref{main:pair}.

\subsection{Rational curves through the recorded values}\label{chain:section}

Let $V$ be a smooth projective target with the boundary and polarization
as above. For a finite nonempty set $I$ and a geometric label $\beta$,
write $Z_\beta(I)\subset V^I$ for the tuples lying on a connected union
of images of nonconstant maps $g_h:\PP^1\to V$ with
$\sum_h(g_h)_*[\PP^1]=\beta$. Repetitions are allowed. In degree zero
take the small diagonal, including $V$ for a singleton. A class supported
on a closed set $Z$ means a class in the image of cohomology with
support in $Z$.

\begin{lemma}\label{chain:closed}
The sets $Z_\beta(I)$ are closed. Two such conditions sharing a
record imply the condition of summed degree on the union of the
records, and one may then forget any of the records.
\end{lemma}
\begin{proof}
For the second assertion join the two unions at the common value.
Closedness in degree zero is immediate. In positive degree the
number of maps and their individual ample degrees
are bounded by $d(\beta)$. Parameterize each map by base point free
tuples of forms in the projective embedding of $V$. The degrees of
the detecting line bundles are locally constant in these families.
For each list choose a spanning tree of intersections, recording a
pair of points with equal images on every edge, and assign the
specified values to points on the sources. This finite collection
of parameter spaces gives constructibility.

For a trait with generic tuple in this locus choose such data over a
finite extension of its fraction field. After normalization and
completion, resolve the map from each $\PP^1$ over the trait by point
blowups in the special fiber, as in the surface argument of
\cite[\S3.1]{L}. The special fiber is a connected union of rational
curves with positive multiplicities. Its pushforward has the original
numerical class by constancy of the degrees of the pulled back line
bundles on the fibers. Every recorded section extends by properness,
and equalities of its values persist by separatedness. Thus the images
of all the special fibers together are connected and contain the
special tuple. Constant components contribute only attachment points,
and multiplicities are accounted for by repetitions. This proves
closedness by the curve test.
\end{proof}

Use Poincar\'e duality to regard an endomorphism of $H(V)$ as a
kernel on $V_o\times V_*$ with output $o$ and input $*$. For several
inputs we use the same convention, multiplying the kernel on the
right by the input classes in order and integrating the input factors.
Taylor maps are graded symmetric in the parameter slots, with the
Koszul rule for extension of scalars. We put these slots first,
followed by the multiplier when present and then the input $*$.

\begin{theorem}[Support in geometric degree]\label{chain:support}
For $v\in H(V)$ and any primary monomial $s^I$ the kernels of
\[
 [Q^\beta s^I]C_v(s),\qquad
 [Q^\beta s^I]P_-(s,z)^{\pm1}
\]
are supported on $Z_\beta(\{o,*\})$, coefficientwise in $z$.
More generally the $\ell$-th Taylor maps at zero of the degree
$\beta$ terms have support $Z_\beta$ on all their factors, including
the $\ell$ primary slots and, for multiplication, the slot $v$.
\end{theorem}

\begin{proof}
We first describe the coefficients for retaining the primary slots.
In Lemma~\ref{refined} use separate records $p_j$, $1\le j\le\ell$,
with auxiliary classes $\lambda_j$, and prescribe
\[
       U1=\sum_j p_j x_j[\Delta_{V,V_j}],\qquad
       x_j^2=0,\qquad |x_j|=2-2c(\lambda_j)-2\dim V .
\]
Here $V_j$ is a copy of $V$ with coordinate $y_j$, and we include
$H(\prod_j V_j)$ in the scalar algebra. The variables $x_j$ are even.
In the solution the coefficient at $Q^\gamma p_J$,
$p_J=\prod_{j\in J}p_j$, carries $x_J=\prod_{j\in J}x_j$ and only
the external factors $V_j$ for $j\in J$.
Indeed rescaling the records gives the multihomogeneity of
Lemma~\ref{refined}, also for the inverse parameter by uniqueness.
Setting the unused variables to zero gives the assertion on factors.
Thus we can use labels $(\gamma,J)$ with products only for disjoint
sets of records. Their total loss and Chern number are
\[
 e(\gamma,J)=d(\gamma)+\sum_{j\in J}d(\lambda_j),\qquad
 c(\gamma,J)=c(\gamma)+\sum_{j\in J}c(\lambda_j).
\]
More precisely the coefficient space for $J$ is
$x_J H^*(\prod_{j\in J} V_j)$, with the unit on each unused
factor. It embeds by K\"unneth in the common scalar algebra.
These spaces are preserved by the record rules, since products
with overlapping records vanish. We suppress the scalar $x_J$
in discussing supports.

\smallskip
\noindent\emph{Supported evaluation.}
Temporarily take any insertion parameter $t$ of this form with
$t_{\gamma,J}$ supported on $Z_\gamma(\{o\}\sqcup J)$, where $o$
now denotes the value at its moving evaluation. This includes
insertions with $J=\varnothing$ and $\gamma\ne0$.
Retain also a variable $y_*\in V_*$ on the pointed tower.
At every site $u$ of label $(\gamma_u,J_u)$ let $b_u$ be the center
of the residual arc. Impose the condition
\begin{equation}\label{chain:site}
  (b_u,(y_j)_{j\in I_u})\in Z_{\gamma_u}(\{o\}\sqcup I_u),
  \qquad
  I_u=
  \begin{cases}
  J_u\sqcup\{*\} &\text{at the fixed evaluation},\\
  J_u &\text{otherwise}.
  \end{cases}
\end{equation}
Use the second rule everywhere on the unpointed diagrams. More
precisely, restrict to the summand where the total multiplicity
of each record equals its exponent in the scalar monomial. The
differences are locally constant and additive on separation, and
the unpointed system has all differences zero. Thus the pointed
prescriptions preserve this summand. There each record present
occurs at a unique site. Take the product of each such space with
the copies of $V$ for the records present and, in the pointed case,
with $V_*$. Each external factor increases the complex index by
$\dim V$, so its normalized dualizing complex contributes ordinary
cochains.

These conditions are closed on finite factors. They are constructible
on coincidence and contact strata. In a trait, cancel common divisorial
factors and resolve the map on the surface of a merging cluster as in
\cite[\S3.1]{L}. The limits of the old centers are values on the
strict transforms of the site sections. They and the new center on
the strict transform of the special disk lie on the image of the
exceptional tree, or agree if the map already extends. With special
fiber multiplicities the tree contributes exactly the increment
$\alpha$ of the geometric label. Lemma~\ref{chain:closed} first
specializes the conditions for the old sites separately and then
joins them using this tree. The new label is
$(\sum_u\gamma_u+\alpha,\bigsqcup_u J_u)$.
The finite-sheet curve test of \cite[\S3.2]{L} proves the assertion.
In particular the same argument on the principal graph, starting
with its loss-zero open, joins \emph{all} recorded evaluations at
a site to its residual center in the geometric class there.

Choose supported lifts of the insertion classes. On the graph cap
with these lifts at the moving evaluations. The reserved factors
divide out before resolving the surface. At each evaluation we can
therefore join the support of its insertion to the graph support,
adding its geometric label. Proper trace gives the unpointed system
with \eqref{chain:site}.

At the fixed mark we use the entire group
\[
 H^*_{Z_\gamma(\{o,*\}\sqcup J)}
       (V_o\times V_*\times\textstyle\prod_{j\in J}V_j),
\]
including the kernel of the map forgetting supports. Choose a
linear section to cocycles in the relative cochain complex.
Pull back along the fixed evaluation $o=\ev_*$ times the identity
on the external factors, cap, and translate at zero by the entire
label $(\gamma,J)$. This is the pointed evaluation map with
\eqref{chain:site}. After forgetting supports it is homotopic
to ordinary evaluation composed with the forgetful map. Indeed
the two choices of ordinary representatives differ by coboundaries
on the same product. Choose primitives linearly there before
pulling back to any of the diagrams.

On a separation open the records are partitioned by their sites.
A detached block carries precisely its own external factors and
the unpointed condition at each of its sites. These assignments
compose on flags. The caps with support, exterior products and
proper traces thus give maps on the supported diagrams by the
same projection formulas as in \cite[\S5.2]{L}. After forgetting
support they compute the usual operations with the indicated
scalar coefficients. Indeed the external factors for disjoint
records combine by exterior product, so one can take exterior
products of chosen cocycles on the $V_j$ in the K\"unneth
identifications. Replacing these representatives by the images
of the supported lifts gives the same comparison by the cochain
homotopy of \cite[\S5.2]{L}. The incidence cap commutes with both
endpoint restrictions of this homotopy.

\smallskip
\noindent\emph{Inverting the evaluation map.}
Filter the supported pointed tower by total loss as in
\cite[\S6.3]{L}. Its grade $e$ in cohomology, with the external
factors retained, is
\begin{equation}\label{chain:grade}
 \bigoplus_{e(\gamma,J)=e} Q^\gamma p_J x_J
 H^*_{Z_\gamma(\{o,*\}\sqcup J)}
       (V_o\times V_*\times\textstyle\prod_{j\in J}V_j)[[z]] .
\end{equation}
Here the label shifts degree by $2c(\gamma,J)$ before the scalar
$x_J$. To verify this, on the exact grade the prescription from a
pointed term of loss at least $e$ uses only detached factors of loss
zero. Translate the loss-zero tower with the displayed support on
its center and external factors by $(\gamma,J)$ at zero. This gives
a map to the grade, since detached zero-loss sites have no records.
Check it on the fiber of each successive weight step. All sites
then coincide at zero, so \emph{every} record belongs to that site.
At exact loss the total label is locally constant. Division by
$w^e$ and deletion of the whole label leave the center and external
variables unchanged. At weight $N\ge e$ the divided trace has scalar
$\binom Ne e!(N-e)!/N!=1$, and both fibers vanish for $N<e$.
Induction on weight gives the comparison on truncations. It requires
no assumption that all records of an arbitrary term on the exact
grade are already at zero.

On the loss-zero tower use the classical sheaf equivalence of
\cite[\S7]{L} over the center times the external factors. Its local
proof works on products of polydisks with the extra factors unchanged.
Taking sections with the indicated support is the fiber of restriction
to the complement. It therefore commutes with the tower limits and,
on each direct image, computes sections with the inverse image
support. This proves \eqref{chain:grade} and identifies the graded map of supported
evaluation with the classical equivalence. The argument works at
each finite rotation stage. Successive extensions and completion
give the supported evaluation equivalence, since loss beyond weight
vanishes and the coefficient truncations on the source are split.

In particular, forgetting supports intertwines this equivalence
with $\Phi_t^z$ on the ordinary coefficients. Thus applying
$(\Phi_t^z)^{-1}$ to a class coming from the supported tower gives
coefficients in the images of the groups in \eqref{chain:grade}.
This conclusion needs no injectivity of the forgetful maps.
Apply it to $\J\Phi_t^z$ on the diagonal input $[\Delta_{V,V_*}]$
of label zero. Incidence is a cap followed by closed trace, so it
preserves \eqref{chain:site}. The derivation term vanishes on this
input. We obtain the asserted kernel support for the evaluation
matrix $C_t(z)$.

\smallskip
\noindent\emph{Normalization and the marking.}
Composition of two matrices pulls their kernels back to a product
with one intermediate factor, takes the cup product and integrates
that factor. Cup products with support and proper pushforward,
together with Lemma~\ref{chain:closed}, give the support of summed
geometric degree with all external records retained. Cup multipliers
in degree zero have diagonal kernels. Consequently the recursion
\eqref{normal}, whose inverse operator at loss $e>0$ is a finite
sum of powers of $\ad L_a$ times scalars in $z$, preserves the
support. So do Laurent projection, factorization and inversion of
either factor by induction on total loss. In particular $U_t$ has
the support, and applying it to $1$ forgets the input by proper
projection.

Now solve for $t$ in increasing total loss. If the lower terms
have the required support, set the higher ones and the current
ones to zero. The resulting $U_t1$ at the current loss has the
required support by what we just proved. The prescribed right
side has it too, since each diagonal has geometric degree zero.
The first variation in Lemma~\ref{refined} adds exactly the
unknown coefficient of $t$ to this column. Subtraction proves the
induction, including for positive geometric labels with no primary
record. This justifies the support hypothesis used in the evaluation
argument.

For descent one can take all $\lambda_j$ equal and merge the records
as in Lemma~\ref{refined}. The monomial $x_J$ still distinguishes
the chosen slots. The exponent of $Q$ left after the subtraction
is $\gamma$. By the projection formula the resulting kernels are
the Taylor kernels of $P_-^{\pm1}$. Indeed a diagonal in each slot
represents the identity on that slot, and distinct square-zero
variables select each ordering once, canceling the Taylor factorial.
For multiplication apply the result with $\ell+1$ slots. By
\eqref{eq:diff}, differentiation of $[z^{-1}]P_-$ supplies the
additional slot $v$ for the marked multiplication. This identity
already incorporates the adjustment of the unit in the marking.
Testing any of the extra slots by fixed classes and projecting them
away gives the two-factor assertion.
\end{proof}

\begin{corollary}\label{chain:project}
Let $f:V\to S$ be a morphism of smooth projective varieties and $B$
an ample divisor on $S$. In geometric degree $\beta$ the two-factor
kernels of Theorem~\ref{chain:support} are supported on $V\times_S V$
if $f_*\beta=0$. Otherwise, with $b=B\cdot f_*\beta$, let $R_b(S)$
be the locus swept out by rational curves of $B$-degree at most $b$.
The kernels are supported on $f^{-1}(R_b(S))\times f^{-1}(R_b(S))$.
\end{corollary}
\begin{proof}
The diagonal handles $\beta=0$. For $\beta\ne0$ the image of a
connected union in the definition of $Z_\beta$ is connected. In
projected degree zero ampleness contracts every component. In
positive projected degree each connected group of contracted
components has image on a nonconstant component, so every
projected value lies on a rational
curve of degree at most $b$. The locus $R_b(S)$ is closed, being
the union of the singleton loci of Lemma~\ref{chain:closed} on $S$
over nonzero effective labels of degree at most $b$. This union is
finite by \cite[\S3.1]{L}.
\end{proof}

\section{Hodge structures on the incidence operations}\label{sec:hodge}
We complete Theorems~\ref{big} and~\ref{main:pair}. There are
two roles for Hodge theory here. Comparison of the two evaluations
on rational curves supplies the divisor equation even in
transcendental directions. The raw incidence tensors themselves
carry a rational Hodge action. For the first argument we use the support theorem
and the restriction of holomorphic forms to rational curves.
The second takes place before specializing any insertion.

\subsection{Holomorphic forms and the remaining degree-two directions}\label{sec:trans}
For each $p$ let $U^p(M)$ be the smallest rational Hodge
substructure of $H^p(M,\Q)$ whose complexification contains
$H^{p,0}(M)$. It exists by intersection. Write $\mathcal U_{\mathrm{hol}}(M)$
for the cup subalgebra generated by all $U^p(M)_\C$.

\begin{proposition}\label{prop:hol-cup}
The coefficients of the operators in Theorem~\ref{chain:support}
are right $\mathcal U_{\mathrm{hol}}(M)$-linear for cup multiplication. For
every $\alpha\in\mathcal U_{\mathrm{hol}}(M)$ one has $C_\alpha=L_\alpha$.
\end{proposition}
\begin{proof}
Let
\[
 R_D=\bigcup_{d(\gamma)\le D} Z_\gamma(\{o,*\})\subset M^2
\]
with its reduced structure. This is a finite union of closed sets
by Lemma~\ref{chain:closed} and boundedness of numerical classes.
We claim that the two pullbacks of each class of
$\mathcal U_{\mathrm{hol}}(M)$ to $R_D$ coincide.

Use the parameter spaces with a spanning tree constructed in
Lemma~\ref{chain:closed}. For each component of $R_D$ there is a
family dominating it, and we can pass to a smooth dense open
of the parameter variety. The pullback of a holomorphic $p$-form
on $M$ under a component map on the product of this open with
$\PP^1$ comes from the parameter variety, since $\PP^1$ has no
holomorphic forms of positive degree. Hence all its sections
give the same pullback, even when attachment points coincide.
The equalities propagate along the tree. Dominance in characteristic
zero gives equality of the two pullbacks on a smooth dense open
of each image component and hence on a projective resolution.
For a disjoint union of such resolutions $\widetilde R_D$,
the kernel of $H^p(R_D)\to H^p(\widetilde R_D)$ has weights
at most $p-1$ by proper simplicial resolution \cite{Del}.
Indeed the remaining terms in total degree $p$ have simplicial
degree at least one. The image of the difference of pullbacks
from $H^p(M)$ is pure of weight $p$ by strictness. Consequently
the difference vanishes on $H^{p,0}(M)$. Its kernel is rational
Hodge and contains $U^p(M)$ by minimality. Since the two
pullbacks are ring maps this proves the claim.

Let $A$ be a coefficient in Theorem~\ref{chain:support} and
take $D=d(\beta)$. By duality its kernel comes from a homology
class on $R_D$. Writing $p_1,p_2$ for the output and input
projections, one can replace $p_2^*\alpha$ by $p_1^*\alpha$
on that homology class. The projection formula with the class
on the right gives
\[
              A(x\cu\alpha)=(Ax)\cu\alpha .
\]
This identity involves no sign, also for odd $\alpha$.
Apply it to each coefficient of $C_v$ and set $x=1$.
The unit gives $C_v\alpha=v\cu\alpha$, and graded commutativity
of the two products gives the last assertion.
\end{proof}

\begin{proposition}\label{prop:trans}
For $b\in H^2(M)$ annihilating all algebraic curves,
$C_b=L_b$ for the big marked loop theory. In particular
$C_b=L_b+E_b U$ holds for all $b\in H^2(M)$.
\end{proposition}
\begin{proof}
Let $K=U^2(M)_\C$. It is defined over $\Q$ and contains
$H^{2,0}(M)$ and its conjugate. Thus $H^2(M)/K$ has type $(1,1)$.
For $n=\dim M\ge2$ use the nondegenerate form
\[
                q(u,v)=\int_M uv\,a^{n-2}
\]
given by hard Lefschetz. Dualizing the quotient with this pairing
shows that $K^{\perp_q}$ is of type $(1,1)$, hence contained
in the complex span of divisor classes by the Lefschetz $(1,1)$
theorem. Pairing $b$ with a divisor for $q$ amounts to testing
$b$ on an algebraic one-cycle. Thus $b$ annihilates $K^{\perp_q}$
and belongs to $K$. The assertion is immediate for $n\le1$.

Proposition~\ref{prop:hol-cup} now gives $C_b=L_b$.
Remark~\ref{grade} gives the divisor equation on the span of
algebraic divisors, using Proposition~\ref{prop:boundary} to
choose a spanning boundary. For completeness, the intersection
form $q$ is nondegenerate on the span of divisor classes by the
Hodge index theorem. Its orthogonal complement annihilates
every algebraic curve: under inverse hard Lefschetz the class of
a curve corresponds to a rational $(1,1)$ class. The two
subspaces therefore exhaust $H^2(M)$, also for a curve by
inspection. This finishes Theorem~\ref{big}.
\end{proof}

\subsection{Hodge tensors on finite factors}
\begin{proposition}\label{hodge:raw}
Keep the inputs of each raw incidence matrix as separate factors.
Its coefficient tensors are morphisms of rational Hodge structures
up to Tate twists, after extending scalars. The normalized negative
factor and the marked multiplications have the same equivariance.
\end{proposition}
\begin{proof}
We work over $\Q$ and keep the Tate twists. On finite type
schemes we use the enhanced six operations for mixed Hodge
modules and the standard $t$-structure of \cite[\S3]{Tub},
so that Betti realization is exact for the ordinary sheaf
$t$-structure. It is conservative on bounded complexes and
faithful on this heart, since it is exact there and detects
zero objects. We use faithfulness only on the heart.

\emph{Finite labels.}
Let $P$ be an ordered algebraic finite factor retaining the
tests of \cite[\S3]{L}, and $Y\to P$ its topological space
of labels. Stratify by coincidences, orders and the finite tests,
using smooth irreducible locally closed strata. On each stratum
there is one copy for each admissible tuple of labels. For every
copy take the normalization of the reduced closure of the stratum.
It maps continuously to $Y$. Indeed, near a point of the
normalization use the cluster coordinates for the groups distinct
there. On the dense open their values are locally constant and
single valued near that point, since the complement of a proper
analytic subset in a small normal irreducible germ is connected.
Properness of the label map gives a limit, unique by these
coordinates. Repeating the test for the groups at each point
proves continuity. Thus the disjoint union $Z$ of the
normalizations covers $Y$ and is finite over $P$.

In $Z\times_P Z$ equality of lifts to $Y$ is analytically closed
by Hausdorffness. It is algebraically constructible, since over
a stratum the two tuples are constant on each connected component
of its inverse image. Hence the relation is Zariski closed.
This works also with two different covers and with the condition
that one lift map to the other under a comparison over an
algebraic map of factors. Here the comparisons on individual
tuples are given by the finite tests, additions and deletions of
labels after stratifying source and target. The evaluation graphs
are covered by taking the same normalizations with the evaluations
retained in the ambient product. Indeed the images of the
normalizations of the dense sheets are closed by properness and
exhaust their closures. For a record polynomial $h_j$ one can
retain its coefficients as well. On a normalization they are
the product formula preceding Lemma~\ref{tag} with the generic record
multiplicities, extended across a merger by additivity. Adjoin
the coefficients of all record polynomials needed at this stage
to $P$ by taking the reduced image of $Z$ in the coefficient
bundle. The image is finite over $P$ by properness and finiteness
of the fibers. The coefficients agree on equivalent lifts,
so $Y$ maps continuously to this image. Use the same cover
and relation there. For a comparison keep the coefficients
on both sides by this graph construction.

Write $f_r:Z_r\to P$ for the reduced $(r+1)$-fold fiber
product over $Y$, finite algebraic by this relation. In the
standard heart put
\[
 A_Y=\ker\big((f_0)_*\Q_{Z_0}\xrightarrow{d^0-d^1}
                            (f_1)_*\Q_{Z_1}\big).
\]
Finite direct images are exact here by proper base change.
This computes the proper \v Cech resolution. Indeed, on a stalk
the augmented complex is the sum, over the labels, of the
augmented cochains of the nerves of nonempty finite fibers.
Thus it is exact also in the heart, and $A_Y$ realizes the
direct image of the constant sheaf on $Y$. In particular we can
use $A_Y$ before taking compact supports and dualizing. Equivalently
the resolution terms have ordinary degrees $\ge0$ after compact
supports, so degree $r$ in the nerve contributes in degrees
$\ge r$ before fixed shifts and duality.

Projections of a common cover give canonical isomorphisms of
these kernels, as may be checked on stalks. For a map of
labelled factors over $g:P'\to P$ pull the cover back and
refine the source cover by pairing each lift with all lifts
of its image. The projections give $g^*A_Y\to A_{Y'}$.
They compose by common refinement and faithfulness on the heart.
Products of covers likewise give the exterior product formula.
These comparisons are coherent since mapping spaces in the
heart are discrete. Thus on an algebraic base $B$, for
$p:P\to B$, we can compute the normalized relative complex as
\[
 R\mathcal{H}om_B\big(Rp_! A_Y[2\delta](\delta),\Q_B\big)
\]
on each index piece. Proper maps give traces by dualizing
pullback, smooth refinements use the pulled-back labels and
smooth purity, and restriction to separation opens uses the
localization triangle. These operations and their compatibilities
are now on algebraic factors.

\emph{Top traces.}
Take the graph with its evaluation records, with $j$ free
positions and at most one fixed mark per separated factor.
On an ordered chart take the top components of the reduced
zero-loss graph closure with their generic labels. Push forward
their fundamental classes from resolutions of the normalizations,
giving each component the weight $\prod_x m_x!$ for the
multiplicities of the roots at its generic point. This is the
transfer of the unordered class of Section~\ref{sec:boundary},
including when a multiple root persists generically. Indeed
the transfer is dual to the sum of permutation actions on
the ordered cover with values in the invariant summand.
Proper base change gives this description on each fiber. For example, for $M=\PP^1$, $A=2[\infty]$ and a transverse
contact at $y$, the factor $(w-y)^2$ has one ordering on the
reduction, with weight $2$. In general this construction gives
a Hodge morphism by smooth orientation and proper trace.
For a smooth base $B$ of dimension $b$ the same construction
uses the absolute dimension $b+\delta+j$. By adjunction and
purity on $B$ it gives the trace
\[
 E=Rp_! A_Y[2\delta](\delta)
      \longrightarrow \Q_B[-2j](-j),
\]
where $Y$ now denotes the labelled graph. In particular the
class has normalized degree $-2j$ over a point. With one free
evaluation in the preceding example it is twice the reduced
top class in degree $-2$. Equivalently, shift the normalized
dualizing complex by $[-2j](-j)$ to put this class in degree zero.

The fiber dimension bound $\delta+j$ from
Section~\ref{sec:boundary} gives $E\in D^{\le 2j}$ by base
change. Hence the space of traces is discrete, with components
\[
 \Hom\big(\mathcal H^{2j}_{\rm std}E,\Q_B(-j)\big)
\]
in the standard heart. This applies also after restriction to
a separation open, with $j$ summed over the blocks. The weighted
orientations multiply there and are preserved by smooth
refinement and changes of frame. The corresponding traces
therefore agree on Betti stalks, hence in the heart, with
contractible comparisons on all flags. We use this argument
before insertion caps, without imposing additional coincidences
on fixed evaluations.

\emph{Incidence and descent.}
Polarize by square-zero records as in Theorem~\ref{chain:support}.
Keep an extra copy of $M$ per input and cap by the diagonal
at its evaluation, taking exterior products on disjoint records.
At the fixed evaluation use the full cochain object of $M$
before capping and translating. Poincar\'e duality recovers the
inputs on cohomology without choosing individual Hodge lifts.
Incidence pulls back the supported Thom class of a line by the
polynomial at zero. Nonvanishing detached factors trivialize
their lines algebraically, compatibly with successive deletions.
The projection and base change formulas thus give the columns
and incidence without real-ray fusion.

The \'etale atlas requires a separate bound. At a fixed stage
take a common lower bound $u$ for the normalized dualizing
complexes on the finitely many original charts. On an iterated
overlap smooth of relative dimension $a$ over such a chart,
purity contributes $[2a](a)$, cancelled by the index increase.
Thus $u$ works on all overlaps and on their derived sections.
Use the semicosimplicial \v Cech diagram with face maps alone.
Layer $r$ of its totalization starts in degree $u+r$. For a
fixed range truncate with one degree to spare, allowing for
the finitely many shifts and fibers on flags at bounded weight.
This requires only finite strings. Compare choices and larger
cuts on common smooth refinements as in \cite[\S\S7--9]{LM}.

At finite rotation stage the jet estimate of
Section~\ref{sec:boundary} and induction on loss give stabilization
in each degree and its neighbors. The resulting Hodge morphisms,
including the filtered evaluation frame, are isomorphisms whenever
their Betti maps are. Apply the inverse frame to incidence on a
column of label zero, keeping the twists $[-2a](-a)$ for labels
and powers of $z$. The recursions \eqref{normal}, triangular
inversion and \eqref{eq:diff} use only rational scalar operations,
Laurent projection, cup product, the unit and composition and
inversion of maps. Thus equivariance persists coefficientwise,
including the additional multiplier slot.
\end{proof}

\subsection{The fundamental solution}
\begin{proof}[Conclusion of the proof of Theorem~\ref{main:pair}]
Associativity and the mixed partial derivatives in \eqref{eq:diff}
give flatness in the primary and logarithmic directions. For instance,
$\partial_v C_b=E_b C_v$, and $E_{b'}C_b=E_b C_{b'}$.
Remark~\ref{grade} gives the equation in the grading direction.
Section~\ref{sec:interp} proves graded self-adjointness. As
$\mu_M$ is skew-adjoint by complementary degrees, these equations
give horizontality of the pairing at $(-z,z)$.
Proposition~\ref{hodge:raw} gives the Hodge assertion.
Theorem~\ref{chain:support} and Proposition~\ref{prop:hol-cup}
give the support and cup product assertions.

We verify directly that the same negative factor intertwines all
the primary and logarithmic equations. With $h=d(\lambda)>0$,
let $R=\sum s^i\partial_i$ and $D_0=E_a+hR$. After the descent
of Lemma~\ref{refined}, equation \eqref{normal} reads
\[
 (zD_0+L_a)P_-=P_-(zD_0+C_a+hC_s).
\]
Indeed $D_0 U=E_a U+h\sum_i s^i\partial_i U$. The constant
coefficient of $P_-$ at $(Q,s)=0$ is the identity.
On matrix-valued series write
\[
 \mathcal L(F)=(zD_0+L_a)F-F(zD_0+C_a+hC_s)
\]
as a difference of composed operators. Set
$F_v=z\partial_v(P_-)-P_-C_v$ and
$G_b=zE_b(P_-)+L_bP_--P_-C_b$.
The commutators with the two sides of the displayed intertwining
identity, using flatness and $[R,\partial_v]=-\partial_v$, give
\[
          \mathcal L(F_v)=-hz F_v,\qquad \mathcal L(G_b)=0 .
\]
At a first nonzero term in $D_0$-weight $l$ these equations have
left operators $(l+h)z+\ad L_a$ and $lz+\ad L_a$, respectively,
after moving the scalar to the left. The first is invertible at
all weights, the second at positive weights, by nilpotence of
$\ad L_a$. The weight-zero term of $G_b$ vanishes. This proves
both intertwining equations and the asserted normalization.
\end{proof}

\clearpage
\part{The big Loop--Floer comparison}

\section{Stable lifts with additional evaluations}\label{cuts}
We now turn to Theorem~\ref{thm}. The intrinsic construction is
complete. To compare it with stable maps we return to the original
monoid $E$ and compute both the product and the total incidence.
This yields a proof of the comparison independent of the auxiliary
incidence in Lemma~\ref{tag}.
For the quantum formulas we push monomials of integral
homology classes to their numerical classes and sum their coefficients.
By \cite[\S8.1]{F}, numerical equivalence of curves here is equality
in rational homology. Thus there are only finitely many possible
torsion lifts for each exponent, and the formulas of \cite{I} extend
coefficientwise to our completions.

Fix a positive parameter $\tau$ over the finite coefficient algebra $B$ as in Section~\ref{positive}.
Use the finite stable lift spaces of \cite[\S\S3--6]{F}. A source has
a parametrized component mapping with degree one to the source line
and complete trees over points of that line. We denote its projection by
$p$. Evaluation marks are disjoint smooth sections on the source.
Their projections can coincide.

\subsection{Inserting the parameter}
For the boundary system, the frame and the product we use respectively zero, one and two distinguished evaluations. Take $l$ additional
labelled evaluations with classes $\tau_{\lambda_j}$ at projected
positions $y_j$, where $\lambda_j\ne0$ and $e_j=d(\lambda_j)$.
At output weight $m$ start on the unordered finite chart of weight
$m-\sum_j e_j$, omitting the term if this number is negative.
Cap its virtual chain by the evaluations in order. After contraction
multiply the cleared tuple, including its pole polynomial, by
\[
                         \prod_{j=1}^l (w-y_j)^{e_j}
\]
and add $\lambda_j$ to the label at $y_j$. Forget the extra marks,
transfer to ordered roots and sum over all ordered lists with weight
$1/l!$. Equivalently, after the old transfer reserve disjoint
sets of $e_j$ output marks and use the coefficient $\prod_j e_j!/l!$.
For old multiplicity $b$ at a common point, the identity
\[
 \binom{b+\sum e_j}{b,e_1,\ldots,e_t}\, b!\prod e_j!
                         =(b+\sum e_j)!
\]
for the marks at that point proves the equality even on the
discriminant, by the sheaf description of transfer in \cite[\S6]{F}.

The trace is proper by properness of stable contraction followed by
the reserved-set construction of \cite[\S5.2]{L}. For each choice of
sets one recovers $y_j$ from a reserved root and divides the tuple
by a monic polynomial on the closed divisibility locus. Each additional
input has net degree zero. On a separation open each reserved set must
stay in a single block. The interlacings of the lists give the product
of the inverse factorials of the block lengths. A flag assigns the sets
to its final blocks, independently of the intermediate assignments.
Thus the flag comparisons for the original evaluation chains descend
by cap and proper trace. All operations use the common Borel base
when rotation is retained.

With no distinguished mark this defines a boundary system
$b^{\st}(\tau)$. With one distinguished mark at zero, it defines maps
$F_\tau^z$ and $F_\tau$ from $H$ to pointed cohomology, with and
without rotation. Extend by the curve translations and by coefficients.
Only $l=0$ survives at loss zero. The graded quotients by loss are
therefore the original classical ones with coefficients in $B$, by
deletion of the label at the fixed mark in \cite[\S7]{L}.
The two maps are frames by completeness. With two distinguished marks
use positions $0,r$ and retain the parameter $r$ for the radial cut.

\section{Cutting at a node with arbitrary primary insertions}\label{cut:section}
We keep every mark until the two branches have been separated.
After separation the reserved sets can be counted on the two sides
independently.

Let $J$ be the entire set of evaluation marks before the reservations.
At a specified separating node let $I\subset J$ be the nonempty set
on the complete side, of class $\beta$. Let $Z'$ be the retained
finite chart with marks $(J\setminus I)\sqcup\{*\}$ and weight
reduced by $d(\beta)$ before the reservations. Write
\[
            T_{I,\beta}=\overline{\mathcal M}_{0,I\sqcup\{*\}}(M,\beta).
\]
For $\beta=0$ this requires $|I|\ge2$.
Define $V_{I,\beta}$ by
\[
 (V_{I,\beta}((v_j)_{j\in I}),w)=
 \int_{[T_{I,\beta}]^{\vir}}
       \left(\mathop{\smile}_{j\in I}\ev_j^*v_j\right)\cu\ev_*^*w .
\]
In formulas with ordered arguments use the subscript $|I|$ for $I$.

\begin{lemma}\label{cut}
Cutting the branch of the node gives on $Z'\times_M T_{I,\beta}$
the virtual chain
\begin{equation}\label{glue}
             \Delta_M^!\big([Z']^{\vir}\boxtimes[T_{I,\beta}]^{\vir}\big).
\end{equation}
Tracing the complete side gives $V_{I,\beta}$ at the retained mark.
If $K$ is the subset of additional marks on that side and the
attachment projects to zero, the resulting translation is
$Q^{\beta+\sum_{j\in K}\lambda_j}$. The other reservations remain
on the retained chart.
\end{lemma}

\begin{proof}
On a prestable chart the specified branch has as base the product of
the two marked prestable bases, with the constant projection of the
tail prescribed by the retained attachment. The smoothing coordinate
is independent of the other sections. We keep all sections on their
respective charts, even on a component whose stability needs the extra
marks. The cutting lemma of \cite[Lemma~3.14]{F} applies to arbitrary $I$.
It identifies the space with the indicated fiber product and the tuple
before division with $(w-p(*))^{d(\beta)}$ times the retained tuple.

Both Proposition~5.10 and Lemma~6.6 of \cite{F} are stated for
one or two evaluations. We prove the extension using the marked
chains and their comparisons of \cite[Propositions~5.9 and~6.4]{F}.
On a common finite refinement the
normalization triangle of \cite[Proposition~4.10]{F} uses the difference of the
two evaluation differentials at the new sections. The other sections
remain in the corresponding prestable bases. The omitted jet variations
vanish at the new sections, and the mark on the retained side keeps
the completion at the attachment. Thus the lifts of those two
differentials to the relative theories exist with the same comparison
to the cotangent arrows. Write $P^\bullet$ for the direct sum of
the two relative theories, restricted to the fiber product, and
$W$ for the common pullback of $\Omega_M$. The theory on the branch
is the homotopy pushout
\[
              P^\bullet\ \longleftarrow\ W\oplus W\
                            \xrightarrow{\ +\ } W .
\]
Indeed the fiber of addition is $(1,-1)W$, giving precisely the
difference in the normalization triangle. Its arrow from the last $W$
lifts common evaluation. Taking the cofiber of this arrow gives
$\cofib(W\oplus W\to P^\bullet)$ over the cotangent complex relative
to the product base enlarged by the common evaluation. These are
identifications of arrows, by the compatibility with cotangent
transitivity in the normalization result.

Alternatively, on the product adjoin both evaluations to the base
and apply the supported diagonal cut of \cite[\S5.2]{F}. The resulting
relative theory is this same cofiber. The smooth comparisons of
\cite[\S5.1]{F} for adjoining evaluations and the supported cut of the
smoothing parameter consequently identify the two chains as in
\eqref{glue}. The comparisons use only restriction at the two sections
and normalization. They descend on the common refinements and flags
by \cite[\S5.3]{F}. For the index $\delta$ before the cut the dimension is
\[
 (\delta-c(\beta)+|J\setminus I|+1)+(n+|I|-2+c(\beta))-n
                         =\delta+|J|-1.
\]

Permute the tail inputs to the front with the Koszul sign, preserving
the order within each group. In the two applications below all
remaining inputs have even total degree. Each evaluation cap pulls
back from its own factor. Trace
the proper complete factor against the diagonal. By the projection
formula the new insertion pairs with $w$ as in the definition of
$V_{I,\beta}$. Fix a diagonal Thom cocycle as in \cite[\S6.1]{F}
and a linear right inverse of the differential onto coboundaries
on $M$. Apply it to the difference between this cochain and the
chosen representative of $V_{I,\beta}$. Along a flag detaching
a residual block the complete side has exactly the same list
of sections, including $K$, in the same order. Its cochain and
the chosen primitive are unchanged. Pullback of the latter at
$*$ therefore supplies the comparison on every such flag and
every refinement. This also commutes with relabelling by the
tensor sign convention above. The complete factor has trivial
rotation. Finally the old degree and
all its reserved sets restore $d(\beta)+\sum_{j\in K}e_j$ roots at zero.
The transfer identity gives the stated translation including at
pre-existing multiple roots. Removing these roots in a flag only
changes the attachment block.
\end{proof}

\section{Comparison of multiplication operators}\label{totalsec}
We compute the two operators in the stable frames and then identify
the change of marking. In the product calculation a node is counted
once. For incidence its multiplicity includes every reserved root
on the complete side.

Write $v\star_\tau w$ for the right side of \eqref{main} in product
form with $s=\tau$. Define the two-point series
\begin{equation}\label{twoseries}
 W_\tau(v)=\sum_{\substack{\beta\in E,\ k\ge0\\(\beta,k)\ne(0,0)}}
       \frac{Q^\beta}{k!} V_{1+k,\beta}(v,\tau^k).
\end{equation}
Here and below $E_a$ applied to a series evaluated at $\tau$ differentiates
all its Novikov dependence, including that in $\tau$.

\begin{proposition}\label{stcalc}
The stable frames satisfy
\begin{align}
 F_\tau(u) F_\tau(v)&=F_\tau(u\star_\tau v),\label{prod}\\
 (F_\tau^z)^{-1}\J F_\tau^z
    &=zE_a+L_a+E_a(W_\tau)
      = zE_a+\big((a+E_a\tau)\star_\tau-\big).\label{inc}
\end{align}
In particular $F_\tau^z$ is normalized and its mirror parameter is $\tau$.
\end{proposition}

\begin{proof}
\emph{The common branch calculation.}
On the smooth prestable base let $\Delta_e$ denote a branch where
a node $e$ persists. Say that a mark is beyond $e$ if it lies on the
side away from the parametrized component. For any two sections $x_i,x_j$,
\[
 \operatorname{div}\big(p(x_i)-p(x_j)\big)
             =\sum_{x_i,x_j\ {\rm beyond}\ e}\Delta_e .
\]
The projections agree exactly when the sections lie on a common
contracted tree. At the generic point of one such branch a smoothing
projects them to $y+t u_i,y+t u_j$ with $u_i\ne u_j$.
The smoothing parameter $t$ has multiplicity one. The other sections
are unrestricted and node parameters are independent. This computes
the divisor on the prestable base. The supported branch formula of
\cite[\S5.2]{F} pulls the sum back to the virtual chain with a trace
from the space of choices of a branch. In particular it counts each
eligible edge of a nested tree with its own stabilizer. We never
assume a section is a non-zero-divisor on the space of maps.

\emph{Two distinguished marks.}
By radial specialization in \cite[\S7.1]{F} the product is cap with the
positive Thom class of $r=0$. Over $r\ne0$ the separated evaluation
chain gives the exterior product by the factorization in
Section~\ref{cuts}. The moving insertions have even total degree and
the suspension sign is the same as in the two-input calculation.
On each branch both distinguished marks are on the complete side.
If $k$ of $l$ extra marks accompany them, Lemma~\ref{cut} integrates
this side with the $2+k$ inputs. The remaining $l-k$ give the retained
frame. In the sum over ordered labels the choice of the subset gives
\[
                  \frac{1}{l!}\binom{l}{k}
                         =\frac{1}{k!}\frac{1}{(l-k)!}.
\]
This remains valid with repetitions by summing over labelled marks.
The translations for the extra inputs combine with their coefficients
to give $\tau$ once for each. Summing the retained terms proves
\eqref{prod}.

\emph{One distinguished mark.}
Fix $p(x_0)=0$. Let $h$ be the pole polynomial before the additional
reservations. The polynomial after them has value
$h(0)\prod_j(-y_j)^{e_j}$ at zero.
By the weighted divisor calculation of \cite[\S7.2]{F} the old
factor gives the evaluation divisor at $x_0$ and the branches beyond
which $x_0$ lies, weighted by their complete degrees. That calculation
restricts the contraction section at $x_0$ on the universal curve
with its graph line. All additional smooth sections are retained
on this curve. Each new factor contributes $e_j$ copies of the
coincident-projection divisor for $x_0,x_j$ just computed. Thus the
full supported divisor is
\begin{equation}\label{weight}
 \ev_0^*[A]_{\rm supp}+
 \sum_{x_0\ {\rm beyond}\ e}
       \left(d(\beta_e)+\sum_{j\in K_e}d(\lambda_j)\right)[\Delta_e] .
\end{equation}
Here $K_e$ records the extra marks beyond $e$, and $\beta_e$ is the
class of the complete side before reservations. The first term uses
the section of $\mathcal O_M(A)$ defining $A$. The addition is in
cohomology with supports. On detaching a block away from zero each
of its factors is trivialized by its nonvanishing value. Successive
deletions divide by their product on a flag. Hence the supported
additivity comparison of \cite[\S8.2]{L} applies before trace.

The evaluation term gives $L_a$. Applying Lemma~\ref{cut} and the
same factorial calculation, a contribution to $W_\tau$ with labels
$\lambda_1,\ldots,\lambda_k$ on the tail acquires the weight
\[
           d(\beta)+\sum_{j=1}^k d(\lambda_j)
                =d\big(\beta+\lambda_1+\cdots+\lambda_k\big).
\]
This is exactly the action of $E_a$ on that term of \eqref{twoseries}.
The rotation on the complete side is trivial, so the matrix contains
no powers of $z$. Translates of the fixed input give the derivation
$zE_a$. This proves the first equality of \eqref{inc}.
For the second, the terms weighted by $d(\beta)$ give
$(a\star_\tau-)-L_a$ by the primary divisor equation.
Choosing one of the $k$ other marks replaces $1/k!$ by $1/(k-1)!$
and its input by $E_a\tau$, giving $(E_a\tau)\star_\tau-$.

For degree zero the complete space with $m$ inputs and one output
is $M\times\overline{\mathcal M}_{0,m+1}$, for $m\ge2$.
Integration of primary classes vanishes for $m>2$ and gives cup
product for $m=2$. In \eqref{twoseries} the surviving constant-map
term is $v\cu\tau$. For positive class the primary unit equation
gives zero after inserting $1$, also for the two-point term by
forgetting the unit mark over the one-pointed stable-map space.
Indeed the forgetful map in positive class is the universal curve
and the virtual class is the flat pullback. Its pushforward is zero
with a unit insertion and equals $d(\beta)$ times the virtual
class downstairs with insertion $a$, as in \cite[\S7.3]{F}.
Thus $W_\tau(1)=\tau$. Since $W_\tau$ has zero coefficient at $Q^0$,
the normalized identity $N=L_a+E_a([z^{-1}]P_-)$ gives
$[z^{-1}]P_-=W_\tau$ in this frame. The parameter follows.
\end{proof}

\subsection{Transport to the principal family}
The computation in the stable frame identifies the target parameter.
To identify the product itself we must also track the unit under
the two paths of boundary systems in \cite[\S\S2, 8.2]{F}.

We justify the use of the comparison of systems with coefficients
in $B$. At zero loss take the original classical path tensored with $B$.
This choice is important since the graded coefficient algebra can have
negative degrees. At exact loss $e>0$ the linear difference tower
of \cite[\S2.2]{F} is tensored with $B$. Indeed two changed blocks
have total loss at least $2e>e$, including on every flag. The moving-mark
identification of that tower is linear and tensoring with the finite
complex $B$ commutes with its limits. Its component group in the
equivariant problem is consequently
\[
 \bigoplus_{d(\mu)=e}
       \big(B\otimes H[[z]]\big)^{2-2c(\mu)} .
\]
Inserting a single new coefficient at $\mu$ hits that component by
the motion and closed trace of \cite[\S2.3]{F}. This extends the
prescribed comparison in the homotopy fiber over lower loss.
Induction with those comparison paths gives the whole-line path
to an equivariant principal system $b(u(z))$ with $u(z)$ of
positive Novikov order. The classical path was fixed over $\C$, so
its map on the classical frame is the identity after scalar extension.

Use the punctured homotopy of \cite[\S2.3]{F} from $b(u(z))$ to
$b(t)$, $t=u(0)$. It removes the positive powers of $z$ since each
moving insertion has a nonempty reserved set and the weight-one line
is trivialized by its nonzero position on this open. Both paths
preserve total incidence on the pointed complex. Thus the transported
$F_\tau^z$ is the unique normalized frame for $b(t)$. By
Proposition~\ref{stcalc} its unit column gives $\ta(t)=\tau$, so
$t=t(\tau)$ and
\begin{equation}\label{W}
                     [z^{-1}]P_{-,\tau}=W_\tau .
\end{equation}

At $z=0$ the whole-line path gives a multiplicative frame $S$ by
\eqref{prod} and the product transport of \cite[\S2.4]{F}.
The second path can act nontrivially on pointed cohomology.
Its transport $T$ satisfies $T(y y')=T(y)y'$ by the fixed-mark
transport lemma of \cite[\S8.2]{F}. To see why the lemma applies,
the two endpoints at the ordinary Borel stage agree everywhere.
On a slit plane containing the moving ray the angular class used
in the path is exact. Its primitive contracts the path there using
the same parameters at every insertion, also over $B$. The moving
tower restricts to this plane by excision on its weight fibers.
The fixed tower and the output remain unrestricted. The localization
boundary therefore transports only the fixed input. This is exactly
the module identity above and requires no positivity of $c_1(TM)$.

If $\epsilon$ is the loop unit, $S(1)=\epsilon$ by bijectivity and
multiplicativity. Hence $R_\tau=T S$ and
$R_\tau(v)=T(\epsilon)S(v)=R_\tau(1)S(v)$.
The adjustment in \eqref{mark} gives $\sigma_\tau=S$. We have proved
\begin{equation}\label{positiveidentity}
                          u\circ_\tau v=u\star_\tau v
\end{equation}
for every positive $\tau$. The marked maps are determined by
normalization and the unit. Thus the resulting identities commute
with reductions of $B_N$, regardless of the intermediate path choices.

\section{Fundamental solutions and quantum differential modules}\label{desc}
The comparison of products now descends from positive parameters.
The same substitution identifies the negative factor, including
all its higher coefficients in $z^{-1}$.

\begin{proof}[Proof of Theorem~\ref{thm}]
Take $\tau=Q^\lambda x$ in \eqref{positiveidentity}. At each
parameter order $k$ the right side is the substitution in
\eqref{main}, with all exponents shifted by $k\lambda$.
By \eqref{descent} we get \eqref{main}. This identifies the
marked product for every $\lambda$ and every polarized pair with
the same quantum product. Ample-degree completions for different
ample classes agree since large multiples of either minus the other
are ample. The comparison at parameter zero uses $t(0)=t^{\rm can}$
and the marking of \cite[\S8.2]{F}.

By \eqref{W} the descended residue satisfies
\begin{equation}\label{res}
 (U(s)v,w)=\sum_{(\beta,k)\ne(0,0)}
          \frac{Q^\beta}{k!}\langle v,s^k,w\rangle_{0,k+2,\beta}.
\end{equation}
Differentiating this formula gives the same multiplication
operators as Theorem~\ref{big}. For an odd direction insert
$\varepsilon\phi_i$ with $\varepsilon$ of the same parity as
$\phi_i$. Moving $\varepsilon$ to the left across $v$ and then
moving $\phi_i$ to the first position produce the same sign twice.
The primary divisor equation gives $L_b+E_bU=C_b$ for all
$b\in H^2(M)$, including the classical cup term.

For clarity we identify the entire negative factor. Use the standard
fundamental solution $\mathsf M_M(s,z)$ of \cite[(2.5)--(2.6)]{I}, so
\[
 (\mathsf M_M(s,z)v,w)=(v,w)+
 \sum_{(\beta,k)\ne(0,0)}
 \frac{Q^\beta}{k!}
 \left\langle v,s^k,\frac{w}{z-\psi}\right\rangle_{0,k+2,\beta}.
\]
The cotangent line is at the last mark. Put $C_v(s)=v\star_s(-)$.
The intertwining equations for $\mathsf M_M$ are
\[
 z\partial_i \mathsf M_M=\mathsf M_M C_{\phi_i}(s),\qquad
 z E_a(\mathsf M_M)+L_a\mathsf M_M=\mathsf M_M C_a(s)
\]
with $s$ fixed in the second equation. Evaluating at a positive
parameter $\tau$ and applying the chain rule gives
\[
 zE_a\big(\mathsf M_M(\tau,z)\big)+L_a \mathsf M_M(\tau,z)
        = \mathsf M_M(\tau,z)\big(C_a(\tau)+C_{E_a\tau}(\tau)\big).
\]
The right multiplier is the normalized matrix of \eqref{inc}.
The curve-class-zero term of $\mathsf M_M(\tau,z)$ is the identity.
Uniqueness by the recursion in \eqref{normal} gives
$P_{-,\tau}=\mathsf M_M(\tau,z)$. Now descend by \eqref{descent}.
In particular $[Q^0]P_-(s,z)=\exp(L_s/z)$ when $s$ is independent,
consistent with the original normalization after the positive shift.

In these frames the primary and logarithmic operators are those
of \eqref{eq:loopconnection}, now with quantum multiplication.
The same grading and Poincar\'e form give the remaining operator
and the paired connection of \cite[\S2.3]{I}. This proves the
comparison of the full graded connections.
\end{proof}

\begin{remark}[A check in the divisor direction]
For $M=\PP^1$ let $h$ be the point class and $q=Q^{[\PP^1]}$.
At $s=t h$ the class of a line contributes $q e^t$ to
$h\circ_s h$ by the divisor equation and the three-point invariant
of degree one. Other degrees vanish by dimension. With the line
as the auxiliary class and $A$ a point, the corresponding product
before descent is $q e^{q x}$ at $\tau=q x h$. A term with $k$
extra marks is in degree $1+k$ and has incidence weight $1+k$.
The shift in \eqref{descent} restores its geometric degree one.
\end{remark}

\begin{remark}[A point insertion on the projective plane]
Take $M=\PP^2$, $a=h$ the hyperplane class, $P=h^2$, $s=uP$
and $q$ the monomial of a line. The first derivative in this
direction satisfies
\[
 [q u]\,(P\circ_{uP} h,h)
       =\langle P,h,P,h\rangle_{0,4,{\rm line}}=1 .
\]
Indeed there is a unique line through two general points. The two
hyperplane insertions give factors of one by the divisor equation.
The two-point incidence calculation gives a check on both the weight
and the factorial. With the line as auxiliary class, put $\tau=q x P$.
The term of $W_\tau$ paired with $h$ at both ends has coefficient
$1/2$ at $q^3x^2$, coming from one geometric line and two moving
points. The incidence matrix in \eqref{inc} has coefficient $3/2$
there. Division by three, descent and differentiation in $u$
give the displayed coefficient.
\end{remark}

\clearpage
\part{Blowups}

\section{Exceptional incidences}\label{vertsec}

We prove Theorem~\ref{main:split} using the principal family of
Theorem~\ref{big}. The starting point is the face of curve classes
contracted by the blowup. We retain every primary parameter on this
face. Sections~\ref{vertsec}--\ref{splitsec} compute a single incidence,
reconstruct all the vertical multiplications and obtain the initial
isometry for the full decomposition. In positive projected degrees
we shall construct the ambient and center rows separately. The
comparison of Theorem~\ref{thm} enters only in the quantum
interpretation at the end of Section~\ref{transfersec}.

Let $\pi:Y\to X$ be the blowup of a smooth connected center
$i:Z\hookrightarrow X$ of codimension $r\ge2$. Put $n=\dim X$,
$m=r-1$, $N_Z=N_{Z/X}$, and
\[
 j:F=\PP_Z(N_Z)\hookrightarrow Y,\qquad p:F\to Z,\qquad
 \xi=c_1(\OO_F(1)),\qquad j^*[F]=-\xi .
\]
Here $\PP$ parametrizes lines, and $p$ denotes the projection of
the exceptional divisor. Let $f$ be the class of a line
in a fiber and put $q=Q^f$. We have $c(f)=m$ and keep
only $\gamma$ with $\pi_*\gamma=0$. This is a face of the effective
monoid by positivity against an ample class on $X$. A curve of
projected degree zero lies in a fiber, so every effective label on
this face is $kf$ for $k\ge0$.
We call this restriction the \emph{vertical theory} and use
$H(V)=H^*(V;\C)$ for each target $V$.

Take a very ample $H$ on $X$ and $B=N H$ with $N$ sufficiently large.
Use $A=\pi^*(B+H)-F$ with first section the product of general sections
of $\pi^*B-F$ and $\pi^*H$. The two divisors are smooth and transverse
by base point freeness and Bertini. The first system embeds the blowup
for $N$ large. In particular $d(f)=1$. We use the reduced boundary of
this pair throughout the vertical calculation.
Proposition~\ref{prop:boundary} identifies the resulting marked
product and normalized negative factor with those for any of the
boundaries used below.

Choose the auxiliary label in Definition~\ref{bigdef} to be $f$.
Then translating any label by any number of reservations preserves
and reflects verticality. The same holds in the refined recording
of Lemma~\ref{refined}. At finite weight positive projected degree
is closed under specialization by the effective increment rule.
Thus we can restrict the diagrams to the open where the labels are
vertical. For fixed primary monomial and fixed input and output
degrees, homogeneity permits at most one exponent of $q$, since
$|q|=2m>0$. The multiplication matrices at each such monomial
therefore have polynomial coefficients in $q$. This permits the
later expansion at large $q$ without evaluating arbitrary series
in $\C[[q]]$ at an invertible element.

\subsection{Keeping the input as a correspondence}
For a smooth projective target $Y$ let $y$ record the value of the fixed
evaluation in the principal graph, and let $x$ be the center of the
remaining arc at zero. To retain $y$ in a pointed trace take the product
of each output space with $Y_y$ and increase its index by $n$. The
pointed term then has an additional degree $2n$ for the graph of the
recorded value. Testing it by a class at $y$ and integrating $y$
recovers the original column by the projection formula.

\begin{lemma}\label{support}
On the vertical families put $W=Y\times_X Y$ and $S=F\times_Z F$.
In the pointed tower with the extra factor impose $(x,y)\in W$, or
$(x,y)\in S$. At geometric loss $k$ with no insertion records, the associated
graded equivariant cohomology in degree $b$ is
\[
          \big(H^*_{W}(Y^2)[[z]]\big)^{b-2km}
       \quad\text{or}\quad \big(H^*_{S}(Y^2)[[z]]\big)^{b-2km},
\]
where the displayed degree includes powers of $z$. With insertion records the shift
is twice the total label Chern number. The equivariant evaluation frame
on the extra factor sends classes with either support to the
corresponding supported tower, and induces the indicated identifications
on the graded terms.
\end{lemma}
\begin{proof}
The residual center is constructible on the contact strata. In a trait
a change of that center is mediated by the exceptional tree in the
resolution of the punctured surface. Its components project constantly
to $X$, by the label rule and positivity of $H$. If the old center
is in $F$, so is the new one. This proves closedness of both support
conditions by the finite-stratum curve test of \cite[\S3]{L}. It also
proves that a recorded value and residual center have the same projection.
For a point of the graph closure use a trait from its dense open,
as in the degree-one support argument of \cite[\S9]{L}. Reservations
cancel before resolving the underlying map. On separation the condition
belongs entirely to the fixed block. Thus the closed supports define
localization triangles on the pointed diagrams.

Now apply the argument of \eqref{chain:grade} with the single
external factor $Y_y$. The condition at the pointed site is the
inverse image of $W$ or $S$ on the product of its residual
center with $Y_y$. The preceding paragraph verifies the only
change in the specialization and separation checks. Division
by the common factor at exact loss leaves both variables unchanged.
The supported classical equivalence thus gives precisely the two
groups displayed above, since the Chern number of $k$ exceptional
lines is $km$. Evaluation preserves the conditions by the same
tree argument and induces this equivalence on every grade. Passing
to successive extensions and then the complete limit proves the
lemma.
\end{proof}

\subsection{The one-pole calculation}
The incidence cap differs from the ordinary evaluation divisor
when the cleared tuple acquires a common zero at the distinguished
site. The support of that difference has just the right dimension
to detect its multiplicity on a single chart.

\begin{proposition}\label{vert}
At $s=0$ the full vertical incidence in the principal evaluation
frame at $t=0$ is
\begin{equation}\label{exc}
 (\Phi_0^z)^{-1}\J\Phi_0^z=zq\partial_q+L_a+qK,\qquad
              K=j_*p^*p_*j^* .
\end{equation}
In particular this frame is normalized on the face, and the inverse
calibration at zero has $t=0$ there.
\end{proposition}
\begin{proof}
Retain the input of the difference $\J\Phi_0^z-\Phi_0^z L_a$ on constant
columns. The factorization of the pole polynomial at zero in
\cite[\S8.2]{L} writes the difference as a supported cap on the graph
where its cleared tuple vanishes at zero. The class has degree $2n+2$,
positive loss at the fixed site, and support in $S$ by the vertical
tree argument. The support $S$ is smooth of complex codimension
$n+1-m$ in $Y^2$. By purity and Lemma~\ref{support},
\[
 H^{2n+2-2km-2b}_{S}(Y^2)=0
                 \qquad(k\ge1,\ b\ge0,\ (k,b)\ne(1,0)).
\]
The remaining group is $H^0(S)=\C$ by connectedness, generated
under purity by the fundamental class $[S]$. In particular one can
subtract the translate by $q$ of the evaluated supported class
$[S]$ after computing the scalar. This subtraction stays in the
same support at all higher losses. The vanishing then proves equality
on every finite interval and in the completed cohomology. This step
is needed even though the cap is initially computed in loss one.

We compute the scalar in weight one after translation, over a general
pair of distinct points $x,y\in F_b$ away from the boundary, with
$b\in Z$ general. By purity restriction to this dense open detects
the scalar. There are no separation conditions
on the translated weight-zero term. The classical equivalence on this
open is pullback to arcs. Thus the coefficient of $[S]$ can be read
on the generic locus of the supported cycle of residual arcs with
the second value retained.

Choose local equations $v_1,\ldots,v_r$ of $Z$ coming from sections
$f_i$ of $\mathcal I_Z(B)$, with $f_1$ the first chosen one, and
coordinates $u$ along $Z$. Trivialize by a nonzero coordinate $X_0$
of $H$ used in the first section. Write $w+t$ for the single pole
factor. On the chart where the first direction coordinate at $x,y$
is nonzero, the cleared coordinates of $f_iX_0$ have the form
\[
 D_1=w+t,\qquad D_i=w b_i(w)+t Y_i,\quad
              Y_1=b_1=1.
\]
The $Y_i$ are direction coordinates of the evaluation record. The
base arc is regular here, with
\[
                    v_i(w)=c(w)D_i(w).
\]
For clarity, include the products $f_iX_j$ in the homogeneous system.
The entries for $f_1X_j$ are divisible by $w+t$ on the dense chart
where the base lies in $X_0\ne0$ at the pole. Take the reduced graph closure
on the open where $Y_i-b_i(-t)$ is invertible for a distinguishing $i$.
The locus $t\ne0$ is dense there. Equivalently the rank-one
relations give this divisibility by evaluating at $-t$ and cancelling
$t(Y_i-b_i(-t))$ for an $i$ distinguishing the directions.
Monic division extends the base ratios to the closure. In the resulting
base chart $v_1$ is likewise divisible by $w+t$ from
$D_i v_1=(w+t)v_i$. Cancellation gives the displayed expression.
Other sections are regular combinations since the $v_i$ generate
the center ideal locally. These divisions can be performed to any
retained order by increasing the initial jet order.

Conversely $u(w),c(w),b_i(w),Y_i,t$ give the graph near the generic
pair by these formulas and formal \'etaleness. For $t\ne0$ the $D_i$
have no common root, and for $t=0$ we get an arbitrary residual arc
centered in $F$, with direction $b(0)$, and the independent direction
$Y$ in the same fiber. The record on the base is the value at zero
of the base arc. The cleared vector at zero is $t$ times a frame
with first coordinate one. Its supported cap has multiplicity $+1$
and the trace has degree one on this locus. The correspondence $[S]$
acts by $K$. This proves \eqref{exc}. Finally $K1=0$, so $N1=a$
and the triangular inverse gives the claimed calibration.
\end{proof}

\section{Reconstruction from exceptional curves}\label{centralSec}

The operator just computed has large generalized eigenspaces.
Its commutant in all endomorphisms would be too large for
reconstruction. Support over $X$ puts the matrices in a smaller
algebra, in which a commuting operator is determined by its value
on the unit.

\subsection{Correspondences over the base}
Use the classical splitting
\[
 H(Y)=\pi^*H(X)\oplus\bigoplus_{k=0}^{m-1}x_k H(Z),
 \qquad x_k b=j_*(\xi^k p^*b).
\]
Let $\R$ consist of block matrices of the following types, with arbitrary
cup multipliers in the indicated cohomologies. The $X,X$ entry is cup
multiplication on $X$. Each $Z,Z$ entry is cup multiplication on
$Z$. The other entries are $L_b i^*$ and $i_*L_b$, for $b\in H(Z)$.
This is an algebra by the projection and self-intersection formulas.
It is closed under graded adjoints for the Poincar\'e form. Indeed the
two types of summands are orthogonal, and on the exceptional part the
pairing matrix relative to the form of $Z$ has entries
$-p_*\xi^{k+l+1}$, with invertible antidiagonal and zeros on one side.

\begin{lemma}\label{R}
All vertical matrices $C_v(s)$ belong coefficientwise to $\R$.
For $b\in H(X)$, $C_{\pi^*b}=L_{\pi^*b}$.
\end{lemma}
\begin{proof}
Every correspondence supported on $W=\Delta_Y\cup S$ acts in $\R$.
Indeed the inclusion of the intersection $F$ into $S$ has a retraction
by the first projection. The homology sequence of this union therefore
expresses its classes as sums from $\Delta_Y$ and $S$. The former act by
cup multiplication. The latter act by sums of
\[
 u\longmapsto j_*\big(\xi^k p^*(b\cu p_*(\xi^l j^*u))\big).
\]
Both assertions follow in block coordinates from the projective bundle
formula and
\begin{equation}\label{excess}
 x_m b=\pi^* i_*b-\sum_{h=1}^{m}x_{m-h}(c_h(N_Z)b),
\end{equation}
the excess intersection identity. In particular, a cup multiplier by
an exceptional class has this same block form.

Retain the evaluation input in $\J\Phi_t^z$ for any insertions on the
vertical face. Lemma~\ref{support} with $W$ shows that expansion in
the evaluation frame gives kernels with this support. More explicitly,
at each graded step lift the resulting class on $W$ by the evaluation
frame with the external variable, subtract that lift and pass to the
next step. After forgetting support, contracting against the external
variable gives the usual matrix coefficients, by the projection formula.
This works also for refined labels. The two normalization recursions
use sums, composites, $L_a$, scalar division and projections of Laurent
series. Each preserves $\R$. Substitution of the inverse calibration
and differentiation in Theorem~\ref{big} do as well. Finally classical
cup multiplication by $\pi^*b$ supercommutes with $\R$. An operator
supercommuting with every regular multiplier is determined by its value
on the unit. This proves the second assertion.
\end{proof}

Put $T(s)=C_{-[F]}(s)$. By Theorem~\ref{big}, Proposition~\ref{vert}
and Lemma~\ref{R},
\begin{equation}\label{T}
 T_0=T(0)=-L_{[F]}+qK,\quad
 \partial_iT=q\partial_q C_{\phi_i},\quad
 [T,C_v]=0,\quad C_v1=v.
\end{equation}
In particular the divisor equations for all pullbacks and for $-[F]$
hold, and hence that for $c_1(TY)=\pi^*c_1(TX)-m[F]$ holds.

\subsection{The centralizer}
\begin{lemma}\label{central}
After inverting $q$ and adjoining the roots $\eta^m=-q$, the centralizer
of $T_0$ inside $\R$ is conjugate in $\R$ to the diagonal algebra of
cup multipliers on $H(X)\oplus H(Z)^{\oplus m}$. Evaluation on $1$
is an isomorphism of vector spaces from the centralizer to $H(Y)$.
Every homogeneous element of this centralizer is graded self-adjoint.
\end{lemma}
\begin{proof}
The action is
\[
 T_0\pi^*a'=-x_0 i^*a',\qquad
 T_0 x_k b=x_{k+1}b-\delta_{k,m-1}q x_0b .
\]
Filter by ordinary cohomological degree on the bases $X$ and $Z$ of
the displayed summands. The $x_m$ term in \eqref{excess} strictly raises
this degree. On the associated graded the matrix is block lower triangular
with zero on $X$ and the companion of $u^m+q$ on $Z$. Hence
\[
 \det(u-T_0)=u^{\dim H(X)}(u^m+q)^{\dim H(Z)} .
\]
Let $P_0,P_\eta$ be the primary spectral projectors. The columns
$P_0\pi^*$ and $P_\eta x_0$ give an invertible matrix $V$ in the block
algebra. This follows on the associated graded because the first vector
of the companion is cyclic. Its inverse is in $\R$ by Cayley--Hamilton.
The conjugated operator is diagonal by blocks, hence each diagonal
entry is a cup multiplier. Distinct scalar eigenvalues exclude off-diagonal
intertwiners. This proves the centralizer description.

For an explicit check of cyclicity, let $h_\eta$ be the cup value of
$T_0$ on the $\eta$ block. It is a unit since its constant term is
$\eta$. The $X$ component of $V^{-1}1$ is $1$ by the choice of
$P_0\pi^*$. Applying $P_\eta$ to $T_0 1=-x_0 1_Z$ shows that the
$\eta$ component is $-h_\eta^{-1}$. Hence evaluation on the unit is
bijective. Since $T_0$ is
self-adjoint, its different primary spaces are orthogonal. In this
basis the Gram matrix on each factor relative to its usual Poincar\'e
form is an invertible cup multiplier, by the block rules and their
adjoint formulas. Hence every diagonal cup multiplier is graded
self-adjoint. Here the graded adjoint uses the sign
$(-1)^{|v||u|}$ in moving an operator of degree $|v|$ past $u$.
\end{proof}

\subsection{All orders of the primary deformation}
We use the Hodge group of the rational Hodge structures generated by
$H(X)$ and $H(Z)$ with the Tate object identified with the unit,
as in \cite{IH}. It acts on $H(Y)$ through the classical splitting
and on the parameter space by the induced action. In particular the
integer Tate shifts of Gysin maps disappear. The variables $z$ and
$q^{1/(2m)}$ are fixed. Euler degrees of these variables have no
bearing on their Hodge action.

\begin{proposition}\label{all}
The vertical primary multiplication at every order in $s$ is uniquely
determined inside $\R$ by \eqref{T}. It preserves the Poincar\'e form
in the Frobenius sense and is equivariant for the Hodge group modulo
Tate twists.
\end{proposition}
\begin{proof}
Given $C_v$ through order $k-1$, the derivative equation determines
$T$ through order $k$. In the commutator equation the difference
between two answers for a coefficient of $C_v$ of order $k$ belongs
to the centralizer of $T_0$ and kills $1$. Lemma~\ref{central} forces
it to vanish. Start with the same lemma at order zero. This is a uniqueness
argument for the existing loop family.

The initial operator is self-adjoint. If the lower orders of all
multiplications are self-adjoint, the derivative equation gives
self-adjointness of $T$ through the next order. Taking adjoints of
the commutator shows that $C_v-C_v^\dagger$ at that order centralizes
$T_0$. It is skew-adjoint, hence zero by the lemma. The argument can
be made on even tangent inputs over auxiliary superalgebras and then
polarized. The Hodge action preserves $\R$, the unit, the initial
operator and the equations, since all structural maps use cup, pullback,
Gysin and Chern classes. Apply uniqueness to the transformed solution
with the corresponding change of parameter. This proves equivariance.
The identities descend from the field extension by injectivity.
\end{proof}

\section{The vertical decomposition}\label{splitsec}

By Proposition~\ref{all} and Remark~\ref{grade} the vertical connection
is defined intrinsically, including its grading and pairing. We
construct a formal isometry to the sum of cup connections. We need to
control both the derivative of the change of basis and the logarithmic
residue in the exceptional variable.

Work over $\mathbb K=\C((q^{-1/(2m)}))$ with formal completion in $s,z$.
Fractional powers of $q$ are even. Degrees after this extension denote
Euler weights independent of Koszul parity. Give $q$ degree $2m$, $z$ degree two. Write
$\rho=c_1(N_Z)$. For the cup connection on $X$ or $Z$ a parameter
differential acts by its cup multiplier divided by $z$. The logarithmic
$q$ direction has the additional term $-L_\rho/(mz)$ on $Z$, as dictated
by \eqref{intro:nov}. Denote these connections by $\D^{\rm cup}$.
Their parameter spaces are affine, so the translations in the
next statement are defined.

\begin{theorem}[Direct vertical decomposition]\label{split}
In the vertical theory the small operator
\begin{equation}\label{exceptional}
 C_{-[F]}(0)=-L_{[F]}+q\,j_*p^*p_*j^*
\end{equation}
determines all primary multiplication operators by the equations
\eqref{T} in the correspondence algebra of Section~\ref{centralSec}.
There are degree-two parameter maps $t_0,t_\eta$ with invertible
joint Jacobian and an isomorphism of graded formal connections with
pairing
\begin{equation}\label{vertical}
 \D_Y^{\rm vert}\simeq t_0^*\D_X^{\rm cup}\oplus
                  \bigoplus_{\eta^m=-q}t_\eta^*\D_Z^{\rm cup}.
\end{equation}
It is equivariant for the Hodge group modulo Tate twists. With zero
constant translation in $H^2(Z)$ one has
\[
 t_0(0)=q^{-1}[Z]+O(q^{-2}),\qquad
 t_\eta(0)=m\eta\,1_Z+O(q^{-1/m}).
\]
If $X$ contains no rational curves this calculation exhausts the
geometric degrees supporting the product.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{split}]
Equation~\eqref{exceptional} follows from Proposition~\ref{vert}
and Lemma~\ref{R}. Proposition~\ref{all} gives reconstruction.
It remains to prove \eqref{vertical} and the statements on the
parameter maps.

\emph{Orthogonal splitting at order zero in $z$.}
Regard a gauge
$V$ as mapping the direct sum to $H(Y)$. All matrices below use the block
rules of $\R$. We start with the columns of Lemma~\ref{central}, multiplying
the $\eta$ columns by $\eta^{(r-2)/2}$. The degree shifts of the columns
are now zero on $X$ and $r$ on $Z$. The induced forms relative to the
standard forms are multiplication by units of total degree zero.
Rescale by inverse square roots of these units. They exist by extracting
a scalar root and a finite binomial series in positive base degree.
Choose the square root on $X$ with scalar term $1$. On a center
block the two choices differ by a sign, which cancels in conjugation.
To extend in $s$, lift the
idempotents in the parameter-adically closed even algebra generated by
$T(s)$. In particular, we take no ordinary characteristic polynomial
over a supercommutative base. Apply them to the same
columns and repeat the orthogonal normalization. All constructions are
formal at $s=0$, and the square roots continue by the binomial series.
We obtain an isometry $V_0(s)$ diagonalizing $T(s)$ by blocks.

\emph{The positive powers of $z$.}
Write $D=q\partial_q$. In the new frame $zD+T$ is block diagonal
modulo $z$. At step $k\ge1$ remove its off-diagonal term of order $z^k$
by a gauge $\exp(z^k B_k)$ with $B_k$ off-diagonal. The equation is
the commutator with the diagonal constant term in $z$. On distinct
blocks its reduction at $s=0$ is a nonzero scalar difference plus
a nilpotent operator, so it is invertible within the off-diagonal
block spaces. The derivative of the gauge contributes only at order
$k+1$. The adjoint identity for a flat pairing at $(-z,z)$ gives
$B_k^\dagger=(-1)^{k+1}B_k$ by uniqueness. These gauges preserve the
pairing. All equations are homogeneous and Hodge equivariant.

In this frame each $z\partial_i+C_{\phi_i}$ is block diagonal as well.
In its flatness equation with $zD+T$ a first off-diagonal coefficient
would commute between different leading blocks. Hence it is zero.
All the diagonal coefficients in these directions and the $D$
direction are cup multipliers. Collect them in a one-form $\omega(z)$
on the $(q,s)$ base for each block, writing the connection as
$\dd+z^{-1}L_{\omega(z)}$. Flatness gives $\dd\omega=0$.
The pairing gives $\omega(-z)=\omega(z)$ since the multipliers are
self-adjoint. For $k\ge1$, the coefficient $\omega_{2k}$ of $z^{2k}$
has total degree $2-4k$. Integrate first in $s$ by formal radial
contraction. The remaining form is a multiple of $\dd q/q$ at $s=0$.
It has no $q^0$ coefficient by its negative degree. Thus it has a
homogeneous primitive $f_{2k}$ by division by the nonzero exponent
of $q$. Gauge by multiplication by
$\exp(-\sum_{k\ge1}z^{2k-1} f_{2k})$. This is an isometry and leaves
only $\omega_0$.

\emph{The logarithmic residue.}
For $\omega_0$ the only possible obstruction to integration is a
$q^0$ term of cohomological degree two at $s=0$. To compute it use
$T_0$ in \eqref{T}. Its output on $X$ comes only from $i_*$, raising
base degree by $2r$. Consequently the $X$ block has no scalar or
degree-two term. On the exceptional blocks, modulo terms raising base
degree by at least four, the characteristic equation for the cup value
is
\[
                  u^m+\rho u^{m-1}+q=0 .
\]
Indeed the map back to $X$ raises degree by $2r$, and \eqref{excess}
gives precisely the indicated correction on the last companion column.
The value on the $\eta$ block is $\eta-\rho/m$ through degree two.
Terms of higher cohomology degree have negative powers of $q^{1/m}$
by homogeneity. On the $X$ block only integral powers occur, by descent
of the zero projector. To see the first correction, normalize the
zero eigenblock so its $X$ projection is the identity. Modulo higher
base degree, its graph over $a'\in H(X)$ has exceptional part
$-q^{-1}x_{m-1}i^*a'$, since applying the companion to this term cancels
$-x_0i^*a'$. The first $X$ output is consequently
$-q^{-1}i_*i^*a'$. Integrating in $D$ gives $q^{-1}[Z]$ in $t_0$.
Thus
\[
        \omega_0^X=\dd t_0,\qquad
        \omega_0^\eta=\dd t_\eta-\tfrac1m\rho\,\dd q/q,
\]
with the stated integration constants, since $D(m\eta)=\eta$.
The parameter Jacobian at zero sends $v$ to the list of cup values
of $C_v(0)$ in the diagonal blocks. This is an isomorphism by
Lemma~\ref{central}. It respects multiplication because the regular
representation does.

For a base Novikov direction the matrix is ordinary cup by a pullback
and becomes the two corresponding cup actions by the projection
formula. Finally homogeneity intertwines the sum of the $z$ derivative,
$mD$ and the weighted parameter derivatives with the shifted grading
operator on the blocks. More explicitly, in the sum of covariant
derivatives the remaining term on $Y$ is $-L_{\pi^*c_1(TX)}/z$.
On $Z$ the two contributions combine to
$-L_{c_1(TZ)+\rho}/z=-L_{i^*c_1(TX)}/z$.
The column shifts $0,r$ match the two centered gradings. This checks
the $z$ direction.

For a fixed parameter monomial homogeneity bounds the positive
$z$-powers at each fixed $q$-power, with increasing $z$-powers forcing
decreasing $q$-powers. Thus this formal gauge also has the Laurent
expansion at large $q$ coefficientwise in the parameters.

Finally, suppose that $X$ contains no rational curves.
Every rational curve of $Y$ is contracted, and $Z$ contains no rational
curves. The rational-locus argument of \cite[\S9]{L} applies to the
geometric coordinate of the refined monoid because the graph has rational
increments, and both normalization and inversion only add exponents.
On $X,Z$ the big products are classical by Theorem~\ref{big}. On $Y$
only the vertical monoid remains, before completed scalar extension.
\end{proof}

\section{Relative fundamental solutions and factorization}\label{beyond}

We now allow all effective classes on $Y$. Write $Q=Q_X$ for
the projected variables and use the coefficient changes of
\eqref{intro:nov}.
We complete in ample degree on $X$ and in primary parameters with
coefficients expanded in $q^{-1/(2m)}$. For connections we use
the Laurent form with coefficients polynomial in $z$ at each
$q$-power. We apply \eqref{intro:nov}
to homogeneous structure coefficients. For fixed $\pi_*\gamma$,
parameter monomial and cohomological entry, the relation
\[
 c_1(TY)\cdot\gamma=c_1(TX)\cdot\pi_*\gamma-m[F]\cdot\gamma
\]
fixes the exceptional exponent in a fixed weight. For $Z$ there
are only finitely many terms of bounded projected degree since the
restriction of an ample divisor is ample.

Index the exceptional blocks by $\eta_j$ and add $h_j$ to the
constant term of $t_{\eta_j}$ as in \eqref{intro:nov}.
These translations have no effect on cup multiplication at $Q=0$.
In positive degree they contribute the character
$\exp(h_j\cdot\beta)$ to the coefficient of a center class $\beta$.
Thus one must choose them before comparing the deformations.

\subsection{What the vertical proof gives by itself}
By Theorem~\ref{split} there are $r$ orthogonal idempotents after
passing to $\mathbb K$ at $Q=s=0$. Lift them in the marked product,
successively in the base and parameter ideals. At each step the
linear equation for an even idempotent correction has coefficient
$2e-1$, an involution modulo the next order. Orthogonality and the
sum condition follow by uniqueness. The direct factors are free of
ranks $\dim H(X)$ and $m$ copies of $\dim H(Z)$. This uses only the
vertical calculation and formal completeness. The support argument in
Lemma~\ref{R} no longer applies in general. A rational curve of positive
projected degree can join points with distinct images in $X$.
Without the restriction to $\R$, commutation with $T_0$ and the value
on the unit no longer determine an operator.

\subsection{Relative fundamental solutions}\label{criterion}
Let
\[
 H_\oplus=H(X)\oplus\bigoplus_{j=0}^{m-1}H(Z).
\]
An ample class $b$ on $X$ orders the induction by $b\cdot\alpha$,
with $E_b Q^\alpha=(b\cdot\alpha)Q^\alpha$. Finiteness at bounded
degree and the positive weight of $q$ justify the substitutions for
homogeneous coefficients. On the two sides write $L_b$ for ordinary
multiplication by the pullback of $b$, respectively by $b$ and $i^*b$.

Use the primary and logarithmic divisor equations of
Section~\ref{intrinsic} and Proposition~\ref{prop:trans}, both in
the projected directions and in the exceptional direction. Start with
the vertical decomposition of Section~\ref{splitsec}, including its
extension in all primary variables at $Q=0$. Fix its
gauge at zero primary parameter $G:H(Y)\to H_\oplus$, and its parameter
values $t^\circ$, with the center divisor translations
$h_j$ from \eqref{intro:nov}. Let $v$ denote the parameter on $Y$ and $u$ the
parameter on the sum measured from $t^\circ$. At $Q=0$ denote the full
vertical change of parameters by $u^0(q,v)$, and the gauge by
$\Psi^0(q,v,z)$, so $u^0(q,0)=0$ and $\Psi^0(q,0,z)=G$.

Thus $G$ intertwines the $q$ and $z$ connections and the classical
base residues at $Q=v=0$. Its value $G_0$ at $z=0$ takes $1_Y$
to a cyclic vector for cup multiplication on $H_\oplus$. Indeed,
the vertical intertwining equation in primary directions gives
$G_0 a=L_{J a}G_0 1_Y$, where $J$ is the invertible differential of
the vertical parameter change.

Denote the relative fundamental solutions by $M_Y(Q,v)$ and
$M(Q,u)=M_\oplus(Q,u)$. They equal the identity at $Q=0$ and zero relative
parameters. For instance, in a primary direction $a$ the equation is
$z\partial_a M_Y=M_Y C_a^Y$. In the projected direction the equation is
\[
 zE_b M_Y+L_bM_Y=M_Y C_{\pi^* b}^Y .
\]
On the sum the analogous equation uses the two restricted divisor
directions. The fixed translations are part of these connections.
At $Q=0$ the base multiplications are $L_b$ on both sides. At degree
$\alpha>0$ one inverts $z(b\cdot\alpha)+\ad L_b$ by the finite
geometric expansion and then solves in the parameters. Flatness gives
the simultaneous equations. Thus both solutions are the identity plus
strictly negative powers of $z$, with finite pole order at each
monomial. The equation in the $q$ direction, $D=q\partial_q$, is
\[
 zD M_Y+T_Y^\circ M_Y=M_Y T_Y,\qquad
 zD M+T_\oplus^\circ M=M T_\oplus .
\]
Here $T^\circ$ is the respective matrix at the normalization point,
and the derivative of $t^\circ$ is included on the sum. These equations
also follow by uniqueness in the base and primary directions. There is
no assumption that $T_Y^\circ$ is a classical cup operator.

The scalar unit shift is
removed by the unit exponential, and a degree-two shift is absorbed
using the divisor equation. Positive cohomological degrees above two in
the constant shift carry strictly negative $q$-powers.
At a fixed class of $X$ or $Z$ and a fixed primary monomial,
each further insertion of degree greater than two raises the
ordinary degree required of the output by its excess over two.
Thus only finitely many such insertions occur in each translated
product coefficient.

\subsection{Reconstruction from the unit column}
Write
\begin{equation}\label{lin:birk}
 G^{-1}M(Q,u)G=B_- B_+,\qquad
 B_-=1+O(z^{-1}),\qquad B_+\text{ regular at }z=0 .
\end{equation}
Use strictly negative powers in $B_--1$. This factorization is recursive
in $(Q,u)$, with Laurent coefficients at large $q$. At each step split
the residual Laurent coefficient into its strictly negative and
regular powers of $z$. This determines both factors uniquely.
Set
\[
 v(Q,u)=[z^{-1}] B_-1 .
\]
This is the reconstructed parameter, with invertible differential at the
origin from the initial splitting. Indeed the differential is
$h\mapsto G_0^{-1}L_hG_0 1$ by extracting the polar coefficient,
and $G_0 1$ is cyclic on the sum of cup representations.
In the $u$ directions the gauge from $B_+$ and the fixed factor $G$ gives
$z\partial_i B_-=B_- A_i$ with $A_i$ independent of $z$, since its matrix
is both regular by gauge transformation and nonpositive in powers of
$z$ by the negative factor. Thus $A_i1=\partial_i v$. The same argument
with the classical residues holds in the logarithmic base directions.

The definition of $v$ prescribes the first coefficient of the
unit column. Its second coefficient detects the whole matrix.

\begin{proposition}[Reconstruction test]\label{reconstruct}
With the above conventions, the single vector identity
\begin{equation}\label{missing}
 [z^{-2}]M_Y(Q,v(Q,u))1_Y=[z^{-2}]B_-1_Y
\end{equation}
implies \eqref{intro:matrix} and the full connection isomorphism
with the chosen initial data after the change of variables
$v=v(Q,u)$. This isomorphism preserves the Poincar\'e pairings.
\end{proposition}
\begin{proof}
The normalized relative solution satisfies
$z\partial_i M_Y(v)=M_Y(v)C^Y_{\partial_i v}$ in each $u$ direction.
Apply $z\partial_i$ to the two unit columns and compare the
$z^{-1}$ coefficients, using $A_i1=\partial_i v$ on the other side.
The hypothesis gives
\[
 ([z^{-1}]M_Y(v)-[z^{-1}]B_-)\,\partial_i v=0 .
\]
Thus the two $z^{-1}$ matrices agree. Differentiating those matrices
recovers all parameter matrices and, with the same classical residues,
all logarithmic base matrices. The two normalized solutions coincide by
uniqueness. This gives the desired gauge $B_+G^{-1}$ from the sum to $Y$.
The remaining directions agree by flatness and their initial values,
since the discrepancy is horizontal for the common parameter and base
connection. The same applies to the pairing by
Theorem~\ref{main:pair}. At first positive base degree a logarithmic derivative plus
a nilpotent commutator is invertible, and in the parameter directions one
uses ordinary formal uniqueness. The same reasoning applies to Hodge
equivariance when both the input theories and the initial data are equivariant.
\end{proof}

\subsection{The choice of initial isometry}\label{lin:caution}
Suppose we only require the initial isometry to intertwine the
$q,z$ directions and classical base residues, with cyclic image of
the unit. These conditions suffice to define the reconstruction
test but do not force \eqref{missing}. The following example
already distinguishes the choices in projected degree zero.

Take $X=\Gr(2,5)$ and blow up a point. Put $h=c_1(S^*)$,
$c=c_2(S^*)$ for the tautological bundle $S$, and
$p=c-2h^2/5$. The cohomology is the sum of the two strings
\[
            1,h,\ldots,h^6,\qquad p,hp,h^2p.
\]
Indeed $\int_X(h^6,h^4 c,h^2 c^2,c^3)=(5,2,1,1)$, with the
integrals taken componentwise. These are the Pl\"ucker degrees
of $\Gr(2,5-j)$ for $0\le j\le3$, since one section of $S^*$
cuts out the Grassmannian of planes in a hyperplane. The numbers
also follow by taking the coefficient of $a^4 b^3$ in
$(a-b)(a+b)^{6-2j}(ab)^j$ by the two-variable Schur formula.
In particular $h^3p=0$ by duality,
$\int_X h^2p^2=1/5$ and $\int_X p^3=11/25$. These identities give
the independent strings above, of total dimension ten by the Schubert
basis, and
\[
                p^2=h^4/25+(11/5)h^2p .
\]
Let $R$ act as $-1$ on the second string and $1$ on the first. It is
an isometry commuting with $L_h$, with the grading and with the Hodge
action modulo Tate twists. It also commutes with multiplication by the
point class. It does not preserve products.

Let $G$ be the gauge of Section~\ref{splitsec} and replace it by
$G'=(R\oplus\id)G$. The only possible ambient translation of negative
$q$-order is a multiple of $q^{-1}[\pt]$ by homogeneity. Thus $G'$
still intertwines the initial $q,z$ connections and classical base
residues. Moreover the ambient component of $G_0 1$ is a scalar plus
a multiple of the point class by the block rules of Section~\ref{centralSec}.
It is fixed by $R$, and multiplication by it commutes with $R$.
In particular the cyclicity condition is unchanged.

Write $J=(G_0 1)^{-1}G_0$ using cup multiplication on the sum.
The initial vertical splitting makes $J$ an algebra isomorphism
from the vertical product at zero parameter to the sum of cup
algebras. For $G'$ this normalized map is $J'=(R\oplus\id)J$.
Take $Q=0$, $u=\epsilon(p,0)$ with $\epsilon$ a formal variable.
At first order $v=\epsilon (J')^{-1}(p,0)+O(\epsilon^2)$. In the
coefficient of $\epsilon^2z^{-2}$ on the right of the unit identity
the positive factor cannot contribute, since the first-order pole
is simple. The result is $\tfrac12(J')^{-1}(p^2,0)$. On the left
the primary differential equation gives one half of the vertical
square of $(J')^{-1}(p,0)$. Thus the difference, left minus right, is
\[
       \tfrac12 J^{-1}\big((1-R)p^2,0\big)
                =\tfrac{11}{5}J^{-1}(h^2p,0)\ne0 .
\]
The example concerns the freedom to change the initial gauge. For
the vertical gauge itself the normalized initial map preserves the
vertical product, as used above.

\section{Separation of the projected-degree obstructions}\label{sec:ob}

We give a criterion for a direct proof that works even when the classical
algebras are far from being generated by divisors. We work with graded
commutators and left derivatives. Equivalently one may test on even
directions with coefficients in finite supercommutative algebras and
then polarize.

\subsection{A regularity problem}
For $u=u^0(q,v)+O(Q)$ put
\begin{equation}\label{ob:psi}
             \Psi=M(Q,u)^{-1}G M_Y(Q,v).
\end{equation}
At $Q=0$ this gives $\Psi^0$ by the vertical comparison. This expression
is horizontal in the primary and logarithmic directions, by the
chain rule and the initial intertwining equations. Its Laurent series
have finite principal part coefficientwise. If $\Psi$ is regular at
$z=0$, its inverse is regular as well, and
\[
       G^{-1}M(Q,u)G=M_Y(Q,v)\Psi^{-1}G
\]
is the required factorization. Indeed both factors start at the identity,
with the indicated negative and regular powers. Also
$[z^{-1}]M_Y1=v$, by the primary equation and the base equation on
the unit. The change of parameters is invertible by its vertical
Jacobian. Thus regularity implies \eqref{intro:matrix} and, in particular,
the unit identity \eqref{missing}.

\begin{proposition}[One obstruction per factor]\label{ob:prop}
Assume regularity has been achieved through all lower projected
degrees. At $\alpha$ of the next positive degree set
\[
    W=[Q^\alpha]\Psi\cdot(\Psi^0)^{-1}.
\]
There is a unique choice of $[Q^\alpha]u$ such that
$W_{-1}1_\oplus=0$, where $W_j=[z^j]W$.
With this choice the negative part of $W$ is block diagonal.
The only tests for its vanishing are the matrices
\[
     R_A=(W_{-1})_{AA},\qquad A=X,Z_0,\ldots,Z_{m-1}.
\]
Each $R_A$ kills the unit of its own block and depends, in the
vertical coordinates $u^0$, only on $u_A^0$ and $q$. In particular
a one-dimensional factor has zero obstruction.
\end{proposition}

\begin{proof}
Changing $[Q^\alpha]u$ by $a$ subtracts $z^{-1}L_a$ from $W$, since
the sum has cup products in degree zero. This proves the normalization
assertion. Use $A_i$ for the matrix part of the sum connection at
$Q=0$, pulled back by the vertical parameter map. For the full gauge
equation, right multiplication by $(\Psi^0)^{-1}$ and extraction at
$\alpha$ give, in each primary or $q$ direction,
\begin{equation}\label{ob:errors}
             E_i=z\partial_i W+[A_i,W]\quad\text{regular in }z .
\end{equation}
Indeed the terms of this degree involving the unknown gauge coefficient
combine as shown by horizontality of $\Psi^0$. All remaining terms
involve regular lower coefficients of the gauge and regular connection
matrices. In the base direction the corresponding statement is
\begin{equation}\label{ob:base}
            z(b\cdot\alpha)W+[L_b,W]\quad\text{regular in }z .
\end{equation}
The base derivative holds $q,v$ fixed.

Take the $q$ equation at fixed $v$. At $v=0$ the scalar parts of its
vertical blocks are $0$ and the distinct roots $\eta$ of
$\eta^m=-q$. The rest of each block is multiplication by a
positive-degree class. Thus the commutator map between any two
different blocks is invertible. At $v=0$ a highest-order off-diagonal
pole in \eqref{ob:errors} would lie in its kernel, since $zD$ lowers
pole order. Induct on $v$-order to obtain the same conclusion for
every coefficient. This order of the argument avoids assuming a
uniform bound on pole orders in the primary variables.

For $k\ge1$ equation \eqref{ob:base} gives
\[
 (b\cdot\alpha) W_{-k-1}=-[L_b,W_{-k}] .
\]
It therefore suffices to kill $W_{-1}$. For the parameter dependence
use $u^0$ as coordinates, so $A_i=L_i$ are constant cup multipliers
in the primary directions. Their adjoint connections commute. Hence
\[
 [L_i,E_j(0)]=[L_j,E_i(0)]
\]
on even tangent inputs, by applying the two adjoint connections to
$W$ and taking the constant term. Here $E_i(0)$ means evaluation at
$z=0$. On block $A$ choose $j$ on another block. Then
$(E_j(0))_{AA}=\partial_j R_A$ commutes with every cup multiplier on
$A$. It kills $1_A$ by the normalization and the block diagonality
just proved. A commuting endomorphism is multiplication by its value
on the unit. This proves the claim, also for odd directions by
polarization.
\end{proof}

\begin{corollary}[Testing a row on a slice]\label{ob:slice}
To kill the obstruction on a block $A$ it suffices to construct a
regular horizontal row to that block on a slice $v=v(Q,\tau)$ through
the origin, with the prescribed initial row of $G$ and primary
translation at $Q=\tau=0$. Use the base and $\tau$ directions for
horizontality. Require that $\tau\mapsto u_A^0(q,v(0,\tau))$ have
surjective differential at zero.
\end{corollary}
\begin{proof}
Write $\tilde u_A$ for the translated parameter of that row.
By uniqueness for the base and primary equations the row equals
$M_A(Q,\tilde u_A)^{-1}G_A M_Y(Q,v(Q,\tau))$. Compare with
\eqref{ob:psi} restricted to the slice. At degree zero the two
parameters coincide. Indeed their difference is zero at $\tau=0$,
and a first nonzero $\tau$ coefficient of the difference would
contribute a simple pole times a surjective constant row.
Inductively the lower positive degrees agree for the same reason.
At the current degree multiply on the right by the inverse vertical
gauge on the slice. The only possible difference of the principal
parts is a simple pole times cup multiplication by the difference
of the two parameter coefficients in the $A$ block. Evaluation
on the unit and the normalization force this difference to vanish.
Thus $R_A$ vanishes on the vertical slice. By
Proposition~\ref{ob:prop} it only depends on that block's parameters,
and a formal submersion has a section. This proves the assertion.
\end{proof}

In particular, for a point center only the ambient row has to be
constructed. For a higher-dimensional center this argument explains
precisely which information about the center remains after constructing
that row.

\subsection{A finite test when the center is generated by divisors}
We can sometimes remove the center parameters and the formal variable
$q$ from the preceding test. Use the homogeneous vertical gauge of
Section~\ref{splitsec}. Write $a=u_A^0$ on a center block and
\[
 t_A^\circ=m\eta\,1_A+h_A+\chi_A(q),
 \qquad h_A=2\pi\mathrm i(j+1/2)\rho/m,\qquad
 \chi_A\in q^{-1/m}H(Z)[[q^{-1/m}]] .
\]
Suppose $\kappa\in\mathrm{NS}(X)_\Q$ has $i^*\kappa=\rho$ in cohomology.
This lift is automatic for a curve. Let $D=q\partial_q$ at fixed
$u^0$ and write $\partial_l$ for differentiation on the chosen block.

\begin{lemma}\label{ob:transport}
For any projected divisor $b'$ with logarithmic equation one has
\[
 \partial_{i^* b'}R_A=(b'\cdot\alpha)R_A,\qquad
 D R_A=\partial_{D t_A^\circ-\rho/m}R_A,\qquad
 \partial_{1_A}R_A=0 .
\]
Moreover, for every primary direction $l$,
\begin{equation}\label{ob:div}
     (b'\cdot\alpha)[L_l,R_A]
                   =[L_{i^* b'},\partial_l R_A].
\end{equation}
\end{lemma}
\begin{proof}
Use $u^0$ as coordinates in \eqref{ob:errors}.
For a base divisor $b'$ and the $q$ direction the corresponding
vertical matrices on the block are $L_{i^*b'}$ and
$L_{D t_A^\circ-\rho/m}$. Subtract from each equation the primary
equation for that cup multiplier. On the diagonal block the
commutator cancels. The remaining constant term in $z$ commutes
with all cup multipliers, by the same curvature computation as in
Proposition~\ref{ob:prop}. Indeed the vector fields after subtraction
commute with all constant primary derivatives. The constant term kills
the unit and hence vanishes. The unit direction itself has scalar
matrix, so the same reasoning applies to it. This gives the first
assertions. Eliminating $W_{-2}$ from the coefficients of $z^{-1}$
in \eqref{ob:errors} and its counterpart for $b'$ gives \eqref{ob:div}.
\end{proof}

\begin{proposition}\label{ob:finite}
Assume $H(Z)$ is generated as a unital algebra by restrictions of
numerical divisors of $X$ for which the logarithmic equations hold,
including $\kappa$. At a first possible degree $\alpha$ as in
Proposition~\ref{ob:prop}, the center obstruction vanishes if and only if
\begin{equation}\label{ob:constant}
      q^{(\kappa\cdot\alpha)/m} R_A(q,-\chi_A(q))=0 .
\end{equation}
The left hand side is a constant complex matrix. It is automatically
zero unless
\begin{equation}\label{ob:range}
      2-\dim Z\ \le\ (c_1(TX)-\kappa)\cdot\alpha\
                  \le\ 1+\dim Z .
\end{equation}
If $c_1(TX)-\kappa$ is ample, only finitely many projected classes
require a center test.
\end{proposition}
\begin{proof}
First we justify the translation by $-\chi_A$. Grade endomorphisms
by the change in ordinary half-degree, ignoring all scalars. The map
\[
 P\longmapsto \big([L_{i^*b'},P]\big)_{b'}
 \quad\text{on }\{P:P1_A=0\}
\]
is injective, using a finite generating list. In fact a member of the
kernel commutes with every multiplier and kills the unit.
Choose a complex linear left inverse on its image respecting this
grading, with the shift by one. Equation \eqref{ob:div} now expresses
each derivative $\partial_l R_A$ as a constant linear function of
$R_A$, of endomorphism degree $|l|/2-1$ for homogeneous $l$.
Every derivative of order at least one in a class of half-degree
at least two thus raises the endomorphism degree by at least one
per such differentiation. This applies to iterated derivatives by
differentiating the same equations. Since the unit variable is absent
and divisor derivatives preserve degree, the series is polynomial of
bounded total order in the higher parameters. These are exactly the
directions in which $\chi_A$ can be nonzero.

By Lemma~\ref{ob:transport} the matrix
\[
           \mathcal R(w)=q^{(\kappa\cdot\alpha)/m}
                      R_A(q,w-\chi_A(q))
\]
has $D\mathcal R=0$ at fixed $w$. Rational powers can be adjoined.
The diagonal coefficient $W_{-1}$ has weight
$1-c_1(TX)\cdot\alpha$ in half-degrees by homogeneity of the
normalized recursion. The translation preserves weights.
This proves the constancy assertion and gives weight
$1-(c_1(TX)-\kappa)\cdot\alpha$ for $\mathcal R(0)$. Its possible inputs
have half-degree at least one, since it kills the unit. Its outputs
have half-degree between zero and $\dim Z$. This proves
\eqref{ob:range}.

We verify that the value at zero determines vanishing everywhere.
Equation \eqref{ob:div} still holds after substitution and rescaling.
If the constant vanishes, let $k>0$ be a first nonzero parameter
order. At order $k-1$ each derivative of the order $k$ term commutes
with all the generating multipliers and kills the unit. It vanishes,
a contradiction in characteristic zero. The final assertion follows
from finiteness in bounded ample degree.
\end{proof}

\subsection{Two ways to eliminate a center obstruction}
\begin{corollary}\label{ob:odd}
For a fixed $\alpha$ let $P_\alpha$ be the space of restrictions
of divisors $b'$ with $b'\cdot\alpha=0$ for which we have the
logarithmic equations. If $H(Z)$ is generated as a unital algebra
by $P_\alpha$ and the odd cohomology of $Z$, then $R_A=0$.
In particular this holds in every degree if $H(Z)$ is generated by
odd classes.
\end{corollary}
\begin{proof}
By Lemma~\ref{ob:transport}, differentiation along $P_\alpha$
kills $R_A$. Applying \eqref{ob:div} with the ample $b$ and
$l\in P_\alpha$ proves that $R_A$ commutes with their multipliers.
Suppose it is nonzero and take its largest exterior degree in the
odd primary parameters, keeping formal even coefficients. For $l$
odd the right side of \eqref{ob:div} has strictly smaller exterior
degree. Thus each coefficient of the top part supercommutes with
multiplication by every odd class. To check the sign one can first
multiply $l$ by a fresh odd scalar, commute even operators, and
move this scalar to the left before extracting coefficients.
Each top coefficient now supercommutes with all multipliers and
annihilates $1_A$, hence vanishes.
\end{proof}

\begin{corollary}\label{ob:curve}
For a rational curve center the only possible center tests on
each block before using the pairing
are one scalar in projected degree $i_*[Z]$ and one in
$\frac12 i_*[Z]$ if the latter is an effective integral class.
\end{corollary}
\begin{proof}
If $\alpha$ is not proportional to $i_*[Z]$ there is a divisor
annihilating $\alpha$ with nonzero restriction. Apply
Corollary~\ref{ob:odd}. Otherwise $\alpha=e\,i_*[Z]$ with $e>0$.
Take a rational multiple of an ample divisor for $\kappa$.
Adjunction gives $(c_1(TX)-\kappa)\cdot\alpha=2e$.
The matrix \eqref{ob:constant} kills $1$, and on the point
class of $Z$ it takes values of half-degree $2-2e$.
Only the values zero and one are possible, each in a line.
\end{proof}

\begin{remark}[The half-class test]
The half-class test in Corollary~\ref{ob:curve} vanishes.
Indeed Theorem~\ref{main:pair} and uniqueness in the base
and primary equations show that all three relative solutions
preserve the pairings at $(-z,z)$. Consequently
$\Psi(-z)^\dagger\Psi(z)=1$. Since the lower coefficients are regular,
the principal part at $Q^\alpha$ of this identity, conjugated using
$\Psi^0$, gives
\[
              W(-z)^\dagger+W(z)\quad\text{regular at }z=0.
\]
In particular $R_A$ is self-adjoint. It kills the unit, so its image
pairs trivially with the unit. In the half-class case the only
possible output of the constant matrix in \eqref{ob:constant} is
in top degree and hence is zero.
\end{remark}

\subsection{Conjugate center copies and a residual scalar}
With the vertical normalization, the vanishing tests on the $m$
center blocks are conjugate. To see this, let $\zeta$ multiply
$q^{1/(2m)}$ by $\exp(\pi\mathrm i/m)$. It sends $\eta_j$ to
$\eta_{j-1}$ with indices read modulo $m$. In the initial construction
of Section~\ref{splitsec} the spectral columns and their orthogonal
normalizations are permuted up to signs. Indeed the projectors are
specified by their eigenvalues and a square root of a given unit
in a connected cup algebra is determined up to sign. The successive
off-diagonal equations have unique solutions, and so do the integrals
in strictly negative $q$-powers. The divisor shifts must be treated
together with the center coefficients. On a center monomial the factor
\[
      q^{-\rho\cdot\beta/m}
      \exp(2\pi\mathrm i(j+1/2)\rho\cdot\beta/m)
\]
becomes the corresponding factor for $j-1$, also at the wraparound
since $\rho\cdot\beta$ is integral. The divisor equation and relative
normalization remove the constant classical exponential of the
translation. Thus the relative equations transform by permutation,
with the initial rows subject to the signs just described.
Conjugation by those scalar signs has no effect on diagonal blocks.
The parameter correction in Proposition~\ref{ob:prop} is equivariant
at each step, since it is evaluated on the unit of the diagonal
blocks after the negative off-diagonal terms have vanished.
Consequently one center block suffices for testing vanishing.

Here is one way to see why further information can be necessary in
Corollary~\ref{ob:curve}. Keep $Z=\PP^1$ with generator $h$ of integral
one, and in its connection replace its line variable $w$ by $c w$
for $c\in\C^\times$. Keep the specified translations, $G$, the
ambient theory and the blowup theory fixed. These alternatives obey
the same flatness, divisor, grading and unit equations and have
identical vertical data. They do change the residual matrix. In the
toric loop theory of $\PP^1$ one has
\[
                C_h h=w\,1,\qquad C_h1=h
\]
at primary zero by the two windings of \cite[\S16]{L}. Indeed
both ray classes reduce to $h$ and a positive power of $w$ has
degree at least four, so neither ray admits a correction in
degree two. Hence the coefficient of
$wz^{-1}$ in its normalized solution is the operator $K$ sending
$h$ to $1$ and $1$ to zero, by the logarithmic equation.
On the center block at $v=0$ the first change in $W_{-1}$, at
$\alpha=i_*[Z]$, is therefore
\[
     -(c-1)\,q^{-\rho\cdot[Z]/m}\exp(h_A\cdot[Z])K .
\]
Indeed only $M^{-1}$ changes to first order in that monomial,
and the fixed unit translation cancels in the relative solution.
No parameter adjustment removes this term, since $K1=0$.
This comparison presumes the lower tests have been passed, which
is independent of $c$ up to this order. It exhibits freedom in
the formal equations alone. The reweighted theory is not asserted
to be the marked loop theory with its given numerical monomials.

\section{The exceptional contact filtration and the ambient summand}\label{sec:amambient}

We construct the horizontal row for $X$ required by
Corollary~\ref{ob:slice}. At each site the contact order with $F$
and the intersection of $F$ with the curve label may change, but
their sum is additive on collision. The grade of corrected order
zero will recover the pointed diagrams for $X$.

Put $x=q^{-1}$. Choose a sufficiently positive very ample $B$ so that
$\mathcal I_Z(B)$ is globally generated and $\pi^*B-F$ is very
ample. Such a choice follows from the relative embedding of
the blowup by generators of the ideal, followed by a Segre
embedding. A general $f_1$ in this space of sections has smooth
strict transform transverse to $F$, and smooth divisor away
from $Z$. Its differential is nonzero at the general point of
$Z$ by generation of the conormal bundle after twisting. Denote
the divisor of $f_1$ also by $B$, and its strict transform by
$B'$. In particular $B$ can be singular along $Z$.
Choose a sum $H$ of general very ample divisors spanning the rational
N\'eron--Severi space. Require transversality on $Y$, on $Z$
and off $Z$ on $X$. Use
\[
 A_X=2B+H,\qquad B'=\pi^*B-F,\qquad
 A_Y=2B'+F+\pi^*H=\pi^*A_X-F .
\]
The two affine opens coincide. Proposition~\ref{prop:boundary}
allows these sections on both targets. We verify the index and
principal-class comparisons at singular contacts in the proof of
Lemma~\ref{am:grade}.

\begin{proposition}\label{am:prop}
On the slice of uncalibrated primary insertions $\pi^*u$, with marked
parameter $s=s_Y(Q,q,u)$ determined by calibration, there is a
formal primary map $t_X$ and a horizontal
surjection, regular at $z=0$,
\[
                 \Psi_X:s_Y^*\D_Y\longrightarrow t_X^*\D_X
\]
in the Laurent completion at large $q$, compatible with the centered
grading. At $Q=u=0$, where $Q$ denotes the projected curve variables,
the map is the ambient row of the vertical splitting with positive
normalization on the unit, and $t_X=q^{-1}[Z]+O(q^{-2})$.
Here the connections refer to the primary and divisor operators and
their graded extension. At $Q=u=0$ the differential in $u$ of
$t_X$ is invertible over the Laurent field.
\end{proposition}

\subsection{Boundary and coefficient conventions}
The vertical calculation of Sections~\ref{vertsec}--\ref{splitsec} applies with one
change to the multiplicity computation. We include it because the
exceptional divisor now belongs to the boundary. The support and purity
arguments there only require $A_Y\cdot f=1$ and a simple normal crossings
boundary. Thus the positive part of the small incidence on the vertical
face is a multiple of $qj_*p^*p_*j^*$, where $F\xrightarrow{j}Y$ and
$F\xrightarrow{p}Z$ are the inclusion and projection. On the support
$F\times_Z F$ the translated class is detected over distinct general
directions by taking the residual arc transverse to $F$. Indeed, in
weight one of the classical family the recorded center belongs to $F$
when the single transverse $F$-contact is at zero. The contact divisor is cut out by a simple zero in the position line.
There is no lower weight with center on $F$. Thus the supported pullback
of the fundamental class is the fundamental class on this chart, with
the second direction retained.

Before translation use weight two and one transverse $B'$-contact
at $-t$, with two ordered marks there. Take generators $f_i$ of
$\mathcal I_Z(B)$ giving normal coordinates near a general point of $Z$,
with $f_1$ the section of $B$. In local trivializations of $B,H$, use
the sections $f_i T$ for $T$ a section of $B+H$ and $f_i f_j H_0$
with $H_0$ the defining section of $H$. Here $T$ ranges over a generating
system, and $H_0$ is nonzero near the base point. On the chart where
both directions have first entry one the equations are
\[
 D_1=w+t,\quad D_i=w b_i(w)+tY_i,\quad f_i=c(w)D_i,\quad
 b_1=Y_1=1,\quad c(0)\ne0 .
\]
Indeed on the dense chart the first coordinate is $(w+t)^2$.
The cleared entries for $f_1 T$ are divisible by $w+t$ since the
contact is with $B'$ away from $F$. This persists on the reduced
closure by monic division. The quotient for a local nonzero $T$
is a unit near the transverse residual arc. Ratios of the quotients
give the base arc, using the embedding by $B+H$. The ratios for the
direction coordinates give $D_i$ by dividing the entries for $f_i T$
by the same unit. At zero they are $tY_i$ by the retained evaluation.
The first coordinate then gives $f_1=c(w)(w+t)$, with $c$ a unit,
and the rank-one relations give the other equations. Conversely the
displayed parameters and the coordinates along $Z$ give this chart by
formal \'etaleness. All other sections are regular combinations of the
generators after trivialization. At $t=0$ the common factor has order
one and the recorded direction is independent of the residual direction.
The cleared vector at zero has a simple factor $t$. The multiplicity
$2!$ of the incoming transverse contact cancels the division by $2!$.
This gives the required scalar $+1$. In particular the raw zero
insertion at $Q=0$ has marked parameter zero and normalized frame
equal to the evaluation frame there. We will use the resulting
vertical isometry of Section~\ref{splitsec}.

Write $\pi^!\alpha$ for the numerical lift with zero intersection
with $F$. It is integral, since one can lift a representative cycle
and correct by multiples of $f$. Curves in the center can be lifted
using a point of the projective fiber over the function field of
each irreducible curve. We use the larger monoid
\[
 \gamma=\pi^!\alpha+kf,\qquad
 \alpha\in E(X),\quad k\ge-B\cdot\alpha .
\]
It contains the effective monoid by nefness of $B'$. Its weight
$d_Y=A_X\cdot\alpha+k$ is strictly positive off zero and has finite
bounded intervals. Using it for labels is a scalar extension of the
original theory. In fact the finite-label construction of
\cite[Section 3]{L} is unchanged with this bound, since all increments
are effective. The original labels form a closed subfamily, and
the principal graph still has only effective increments. Proper trace
of that subfamily intertwines evaluation and the operations, as in
\cite[Section 9]{L}. On the loss grades it is the inclusion on
monomials by translation, which proves the assertion in the two
evaluation frames. Write $Q^\alpha q^k$ for the enlarged monomial.

We first use uncalibrated insertions $u$ on $X$ and $\pi^*u$ on $Y$.
Give each basis coordinate a separate reservation of a fixed nonzero
class $\lambda$ on $X$, respectively $\pi^!\lambda$ on $Y$. The numbers
of dummy marks agree. We always distinguish the geometric label from
these reservations, as in Section~\ref{positive}. We suppress their
monomials after recording their multiplicities. This is legitimate also
before calibration. Every term of a fixed insertion multidegree has that
same multidegree in the reservation labels, by the multiplicative
rescaling of the label coordinates. All operations below are made
first at a finite insertion order.

\subsection{Filtering the pointed diagrams}
For each site $y$ set
\[
                 a_y=v_{F,y}+F\cdot\gamma_y .
\]
Reservations have zero $F$-degree. The integers $a_y$ add on collision,
by the specialization formula of \cite[Section 3]{L}. The principal
boundary prescription has $a_y\ge0$ everywhere, since this holds on
its dense graph. For $l\in\Z$ write $C_l$ for the equivariant pointed
complex with closed supports
\[
          a_0\ge l,\qquad a_y\ge0\quad(y\ne0).
\]
Here $0$ denotes the site of the fixed evaluation. These supports are
closed by constructibility and the cluster rule. In the restriction
diagram the pointed input is supported as required after multiplication
by the prescribed detached factors. Thus all separation maps, with their
compositions on flags, are defined on the supported diagrams. Write
$C_l/C_h$ for the cofiber when $h\ge l$.

\begin{lemma}\label{am:grade}
For $l\le0$, $C_l/C_{l+1}$ identifies with the pointed complex for $X$,
with a shift by $q^{-l}$. The comparison uses $-l$ extra marks at
zero. Under this identification multiplication by $q$ from grade $l$
to grade $l-1$ is the identity on the unshifted complex.
\end{lemma}
\begin{proof}
By localization the root has $a_0=l$. Project to total
$\sum_y a_y=l$, an open and closed condition at each weight. The
discarded terms have zero successive weight fibers. Indeed these
fibers lie over the configuration with every mark at zero, where
the total is necessarily $l$. Equivalently one can take the projection
on the supported restriction diagrams before taking their cofibers.
On the target the detached prescription uses its part of total zero.
The comparison of weight fibers and induction on the weight give the
equivalence. Every detached site now has $a_y=0$.

For $l<0$, division by the $-l$ common roots at the origin and
subtraction of $(-l)f$ reduce this diagram to $l=0$. The new root
coefficient of $f$ is $v_{F,0}\ge0$. On separated opens the removed
roots belong to the distinguished group. To be precise, translation
from total zero gives the map by summing over the choices of these
roots with the divided normalization. It is an equivalence on successive
weight fibers by monic division with the fixed evaluation retained,
with scalar $\binom{N}{-l}(-l)!(N+l)!/N!=1$ at weight $N\ge-l$.
Lower weight fibers vanish. This proves the assertion without choosing
an ordering of coincident roots.

At total zero and with all $a_y=0$, projecting to $X$ gives the
same formal loop in the common affine open, with label $\alpha_y$.
The inverse assigns
\[
          \gamma_y=\pi^!\alpha_y+v_{F,y} f .
\]
Here $v_{F,y}$ is the order of the center ideal on the extended
$X$-arc. It is finite because the generic point avoids $B$. The
$B$-contact is the sum of the $B'$- and $F$-contacts, and
$d_Y(\gamma_y)=d_X(\alpha_y)+v_{F,y}$. Thus the pole bounds agree
including at coincident marks. To check the finite chart comparison,
the affine coordinates for $Y$ are a subsystem of those for $X$,
using the sections of $A_X$ vanishing on $Z$. Conversely each extra
affine coordinate of $X$ is a polynomial in those of $Y$, since
they embed the same affine open. The remainder conditions for the
$X$ pole bound are satisfied on the indicated locus by the contact
calculation, hence on its reduction. Equivalently we can work on
the common closed subfamily of the unlabelled pole spaces obtained
by imposing these finitely many remainders. There the two coordinate
maps are inverse by monic division, allowing common smooth refinements
as in \cite[Section 2]{L}. On labels, projection is continuous by
the corrected orders of pullbacks of detecting bundles, and the inverse
is continuous since the corrected order for the additional bundle
$\mathcal O(F)$ in its boundary section is fixed to zero. Alternatively
the finite proper label maps make this continuous bijection over
the common unlabelled locus a homeomorphism.

To compare indices, the order of $F$ on $Y$ is precisely the
order $h$ of the center ideal on the extended $X$ arc. Use the
tangent lattices in the common Laurent module. The map from
the regular $Y$ lattice into the regular $X$ lattice has
cokernel of length $mh$ by the Jacobian divisor $mF$ of $\pi$.
Hence its relative index against the same omitted lattice
decreases by $mh$. The label Chern number increases by $mh$.
Thus the indices agree even at singular contacts. The calculation
adds on separated sites. At a smooth point of $B$ the same
cancellation is visible in normal coordinates. With $B$-contact
fixed, one of the $r$ conditions of order at least $h$ already
holds. The other $r-1$ coordinates cost $mh$ jets, with exact
order an open condition. At a singular point the lattice computation
avoids any assertion of this kind about the contact strata.

Finally, at total zero the transverse locus of the principal
graph on $Y$ has no $F$ contacts. It maps isomorphically to the
locus of transverse contacts outside $Z$ on $X$. This open is dense
on the zero-loss graph with moving poles. Indeed at a cluster
the unordered graph is given by free arc coordinates as in
\eqref{eq:boundary-prep}. A general deformation of the arc
avoids a subset of codimension at least two and meets a smooth
divisor transversely. To see this with finitely many coefficients,
use local \'etale coordinates and vary constant and linear
terms. At a moving source point the center condition has
codimension at least two, as does the tangency condition away
from it, before the one-dimensional point is allowed to vary.
One may use polynomial arcs in these coordinates and lift on an
\'etale neighborhood of the original point. Preparation keeps
the prescribed number of zeros in the cluster, with the given
multiplicity two for $B$.
The record map is proper by projectivity and the comparison of the
underlying labelled diagrams. Taking closures and the ordered trace
therefore carries the principal class to the principal class, by
degree one on the dense open and equality of indices.
The multiplicities of the $B'$ and $B$ contacts agree. The same
assertion with any prescribed evaluations pulled back from $X$
follows by the projection formula. The identifications commute with
separation since they use the same loop on each block, and respect
the reserved sets. They therefore compare the pointed diagrams with
the required boundary systems.
\end{proof}

\subsection{A lattice at large \texorpdfstring{$q$}{q}}
We explain both the completion and the map into it. Work in bounded
ample degree on $X$ of the projected geometric labels, at bounded
reservation order and in a fixed total cohomological degree. These
cutoffs are implemented by localization at the complements of the
closed higher levels. For projected degree use an ample class on $X$.
The cluster increment has nonnegative projected degree, even in the
larger monoid. We pass to the corresponding limits at the end.

For $h\ge1$ set
\[
       U_h=\varinjlim_{d\ge h}q^{-d}
                    \big(C_{-d}/C_{h-d}\big),
\]
where the prefactor is a degree shift and the transition is translation
by $q$. Every interval here has grades at most zero. By
Lemma~\ref{am:grade} the transitions are equivalences. The
maps from $U_{h+1}$ to $U_h$ have fiber $x^h U_1$. Multiplication
by $x$ from $U_h$ to $U_{h+1}$ uses the inclusion at the lower
end, with $d$ replaced by $d+1$ and the upper end unchanged.
On the successive grades these maps are the identity in the indicated
shifts. Denote the inverse limit by $U$. The columns of the
equivariant $Y$ evaluation frame on $\pi^*H(X)$ are supported in
$C_0$. They map to $U_h$ by translating by $q^d$ and taking the
indicated quotient. Their reduction in $U_1$ is the $X$ evaluation
frame by Lemma~\ref{am:grade}. Thus the columns give a free
cohomology frame over the $x$-adic ring. Indeed, their first $h$
translates by $1,x,\ldots,x^{h-1}$, with projected and reservation
monomials, give an equivalence on the associated grades of $U_h$
and hence on the finite interval. The cohomology transitions are
surjective. We use this frame and the completed total cohomology
convention of \cite[Section 6]{L}.

The full pointed complex maps on cohomology to $U[x^{-1}]$ in
these cutoffs. First, imposing nonnegative loads at detached sites
alone changes no weight fiber and hence gives an equivalence by
induction. Next, the union as $d$ increases of $C_{-d}$ computes
the full cohomology in the stated cutoffs. To see this, on a
weight fiber discarded by the root bound one has
$k=v_{F,0}-a_0>d$. At fixed site the normalized cohomology of the
contact stratum starts in degree at least
\[
          2\big(|v|+c_1(TX)\cdot\alpha+mk\big),
\]
up to the bounded reservation shifts. This follows from the smooth
exact-contact calculation of \cite[Section 3]{L}. Stratification,
or first the loss and then the contact filtration at a finite weight,
gives the same uniform lower bound with $|v|$ omitted and the minimum
over the finitely many $\alpha$. This tends to infinity with $d$,
also on finite Borel bases. Induction on weight and the inverse limit
give stabilization in every fixed degree and its neighbors. A class
in $C_{-d}$ maps by
\[
       c\longmapsto q^d\big(q^{-d}c\big)\quad\text{in }U[x^{-1}].
\]
In parentheses one uses translation to a larger index if needed
before taking each quotient. The formula is independent of the
chosen root bound by the definition of multiplication by $x$.
It commutes with translation by $q$ and by $Q^{\pi^!\alpha}$,
the latter preserving the root load. Consequently it gives a matrix
from the $Y$ frame over the Laurent coefficients to the frame of $U$.
There is no evaluation of an arbitrary series in $q$ at infinity.
In fixed projected degree and insertion monomial a homogeneous matrix
regular in $z$ has $q$-powers bounded above and at each $q$-power
has only finitely many $z$-powers, by $|q|=2m>0$. This justifies
coefficient extension and the indicated completions.

\subsection{Incidences on the lattice}
Use the supported first Chern caps of Section~\ref{intrinsic}. The
components of $H$ and $B'$ have nonnegative loads, the latter since
$B'\cdot\gamma=B\cdot\alpha+k\ge0$. For $F$ on $C_l$ use the
polynomial
\[
        w^{a_0-l}\prod_{y\ne0}(w-y)^{a_y}
\]
evaluated at $w=0$, and add $lz$ times the identity to the cap.
This is defined on the full support. Its coefficients are continuous
by the cluster rule, including at collisions with the fixed point.
Multiplication by nonzero detached factors gives the compatible
trivializations on separation opens. The added scalar makes these
operators compatible under inclusions of supports, by the Thom
product formula and the Euler class of a root fixed at zero. It
also gives the Leibniz term $-z$ for multiplication by $q$.
On $q^{-d}C_{-d}$ the twist therefore adds $dz$ to the operator.
On $U_1$ the resulting matrix part is zero, since at total $-d$
the polynomial is one and the two scalar corrections cancel.
The incidence on $U$ thus has form
\[
          z x\partial_x + A_x,\qquad A_x\equiv0\pmod{x}.
\]
The caps for the components of $H$ and the reservation records descend
to their $X$ counterparts modulo $x$. All these operators commute by
the supported product of Thom classes on the same diagrams. For
the reservation records we use ordinary primary derivatives after
removing the monomial factor. More explicitly one can add another
record of the same class with square-zero coefficient $\epsilon v$,
apply its cap and read the coefficient of $\epsilon$ after merging.
This gives $z\partial_v$ and a regular matrix, by precisely the
separate-record calculation of Section~\ref{intrinsic}. In the
evaluation frame the new cap has zero matrix when the record is absent.
Consequently taking this coefficient also differentiates changes of
frame by the Leibniz rule. The operation respects the projections
because the added reservation has zero $F$-degree. This description
applies with graded coefficients. Subtract the reservation derivatives
weighted by the divisor degree of the reservation from the corresponding
divisor operators to keep $u$ fixed.

For clarity, on the full $Y$ frame these are the marked connection
operators pulled back by calibration. For the $F$ cap this follows
by the same normalization argument as for the other divisor caps.
Its classical term is $L_{[F]}$ by local preparation of the boundary
equation on the loss-zero locus. Its translation derivation is
$E_F=x\partial_x$. The signed cap commutes with total incidence,
so conjugation by the fundamental factor in the normalized frame
gives $zE_F+L_{[F]}$ by the invertibility of
$zd_Y(\gamma)+\ad L_{A_Y}$ in positive degree, with the total
weight used for reserved monomials. Thus before that conjugation
the matrix is $L_{[F]}+E_F U_t$, in the notation of
Section~\ref{positive}. The corresponding divisor identity for the
marked product follows also by linearity from the identities for the
nef components $B'$ and $\pi^*H_i$ spanning the divisor space.
Here and for the other operators the separate-record calculation
and the chain rule replace the uncalibrated insertion by
$s_Y=U_t1$. For example, if $t$ denotes the raw insertion and $s_Y=U_t1$,
triangular inversion gives $U_t=U^Y(Q,q,s_Y)$. The normalized
matrices for $\partial_u$ and $E_F$ at fixed $u$ are respectively
\[
    \partial_u U_t=C^Y_{\partial_u s_Y},\qquad
    L_{[F]}+E_F U_t=C^Y_{[F]}+C^Y_{E_F s_Y}.
\]
For the base divisors the identical chain rule applies after subtracting
the reservation derivatives. One takes one extra insertion order
before each derivative. This step compares the two specified boundaries directly.
On $U_1$ we may similarly change from the raw $X$ frame to its
normalized one at the calibrated parameter $t^{(0)}(Q,u)$.
This change of frame lifts to $U$ by using the same matrix independent
of $x$. In particular the reduction at $x=0$ is the marked $X$
connection, with the $u$-Jacobian of $t^{(0)}$ invertible since at
$Q=0$ calibration is the identity.

\subsection{Extending the identification in \texorpdfstring{$x$}{x}}
We give the formal argument to avoid a uniqueness assumption on
deformations of an algebra. Suppose the frame and the map $t_X$
have been chosen through order $x^{k-1}$, for $k\ge1$, identifying
all operators on $U$ with those pulled back from $X$ modulo $x^k$.
Lift them in any homogeneous way to order $k$ and write, in this
frame, the difference of the $x\partial_x$ matrices as
$x^k R(z)$ modulo $x^{k+1}$. In the flatness equation with each
$u$ direction, take the difference at order $x^k$ and put $z=0$.
Both $x\partial_x$ matrices vanish at $x=0$, so
\[
           [R(0),C^X_{\partial_i t^{(0)}}]=0 .
\]
The primary Jacobian is invertible, and a map commuting with all
regular multipliers of a unital commutative algebra is multiplication
by its value on the unit. Adding $x^k R(0)1/k$ to $t_X$ therefore
removes the difference at $z=0$. The remaining matrix is divisible
by $z$. Acting on the frame by $1+x^k B(z)$ adds $kz B(z)$ at order
$k$, so there is a unique regular correction killing this remaining
difference. Flatness now implies that the order $k$ discrepancy in
every other direction is killed by $kz$ and hence vanishes.
Induction gives a regular identification of $U$ with the pullback
of $\D_X$. All choices of corrections are homogeneous. The grading
identity in Section~\ref{intrinsic} supplies the $z$ direction as well.
Composing the projection to $U[x^{-1}]$ with this identification
gives $\Psi_X$. It is surjective since the raw pullback columns
were a frame of $U$. Its parameter differential in $u$ is invertible
at $Q=u=0$ as its $x=0$ reduction is the identity there.

\begin{proof}[Completion of the proof of Proposition~\ref{am:prop}]
It remains to check the initial row, since arbitrary initial gauges
need not have the same reconstruction. Set $Q=u=0$. The uncalibrated
and marked $Y$ frames agree here, as checked above. On pullback
columns the constructed row has reduction the identity at $x=0$,
and on every column it is regular in $x$, since the raw evaluations
land in $C_0$. Compare with the inverse vertical gauge from the
direct sum to $Y$ in Section~\ref{splitsec}. The composite on each
center column vanishes. Indeed the scalar part of its source
$q\partial_q$ multiplier in the $z$-scaled connection is a nonzero
root of $\eta^m=-q$, and its target multiplier has zero scalar
part by homogeneity and $t_X(0,0,0)=0$. The lowest nonzero power
of $z$ in an intertwiner would intertwine these two multipliers,
which is impossible.

The ambient column of the inverse vertical gauge is $\pi^*$ modulo
strictly positive powers of $x^{1/(2m)}$. To see this, its coefficients
belong to the block algebra of Section~\ref{centralSec}. A map from $X$
to an exceptional summand raises ordinary degree by at least two,
and the $X$ block acts by cup multipliers of nonnegative degree.
Homogeneity forces positive powers of $x$ except for the scalar
$X$ term of order zero in $z$, which is one by the specified choice
of square root. Thus the composite $S$ on this column is the
identity modulo positive powers of $x^{1/(2m)}$. Write $t^v$ for
the vertical ambient value and $t$ for the new value at $Q=u=0$.
Both have zero constant coefficient in $x$. The equation
\[
 z x\partial_x S=S L_{x\partial_x t^v}-L_{x\partial_x t} S
\]
at the first differing positive power, evaluated at $z=0$, forces
equality of the parameter coefficients by evaluation on the unit.
The equation then forces the corresponding coefficient of $S-1$
to vanish. Induction proves $t=t^v$ and $S=1$, proving the
initial assertion and the expansion.
\end{proof}

\begin{remark}[Centers generated in odd degrees]\label{sec:oddend}
If $H(Z)$ is generated as a unital algebra by odd classes, the
ambient row already suffices. In Corollary~\ref{ob:slice} take
$v(Q,\tau)=s_Y(Q,q,\tau)$ and relative ambient parameter
$t_X(Q,q,\tau)-t_X^\circ$. At $Q=0$ this parameter must equal
$u_X^0(q,v(0,\tau))$ by the simple-pole argument in that corollary.
Its differential is invertible by Proposition~\ref{am:prop}.
At each first possible projected degree the ambient obstruction
therefore vanishes, and Corollary~\ref{ob:odd} eliminates every
center obstruction. Induction gives \eqref{intro:matrix}.
This applies to a point and to a curve of positive genus, since
the point class on such a curve is a product of two classes of
degree one by Poincar\'e duality.
\end{remark}

\begin{remark}[Loss of contact]
Even with $X=\PP^2$ and $Z$ a point the following degeneration occurs.
Take affine coordinates $(a,b)$ centered at $Z$, source coordinate $w$,
a parameter $s$, and $l>1$. The family
\[
                  a=\frac{w^l}{w-s},\qquad b=0
\]
has order $l$ along the ideal of $Z$ at zero for $s\ne0$. The residual
arc has order $l-1$. At the scale $w=s+s^l u$ the limit is
$a=1/u$, which covers a line leaving the center. Thus an argument
which identifies a center block simply by sending contact order to
infinity loses actual projected curve contributions.
\end{remark}

\section{The auxiliary space and restriction to the blowup}\label{gcap:sec}

For a positive-dimensional center we construct a row without
assuming any generators for $H(Z)$. We use two maps out of a
single auxiliary pointed complex. The first restricts to the
blowup and the second to a fixed component isomorphic to $Z$.
Their effects on the exceptional variable differ. A new mark
can increase the space of allowed principal parts even when the
meromorphic function being restricted is unchanged.

\subsection{The end at infinity}
Keep $B,f_1,B'$ and $H$ from Section~\ref{sec:amambient},
with $H$ sufficiently positive for the following construction.
In particular $B'$ is smooth, very ample and transverse to $F$.
Write
\[
 \overline W=\operatorname{Bl}_{Z\times0}\PP_X(\OO\oplus B),
 \qquad W=\overline W\setminus X_\infty,\qquad
 E=\PP_Z(N_Z\oplus B|_Z).
\]
The projective bundle parametrizes lines, $X_\infty=\PP_X(B)$,
$E$ is the exceptional divisor, $t$ is the coordinate in the line
bundle $B$, and $Y_0$ is the proper transform of $t=0$.
The circle scaling $t$ has parameter $\lambda$. Use the boundary
$Y_0+X_\infty+H$, with pullbacks understood. This divisor is very
ample for $H$ sufficiently positive. Indeed on projective bundle
charts the relative system is the quadratic system on the line
fibers with the ideal of the center imposed once. Near $t=0$ its
coordinates are generators of $\mathcal I_Z$, $t$ and $t^2$.
They separate the exceptional directions, and on the strict
transform of a line meeting the center the last two give the
linear system of degree one. Equivalently, in the chart with
$t$ the exceptional generator their ratios include $t$ and
$\mathcal I_Z/t$, and on a chart with generator $f$ from the
ideal they include $t/f$ and $\mathcal I_Z/f$. At infinity use
$t^2$. Thus the system embeds relatively. Choose all intersections
with the pullback boundary transverse.

For a numerical label $\gamma$ put
\[
 \alpha=\pi_*\gamma,\qquad a=Y_0\cdot\gamma,\qquad
 p=X_\infty\cdot\gamma,\qquad k=-E\cdot\gamma=a-B\cdot\alpha-p .
\]
Here $\pi$ also denotes projection from $\overline W$ to $X$.
Allow $\alpha\in E(X)$, $a\ge0$ and $p\ge-B\cdot\alpha$.
Indeed $Y_0$ is nef by restriction to itself and
$X_\infty+B$ is nef by global generation. The weight
$H\cdot\alpha+a+p$ is positive off zero and has finite bounded
intervals. This is the scalar extension by larger label sets
used in Section~\ref{sec:amambient}. On $Y$ use
$\alpha\in E(X)$, $a=B'\cdot\gamma_Y\ge0$, weight
$H\cdot\alpha+a$, and boundary $B'+H$. Denote the translations
for $(\alpha,a,0)$ and $(\alpha,a)$ by $Q^\alpha y^a$ and
$Q^\alpha q^a$, respectively. Thus $Q$ here measures the lift of
$B'$-degree zero. For these labels one has
\begin{equation}\label{gcap:degree}
 c_1(T\overline W)\cdot\gamma-c_1(TY)\cdot\gamma_Y=a .
\end{equation}
In fact $c_1(T\overline W)\cdot\gamma=c_1(TX)\cdot\alpha+
B\cdot\alpha+2p+rk$ and on $Y$ the last correction to
$c_1(TX)\cdot\alpha$ is $mk$ when $p=0$.

We specify the convention for the extra variables. A
\emph{record} (also called a tag below) is a nonnegative
integer count at each site, added on collision, with a prescribed
number of dummy pole marks. It is independent of the geometric
label. A record of size $l>0$ adds $l$ to the common order
and the assigned Chern number to the index. Its count has no
geometric increments. One can assign the size and index directly,
since the proofs with separate records in Lemma~\ref{refined}
only use monic division by the reserved factor, addition of
these integers and the divided trace. In particular a record
of size one and index zero is allowed even when there is no
curve of degree one. When we use a monomial to specify a record,
its size and index are those of the monomial. We distinguish
the count from the geometric label until the stated substitution.
The load of a divisor at a site means its residual contact
order plus its degree on the label, including any assigned
degree on the records.

Use raw moving insertions with separate records, with reservation
labels $(\delta,0,0)$ for any fixed nonzero $\delta\in E(X)$.
At every site $s$ impose
\begin{equation}\label{gcap:zero}
                      v_{\infty,s}+p_s=0.
\end{equation}
The separated factors of the principal prescription are restricted
accordingly. More precisely, first use the closed condition that
all these sums are nonnegative, then take total zero, an open and
closed condition there. This makes sense on all flags since the
sums add on collisions, and the principal graph has nonnegative
sums by density. Denote the resulting pointed complex by $C$ and
the $Y_0$ incidence by $J$. It uses the corrected multiplicities
$v_{Y_0,s}+a_s$. In particular $[J,y]=zy$. One must allow
negative $p_s$ in \eqref{gcap:zero}.

\begin{lemma}\label{gcap:infty}
In the filtration by projected degree and reservation order,
the graded pieces of $C$ at fixed projected class and records
have a further finite filtration. The term indexed by $p=0$ is
the corresponding translate of the vertical complex of $W$ with
no insertions. On each term indexed by $p<0$, $J$ acts as zero
modulo $z$ and is nilpotent modulo $z^N$ for each $N$.
\end{lemma}

\begin{proof}
Use the ample degree of the geometric label at the root and the
root reservation order for closed supports, taking their sum as
filtration index. On the associated grade we can restrict to total
index equal to the root index. This is restriction to an open
locus, and the discarded diagrams have zero successive weight
fibers, since on those fibers every mark is at the root. Thus all
detached labels have projected degree and record order zero.
They have $p=0$ by the two inequalities on $p$.
The root projected class and records are locally constant on
this grade. Filter next by $p_{\rm root}\ge l$.
Indeed a new curve contracted in $X$ has nonnegative $X_\infty$
degree. The range $-B\cdot\alpha\le p\le0$ is finite.

On the term $p=0$ all residual arcs avoid infinity at their
centers. Translation at the root by $(\alpha,0,0)$ and the
records gives the comparison with the vertical term. On the
weight fibers remove the prescribed common factor at zero.
The remaining label is $(0,a,0)$, which is allowed for every
$a\ge0$, and the remaining contact orders are unchanged.
If $e$ marks are removed at weight $n'$ the normalized
translation has scalar $e!\binom{n'}e(n'-e)!/n'!=1$.
Induction on weight proves the assertion.

On an exact term $p<0$ first impose the additional support
that every detached site of positive $Y_0$ load have residual
center over $t=0$ in the projective bundle. It contains the
vertical detached prescription. Indeed the label of such a site
is either positive exceptional, in which case the vertical tree
lies over $t=0$, or it has positive actual $Y_0$ contact.
This is a closed support on the exact term. At a merger away
from the root the tree has constant image in the projective
bundle, by projected degree and degree in the line fiber both
being zero. The same holds at any merger with the root preserving
$p$. But the root has residual center at infinity since
$v_{\infty,0}=-p>0$. No detached site constrained to $t=0$
can meet it within this term. These arguments give closedness
by the finite-stratum specialization test. The supported
restriction diagrams are equivalent to the original ones by
induction on weight, since their fibers with every mark at zero
are unchanged.

Consequently the corrected $Y_0$ order $a$ at the root is
locally constant there. The corresponding polynomial at the
root has a fixed factor $w^a$ and its other factors are
nonzero at zero. Their product trivializes the remaining line
compatibly on the flags. Additivity of the supported caps
gives $J=az$ on this summand. In particular $J^N=0$ modulo
$z^N$, uniformly in $a$.
\end{proof}

\subsection{The vertical master operator}\label{sect:wv}
Write $b=c_1(B|_Z)$, $L=\lambda+b$, $N=N_{Z/X}$ and
$\rho=c_1(N)$. We use $B$ also for the divisor class on $X$.
Let $n_i$ be the formal Chern roots of $N$.
Denote the inclusion and projection of $E$ by $j_W,p_W$ and put
$e_l(v)=(j_W)_*(\xi_W^l p_W^*v)$, where
$\xi_W=c_1^T(\OO_E(1))$.

\begin{lemma}\label{lem:verticalW}
In projected and insertion degree zero the evaluation frame of
$C$ has space of columns
\[
 H_T(W)=H(X)[\lambda]\oplus\bigoplus_{l=0}^{r-1}e_l H(Z)[\lambda].
\]
In this frame
\begin{equation}\label{wm:vert}
 J=z y\partial_y+L_{\lambda+B-[E]}+yK,\qquad
 K=(j_W)_*p_W^*(p_W)_*j_W^* .
\end{equation}
The base residues are pullback cup multipliers.
The scalar eigenvalues of the matrix of $J$ at $z=0$ are $\lambda$
and the solutions $u$ of
\begin{equation}\label{wm:scalar}
                    u(u-\lambda)^m=-y .
\end{equation}
Their multiplicities at a generic point are $\dim H(X)$ and $\dim H(Z)$
respectively.
\end{lemma}

\begin{proof}
At zero projected degree the condition at infinity forces
$p=v_\infty=0$. The classical calculation of the pointed tower
therefore takes place on $W$, with the other boundary components
retained. Indeed the calculation is local on the root center,
and the detached transverse contacts are restricted to
components other than infinity. Translation in vertical degree and
the loss filtration give the evaluation frame as in
\cite[\S7]{L}. The blowup splitting holds over finite Borel
bases by the projective bundle and excision sequences, and the
line bundle retracts onto its zero section.

For the positive-degree part of the $Y_0$ incidence keep the
input record. The difference from classical incidence has positive
loss at the root and is supported on $E\times_Z E$. The
tree accounting for the loss projects to a point of the line
bundle since it has base and line-fiber degree zero. The support
and translation argument of Section~\ref{vertsec} now has codimension
$\dim W+1-r$ and a degree $d$ translation contributes $rd$ in
half-degrees. Thus only $d=1$ and the fundamental class can occur,
with no power of $z$ or $\lambda$. Keep the input in the proper
space $\overline W$, since both input and output of a nonconstant
vertical tree lie on $E$. In a general chart trivialize $B$ and
avoid $H$. The variables transverse to the center are $t,v_1,\ldots,v_r$.
At a moving $Y_0$ contact with pole polynomial $w+s$ the graph,
near two distinct directions with first entry one, has
\[
       t=c(w)(w+s),\qquad
       v_i=c(w)(w d_i(w)+s D_i),\qquad c(0)\ne0 .
\]
Here $D_i$ are recorded direction coordinates and $d_i(0)$
the residual ones. The formulas follow by dividing the cleared
direction entries after subtracting their values at zero, with
the common scale recovered from a unit base coordinate. Conversely
they give the chart by formal \'etaleness. The cap has multiplicity
one since the cleared vector at zero has simple factor $s$.
This gives $+K$. A pullback divisor from $X$ has no correction
because the base evaluation stays single-valued on a vertical
tree. Its corrected polynomial is the ordinary prepared base
equation, including at the root.

The excess formula reads
\[
 e_r(v)=\pi^* i_*(Lv)-\sum_{\ell=1}^r
       e_{r-\ell}\big(c_\ell(N\oplus B(1))v\big).
\]
Here $B(1)$ has Chern class $L$. This follows by capping
with the top Chern class of the quotient by the tautological
subline and using the zero-section Gysin map for $B(1)$.
The matrix of $J$ takes $\pi^*v$ to
$\pi^*((\lambda+B)v)-e_0(i^*v)$, and takes $e_l(v)$ to
$e_l(Lv)+e_{l+1}(v)-\delta_{l,r-1}y e_0(v)$.
Filter by ordinary degree on the bases of these summands.
The map back to $X$ strictly raises that degree, and the last
companion relation on the center is
$(u-\lambda)^r+\lambda(u-\lambda)^{r-1}+y=0$. This proves
\eqref{wm:scalar}. The $e_l$ project to a basis on the complement
of the ambient generalized eigenspace for $y\ne0$ by the same
filtration.
\end{proof}

We will also need the vertical incidence of $B'$ on $Y$,
\[
       J'=zq\partial_q+L_{B'}+qj_*p^*p_*j^* .
\]
The proof just given applies with center of codimension $r$
and no extra line direction. Locally one takes $f_1$ as the first
normal coordinate over the dense open of $Z$ where its differential
is nonzero. The purity calculation detects the scalar on this
open. A system of sections of $\mathcal I_Z(B)$ generating the
ideal and giving the embedding on the blowup provides the direction
coordinates. Thus this computation requires only smoothness of
the strict transform. The restrictions of all base residues and
the vertical cup correspondence calculations of Sections~\ref{vertsec}--\ref{splitsec}
apply to this boundary.

\subsection{The surviving part of the module}
We spell out a localization used here so that no freeness assertion
for the extra terms at infinity is needed. Use polynomial equivariant
coefficients in $\lambda$, finite projected and insertion order,
and a rotation Borel base with $z^N=0$. Use homogeneous components
before passing to the completions. In fixed projected degree
$\alpha$ and insertion order the coefficient $p$ is bounded,
and the Chern number increases by $r$ when $a$ increases by one.
The lower degree bound on the contact strata, as in
Section~\ref{sec:amambient}, therefore permits only finitely many
$a$ in a fixed cohomological degree. The same argument allows
the usual interpretation of polynomial equivariance by stabilization
of finite Borel bases.

Put $U=J(J-\lambda)$ and invert $U$ on cohomology, then invert
$y$. Localization at $U$ is the exact direct limit of the maps
$U$ with their degree shifts. It is taken over the coefficient
ring without $y$. The identity $J y=y(J+z)$ extends $y$ to
this localization, since $U(J\pm z)$, meaning
$(J\pm z)(J\pm z-\lambda)$, is invertible there by nilpotence
of $z$. Conversely $J$ extends after inverting $y$ by the same
identity. One could equally invert $y$ first. Other commuting
incidences extend as well.

Use the vertical calculation $J=z y\partial_y+L_{[Y_0]_T}+yK$
and its block decomposition. Modulo $z$, the polynomial
annihilating the ambient block is a power of $J-\lambda$.
On the remaining block a power of
\[
                 J(J-\lambda)^m+y
\]
vanishes. The two polynomials are relatively prime over
$\C[\lambda,y,y^{-1}]$, and $U$ is invertible on the latter
block. The localization therefore retains precisely this latter
block, of rank $r\dim H(Z)$. This argument works modulo $z^N$
by successive $z$ quotients of the free vertical module. In
particular it needs no inversion of $\lambda$. Throughout we take the images
of $e_0,\ldots,e_{r-1}$ applied to a basis of $H(Z)$ as the
vertical frame. Indeed, modulo $z$ the filtration by ordinary
degree on the bases used for \eqref{wm:scalar} identifies the
projected associated graded with the entire companion block
because the ambient diagonal block is killed and the exceptional
block survives unchanged. The graded images of these columns are its
standard basis over $\C[\lambda,y,y^{-1}]$. Inverting the matrix
through the finite filtration, then through the successive $z$
quotients, proves the basis assertion over the same coefficient
ring modulo $z^N$. In particular this choice introduces no pole
along $\lambda=0$ when $y\ne0$.

By Lemma~\ref{gcap:infty} all $p<0$ terms disappear under this
exact localization. In the remaining term every vertical class
in the frame lifts to the cohomology of the filtered complex
by applying the same polynomial and localized operators to
the original evaluation columns with insertions. Here
ordinary vertical columns may be lifted from $\overline W$ since
pullbacks from $X$ and exceptional columns already span on $W$.
The translations $Q^\alpha$ and the records commute with $J$.
Consequently these lifts and their translates give a free frame
through every projected and insertion cutoff. Indeed all the
graded generators lift to classes, so every connecting
differential vanishes, and the frame map is an isomorphism on
the finite filtration. Passing to the compatible limits gives
the same statement over the completed coefficients. This also
proves compatibility of the surviving module with setting
$\lambda=0$, by applying the argument before and after this
specialization and comparing the translated vertical frames.

\subsection{The cap of a meromorphic function}
At $\lambda=0$ forget the scaling of $t$, retaining rotation.
On the common affine chart of the auxiliary space put $g=f_1/t$.
Its poles on $\overline W$ are bounded by $Y_0$. It vanishes
on $X_\infty$. The closure $S$ of $g=1$ is the strict transform
of the graph of $f_1$. It is naturally $Y$, and
$Y_0|_S=B'$. In fact in coordinates $v_i$ generating the center
ideal, write $f_1=\sum b_i v_i$. The directions on the exceptional
divisor of $S$ are $[v_1:\cdots:v_r:\sum b_i v_i]$, giving
the claimed graph on the blowup. In particular the section
$g-1$ of $\OO(Y_0)$ cuts $S$ simply. The zero divisor is
transverse to $Y_0$ and the chosen pullbacks of $H$, by the
conditions on $B'$ and $H$.

At a configuration let
\[
 P(w)=\prod_s(w-s)^{v_{Y_0,s}+a_s},\qquad
 R(w)=\prod_{i\in I}(w-w_i)\prod_{j\in J'}(w-b_j),
\]
where $I$ is the set of pole marks and $J'$ is the set of remaining
evaluation marks, including the root in the pointed case.
Every distinct site occurs in $R$. Form the supported top Chern
cap of the section
\begin{equation}\label{gcap:cap}
                P(g-1)\pmod{PR}.
\end{equation}
The coefficient of $w^i$ of its monic remainder has rotation
weight $\deg P-i$. This describes a vector bundle of rank
$\deg P+\deg R$ on each part of constant degrees.
The coefficients of $P$ are continuous by addition of the
corrected orders on a cluster. The numerator in
\eqref{gcap:cap} is integral in the source completion.
To see this on finite factors, multiply first by the entire pole
polynomial, using the section of the polarization obtained from
$g-1$. The polynomial is divisible by $P$ by the corrected order
formula. Divide out the complementary monic factor. The remainder
is zero pointwise by the pole bound on $g$, so the division
defines continuous coefficient functions on the reduced labelled
factors. Computing any finite number of coefficients requires
only finitely many retained coefficients.
For the algebraic cut let $h$ be the full pole polynomial.
We have $P\mid h$ by the zero infinity load and the nonnegativity
of the other loads. Cancellation of monic factors in the completed
source gives, on the reduced charts,
\[
 P(g-1)\equiv0\bmod PR
 \quad\Longleftrightarrow\quad g-1=Ru
 \quad\Longleftrightarrow\quad h(g-1)\equiv0\bmod hR ,
\]
where $u$ is regular. The last condition uses only the unlabelled
retained coefficients, since $h(g-1)$ is a cleared section.
Use it for the finite cut and monic division by $hR$ to retain
the required coefficients of $u$. For the Thom class keep the
bundle of \eqref{gcap:cap}. Changing this bundle to the larger
remainder bundle would also change the excess calculation.
On the zero set of \eqref{gcap:cap} we have $g=1+Ru$ with $u$
regular. In particular $g$ is a unit, the extended arcs avoid
$X_\infty$, and all $p_s$ are zero by \eqref{gcap:zero}.
Scaling $t$ by $g$ takes the formal loop to $S$. The inverse
takes a loop in the affine open of $S$ and an arbitrary $u$
and scales its $t$ by $(1+Ru)^{-1}$. Both operations use units
of the completed source and preserve $Y_0$ and $H$ contacts.
They identify the zero set with the labelled family for $Y$
times the free regular series $u$. Indeed $a_s$ becomes precisely
the label degree for $B'$ and the pole weights agree. Conversely
every such $Y$ label gives an allowed label with $p_s=0$.
The topology of the label comparison follows from the corrected
orders for the spanning $H$ components and $Y_0$, with the
additional order \eqref{gcap:zero} fixed. For an explicit check
of the loop coordinates one can use a weight basis for the
scaling action on the embedding sections of $\overline W$.
Scaling by a source unit multiplies the corresponding affine
coordinates by integral powers of this unit. The restriction
of the embedding to $S$ is a closed embedding with the same
first section. Extra affine coordinates of $S$ are polynomial
in the restricted ones. Their bound follows on the reduction
by the contact calculation, as in Lemma~\ref{am:grade}.
Monic division and common smooth refinements now give the
comparison on finite factors.

After the cap remove the free regular series by smooth purity.
This gives a degree-zero operation on normalized chains.
Indeed with $e$ further coefficients of $u$ retained the change
of index from $Y$ to the auxiliary chart is
\[
             e+\deg R+\sum_s v_{Y_0,s}+\sum_s a_s .
\]
On the exact contact strata the extra regular direction comes
from $t$ after unit scaling. Before the regular jet constraints
it has $e+\deg R$ retained coefficients. The normal coordinate
of the graph in the target is a unit times $P(g-1)$ after
removing the factors due to labels. Thus one also retains the
first $v_{Y_0,s}$ normal coefficients at each site. Equivalently
the tangent jet coordinates transverse to $S$ are the coefficients
of its local equation through the contact order, followed by
the coefficients of the regular quotient by the contact polynomial.
The contact codimensions on the two targets agree. The last sum
in the formula is exactly the difference of the label terms by
\eqref{gcap:degree}, also with records, which have $a=0$.
This proves the index assertion.

All operations are compatible with separation. The remainder
bundle splits by Chinese remainders, with a unit factor from
$P$ on each complementary group. The jet equations from $R$
change by units as well. The unit factors multiply on flags.
For the caps one may pull back the Thom classes of the universal
complex vector bundles relative to the complement of zero.
An isomorphism of bundles preserves the oriented Thom class,
and the class of a sum is the exterior product. The lower
relative degrees vanish by the Thom isomorphism, so the
comparisons with these given classes extend coherently to the
flags. The free tails have their usual complex orientation.
In particular the unpointed prescription gives a boundary
system $b'$ on $Y$ and the pointed operation gives a map
$T$ into its pointed tower. These assertions concern the
systems themselves, before a choice of cohomology frame.

On the locus of zero loss the resulting system is the classical
one. On this locus the input is the graph of actual arcs, and
the equations of \eqref{gcap:cap} are independent normal jet
coordinates along $S$. In local coordinates for the transverse
divisors use the prepared equations for the $Y_0$ and $H$ contacts.
Modulo $PR$ the equation for $S$ differs from the numerator in
\eqref{gcap:cap} by a unit. Its coefficients are free, also for
multiple contacts. Thus the multiplicity is one, with the same
ordered pole multiplicities on the two sides. A recorded evaluation
class restricts to its pullback on $S$ at zero loss.

For the linear term in the primary parameters we need the same
calculation at zero \emph{geometric} loss with one reserved
insertion. Let $b_1$ be its position and $l\ge1$ its number
of reserved roots. The translation has $Y_0$-degree zero and
leaves $P$ unchanged. Write $R_0$ for the old modulus factor
omitting this evaluation, keeping $b_1$ as an external parameter,
and put $d=w-b_1$. Counting the evaluation itself gives $R_0d$.
Forgetting it and reserving the roots gives $R_0d^l$.
The successive conditions are read from the exact sequence
\[
 0\longrightarrow\OO/(d^l)\xrightarrow{\ PR_0\ }
 \OO/(PR_0d^l)\longrightarrow\OO/(PR_0)\longrightarrow0
\]
in the completed source $\OO$. After the old cut write the
numerator as $PR_0u_0$. The new equations kill the first $l$
coefficients of $u_0$ at $b_1$. At an isolated $b_1$ the first
imposes $g(b_1)=1$ before unit scaling at that site. Use free normal
coordinates near this new zero set, where $g$ is a unit. If the
evaluation was already counted, this first cut has been made
and only $l-1$ equations remain, none for $l=1$. At a collision
the same sequence is exact by monic division without any
coprimality hypothesis. These are independent coordinates of
the free normal series on the old graph. The product Thom
identification for the sequence cancels the corresponding
smooth directions with multiplicity one. The evaluation
restricts to $S$ with its original reservation. In the divided
trace the choice
of $l$ positions among $N$ has coefficient
$\binom Nl l!(N-l)!/N!=1$.

\subsection{The excess of a translation}
Let $J'$ now denote the corrected $B'$ incidence on the output
tower. It is an operator including the derivation $zq\partial_q$.
The polynomial for it is the restriction of $P$. Its supported
first Chern cap commutes with \eqref{gcap:cap} by the product
of the two Thom classes. The same holds for each base and record
cap. We have
\begin{equation}\label{gcap:euler}
 \begin{aligned}
        TJ&=J'T,\\
 T(Q^\alpha y^d c)
   &= Q^\alpha q^d \prod_{i=1}^d(J'+iz)T(c),\\
 T(yc)&=q(J'+z)T(c)=J'qT(c).
 \end{aligned}
\end{equation}
To prove the middle formula let the translation add $l$ marks
at zero. Then $P$ changes to $w^dP$, $R$ to $w^l R$, and $g$
is unchanged. On the source of the trace the new section
lies in the subbundle of remainders divisible by $w^d$.
The quotient consists of the first $d$ coefficients. Their
Euler classes are those of the lines of $P(0)$ tensored by
the position lines of weights $d,d-1,\ldots,1$. In the
pointed diagram the first Chern operation for the line of
$P(0)$ is precisely $J'$. To verify the identification with
supports, on every detached block trivialize this line by the
nonzero value of its factor at zero. The Thom class for its
section with this trivialization is the supported first Chern
class used for incidence. For the lines tensored with position
lines use the fixed zero section on the latter and additivity
of first Chern classes, with the same trivializations on
detached factors. Thus the excess contributes exactly the
displayed product. This calculation uses the usual excess
formula directly from the Thom class of a subbundle and the
Euler class of the quotient.

In the divisible subbundle the additional $l$ equations from
$w^lR$ set the first $l$ coefficients of the regular free
tail $u$ to zero. They cancel the corresponding smooth
directions by purity, on arbitrary classes. The remaining
trace is the translation on $Y$, including the same divided
multiplicity. This proves \eqref{gcap:euler}. In particular
record translations and the $Q^\alpha$ translations pass unchanged.
After projection onto the center summands on $Y$ the map extends
to the localization above, since there $J'$ is invertible and
$U$ maps to $(J')^2$ at $\lambda=0$. Work first at finite $z$
and parameter order, where invertibility follows from the
vertical constant term, and then take the limits.

\subsection{Returning to marked parameters}
We justify using the marked connection for the output even if
higher loss terms of $b'$ differ from those of the principal
graph. Here is the required argument on the collision diagrams.
Keep rotation in the argument and keep the reservation records
independent. A boundary system with classical restriction at
zero loss can be joined by a path to a principal system with
insertions $v_\mu(z)$ at nonzero refined labels $\mu$.
Their coefficients are regular in $z$. We explain this statement
since imposing a cap on a graph closure need not commute with
taking that closure.

Induct on total pole loss $e$, which includes the reserved
losses. Given a comparison below $e$, compare the two extensions
through $e$ in the homotopy fiber over the lower system.
Translation by one extension gives the linear complex of
differences on exact loss $e$. Indeed localization gives that
fiber on every open of each flag, and two changed factors in a
separated product have total loss at least $2e$. A single
changed factor has all others classical. On iterating the prescribed products the choice of a final changed
factor determines its containing factors at preceding vertices.
This checks the linear face equations. The homotopies on flags
starting with one block are arbitrary relative cochains with those
faces. The weight-fiber comparison below computes this whole complex.
The linear complex is the sum over labels $\mu$
of weight $e$ of the classical pointed towers with a moving
root and with label shift $2c(\mu)$. To see this, give the
root a free position, insert $e$ coincident marks there and
apply the label translation. On any flag the reserved subset
must lie in the changed block. On a weight fiber the marks all
coincide at a single free position, and division by the common
factor with scalar $e!\binom{n'}e(n'-e)!/n'!=1$ is an inverse.
The free position contributes degree $-2$, equivariantly by
the Thom isomorphism of the position line. Induction on weight
proves the assertion on the towers.

Consequently a degree-zero difference class is a sum of
classical evaluations of degree $2-2c(\mu)$, with coefficients
in the Borel ring and the graded parameter algebra.
Adding them as insertions realizes precisely this difference,
since each new term has one such insertion and no other loss.
A path in the resulting common component of the fiber extends
the lower comparison. All steps stabilize at fixed weight.
The argument works separately in each record multidegree.
A path transports pointed cohomology and the incidence operators.
Indeed the endpoint maps from the interval diagram are
equivalences on weight fibers by contraction, and the supported
caps act on that same diagram. This proves the assertion with
all divisor and record caps retained.

In the resulting principal frame, calibration with the regular
coefficients $v_\mu(z)$ gives a marked parameter $s(z)$.
More explicitly, first perform the normalization with independent
formal insertion coefficients, then substitute $v_\mu(z)$ into
the resulting frame and the marked parameter. The frame stays
regular, and the pulled-back connection uses the chain rule
including all derivatives of $s(z)$. One sees this directly
by separating the labels for the substituted insertions.
On merging, each substituted label contributes its own
multiplicity to each divisor or record cap. Thus the matrix
for a logarithmic base derivation $D$ of divisor class $b$ is
$C_b+C_{Ds(z)}$, and for variation of an insertion coefficient
it is $C_{\partial s(z)}$. These are the identities of
Section~\ref{intrinsic}, with the record derivatives subtracted
from the divisors to keep the raw parameters fixed. For ordinary
derivatives give a new record of the same type coefficient
$\epsilon$ with $\epsilon^2=0$, then merge and extract the linear
term. Equivalently keep separate record variables and apply the
logarithmic identity before canceling that variable. The
transform \eqref{gcap:euler} respects this procedure since the
reservations have $a=0$. In particular it intertwines the
operators in all raw parameter directions, including odd
directions by graded polarization.

Set $s=s(0)$. Parallel identification along
$s+u(s(z)-s)$, $0\le u\le1$, has regular coefficients since
the tangent of this segment is divisible by $z$. It is computed
by formal integration in $u$ at positive refined loss.
Flatness gives the same identification for every pulled-back
operator. Thus $T$ takes values in the marked connection of $Y$
at $s$, with \eqref{gcap:euler} interpreted in that frame.
All comparisons are homogeneous. When suppressing reservations
one retains their separate parameter multiplicities throughout,
as in Lemma~\ref{refined}.

\subsection{Vertical normalization of the restriction}
At projected degree and insertion order zero the comparison
of boundary systems just made can be chosen to have zero
insertions and to be the classical comparison off the exceptional
divisor. Indeed at positive loss $d$ a vertical principal graph
on the auxiliary space can only have that loss over $t=0$
and $Z$. On the cap slice this means that the residual center
is in $F$. The vertical principal graph on $Y$ has the same
support property. Compare the two systems as above with the
prescribed identification off this support. The one changed
block in the linear difference tower now has its residual
center in $F$. This is closed at the distinguished site since
vertical increments project to points. Monic division gives
the classical pointed tower with supports in $F$, as in
Lemma~\ref{support}. The possible difference lies in
\[
                        H_F^{2-2md}(Y)[[z]]
\]
with the $z$ weights included in the indicated total degree.
It is zero by purity for every $d\ge1$, also for $m=1$.
Thus the relative paths exist. For all other coefficients
extend these choices by the same loss induction, keeping the
projected-degree-zero, insertion-order-zero part fixed.

Let $j_W:E\to W$ and $p_W:E\to Z$ be inclusion and projection,
and write
\[
 e_i(u)=(j_W)_*(\xi_W^i p_W^*u),\quad
 x_i(u)=j_*(\xi^i p^*u),\qquad
 \xi_W=c_1(\OO_E(1)).
\]
At $\lambda=0$ on the vertical evaluation columns the transform
is given by
\begin{equation}\label{gcap:columns}
 \begin{aligned}
   T(\pi^*v)&=\pi^*v, &
   T(e_i(u))&=x_i(u) &&(0\le i<m),\\
   T(e_m(u))&=x_m(u)-q x_0(u).
 \end{aligned}
\end{equation}
Here $x_m$ denotes the indicated classical Gysin expression.
To verify the first column keep the external $X$ record in
the graph of projection and use supports as in
Lemma~\ref{support}. Both sides are supported on the graph
of $Y\to X$, of codimension $\dim X$ in $Y\times X$.
They agree at zero loss by restriction to $S$. No coefficient
of $q^d$, $d>0$, can contribute since its degree is below
twice this codimension. For $e_0$ keep the external $Z$
record of the correspondence $E\to Z$.
Its restriction to $S$ is $F\to Z$ with multiplicity one by
transversality to $E$. Both terms are supported on this graph
in $Y\times Z$, of codimension $1+\dim Z$. Again positive
loss is excluded by purity. These support calculations apply
after transport along the path since detached factors do not
change the external record and vertical trees preserve the
projection to $X$. The vertical marked $Y$ frame is the raw
evaluation frame by Proposition~\ref{vert} in the version for $B'$
verified in Section~\ref{sect:wv}. On $W$ one has
$J e_i(u)=e_i(bu)+e_{i+1}(u)$ for $i<m$ at $\lambda=0$.
On $Y$ the same formula for $J'$ has the additional term
$-q x_0(u)$ when $i=m-1$, by the one-pole calculation.
Equation~\eqref{gcap:euler} now gives all of
\eqref{gcap:columns}.

\section{Localization and the normal directions}\label{sec:fixed}

\subsection{Localization on the finite factors}\label{sec:chart}

We use $T=\C^\times$ for a target action, $\lambda$ for the first
Chern class of its weight-one representation, and $u=\lambda^{-1}$.
We keep source rotation separate. A fixed loop below is fixed under
the target action alone. In particular its source need not be constant.

\begin{lemma}[Fixed diagrams]\label{lem:chart}
Let $U$ be smooth affine with a $T$-action and fixed scheme $Z^o$.
Assume that its coordinate ring has homogeneous generators of
weights $0,1,-1$. Use such an embedding for the initial pole
bounds, imposing any additional bounds by finite remainders.
Suppose that on $Z^o$ the moving tangent bundle is
\[
          V_+(1)\oplus V_-(-1)
\]
and that $V_\pm$ extend to bundles on a smooth projective
compactification $Z$. Here $(j)$ means target weight $j$.
Consider bounded collision diagrams of $U$, including restrictions
to retained invariant loci, with the finite curve labels as in
\cite[\S3]{L}. Take target equivariant chains, and localize at
$\lambda$ on the finite stages, keeping a finite Borel base for
source rotation. The following rules hold.
\begin{enumerate}
\item On each chart the inverse of proper trace from the fixed
finite factor computes localization. The comparison between charts
on the fixed diagram uses only the moving Laurent module
$\Gamma(\gamma^*V_+)\oplus\Gamma(\gamma^*V_-)$ on the punctured
source of the fixed loop $\gamma$, with its indicated weights.
In particular two affine models with the same fixed diagram and
these same bundles have the same comparisons, after accounting for
their index shifts.
\item Suppose that the fixed diagram carries labels $\beta$ for
$Z$, with the specialization rule of \cite[\S3]{L}. One may
also use the lattices of $\det V_\pm$ with the corresponding
transport rule. There is a model of the localized fixed diagram
over $\C[[u]]$ whose reduction modulo $u$ is the ordinary normalized
diagram for $Z$. More precisely, in the inverse-trace coordinates
multiply by
\begin{equation}\label{eq:chart-scale}
       \lambda^{d_++c_1(V_+)\cdot\beta}
       (-\lambda)^{d_-+c_1(V_-)\cdot\beta}.
\end{equation}
Here $d_\pm$ are the relative dimensions of the regular arc lattices
with respect to the omitted tangent lattices. The exponents add over
sites. For lattice coefficients replace the two Chern numbers by
the corresponding shifts in arc coordinates. A translation adding
$\beta$ therefore acquires the scalar
$\lambda^{c_1(V_+)\cdot\beta}(-\lambda)^{c_1(V_-)\cdot\beta}$.
The assertion concerns the diagrams and their identifications.
A specified system of classes on them must separately be checked
to be regular in these coordinates.
\end{enumerate}
These comparisons respect separated products, restrictions, closed
traces with the same omitted directions, and caps pulled back from
retained data. They hold over the position base and on flags.
\end{lemma}

\begin{proof}
We give the chart construction, since target localization on a
single, arbitrarily chosen finite factor would require an action
which that factor might not have.

\emph{Homogeneous factors.}
Use the indicated homogeneous affine embedding. As in \cite[\S7]{LM},
one can first take a common larger bound in the monic parameter
$h$ of the whole configuration, allowing finite remainders to
impose the specified bounds afterwards. The algebra of the source
is free of finite rank over the series ring in $h$. The polynomial
first-order retraction in the Newton construction there can be
chosen homogeneous. Indeed the splitting modulo the square of
the ideal exists by smoothness. The choices form an affine space
under derivations into the conormal module, and one can take the
degree-preserving part of a splitting. The discrepancy on products
is linear in this adjustment because the ideal is square-zero.
Lift the resulting coordinate functions homogeneously. All the
iterations, coefficient cuts and approximate centers are then
equivariant.

We supply the equivariant lattice required in Step~2 of the proof
of \cite[Theorem~7.1]{LM}. At a fixed finite approximation with
graded coordinate ring $R$, the Laurent tangent module is
$M=P R((h))^a$ for a homogeneous idempotent $P$, with weights on
the coordinates understood. Write $\Pi$ for the nonnegative
coefficient projection. The continuous homogeneous operator
$D=P\Pi P$ on $M$ satisfies
\[
             D^2-D=-P(1-\Pi)P\Pi P .
\]
The right hand side factors as $AB$ through a finite free graded
module. Indeed $(1-\Pi)P\Pi$ has image in the finite interval of
negative powers allowed by the lower bound on $P$. If $g$ is the
characteristic polynomial of $BA$, then
\[
                   (D^2-D)g(D^2-D)=0 .
\]
The coefficients of $g$ are invariant. Over a Nisnevich cover
of $\operatorname{Spec}R^T$ separate the polynomial
$t(t-1)g(t^2-t)$ into two coprime monic factors grouping the
root $1$ and the root $0$ separately. At each residue field
take all copies of the factor $t-1$ on one side and the rest
on the other. This coprime factorization lifts over the
henselization and descends to an \'etale neighborhood. One can
use a finite cover by the Noetherian splitting filtration.
The quotient ring is of finite type, as is also seen by taking
the weight-zero monomials of a finite homogeneous presentation.
Pull this cover back to $\operatorname{Spec}R$. The Chinese
remainder projection $E$ onto the first part is an equivariant
idempotent polynomial in $D$. Its difference from $D$ is a
multiple of $D(D-1)$, so it factors continuously through a finite
free module.

Thus $L=E M$ is bounded above by a Laurent lattice and contains
all sufficiently deep vectors of $M$. Indeed $D$ acts as the
identity on deep vectors, and $P\Pi$ has a uniform lower bound.
The complementary image is discrete and projective. To see
projectivity, use $(1-E)P$ as a retraction onto that image.
It kills a deep tail and therefore factors through a free
direct sum of coefficient modules. Similarly $EP$ retracts a
sufficiently large product lattice onto $L$. These split
descriptions commute with completed change of coefficients.

Here is a way to ensure product coordinates of homogeneous weights
without a freeness assumption on a graded projective. Adjoin an
independent regular arc with values in the ambient representation
on the formal source, enlarging the representation by direct sums
if necessary. This harmless stabilization has a canonical regular
lattice. On any original product chart its entire arc factor is
omitted, so smooth normalization gives the original relative
complex. This assertion holds over each finite Borel base by local
trivialization and the complex orientation. The arc factors take
products on separation and use the same completed source on
diagonals. Write $J$ for the new product lattice. It is a countable
product of copies of the finite ambient representation over $R$,
and $L$ is a continuous equivariant summand of such a product by
the preceding retraction. Partitioning the copies into countably
many infinite lists, splitting off $L$ in each list and reindexing
the $L$ factors gives $L\oplus J\simeq J$. The product identification
and its inverse are continuous. In the rest of the finite-factor
construction the extra arc is a free variable. In particular it
can be kept in the tangent parametrization, with no nonlinear
correction in that variable. Scaling the small lattice simply
retains finitely many more coefficients of the extra arc.

The remaining steps of \cite[Theorem~7.1]{LM} now give product
charts with homogeneous tail coordinates. The intertwiner of the
two tangent idempotents, contraction iteration and coefficient
matching all preserve the grading. Each finite list of equations
uses finitely many coordinates from the product. One retains
those coordinates and, for an invariant condition, its homogeneous
equations. The same procedure gives common refinements by
retaining the pullbacks of generators of all requested factors.
The comparison morphisms are smooth by the product lifting
argument of \cite[\S3]{LM}. On overlaps apply the same argument
to the finitely presented \'etale equations and the pulled-back
charts. In more detail, a graded finitely presented algebra over
a product chart has finitely many homogeneous generators and
relations, using only a finite part of the tail in their
coefficients. This presents the overlap with the other variables
free. For a finite string of maps one enlarges the chosen factors
backwards along the string. This gives the filtered refinements
used in descent. Source rotation can be treated over trivializations
of its finite Borel base. Its changes of coordinates commute with
$T$, so the same comparisons apply there.

\emph{Localizing a refinement.}
Taking fixed points of an equivariant product chart retains its
fixed factor and weight-zero tail. These charts cover the fixed
loops since a connected torus fixes the discrete fibers of an
equivariant \'etale map over a fixed point. A loop is fixed
precisely when it factors through $Z^o$, by the homogeneous
coordinate equations. The label diagrams are pulled back to
these charts with their given topology. At each finite factor
the complement of the fixed part becomes acyclic after target
localization. For example cover the complement in an equivariant
affine embedding by the nonvanishing loci of coordinates of
nonzero weight. On each such locus a nonzero multiple of
$\lambda$ vanishes by the equivariant trivialization of the
corresponding line, and the same holds after pulling back the
labels or restricting supports. Finite descent and the
closed--open triangle prove the assertion. This uses target
equivariant cohomology before inversion, as opposed to inverting
a nilpotent class on a finite target Borel base.

Let $v:P'\to P$ be a smooth comparison. Put $i:P^T\to P$,
$i':(P')^T\to P'$ and $v_0=v|_{(P')^T}$. On the fixed charts
the formula is
\begin{equation}\label{eq:chart-refine}
       (i'_*)^{-1}v^* i_*=
       e_T\big((T_v|_{(P')^T})_{\rm mov}\big)^{-1}v_0^* ,
\end{equation}
where smooth pullbacks include the dimension shifts.
In fact base change first puts the left side over $P^T$.
There the morphism is smooth with trivial action on the base.
Its fixed locus is relatively smooth with normal bundle the
moving tangent bundle, as one sees in relative homogeneous
\'etale coordinates along the fixed locus. Apply the Thom
self-intersection formula there. This proof requires no smoothness
of $P$ itself.

\emph{Comparing omitted directions.}
On a fixed chart let $L_\pm$ denote the two moving parts of the
tangent to the omitted product. These are lattices in the Laurent
modules of $V_\pm$, including the free stabilized directions
with their regular reference lattices. This follows either by
differentiating the small-lattice construction or by the
coefficient-residue description of \cite[\S8]{LM}. In that
description the coefficient differentials surject onto the free
relative cotangent of the omitted product. Dualizing gives a
split inclusion of its tangent, with discrete projective quotient
and uniform Laurent bounds. Taking weight parts preserves the
splitting on the fixed chart. Under a refinement the new lattice
$L'$ is contained in the old $L$, and $L/L'$ is the pullback of
the moving tangent in \eqref{eq:chart-refine}, by the relative
tangent sequence. Here and below $L=L_+\oplus L_-$.

For two models work over a common refinement of the fixed charts.
One can stabilize both by the same extra arcs. Choose a
coprojective lattice $K$ contained in both $L$ and $L'$, for
instance $h^aL$ for $a$ sufficiently large. Then $L/K$ and
$L'/K$ are finite projective as summands of the discrete
projective quotient by $K$, finite by the lattice bounds.
These finite bundles descend to a further finite factor by
finite presentation. The change of inverse-trace coordinates
from $L$ to $L'$ is
\begin{equation}\label{eq:chart-ratio}
                    \frac{e_T(L'/K)}{e_T(L/K)} .
\end{equation}
Indeed this extends \eqref{eq:chart-refine}, and shrinking $K$
cancels a common factor. It gives transitive comparisons by
choosing one lower lattice for a whole finite diagram. For transport by an identification of the Laurent
modules use the transported source lattice and the target lattice
in \eqref{eq:chart-ratio}. In particular multiplication by powers
of a local parameter is allowed on the punctured source with a
distinguished mark. If such a map intertwines two actions via a
change of torus variables, first pull the characters back by this
change. The auxiliary arcs with their regular reference have
ratio one when entirely omitted.

For clarity, the Euler formulas can be used before passing to
cohomology. Use the Thom arrow of the zero section followed by
restriction to that section, and invert this composite after
localization. In the proof of \eqref{eq:chart-refine} the same
arrow occurs after smooth base change. For a flag of subbundles
one takes the product Thom arrow for the quotients in the flag.
Splitting the flag identifies this with the arrow for the whole
bundle, by the exterior product of complex orientations.
The choices of smooth splittings form a contractible affine
space and can be extended over simplices relative to the faces,
using partitions of unity. In this description all comparisons
for a finite family of lower lattices are obtained on a common
smaller lattice. This gives compatibility with the faces of
the refinement and separation diagrams. Equivalently these
are the multiplicative Thom identifications for exact sequences
of complex bundles. Closed traces can be computed with the
same omitted variables on both sides, by retaining the equations
of the inclusion. The comparison then follows from functoriality
of proper trace and the projection formula. Products use direct
sums of the omitted lattices. These arguments apply with the
position and support restrictions retained throughout.

\emph{The leading term.}
At a field point let $G_\pm$ be the regular lattices given by
extending the loop to arcs in $Z$, with the auxiliary arc
summands included. Define
\[
       d_\pm=[G_\pm:L_\pm],\qquad
       [G:L]=\dim G/(G\cap L)-\dim L/(G\cap L).
\]
The two corrected integers in \eqref{eq:chart-scale} are
locally constant on the indicated labelled charts. We recall
the index argument of \cite[\S3.3]{L} in this form. On a trait,
use the monic parameter $h$ and a basis for the restriction of
scalars of the punctured module over $R[[h]][1/h]$, with $R$
the complete discrete valuation ring. This localized regular
factorial ring of dimension one is a principal ideal domain.
The relative rank of $L_\pm$ against the standard lattice in
that basis is constant by cutting by a common deep free lattice
and using projectivity of the finite quotient. The change in the
relative rank contributed by $G_\pm$ is the change of the order
of the basis determinant in the regular norm lattice of
$\det V_\pm$, with the determinant of the free source algebra
removed. The monomial basis of the source trivializes that last
factor. By the cluster formula of \cite[\S3.2]{L} the change is
$-c_1(V_\pm)\cdot\beta_{\rm inc}$ for the curve increment
$\beta_{\rm inc}$. This proves the cancellation on traits.
Constructibility follows on the finite exact-contact strata by
retaining the jets for the two lattice cuts. The curve test gives
local constancy. The same proof works with the two determinant
lattice labels. A refinement adds the ranks of the respective
moving quotients to the two exponents.

After \eqref{eq:chart-scale} every Euler factor in
\eqref{eq:chart-ratio} is therefore replaced by its reduced
factor
\[
       \frac{e_T(E(\epsilon))}{(\epsilon\lambda)^{\rk E}}
                  =\sum_{k\ge0} c_k(E)(\epsilon u)^k,
                  \qquad \epsilon=\pm1 .
\]
This and its inverse are regular at $u=0$ with constant term one.
For coherence one may take the universal Chern classes on
classifying spaces of complex bundles for these normalized Euler
maps. In a splitting into weight parts the
degree-zero term is the unit orientation, and the terms with
positive Chern index all carry a positive power of $u$, also on
families of splittings. Thus the reduction of the descent data
is ordinary smooth fixed pullback. To verify the remaining normalization on the fixed diagram,
observe that on an exact-contact chart the omitted moving
codimension is $d_++d_-$, and for a
label in $Z$ the ambient tangent degree exceeds the fixed
tangent degree by $(c_1(V_+)+c_1(V_-))\cdot\beta$. This accounts
for the full index difference when the ambient contacts are the
restrictions of the same transverse boundary components. More
generally one keeps any separately specified index shifts.
On the locus of regular arcs with no loss the comparison on
smooth charts has leading term ordinary restriction by
self-intersection. All statements are coefficientwise on finite
diagrams and then apply to their completed towers.
\end{proof}

\subsection{The middle fixed component}\label{sec:middlefixed}

Inverting the target parameter at a finite weight and taking a pole
tower need not commute. We use only the map \emph{from} a completed
equivariant theory to the tower of localized diagrams.

Write $b=c_1(B|_Z)$ and put
\[
 V_+=B|_Z,\qquad V_-=N_{Z/X}\otimes B^{-1}|_Z,\qquad
 \chi=c_1(V_+)+c_1(V_-)=\rho-mb.
\]
The target weights are $1,-1$, respectively. In this subsection
alone put $u=\lambda^{-1}$. Our coefficient rings allow Laurent
series in $u$, regular in $z$ at each $u$-power. We will identify
any extra exponential factors before using this convention.

\begin{proposition}\label{prop:middlefixed}
Suppose $\dim Z>0$.
Use the master open obtained by removing $X_\infty,Y_0$ and the
pullback of $H$. In the infinity-load-zero diagrams set the
exceptional variable $y$ equal to zero and use the raw insertions
$\theta$ with reservations of zero $Y_0$ and $X_\infty$ degrees.
Let $\iota:Z\to W$ denote the middle fixed component.
There is a regular horizontal row from the equivariant pointed
theory in the evaluation frame to the big theory of $(Z,H|_Z)$
in the projected base and insertion directions, with coefficients
\begin{equation}\label{eq:zsub}
 Q_Z^\beta=Q^{i_*\beta}\lambda^{-b\cdot\beta}
                 (-\lambda)^{(rb-\rho)\cdot\beta}.
\end{equation}
At $Q=0$ the target primary parameter and the row are
\[
       \iota^*\theta+h(u),\qquad K(u,z)\iota^*,
\]
respectively, with $h$ and $K$ given in \eqref{eq:zinitial} below.
In particular the row is surjective if the source columns restrict
onto $H(Z)$ over the Laurent field. All corrections are homogeneous.
The initial cup operators have coefficients polynomial in Chern
classes in each order of $u$.
\end{proposition}

We prove this using a second compactification over $Z$. This step
retains independent curve labels on $Z$ even if the normal
determinant has no numerical extension to $X$.

\subsubsection*{An auxiliary tower over the fixed component}
Let $S$ be a smooth projective variety, $A$ a very ample boundary
with simple normal crossings support, $S^o$ its complement.
Consider bundles $E_+,E_-$ on $S$ of target weights $1,-1$.
Allow either to have rank zero. Write
\[
 P=\PP_S(\OO\oplus E_+\oplus E_-),\qquad
 P^o=\operatorname{Tot}_{S^o}(E_+\oplus E_-).
\]
Use the hyperplane at infinity $D_\infty$ and the inverse image of
$A$ as boundary. The polarization can be $D_\infty+kA$ for large
$k$. Increasing the common multiplicity of $A$ only reindexes the
fixed diagram. Indeed all geometric weights of a nonempty site there are
multiples of $k$. A record of size $l$ on $S$ is taken with
size $kl$ in this comparison. In unordered notation the monic pole polynomial
is a $k$th power, and taking its monic root on this locus is
algebraic by coefficient recursion. The coordinate maps in both
directions are polynomial on $S^o$. The remainder conditions for
the bounds agree on the reduced loci by the contact formula, with
common smooth refinements by \cite[\S2]{L}. The unordered classes
have multiplicity one on transverse contacts by the ordering
trace of \cite[\S5.1]{L}. The same argument for the reserved roots
gives the identity with the divided normalization on ordered
diagrams. In particular no factor $k$ occurs for the incidence
of a single boundary component with its original multiplicity.

Localize as in Lemma~\ref{lem:chart}. In the fixed diagrams the
punctured loops take values in $S^o$, and the extended arcs in $S$.
Their $D_\infty$ contact is zero. Keep the part of the principal
system with zero $D_\infty$ load. Each load is nonnegative on the
principal graph by specialization from its dense part, so this is
a separated prescription. The labels in this part are exactly the
classes of $S$ lifted by the zero section. Indeed the projection
and the $D_\infty$ degree determine a numerical class on $P$, and
every effective class on $S$ has such a lift. This description
also works with insertions lifted by the zero section. On fixed
factors one retains these labels at every site. The locus is
closed since fixed collision increments have zero fiber degree.
Use the same restriction for the pointed graph and its translates.

In the coordinates \eqref{eq:chart-scale} call the resulting fixed
diagrams over $\C[[u]]$ the twisted diagrams. They carry the
variables $Q_S^\beta$ of $S$ with their ordinary grading. Thus the
comparison with the auxiliary ambient diagram uses
\begin{equation}\label{eq:zcoef}
    Q_P^{0_*\beta}\longmapsto
       \lambda^{c_1(E_+)\cdot\beta}
       (-\lambda)^{c_1(E_-)\cdot\beta} Q_S^\beta ,
\end{equation}
where $0_*$ is the zero-section lift. Primary insertions may use
independent tags carrying no geometric degree in either bundle.
They have a positive reservation as in Section~\ref{tagged}.

On the open of zero geometric loss there is a canonical further
identification with the ordinary diagrams. There the regular arc
lattices $G_\pm$ vary in families. Use them as reference instead
of the omitted lattices in \eqref{eq:chart-ratio}, with the
reduced Euler factors. This identification reduces to the identity
modulo $u$. It takes the localized principal class to the ordinary
principal class. In fact on this smooth open the moving directions
are the jets of $E_+\oplus E_-$ on the extended arcs, with no
moving contact equations. Their inverse Euler class is exactly
canceled by changing to the regular reference. The free-position
calculation works also with prescribed primary evaluations and
with their records. Thus at geometric degree zero, for raw insertions
pulled back from $S$, the evaluation and incidence are the ordinary
ones.

\subsubsection*{Lifting a family over the power series ring}
Use ordinary primary variables $t$ realized first by a positive
reservation. Filter by total loss including reservations. At a
given positive loss $e$ suppose the system fixed below $e$. The
complex of differences of two extensions has one summand for each
possible label $\mu$ of loss $e$, with the classical pointed complex
translated by that label and by a free position. Its cohomology is
\begin{equation}\label{eq:zdiff}
   \bigoplus_{d(\mu)=e}
       H(S)[z][[u]][2-2c(\mu)] .
\end{equation}
Graded sums and Borel limits have the conventions of
Section~\ref{positive}. Over the Laurent field invert $u$
coefficientwise. Over the punctured position line the formula
has $H(S)$ in place of $H(S)[z]$.

Here is the verification, including the obstruction version. On
the diagrams for loss at most $e$ the fiber of restriction to
loss below $e$ is given by closed trace from loss $e$.
In a prescribed product on a flag beginning with a proper separation,
expand in the differences. Two changed factors have total loss at
least $2e$. A surviving changed factor has loss $e$ and all its
partners have loss zero. Thus the linear prescription is the sum
over one changed \emph{initial} block. On a face obtained by
applying the prescription again to that block, sum over its
changed subblock. For iterated products down to the final partition
the final choice determines the preceding ones. This verifies
composition on the prescribed faces. A form on a flag beginning with
one block, including such a form inside a changed block, is an
arbitrary relative cochain subject to its face equations. We impose
no decomposition of that form by final blocks. Extension is affine
linear over the resulting complex of fibers, including these
cochains. Concretely in the
model by forms on flags take graded lifts of the known terms and
homotopies. Use degreewise surjective restriction models.
On each new flag lift its value downstairs first, then correct
the face discrepancy by extending boundary forms in the kernel
of restriction. This gives all lifts on the one-block flags,
the other flags being prescribed by products. The differential
defect is a degree-one cocycle in
the linear complex since every product containing two differences
vanishes. Adding a degree-zero cochain changes this defect by its
differential. This gives the obstruction in $H^1$, and when it
vanishes the components of choices relative to the lower system
are a torsor under $H^0$.

To compute the linear complex move a distinguished evaluation to
$y$, add $e$ reserved marks at $y$ and the label $\mu$, and take
the closed trace with factor $e!$ summed over the choices of marks.
Use the zero-loss identification after removing the label.
This is a map of the linear diagrams since all reserved marks must
be in the varied block. On the successive weight fibers all marks
are at the same moving point and monic division inverts this map,
with scalar $e!\binom Ne(N-e)!/N!=1$. Motion contributes the shift
by two. The completed classical calculation of \cite[\S7]{L} now
gives \eqref{eq:zdiff}. On the punctured line the motion map uses
the pointed tower on the source with the point $0$ omitted, based
at $y\ne0$. Its comparison with the full pointed tower is an
equivalence by the same weight-fiber argument. The Borel space of
the punctured weight-one line is contractible. This proves the
assertion there as well. These calculations work over previously
adjoined coefficient fields and with refined labels and tags.

For clarity, form the integral version by taking successive
quotients by $u^k$. On exact loss the regular-reference identification
computes the linear complex over these quotients with surjective
cohomology transitions. In the tower formed by localizing first at
each weight, the same motion map computes the linear complex with
Laurent coefficients. At fixed loss the classical pointed tower
stabilizes degree by degree by the contact length bound in
\cite[\S7]{L}. For a fixed total degree the negative powers of $u$
in its cohomology are uniformly bounded since the unshifted classical
complexes have no negative cohomology and $|u|=-2$. The positive
powers are handled by the product over their coefficients.
Consequently the map on the obstruction group from the integral to
the localized calculation is injective.

We obtain a family $b_E(t)$ on the twisted diagrams over $\C[[u]]$
with the following properties.
\begin{enumerate}
\item On geometric degree zero it is the ordinary family with
raw parameter $t$ in the regular reference.
\item Modulo $u$ it is the ordinary principal system of $S$ with
this same parameter.
\item In the tower of localized diagrams it is joined by a path
to the localization of an auxiliary principal system on $P$ with
possibly $z$-dependent insertions.
\end{enumerate}
Indeed begin on geometric degree zero and use classes pulled back
from $S$. Induct on total loss relative to the path already chosen.
The localized system extends at the next loss, so the integral
obstruction vanishes by \eqref{eq:zdiff}. An integral lift can be
adjusted to the specified reduction since the degree-zero group
surjects onto its reduction modulo $u$. Now compare this lift to
the localized lift. Every difference class in \eqref{eq:zdiff}
over the Laurent field is realized by a new auxiliary insertion.
Use a pullback from $S$ multiplied by the inverse of the scalar
in \eqref{eq:zcoef}. At this loss only its single free evaluation
on the open classical graph contributes. Thus the path extends
with its previous restriction. All steps keep the homogeneity
in the tags separately. Equivalently polarize each monomial using
square-zero variables before merging. Passing to the limits gives
the three assertions. This avoids any global trivialization of the
reduced Euler factors at positive loss.

A path gives an equivalence of pointed diagrams by taking polynomial
forms on the interval with the same interval variable on every
block. The endpoint maps are equivalences on weight fibers, which
are independent of the detached system. This argument also applies
to a path given only off the origin, because the detached blocks
of a pointed diagram avoid the origin. All supported incidence
caps commute with these equivalences by the projection formula.

We shall use the following consequence. Any two such localized
systems agreeing classically admit a comparison on the punctured
line after adjusting the raw parameter of the second, provided
that parameter varies in all classical directions. At loss $e$
the required adjustment is just the class in the punctured version
of \eqref{eq:zdiff}. It has no $z$ dependence. For a substitution
containing a new geometric monomial or a product of tags, do this on the auxiliary
principal representatives over the Laurent field. Replace the
distinguished tag of the varied insertion by the new label
with its reserved set. To implement this on the tower, take each
positive monomial as a separate tag before the construction above.
Merge by addition of labels and sum over the reserved subsets.
All the motion maps commute with these operations on each flag.
The choices can be made multilinearly on ordered inputs and then
symmetrized. Alternatively, at every order perform the construction
with a single tag of weight one for each formal coefficient,
then enlarge its reservation at the same site by the extra common
roots. On a flag the new roots belong to the same final block.
For the normalized trace the scalar on weight fibers is again one.
These are the separate-label and merging operations of
Lemma~\ref{refined}. One takes positive reservation weights before
removing the auxiliary powers. In particular this comparison gives
a formal change of primary parameter with identity linear term
at zero geometric degree if the families there are identical.

\subsubsection*{Coefficient limits and substitutions in the lifting argument}

We give more detail on two points concerning the lifting
argument. The same constructions will be used for one and for
two auxiliary torus parameters. In the latter case take
\[
       R=\C[[u,v]],\qquad F=\C((u))((v)),
\]
and omit $v$ in the former case. The integral diagrams use
successive quotients by powers of the maximal ideal of $R$.
The localized diagrams use $F$ at finite weight and finite
rotation base. All target characters that have to be inverted
are units in $F$, including mixed characters in the two-torus
case. In fact a character is $a/u+b/v$, and for $b\ne0$ its
inverse is the $v$-adic expansion of $v/(b+av/u)$. Only pure
characters occur in the moving tangent of the fixed component.
For the omitted auxiliary arcs in the chart proof one can
likewise use only the pure characters. Indeed the affine
bundle over $S^o$ has a coordinate algebra generated over its
base by the dual summands in symmetric degree one. Use those
generators for the first bound and impose any further embedding
equations by finite remainders. The affine blowup chart over
the complement of $H$ is generated over its base by the
fiber coordinate and the ideal divided by that coordinate,
interpreted in local frames of $B$. Finite module generators
on the affine base again have weights $1,-1$.
Thus the reduced Euler comparisons themselves are over $R$.
For a sum of moving bundles one may use separate lower lattices
in the distinct weight spaces. Setting $v=0$ then deletes the
reduced Euler factors of the new summand on every refinement
and every flag. This identifies the reduction with the previously
chosen one-parameter diagrams, also on the regular reference at
exact loss.

Here are details about obstruction groups. Keep the rotation base
$\PP^l$ fixed first. For either linear complex at exact loss
(pointed columns, or unpointed variations) remove the common
factor as above. The regular arc reference identifies the
resulting complexes with the ordinary classical ones tensored
with the coefficient module, including the indicated shifts.
At bounded weight the ordinary complexes have finite dimensional
cohomology. The maps into any fixed weight truncation therefore
have stationary images. Tensoring with $F$ over $\C$ takes those
images to the stationary images for the localized complexes.
The statement also holds for every finite quotient of $R$.
For a fixed ordinary degree the images are computed by the
stable classical group by the contact bound. The completed
classical group at this Borel stage is supported in a finite
interval of ordinary degrees, so a single sufficiently high
weight detects all of it. At each smaller fixed weight no other
ordinary degrees can persist in the images. There are only
finitely many degrees at that weight and each outside the
indicated interval has eventually zero image. This proves that
the inverse limits here give the ordinary classical group
tensored with $F$, respectively with the finite quotient of
$R$, and that there is no derived-limit correction. It is not
necessary to move the field extension through an infinite
product of coefficient modules.

The transitions on the resulting groups for the integral
quotients are surjective. The transitions in $l$ on the full
position line truncate the powers of $z$. For the punctured
position line the finite base carries the extra cohomology of
$\C^{l+1}\setminus0$, with the top class killed by transition
from a higher base. In both cases the stable images give the
asserted limits. Thus the comparison of the integral obstruction
group with the localized one is injective. This follows at
each $l$ from $R\hookrightarrow F$, using the integral limit
first. The corresponding group of difference classes surjects
onto its reduction at $v=0$, or at $u=0$ in the one-parameter
case. These assertions concern cohomology of the linear
complexes. More explicitly, for a cocycle obstruction whose
reduction already has a specified primitive, first take any
integral primitive by injectivity. The discrepancy of its
reduction from the specified primitive is closed. Lift its
class by surjectivity and then lift a cochain for the remaining
exact discrepancy. The corrected primitive has precisely the
required reduction. This argument uses degreewise surjective
models of restriction, obtainable by the mapping path
construction. It works also for pointed columns. In particular
one can retain the full previously chosen family and frame when
adding the second torus.

For the use of $F$ in changes of frame and in shifts, work
at each finite rotation base, with the same base for all
the maps in a finite diagram. Coefficients of insertions can
be lifted one power of $z$ at a time. The preceding calculation
of the variation group is $H(S)$ tensored with the coefficient
ring and the truncated polynomial ring in $z$. Equivalently
use the inverse limit of the linear complexes in $l$ from the
outset. A compatible sequence of coefficients in that limit
means an element of $F[[z]]$. No uniform bound on the poles
of the different $z$-coefficients is imposed. Each shift of
an inverse character $v\mapsto v/(1-zv)$ acts continuously
at each such truncation. Vanishing of a prescribed polar
coefficient of an expression over $R$ can be checked over
$F$ by the coefficientwise injection. For solutions with
poles in $z$ one first uses the regular operators on the
rotation tower and then solves the Laurent equations. One
never inverts $z$ on a finite Borel base.

We also specify the parameter functoriality. A positive
reservation for a formal variable can have size one and
zero moving index. Use a finite set of distinct records for
the coefficient multilinear in a list of inputs, each with a
fresh square-zero scalar of the required parity. In the lifting
procedure use all subsets of the list and require a term for
a subset to carry exactly its records, each once. This is a
direct summand in the linear problem. Record multiplicities
add on every separated product. The classical motion maps and
the realization by one auxiliary insertion preserve this
summand. At a given loss one can choose linear lifts on the
tensor product of the input spaces, equivariant for relabelling
by finite averaging with the Koszul action. Indeed the
obstruction, the comparison of lifts and the conditions on
lower subsets at that step are affine linear. Use the same
choices for isomorphic lists. This gives compatible polarized
systems, paths and columns. Evaluation on equal even inputs
uses the divided convention, or equivalently the exponential
generating series of the multilinear maps. This construction
does not require division by an odd parameter.

To see the chain rule, let $J_i$ be the supported incidence
for a specified record $i$, and let $J_A$ denote total pole
incidence, using reservation sizes $a_i$. In the uncalibrated
variables the operator at fixed inputs is
$J_A-\sum_i a_iJ_i$. A coefficient with a new record of
square-zero input $\epsilon h$ gives, on taking its linear
part after merging, $z\partial_h+C_h$. Indeed a term without
the new record has zero supported cap, the new record at
the root contributes the Euler class $z$, and the Leibniz
term on the translated coefficients is the sum over the
choices of the differentiated input. The remaining contribution
is defined by capping the frame columns. The same reasoning
with two distinct records and the supported Thom product
proves commutation with the other operators, with the usual
graded sign after removing the scalars. These definitions
apply to the integral lifts, since the record operations
preserve their coefficients and the reduced Euler comparisons.

Finally consider substituting a series $F_0(Q,t)$ with no
constant monomial in the joint ideal into the raw inputs.
It suffices to do this after localization for the substitutions
which introduce projected labels. Expand multilinearly, assigning
to each old input one monomial $Q^\alpha$ times a product of
new records indexed by a set $I$. The new size of its
reservation is
\[
                  a'=A\cdot\alpha+\sum_{i\in I}a_i .
\]
Start with size one on the old input, so $a'\ge1$. Enlarge
its reservation by $a'-1$ roots at the same site and merge
its label with $\alpha$, retaining the new records. This is
a closed trace. Its site is retained by a pole before and
after the operation. On every separation flag all new roots
belong to that one block. At a site with other roots the sum
over assignments, the reservation factorials and the divided
factors cancel, just as for translation. In particular the
trace acts on root coefficients by the stated substitution.
For projected labels perform this operation on the unscaled
diagram after the numerical trace. If the adjusted size
involves a new external projected label, take that label
as an independent record up to this last trace.

On such a term the new pole polynomial differs by
$(w-y)^{a'-1}$ for an old record at $y$. Its total incidence
therefore adds $(a'-1)J_{\rm old}$ by supported additivity,
and the new records in $I$ each contribute the incidence of
this same position. After subtracting the new reservation
terms, the net change from the old fixed-input operator is
$(A\cdot\alpha)J_{\rm old}$. After summation this is exactly
the primary term for $D_A F_0$. Selecting one new record in
the same computation gives the term for $\partial_iF_0$.
This proves the pullback equations including the derivative
of the parameter map. It applies to a comparison path since
the closed traces, label changes and supported caps commute
with restriction to its endpoints.

\subsubsection*{The lattice of solutions and its shift}
Let $D_\xi$ act on $Q_S^\beta$ by $\xi\cdot\beta$, keeping $t$
fixed. The pointed tower has a free frame lifting the classical
one. Over the Laurent field, transport the localized evaluation
columns pulled back from $S$ along the path just constructed.
At each exact loss the usual translation computation identifies
the pointed grade with the classical tower times its label, in
the regular reference. The columns and their translates thus give
a frame. To lift integrally, the obstruction for a pointed column
at the next loss belongs to the shifted classical group without
the free-position shift. It injects into its Laurent version just
as in \eqref{eq:zdiff}. Over that field every lower column lifts
by the frame calculation. Choose the reduction modulo $u$ to be
the ordinary evaluation column at each step. The resulting integral
columns give the required frame by the same associated-graded
argument.

The supported caps give commuting operators $zD_A+C_A$ and
$z\partial_j+C_j$ with regular matrices in this frame. For the
latter use the incidence of a tag and then polarize, as in
Section~\ref{intrinsic}. This reasoning uses only the independent
tag count and the supported Thom comparisons, so applies also
to the lifted system. More explicitly, with one extra square-zero
variable take the coefficient linear in its tag after merging.
Its matrix part has zero reduction when this extra tag is absent.
The Leibniz term differentiates any change of frame. For a base
incidence subtract the tag degrees times their operators.
Equivalently these assertions can be checked on the transported
localized graphs and then on the integral columns, using the same
caps. For the latter verification, choose all variations and paths
with independent records and take the mixed coefficients before
merging.

Write $M_E(Q_S,t,u)$ for the solution in this frame of
\[
   zD_A M_E+L_A M_E=M_E C_A,\qquad
                      [Q_S^0]M_E=\exp(L_t/z).
\]
At geometric degree zero use the regular-reference evaluation
frame. The recursion inverts $z(A\cdot\beta)+\ad L_A$ and is
defined in Laurent series in $z$ with a finite principal part
at each monomial and $u$-power. Commutativity and uniqueness
give $z\partial_j M_E=M_E C_j$. We use the lattice of columns of
$M_E$ over the regular ring. It is independent of the lifted frame.
Modulo $u$ it is the ordinary lattice in the raw primary parameter.
Indeed normalization in \eqref{normal} changes the frame by a
regular matrix, and the displayed equation follows by subtracting
the tag operators. Here and below the normalization at geometric
degree zero includes the indicated primary exponential.

Put $c=c_1(E_+)+c_1(E_-)$, let $p_i,n_i$ be the Chern roots
of $E_+,E_-$, and define
\[
 u'=\frac{u}{1-zu},\quad d=-\log(1-zu),\qquad
 \sigma Q_S^\beta=Q_S^\beta e^{d(c\cdot\beta)},\quad
 \sigma u=u',\quad \sigma t=t .
\]
Define the cup operator
\begin{equation}\label{eq:zshift}
 S_E(u)=
    \prod_i(1+p_i u)
    \prod_j\frac{1-zu}{1-(z+n_j)u}.
\end{equation}
Then
\begin{equation}\label{eq:zregular}
                  M_E^{-1} S_E(u)\,\sigma M_E
             \quad\text{is regular in }z.
\end{equation}

\smallskip\noindent\emph{Compatibility lemma for the pointed shift.}
The change of moving Laurent modules at the root and the torus
action on loops away from the root give a single comparison
of the pointed diagrams, including the comparison homotopies
on all separation flags. In regular references its initial
operator, after scalar normalization, is \eqref{eq:zshift}.

\smallskip\noindent\emph{Proof of the lemma and of \eqref{eq:zregular}.}
Work at finite
weight and finite rotation base, with target localization as in
Lemma~\ref{lem:chart}. First use unscaled inverse-trace coordinates
on the auxiliary principal representatives. Pull the input character
back to $\lambda-z$. Indeed the output action of $(a,b)$, rotation
and target respectively, on $w f(w)$ of target weight one is
$w(b/a) f(w/a)$. Thus on weight $\epsilon$ the map
$g_\epsilon f=w^\epsilon f$ intertwines the two actions.
It is defined on the punctured source of a pointed chart,
since the monic parameter includes the distinguished site even
when its pole bound is zero. On a detached chart $w$ is already
a unit on the unpunctured completion. At zero we make no assertion about
preservation of ambient pole bounds. Chinese remainders restrict
this very same map to all the blocks of a separation.

We detail the chain comparison. For a smooth refinement $v:P'\to P$
in \eqref{eq:chart-refine} put $Y'=P'\times_P P^T$,
$s:Y'\to P^T$, and $k:(P')^T\to Y'$. Smooth base change reduces
the calculation to $s^*$ followed by inverse trace for $k$.
Here $k$ is a regular embedding in a relatively smooth space,
with normal bundle $N$ the moving relative tangent. The oriented
pullback $k^!$ satisfies
\[
           k^!s^*=v_0^*,\qquad k^!k_*(a)=e_T(N)\cap a .
\]
Use the Thom identification for the first composite and its
restriction to the zero section for the second. Since $k_*$
is an equivalence after localization, $e_T(N)^{-1} k^!$ with
this identification computes its inverse. For two successive
refinements the fixed embedding over the original fixed base
factors through the pullback of the intermediate fixed embedding.
The normal sequence is the sequence of the two moving quotients.
Thus the composite uses the product Thom identification for
that sequence. The same argument for a string uses the flag of
normal bundles. It also works after restricting the fixed base,
including to singular supports. This realizes
\eqref{eq:chart-refine} by the same arrows of pairs as the
multiplication rule for \eqref{eq:chart-ratio}. Inverses here
are taken with their inverse identifications, whose space of
choices for an equivalence is contractible.

On a common fixed refinement, write $L_s,L_t$ for the source and
target omitted moving lattices. The fixed map is the identity.
Transport $L_s$ by $g=\bigoplus g_\epsilon$, then use
\eqref{eq:chart-ratio} from $gL_s$ to $L_t$. If the charts use
the free stabilizing arcs of Lemma~\ref{lem:chart}, transport
their directions by the same weights in their Laurent extensions.
Writing $J_s,J_t$ for their regular moving lattices, the full
formula is
\[
  \frac{e_T(L_t/K)}{e_T(gL_s/K)}
  \frac{e_T(gJ_s/K_0)}{e_T(J_t/K_0)} .
\]
The second quotient removes the comparison on the auxiliary
regular references. Indeed when the entire extra factor is
omitted its two contributions cancel by direct sum. Refining
either chart changes only the first quotient, by
\eqref{eq:chart-refine}. This gives the same normalization also
for product coordinates mixing original and extra directions.
On detached opens $gJ_s=J_t$. At zero the reference correction
is necessary if these auxiliary directions are transported.

Here $K$ and $K_0$ are common lower lattices in the respective
modules. To specify the comparisons on a finite flag, restrict
to its final open and pull all the charts to a common fixed
refinement. In each terminal block take lower lattices deep
enough that their direct sums lie in all the indicated lattices,
including those pulled from coarser vertices. This is possible
by the uniform Laurent bounds, using deep multiples of a product
chart lattice as in Lemma~\ref{lem:chart}. Include regular
references whenever they vary in families. A coarser omitted
lattice need not itself be split by the separation. Compare it
to a product chart by the same formula. The finite quotients
and their maps may all be retained at a further finite stage.
For a smaller choice $K'\subset K$ the two new Thom arrows
have the same extra factor for $K/K'$, by the exact sequences
of quotients. Cancel it using the inverse identification above.
Do the same for $K_0$. For a chain of shrinkings the cancellations
are those of the single flag of quotients. The splittings used
to compare the Thom arrows extend over a simplex relative to its
faces as in Lemma~\ref{lem:chart}. In particular one can keep
the choices on a face and those on the full flag by passing on
their overlap to a common smaller choice. More formally, retain
the nerve of lower choices ordered by shrinking, using direct
sums on products. After common refinement every finite family,
including the restrictions of earlier choices, has a common
successor, which can again be taken split on the final open.
These nerves are contractible locally on the separation open.
On intersections one includes the choices from each open in
the same finite list. The simplex comparisons just constructed
then identify the restrictions on all faces.
This gives coherent descent without extending a split lattice
across a collision. Restrictions, products and closed traces
with retained equations use these same comparisons by base
change and the projection formula. One can take the simultaneous
cochain model of Section~\ref{aff:systems} after these identifications.

For example, suppose a block $D$ first detaches from the root
and then separates into $D_1,D_2$. On the last open use
$K_{D_1}\oplus K_{D_2}$ below the lattices on $D$. Passing
through a chart on $D$ inserts its quotient Euler arrow and
the inverse arrow, with the cancellation homotopy just described.
The remaining arrows on $D_1,D_2$ are the product arrows for
direct separation. Further subdivision uses the same flag of
quotients, so the homotopy itself restricts to the face homotopy.

On a detached open there is a further check. Multiplication by
$w$ in the target torus acts on the actual auxiliary loops.
In homogeneous coordinates relative to the boundary section it
multiplies by units $w^j$ of the respective weights $j$,
preserving the pole tests and common factors in both directions.
On a resolving surface it acts regularly near the detached
cluster, by a constant torus element on each exceptional fiber,
preserving numerical labels. At a recorded evaluation $y$ the
action is by $y$, first on the dense graph and then on its
closure. Transport an input product chart by this isomorphism,
including its free coordinates. Its omitted lattice is precisely
$gL_s$, by differentiation at the fixed loops. In this transported
chart inverse proper trace is natural and the fixed change is
the identity. Passing to the chosen output chart gives exactly
the quotient above. This proves agreement with the detached
map as a diagram comparison. Indeed on every further separation
the transported product charts are the products of the transported
charts, and all changes from these charts use the very same
refinements and Thom identifications. The principal orientations
are preserved before localization, by the dense graph and its
closure, with the product identifications of the fundamental
classes. In fact before capping and localization the top
classes on the normalized closures have no higher ambiguity
by the dimension argument of Section~\ref{sec:hodge}.

Keep each auxiliary insertion at its recorded position until
after capping. Its class pulled back from $S$ is unchanged.
For its character coefficients the nonzero $y$ identifies the
input target line with the output line by multiplication by $y$.
We spell out the homotopy since the coefficients need not be
constant in the target character. On the punctured position
line choose an angular form $\theta$ with $\mathrm d\theta=z$ pulled
back from the rotation base, using the trivialization by position
and the corresponding sign. Write $\theta_y$ for its pullback.
In a differential form model, for a coefficient $f(\lambda,z)$
use on the interval $0\le s\le1$ the closed coefficient
\[
             f\big(\lambda-z+\mathrm d(s\theta_y),z\big).
\]
It joins the shifted to the original coefficient. The formula
uses finite Taylor expansion in the correction to $\lambda$
at a finite rotation base, since $z$ can be represented by the
curvature form there and $(\mathrm ds\wedge\theta_y)^2=0$. Thus it
also works coefficientwise for the Laurent coefficients above.
These forms are pulled back from the position and Borel spaces
and act by cap, so no smoothness of the graph is required.
Use the same interval on all factors and the same angular form
at every marked position, with compatible connections on the
finite rotation bases. At a coincidence the pullbacks agree.
The homotopy therefore respects all separated products,
reservations and traces forgetting evaluations. It is constant
for the uncorrected primary inputs pulled back from $S$.
This supplies the comparison of detached prescriptions on the
punctured line. No trivialization at zero is used.

Consequently the comparison on the full pointed chart restricts
on every prescribed face to the pointed comparison times the
detached ones, with the preceding path on their insertions.
It commutes with base and record caps since the sections and
their nonvanishing factors are unchanged. Return to the scaled
coordinates by conjugating this whole diagram comparison.
Keeping $Q_P^{0_*\beta}$ fixed in \eqref{eq:zcoef} gives the
multiplier $(\lambda/(\lambda-z))^{c\cdot\beta}$ on
$Q_S^\beta$, exactly $\sigma$. Path transport uses the shifted
pullback of the chosen path at the input and the original path
at the output, together with the punctured path above. No
equivariance of the chosen lifts under the shift is needed.
Both caps and translations act on the interval diagrams
themselves and commute with endpoint restriction. These endpoint
maps are equivalences by contraction on the weight fibers.

At geometric degree zero use the regular reference throughout,
with the paths constant there. Write $G_\pm^{\rm orig}=G_\pm/J_\pm$
for the regular lattices after removing the stabilizing arc
summands $J_\pm$. The remaining quotients at the root are
\[
 G_+^{\rm orig}/wG_+^{\rm orig},\qquad
             w^{-1}G_-^{\rm orig}/G_-^{\rm orig}.
\]
They are the
evaluation bundles with characters $\lambda$ and $-\lambda+z$,
respectively, since $w^{-1}$ has rotation weight one. This
calculation is unchanged with primary records, including those
meeting zero, by the regular arc evaluation sequence. The
comparison on the evaluation frame is therefore cup by
$e_\lambda(E_+)/e_{-\lambda+z}(E_-)$. Dividing once on the
pointed block by $\lambda^{\rk E_+}/(-\lambda+z)^{\rk E_-}$
gives \eqref{eq:zshift}. All these constructions are regular
in $z$ and compatible in the finite towers. The resulting
semilinear map intertwines the base equation. Its matrix is
\eqref{eq:zregular} by uniqueness, since a first difference
in positive degree $\beta$ is killed by
$z(A\cdot\beta)+\ad L_A$. The displayed expression is integral
in $u$, so coefficientwise injection proves regularity there
as well. For a shift in the second torus leave the other weight
spaces unchanged throughout.

\subsubsection*{A divisor equation with no boundary hypothesis}
For every line bundle $L$ on $S$, writing $\xi=c_1(L)$, we have
\begin{equation}\label{eq:zdiv}
             M_E^{-1}(zD_\xi+L_\xi)M_E
                \quad\text{regular in }z .
\end{equation}
Repeat the auxiliary construction with one more summand $L$ of
weight one under a second, independent torus, trivial on
$E_+\oplus E_-$. The first torus is trivial on $L$.
Use parameter $\lambda_2$ and $v=\lambda_2^{-1}$. The proof of
Lemma~\ref{lem:chart} applies with the two gradings by taking
the invariant degree $(0,0)$ in forming the idempotent and using
the separate weight parts of the moving module. On the fixed component
there are only the two original characters and the one new
character. Consequently the reduced Euler factors have expansions
over $\C[[u,v]]$ and setting $v=0$ gives exactly the previous
twisted diagrams. The lifting argument gives a family reducing
to the already chosen one modulo $v$, and frames reducing to
the old frames. The exact-loss groups are the ordinary groups
tensored with the two-variable ring. The obstruction injects
into the tower localized at both characters since restriction to
each fixed pair of powers gives the original classical calculation.
For precision use the iterated field $\C((u))((v))$ weight by
weight. At a finite rotation Borel stage the classical completed
group lies in a finite interval of ordinary degrees. Its map to
a sufficiently high weight truncation is injective on this
whole interval by the contact length bound. Thus the difference
classes used for corrections have coefficients in the indicated
field since their finitely many ordinary degrees can all be read
off on the same truncation. The other ordinary degrees vanish
coefficientwise in the limit. Equivalently one can first split
the classical complexes by ordinary degree and use the
degree-by-degree stabilization and the resulting surjectivity
onto stable images. This proves the required injectivity and
realization of the Laurent difference classes also in this case.

Apply \eqref{eq:zregular} just in the second direction. The shift
moves $v$ by $O(v^2)$, moves $Q_S^\beta$ by the factor
$1+zv(\xi\cdot\beta)+O(v^2)$ and has initial multiplier
$1+vL_\xi$. In the coefficient of $v$ the new unknown first
coefficient of the solution cancels against the inverse. The
result is precisely \eqref{eq:zdiv} in its matrix part.

This also proves the divisor equation on the ordinary theory
(take the first moving bundle zero). In the normalized negative
frame the conjugation in \eqref{eq:zdiv} has only nonpositive
matrix powers of $z$, so its matrix is $L_\xi+D_\xi U$.
It commutes with every primary multiplier at $z=0$ and takes the
unit to $\xi$ when the marked parameters are fixed. Thus the matrix
is $C_\xi$. In writing this conclusion we have changed from the
raw to the calibrated parameters, subtracting the corresponding
primary derivatives by the chain rule. In this calculation $M(Q_S,s)$ denotes the normalized negative
factor of the ordinary theory of $S$, with its primary exponential
at $Q_S=0$. It consequently satisfies
\begin{equation}\label{eq:zexp}
 M(Q_S^\beta e^{a(\xi\cdot\beta)},s)
   =e^{-aL_\xi/z}M(Q_S,s+a\xi).
\end{equation}
Indeed the derivative in $a$ of
$e^{aL_\xi/z}M(Q_S^\beta e^{a(\xi\cdot\beta)},s-a\xi)$
vanishes by the primary and divisor equations. The left notation
in \eqref{eq:zexp} means the substitution on all monomials.

\subsubsection*{Removing the moving bundles}
Write $\log S_E$ also for the cup class giving this logarithm.
There is a unique $H_E\in uH^{>0}(S)[z][[u]]$ satisfying
\begin{equation}\label{eq:zinitial}
 \begin{split}
 H_E(u',z)-H_E(u,z)&=z\log S_E(u)-dc,\\
 h(u)&=H_E(u,0),\qquad
 K(u,z)=\exp\!\left(L_{(H_E(u,z)-h(u))/z}\right).
 \end{split}
\end{equation}
Indeed the right side belongs to $zu^2 H^{>0}(S)[z][[u]]$.
On a monomial $u^k$ with $k\ge1$ the difference operator starts
with $kzu^{k+1}$, giving existence and uniqueness recursively.
The coefficients are homogeneous, with $H_E$ of total degree two.
Thus $h$ starts in ordinary degree four. Put $C=\exp(L_{H_E}/z)$.
Then
\[
                C S_E (\sigma C)^{-1}=\exp(d L_c/z).
\]
These equations characterize the Chern-dependent factors without
choosing logarithms of scalar characters.

We claim there is a parameter $s=s(Q_S,t,u)$ with
$s(0,t,u)=t+h(u)$, reducing to ordinary calibration at $u=0$,
such that
\begin{equation}\label{eq:zG}
                  G=M(Q_S,s)^{-1} C M_E(Q_S,t,u)
\end{equation}
is regular. Induct in ample degree. At degree zero $G=K$.
Suppose all lower degrees settled. Write $W=[Q_S^\beta]G\,K^{-1}$
at the next positive class and choose $[Q_S^\beta]s$ uniquely by
$W_{-1}1=0$, where $W_j=[z^j]W$. Indeed the parameter correction
subtracts $z^{-1}$ times its cup operator. Modulo $u$ the ordinary
calibration already gives regularity, hence agrees by this
normalization. At this degree we have
\begin{equation}\label{eq:zrelations}
 z(\xi\cdot\beta)W+[L_\xi,W],\qquad
 z\partial_j W+[L_j,W]\quad\text{regular in }z
\end{equation}
for every divisor $\xi$ and primary basis direction $j$.
This follows by subtracting the regular connections on the two
sides of \eqref{eq:zG}, using \eqref{eq:zdiv}. The cup matrices in
these relations are the classical residues at $Q_S=0$ in the raw
coordinates. All lower coefficients are regular.

By \eqref{eq:zregular}, \eqref{eq:zexp} and \eqref{eq:zinitial},
\[
       G^{-1} V\,\sigma G\quad\text{is regular},\qquad
       V=M(Q_S,s)^{-1}M(Q_S,\sigma s+dc).
\]
The matrix $V$ itself is regular. Indeed $\sigma s+dc-s$ is
divisible by $zu$, and the primary differential equation gives
a regular Taylor expansion for a displacement divisible by $z$.
Furthermore
\[
     V_0=[Q_S^0]V=\exp(L_{h(u')-h(u)+dc}/z)
                      =1+uL_c+O(u^2).
\]
At degree $\beta$ the only possibly polar terms therefore give
\[
        e^{d(c\cdot\beta)}W(u')-V_0^{-1}W(u)V_0
                         \quad\text{regular}.
\]
If $u^k$ is the first coefficient of $W$ having a pole, $k>0$.
Write this coefficient as $T$. The coefficient at $u^{k+1}$ of
the last relation says
\[
             z(k+c\cdot\beta)T+[L_c,T]\quad\text{regular}.
\]
Subtract \eqref{eq:zrelations} for the determinant divisor $c$.
Thus $T$ has at most a simple pole. The primary equations of
\eqref{eq:zrelations} now imply that the residue commutes with
every cup multiplier, since the higher poles vanish identically
in the primary parameters. It kills $1$ and hence is zero. This
contradiction proves the induction. The same proof with an extra
odd scalar gives the graded commutations. Formula \eqref{eq:zG}
is horizontal in all primary and base directions by construction.

\subsubsection*{Returning to the master diagram}
We apply the preceding argument to $S=Z$, $E_\pm=V_\pm$.
The affine fixed subvariety of the master open is $Z\setminus H$.
In local coordinates of $X$ normal to $Z$ the blown-up chart
outside $Y_0$ has coordinates $x_i/t_0,t_0$, where $t_0$ is
the line coordinate of $B$. This gives moving bundles
$N_{Z/X}\otimes B^{-1}$ and $B$ with the claimed weights.
First project to total $Y_0$ load zero. This is a map of the
pointed diagrams since every site has nonnegative $Y_0$ load
and the cluster sums are locally constant. It kills the image
of $y$, which increases this load by one. In particular it factors
through the cofiber of translation by $y$. Translation identifies
the latter with restriction to $a_{\rm root}=0$ since monic
division on weight fibers identifies the closed support
$a_{\rm root}\ge1$ with the image of translation. Positive $Y_0$ contacts may
still occur on this cofiber, and are discarded by the projection.
The same argument with a finite cutoff in projected degree applies
over every rotation Borel base.

For clarity, over the Laurent field in $\lambda$ the cofiber
has the classical frame with space of columns $H_T(W)$.
Use the filtration by projected degree, reservations and then
root $p$ as in Lemma~\ref{gcap:infty}. On a negative $p$ grade
the nonzero leading normal coefficient of the arc at infinity
trivializes the pullback of
$N_{X_\infty/\overline W}\otimes\mathrm{Rot}^{\,p}$, where
$\mathrm{Rot}$ denotes the position line. To check this on the
exact diagram, discard the detached positive $Y_0$ loads near
the root by the support argument of that lemma. The remaining
detached contacts have zero infinity degree, and a merger
preserving the grade has zero projected and line-fiber degree.
Its entire exceptional tree maps to the same point at infinity
in the projective bundle. In particular no nonconstant tree there
is possible, since the blowup is an isomorphism near infinity.
After removal of the fixed root label the prepared normal equation
therefore varies in families near the root, with order exactly
$-p$. This also follows on finite factors by retaining its jets
through that order. The target weight of the normal line is
$-1$, so $\lambda$ acts nilpotently on this grade at a finite
rotation Borel stage, by the dimension bound on the base and
nilpotence of $z$. The bound is independent of the pole weight.
The remaining $p=0$ grade is the classical tower on $W$ since
the root has no remaining $a$ label. The evaluation columns lift
these generators simultaneously. This gives the frame by induction
on the finite filtration. The zero-load projection in geometric
degree zero restricts the classical columns from $W$ to
$W\setminus Y_0$ by the classical root calculation. On taking
target fixed inverse traces in the regular reference it is
therefore exactly $\iota^*$.

The principal graphs and the indicated insertion graphs have
nonnegative loads, so the fixed inverse traces on the zero part
have $X_\infty,Y_0$ contact and degree zero at every site.
Projection to $\alpha$ on $X$ determines a remaining label since
the two additional numerical coordinates are the intersections
with $X_\infty,Y_0$. On an actual fixed collision the increment is
the pushforward of the increment in $Z$, by applying the cluster
formula to the same extended arcs. We may enlarge the label set
to allow all effective $\alpha$ of the projected ample degree
with both extra coordinates zero. This enlargement is by a closed
trace on the old labels and does not change the prescribed
systems. It makes no assertion about effectiveness of their
individual lifts in $W$.

Use the unscaled inverse-trace coordinates for these projected
labels. By Lemma~\ref{lem:chart} the auxiliary and master fixed
diagrams then have the same changes of charts. The fixed pole
bounds agree since the restrictions of the infinity sections to
$Z$ are units. More explicitly, both affine embeddings restrict
to embeddings of the same affine open, and each extra coordinate
is polynomial in the other coordinates. Their finite remainder
conditions on the fixed punctured loops are equivalent by the
contact formula, after the common multiplicity adjustment above.
The dimension correction for a lifted $\beta$ is precisely
$(c_1(V_+)+c_1(V_-))\cdot\beta$. Indeed
$TW|_Z=TZ+V_++V_-$ in the Grothendieck group.
To pass from the scaled auxiliary diagram to the unscaled master
diagram undo \eqref{eq:chart-scale} and forget the label by
$\beta\mapsto i_*\beta$. This is continuous by the cluster rule,
proper at finite weight by finiteness of the label maps, and
respects closed traces, caps and separated products.
By \eqref{eq:zcoef} the resulting coefficient rule is
\eqref{eq:zsub}. The boundedness of the sums follows from
ampleness on $Z$ of the restricted ample divisor. In particular
the factors involving $b$ and $\rho$ are taken before summing
over the preimages of $\alpha$.

On projected labels at a fixed loss the classical linear
calculation \eqref{eq:zdiff} is still valid over the Laurent
field, with one summand per projected label. In fact remove that
whole label by monic division and use the regular arc reference
on the remaining open of zero loss. The label shifts the ambient
index by its given Chern number. The calculation requires no
extension of $\det N$ to $X$. In particular the pointed frame
of the auxiliary system after trace becomes a frame over all
projected labels by allowing their translates at the root,
since on each associated grade the map is the identity on the
classical columns in regular-reference coordinates.

The localized master principal system and the traced auxiliary
one agree at geometric degree zero for $t=\iota^*\theta$.
The punctured comparison following \eqref{eq:zdiff} therefore
gives a parameter $t=\iota^*\theta+O(Q)$ and a path between
them off zero. For an adjustment at a projected class outside
the image of the center monoid use that projected label as
an independent insertion tag after the trace. More explicitly
the auxiliary construction allows extra tags of any positive
reservation with zero moving index. Merge such a tag with the
projected label on the target by the closed trace and the
corresponding grading shift. At its first changed loss this is
the motion map on the entire classical summand. The same
merging on the pointed complexes gives precisely substitution
of that projected monomial in the raw variable. Equivalently
one may use the localized auxiliary principal systems with
their freely assigned insertions, regarding the external labels
as independent records until after the trace.

Apply the inverse proper trace on the master pointed diagrams,
then the path equivalence and the identification of the traced
auxiliary frame. The resulting row to the twisted theory is regular,
and at geometric degree zero it is ordinary restriction in the
regular reference. It intertwines the base operator for $H$
because that cap uses the same sections and multiplicities.
For the other directions one can either keep the independent
insertion records or use uniqueness. In detail, the difference
in any insertion equation is horizontal for the base equation
by flatness. It vanishes at $Q=0$ by ordinary restriction and
$t(0,\theta)=\iota^*\theta$. At its first possible positive
degree it is killed by $z(H\cdot\alpha)$ plus the difference
of the left and right classical cup actions of $H$, an invertible
operator over Laurent series in $z$ by nilpotence. This proves
the insertion equations and works also for additional projected
divisors. In this argument the full base operator on each side
includes the derivatives of the corresponding parameter with
respect to the base. Finally compose with \eqref{eq:zG} and use
\eqref{eq:zsub}. This proves Proposition~\ref{prop:middlefixed}.

\section{Continuation and transformation of the center summands}\label{sect:continue}

In this section $u$ denotes a root of \eqref{wm:scalar}, replacing
the local notation $u=\lambda^{-1}$ of Section~\ref{sec:middlefixed}.
We return to $L=\lambda+b$ and to the Chern roots $n_i$ of
$N=N_{Z/X}$ from Section~\ref{sect:wv}. At $y=0$ the middle fixed component is visible for invertible
$\lambda$. The cap of the meromorphic function is defined at
$\lambda=0$. We use the root cover \eqref{wm:scalar} to pass
from one to the other.

\subsection{An explicit vertical row}
Use the embedding of the function field of the root cover
$\C(\lambda,u)\hookrightarrow\C(\lambda)((y))$ given by the
unique root $u\in y\C(\lambda)[[y]]$ at $\lambda\ne0$.
For a scalar amplitude adjoin the required square root, choosing
its branch at $y=0$ (and adjoining $(-\lambda)^{1/2}$ there
if necessary). We use the rational field itself only after
this scalar has canceled. All formulas in Chern roots are symmetric. Expansions in positive
cohomological degree in a cup algebra terminate by nilpotence.

In this calculation $G(x)$ denotes a scalar Stirling symbol,
independent of the initial isometry $G$. It is characterized up
to a constant by
\[
 G(x)/G(x-z)=1/x,\qquad
 \log G(x)=\frac{x-x\log x}{z}-\tfrac12\log x+
                       \sum_{j\ge1}d_j(z/x)^j .
\]
Existence and uniqueness of the coefficients follow by Taylor
expansion of the difference, since the first term of the
difference of $(z/x)^j$ is $-j(z/x)^{j+1}$. The logarithms
are local primitives with derivative $1/x$. Set
\begin{equation}\label{wm:A}
 P(s)=\frac{\prod_{i=1}^r G(s-L+n_i)}{G(s-L-z)}
      =\exp(F(s)/z)\,A(s,z).
\end{equation}
Here $F$ is the coefficient of $z^{-1}$ in the logarithm and
$A$ is regular in $z$. In particular
\[
  F'(s)=\log(s-L)-\sum_i\log(s-L+n_i),\qquad
  \frac{P(s)}{P(s-z)}=\frac{s-z-L}{\prod_i(s-L+n_i)} .
\]
We keep the logarithm of $s-\lambda$ common to all factors,
expanding the other terms in nilpotents.

\begin{lemma}\label{wm:saddle}
Write $a$ for the lift of $u$ to the cup algebra satisfying
$a=-y\exp F'(a)$. Put
\[
       \Phi=F(a)-aF'(a)+a,\qquad D_y=y\partial_y .
\]
There is a unit $R$ regular in $z$ such that
\begin{equation}\label{wm:formal}
 e^{\Phi/z}R=P(zD_y)e^{-y/z}
\end{equation}
as an expansion at $y=0$. The right side multiplies the coefficient
of $y^k$ by $P(kz)$. The left hand factors satisfy
\[
 D_y\Phi=a,\qquad
 R|_{y=0}=A(0,z),\qquad
 R|_{z=0}=A(a,0)(1-aF''(a))^{-1/2}.
\]
After dividing by the scalar leading amplitude
$[R|_{z=0}]_{H^0}$ the coefficients of $R$ are rational on
the root cover and regular at $\lambda=0$, $y\ne0$.
The scalar amplitude itself is an algebraic unit there.
\end{lemma}

\begin{proof}
The implicit derivative is invertible since the scalar part
of $1-aF''(a)$ is $(ru-\lambda)/(u-\lambda)$.
The derivative of the phase follows immediately.
For the expansion introduce a variable $x$. Taylor expansion of the
symbol at $a$, writing $D_x=z\partial_x$, gives the exact expression
\begin{equation}\label{wm:wick}
 R=\left.
 A(a+D_x,z)
 \exp\left(\sum_{k\ge2}\frac{F^{(k)}(a)D_x^k}{k!z}\right)
 \exp\left(\frac{a(e^x-1-x)}z\right)\right|_{x=0}.
\end{equation}
Indeed apply $P(D_x)$ to $\exp(-ye^x/z)$ at $x=0$.
The linear term $F'(a)(D_x-a)$ translates by $F'(a)$ and
changes $-y$ to $a$. Conjugating the remaining derivatives
by $\exp(ax/z)$ subtracts the linear term from the second
exponential. This proves the formula coefficientwise in $y$
using Taylor expansion in $z$ of the finitely many eigenvalues
$kz$ needed at each step.

To verify regularity set $x=\sqrt z\,X'$. Both exponentials
have quadratic leading terms. At any higher $\sqrt z$-order
their remaining factors and the amplitude contribute only
polynomials in $X',\partial_{X'}$ of bounded degree. The quadratic
contraction is
\[
 \left.e^{c\partial_{X'}^2/2}e^{a(X')^2/2}\right|_{X'=0}
                =(1-ac)^{-1/2},\qquad c=F''(a).
\]
This follows by the binomial expansion. With polynomial
insertions, differentiate the identity with linear sources
$e^{v\partial_{X'}}$ and $e^{wX'}$. The extra factor is
$\exp((av^2+2vw+cw^2)/(2(1-ac)))$, as is checked by expanding.
Thus every contraction is the indicated square root times a
rational function. Odd total powers of $\sqrt z$ give zero by parity.
Higher derivatives of $F$, logarithmic derivatives of $A(s,0)$
and coefficients of $A(s,z)/A(s,0)$ have denominators only in
$s-L$ and $s-L+n_i$. This proves the assertions, including
regularity on the stated locus.
\end{proof}

Write $\chi=\rho-mb$ as above. Sorting the terms of $\Phi$ by
ordinary cohomological degree gives
\begin{equation}\label{wm:phase}
    \Phi_{[0]}=ru-m\lambda+m\lambda\log(u-\lambda),\qquad
    \Phi_{[2]}=-\chi\log(u-\lambda),\qquad
    \Phi_>\in H^{\ge4}(Z)\otimes\C(u,\lambda).
\end{equation}
Indeed the variation in $a$ cancels on taking the first variation of the
critical value, by $a=-y\exp F'(a)$. Expanding the logarithms
gives these formulas. At $\lambda=0$ the argument is nonzero
and all terms are regular. We use the divisor part by the substitution
\begin{equation}\label{wm:sub}
      Q_Z^\beta\longmapsto
        Q^{i_*\beta}(-1)^{b\cdot\beta}
                       (u-\lambda)^{-\chi\cdot\beta}.
\end{equation}
The sign is fixed at $y=0$ by \eqref{eq:zsub}. In the $D_y$
direction the coefficient derivative contributes
$C_{D_y\Phi_{[2]}}$ in the marked connection by the divisor
equation of Proposition~\ref{prop:trans}. In particular no
extension of $\rho$ from $X$ is used.

Define a row $\mathcal P$ on the vertical module, with
$D=zD_y+a$ on the cup algebra of $Z$, by
\begin{equation}\label{wm:row}
 \mathcal P\pi^*v=R\, i^*v,\qquad
 \mathcal P e_l(v)=-(D-L)^{l+1} R\, v .
\end{equation}
This row intertwines $J$ and $D$. For the last companion
column the necessary identity, using $i^*i_*v=e(N)v$, is
\[
     \left(D\prod_i(D-L+n_i)+y(D-L)\right)R=0 .
\]
Conjugate by $e^{\Phi/z}$ and use the ratio in \eqref{wm:A}
on consecutive coefficients of \eqref{wm:formal}. The result
holds on the entire root cover since after cancellation of the
scalar amplitude the identity is rational. The other columns
follow immediately from Lemma~\ref{lem:verticalW}. The row
intertwines the classical pullback divisors. On the projected $e_0$
its leading cup value has scalar part $-(u-\lambda)R_{[0]}|_{z=0}$,
so it is surjective.

At $y=0$ the row and phase agree with
Proposition~\ref{prop:middlefixed} up to a common scalar
invertible in the coefficient field, independent of the base
and primary variables and of $y$. Indeed the row becomes
$A(0,z)\iota^*$, since $\iota^* e_l=L(-L)^l$ on center inputs.
For the translation and the positive-degree part of this unit,
divide $P(0)$ by its value at $b=n_i=0$ and remove
$\exp(-\chi\log(-\lambda)/z)$. The logarithm of the result
times $z$ belongs to $\lambda^{-1}H^{>0}(Z)[z][[\lambda^{-1}]]$.
Its change under $\lambda\mapsto\lambda-z$ is exactly
$z\log S_E-d\chi$ in \eqref{eq:zinitial}, by the ratio
\[
   \frac{P(0;\lambda-z)}{P(0;\lambda)}
                   =\frac{-\lambda-b}
                          {\prod_i(-\lambda+z+n_i-b)} .
\]
Uniqueness in that equation proves the agreement. We keep the
full amplitude $R$ during continuation. Dividing by a series
at $\lambda=\infty$ before continuing could introduce spurious
poles at $\lambda=0$.

\subsection{Extending at \texorpdfstring{$y=0$}{y=0}}
We give details of the coefficient comparisons on the two
charts. Take $\theta$ in the span of the pullbacks from $X$
and $e_0,\ldots,e_{m-1}$ on $H(Z)$, with the coefficient of a column
of degree $d$ given degree $2-d$. Use a separate reservation of
$Y_0$ and infinity degree zero. Products of the formal variables
are interpreted in the graded sense. Denote the projected
base operator for a divisor $l$ on $X$ by $\nabla_l$ in the
$z$-scaled convention, with derivative $zE_l$.
The correction for reservation degree is always understood.
The operators $J,\nabla_l,\nabla_{\theta_i}$ commute in the
graded sense by the common supported caps. This remains true
after localization of the module.

Invert $\lambda$ first and work at $y=0$. In the filtration
of Lemma~\ref{gcap:infty} the terms $p<0$ disappear already
after this inversion, coefficientwise in the vertical variable.
On the exact term at the root, the leading normal vector of
the infinity contact is nonzero. Its line has target weight
$-1$, with an added rotation weight and a pullback of a line
on $X$. Hence $\lambda$ acts by a nilpotent operator at finite
rotation level on the cohomology of a weight fiber. Equivalently
there are no target-fixed arcs with finite strictly positive
infinity contact. To make this argument uniform, work first on
an exact $p$ term on the support used in
Lemma~\ref{gcap:infty}. At the root the projected and infinity
degrees are constant. A joining tree is constant in the
projective bundle and at infinity, hence constant in $\overline W$.
The extended center and leading normal vector therefore vary
continuously there. This can also be checked by dividing out
the fixed common order at zero on disks separating all other
marked points and using preparation of the infinity equation.
When extra marks enter the disk, their corrected infinity order
is zero and the ratio of the two denominators is a unit.
The leading vector gives the same trivialization on every flag.
Thus the nilpotence bound is at most $\dim X+1$ plus the rotation
cutoff, independently of the weight. Alternatively one can use
the filtration by vertical degree and the classical contact
tower with fixed root infinity order, whose root leading
coefficient has this very line. Localization is taken at each
finite projected and vertical cutoff before the formal limits.

The surviving $p=0$ grades give a free evaluation frame on
$H_T(W)$, completed in $y,Q,\theta$ after passage to the
Laurent field in $\lambda^{-1}$. Indeed the vertical columns
and their translations lift, just as in the construction after
Lemma~\ref{gcap:infty}. To compare at $y\ne0$ with that
construction, use first the map of the original tower to its
vertical completion, then localize at $y,U$. On each projected
grade this compares the same vertical columns. Thus it is scalar
extension on the surviving module. One need not substitute an
inverse variable into an arbitrary infinite series.

Modulo $y$ restrict to the part with zero $Y_0$ load at
every point. More precisely project to the corresponding
root grade with nonnegative loads and discard positive detached
loads, as in Lemma~\ref{gcap:infty}. All $Y_0$ orders and
labels $a$ are nonnegative. The projection kills $y$ and
intertwines $J$ with zero. At $Q=\theta=0$ this is the classical
restriction to $W\setminus Y_0$, followed by localization on
$\iota(Z)$. The classical computation applies on this open
because the transverse $Y_0$ marks have been omitted. The
other fixed locus in $W$ is $Y_0$ itself. Consequently the row
of Proposition~\ref{prop:middlefixed} identifies the zero
eigenblock of $J$ at $y=0$ with the indicated pullback of
the $Z$ connection. Indeed the other eigenvalue is $\lambda$,
and the row is onto and kills that complementary summand.
This assertion lifts over all $Q,\theta,z$ by the two coprime
factors of the characteristic polynomial at the origin, or by
successive off-diagonal elimination. The parameter differential
is onto at the origin since $\iota^*e_0=L$ is invertible there.

The zero block extends to the $y$-adic connection. In a frame
respecting the split at $y=0$, eliminate off-diagonal terms of
$J$ at $y^k$, $k>0$. The linear operator is $kz$ plus the
difference of the two residues on Hom, invertible since its
scalar part modulo the nilpotent cup operators is
$\pm\lambda$ at the origin. Flatness forces the other operators
to respect the splitting by the same argument. Compare the zero
block with the pullback of the $Z$ connection through all powers
of $y$. Suppose the comparison and primary parameter have been
chosen below order $k$. Lift them arbitrarily and take the
order-$k$ difference of the two $J$ matrices. Modulo $z$ this
difference commutes with the primary matrices in all $\theta$
directions, by flatness and the vanishing of the $J$ residues
at $y=0$. These span the full regular representation since the
parameter differential is onto. Thus the difference is a
multiplier. Correcting the parameter at order $k$ by its value
on the unit divided by $k$ removes the difference modulo $z$.
A frame change at this order subtracts $kz$ times its coefficient
and removes the remainder. Every other difference now vanishes
since it is killed by $kz$. Initially keep the substitution of
\eqref{eq:zsub}, expressing subsequent changes by primary translations.
This determines a regular row on the completed chart.

At $Q=\theta=0$ the row can be taken to be \eqref{wm:row}
and the translation to be \eqref{wm:phase}, with the character
of \eqref{wm:sub}. Indeed multiply the initial row by the
scalar described after \eqref{wm:row} and add the constant scalar
phase at $y=0$, both independent of $Q,\theta$. The explicit row
solves the same equations, and the recursion just given is unique.
The change from the fixed character at $y=0$ to \eqref{wm:sub}
is a divisor translation with formal logarithm of a unit equal
to one at $y=0$. In the target connection we henceforth absorb
the divisor part by this character.

\subsection{Continuation of the full row}
\begin{proposition}\label{wm:continued}
On each simple sheet of \eqref{wm:scalar} with $y\ne0$ the surviving
module has a regular horizontal row onto the pullback of the big $Z$
connection with substitution \eqref{wm:sub}. Its initial row
and primary translation are \eqref{wm:row} and \eqref{wm:phase}.
All coefficients extend to $\lambda=0$, $y\ne0$.
\end{proposition}
\begin{proof}
Use the frame constructed after Lemma~\ref{gcap:infty}.
For clarity, at finite $Q,\theta$ order and modulo $z^N$ the
surviving vertical columns form a basis over
$\C[\lambda,y,y^{-1}]$ on each $z$-quotient. Indeed the two
annihilating polynomials are comaximal there, since setting
$J=\lambda$ in $J(J-\lambda)^m+y$ gives the unit $y$.
The lifted columns give a basis by the finite filtration.
The incidence matrices therefore have Laurent polynomial
coefficients in $y$, polynomial in $\lambda$, at these orders.
Solve for the relative solution $M_W$
in the projected and primary directions, starting with the
identity at $Q=\theta=0$. In an ample base direction the residue
there is classical pullback $L_l$ on the vertical columns.
All projections commute with it. At positive projected
degree $\alpha$ and $\theta=0$ invert
$z(l\cdot\alpha)+\ad L_l$, using nilpotence of $L_l$. Then integrate
in the $\theta$ variables by the flat equations. This constructs
a Laurent series of finite pole order in $z$ at each monomial.
To compute any one coefficient in $z$ only a finite truncation
is needed, since each recursive step loses at most the nilpotence
index of $\ad L_l$ in the ample equation, or one power in a
primary equation. The inverses use only $l\cdot\alpha$, powers
of $z$ and nonzero integers. Thus every coefficient remains in
$\C[\lambda,y,y^{-1}]$. The resulting solution intertwines $J$
with its initial value by flatness and uniqueness.

On $Z$ define the analogous relative solution $M_Z$ with variable
additional translation $s$ measured from \eqref{wm:phase}, using
the divisor convention above. All its coefficients are rational
in $\lambda,u$ and regular at $\lambda=0$, $u\ne0$.
Indeed the scalar translation has no effect on multiplication
and the divisor translation has already been absorbed.
At fixed projected degree there are finitely many center classes.
An insertion of half-degree greater than one raises the required
output degree by its excess over one. Thus for a fixed primary
monomial, only a polynomial in the remaining translations of
degree at least four occurs in each product matrix. The same
property follows for the relative solution by recursion.
Here we normalize at the translated origin, so no expansion of
a constant scalar exponential in $z^{-1}$ is used.

The required row, if regular, must be
\begin{equation}\label{wm:Rpos}
             M_Z(Q,s)^{-1}\mathcal P M_W(Q,\theta).
\end{equation}
Solve for $s$ in the ideal $(Q,\theta)$ inductively. At a
new monomial changing $s$ by $v$ subtracts
$z^{-1}L_v\mathcal P$ at that monomial. For this test alone
divide the expression and its change by the scalar leading
amplitude $[R|_{z=0}]_{H^0}$. By Lemma~\ref{wm:saddle} the
resulting initial row has rational coefficients, and at $z=0$
its value on $e_0$ is a cup multiplier with scalar
$-(u-\lambda)$. Composing $e_0$ with the inverse of this
multiplier and evaluating on $1_Z$ gives a column over the
root field sent to $1_Z$. Requiring the simple pole to vanish
on this column determines $v$. All denominators are nonzero at
$\lambda=0$, $u\ne0$. The parameter coefficients and the row
coefficients divided by the amplitude are therefore rational.
We retain the original amplitude in \eqref{wm:Rpos}.

Over the formal branch $u=0$ at $y=0$ a regular solution was
just constructed. It agrees with this recursion by uniqueness.
In particular every coefficient of every remaining pole in
\eqref{wm:Rpos} vanishes there. The field embedding at the start
of the section is injective, so all those poles vanish identically.
For the $y$ equation the logarithmic derivative of the amplitude
is rational by \eqref{wm:wick}, so the same reasoning proves
horizontality in $y$. This proves the
claim on every sheet, including the specialization at $\lambda=0$.
\end{proof}

At $\lambda=0$ the $r$ rows together are an isomorphism to
the sum of the $r$ pullbacks. Modulo $Q,\theta,z$ they are
the surjective rows on the $r$ distinct scalar eigenspaces.
Their ranks sum to the rank computed after
Lemma~\ref{gcap:infty}. This verifies the assertion by
successive lifting. We use the rows locally over $y\ne0$.

\subsection{Changing the logarithmic variable}\label{sect:flow}

We work at $\lambda=0$. The last equation of \eqref{gcap:euler}
changes $y$ into $J'q$, in that order. We explain why this operation
on a connection coming from a big product yields another pullback
of the same big connection. This step has to preserve regularity
at $z=0$. In particular replacing $J'$ by just its eigenvalue
would not suffice.

\subsubsection*{An interpolation by differential operators}
We work locally in the ordinary variable, away from zero. Fix a
nonzero $\eta$ and a logarithm of it. At time $\tau$ take germs
at
\[
       q_\tau=-\eta^{r-\tau},\qquad 0\le\tau\le1 .
\]
Use $q$ for the current variable, so $q=y$ at time zero. The scalar
velocity $v$ is defined by $v^{r-\tau}=-q$, $v(q_\tau)=\eta$,
with the chosen logarithm. Write $x=\log q$, $D_x=\partial_x$.
Thus holding $v$ fixed replaces $\partial_\tau$ by
$\partial_\tau-(\log v)D_x$. All power series in $Q,\theta,z$
below have holomorphic germs as coefficients. Equivalently one can
use formal germs in $\log(v/\eta)$ with coefficients differentiable
in $\tau$.

At time zero the comparison of Proposition~\ref{wm:continued}
has target the $Z$ theory with primary value $t$ including
\eqref{wm:phase} and the additional translation of
\eqref{wm:Rpos}. In this subsection write the logarithmic divisor
part explicitly in $t$. Thus the fixed coefficients for the center
are $(-1)^{b\cdot\beta}Q^{i_*\beta}$, and a divisor value $d$ in
$t$ contributes $\exp(d\cdot\beta)$. The divisor equations give
this description also for all the operators. Set
\[
    A=C_{\partial_x t},\qquad J_t=z\partial_x+A .
\]
The product defining $C$ is the big product at $t$. In the other
directions we always use the whole pulled-back connection,
including the projected logarithmic terms. At $Q=\theta=0$
the scalar part of $\partial_x t$ is $v$.

Let $H(p,z)$ be the formal symbol
\[
 H(p,z)=-z\log G(p)
       =p\log p-p+\tfrac z2\log p+O(z^2/p),\qquad
 H(p+z,z)-H(p,z)=z\log(p+z).
\]
For differential operators the argument denotes substitution
by composition. This is well defined by Taylor expansion near
the nonzero scalar at the center of a germ. Indeed modulo
$Q,\theta,z$ and the maximal ideal of the germ the difference
from that scalar is nilpotent. At finite order in $z$ only finitely
many derivatives can hit coefficients. More explicitly a run
of $k$ factors of the difference, with $l$ differentiations
and $j$ positive parameter factors, has at least $k-l-j$
zero-parameter multiplication factors split into at most
$2l+j+1$ undifferentiated strings. Each string gains one germ
order per fixed nilpotence length. This proves continuity in
the joint topology and justifies the analytic functional calculus
used below.

\begin{lemma}\label{flow:lemma}
There is a family of primary values $t=t(\tau)$ with the initial
value above satisfying
\begin{equation}\label{flow:HJ}
          \partial_\tau t= H(A,0)\,1 .
\end{equation}
There are maps $\mathcal F_\tau$ on sections of the initial
center connection to sections at time $\tau$, regular in $z$,
starting at the identity. They commute with the pulled-back
connection operators in the $Q,\theta$ directions, and
\begin{equation}\label{flow:alg}
     \mathcal F_\tau J_{t(0)}=J_t\mathcal F_\tau,\qquad
     \mathcal F_\tau\, y= J_t^\tau q\,\mathcal F_\tau .
\end{equation}
At $Q=\theta=0$ the new cup value has scalar part $(r-\tau)v$,
degree-two part $-\chi\log v$, and only strictly negative
powers of $v$ in higher ordinary degree.
\end{lemma}

\begin{proof}
At zero parameters let $\Phi_0$ be \eqref{wm:phase} for
$\lambda=0$, and $a_0=D_y\Phi_0$. Solve in the cup algebra
\begin{equation}\label{flow:crit}
       a_\tau=a_0(q a_\tau^\tau),\qquad
       \Phi_\tau=\Phi_0(q a_\tau^\tau)-\tau a_\tau .
\end{equation}
Inverting the implicit derivative requires only the nonzero
scalar $1-\tau/r$. The scalar root is $v$. Differentiation
gives $\partial_x\Phi_\tau=a_\tau$ and
$\partial_\tau\Phi_\tau=a_\tau\log a_\tau-a_\tau$ at fixed $x$.
In degree two the change of argument cancels the corresponding
part of $\tau a_\tau$, leaving $-\chi\log v$. Higher terms are
homogeneous of half-degree one if $v$ has weight one. This
follows by expanding the nilpotent part in $a_\tau/v$, using
$qv^\tau=-v^r$. Only the stated divisor logarithm remains.

Lift \eqref{flow:HJ} one $(Q,\theta)$ order at a time.
At the next monomial the unknown correction $w$ obeys an
inhomogeneous equation whose linear part is
\[
                 \partial_\tau w=(\log a_\tau)\cu\partial_x w .
\]
Indeed the product at projected degree zero is constant cup
product. The derivative of $H(p,0)$ in that commutative algebra
is $\log p$. At fixed $v$ the remaining derivative coefficient
has positive ordinary cohomological degree. Integration in
increasing cohomological degree therefore gives a unique solution.
Differentiation in $x$ at fixed $\tau$ is
$(r-\tau)^{-1}v\partial_v$, so no singular time is crossed.
The same argument applies to arbitrary primary monomials with
their Koszul signs.

For a section $f$ solve the equation
\begin{equation}\label{flow:sections}
 z\partial_\tau f_\tau=
    \big(H(J_t,z)-C_{\partial_\tau t}\big) f_\tau,\qquad f_0=f .
\end{equation}
The right side is divisible by $z$ on regular sections, since
$H(A,0)$ is multiplication by its value on the unit.
After division, at each new $Q,\theta,z$ coefficient the only
derivative of the unknown is multiplication by $\log a_\tau$
times $\partial_x$. The zeroth order term there is cup
multiplication by
\[
        \tfrac12 \log a_\tau+
                  \tfrac12 a_\tau^{-1}\partial_x a_\tau .
\]
Indeed the coefficient of $z$ in $(z\partial_x+a)^k$
is $k a^{k-1}\partial_x+\binom{k}{2}a^{k-2}\partial_x a$ in
the commutative cup algebra. This proves the formula by Taylor
expansion. After following $v$ the equation is again triangular,
with an ordinary scalar linear equation on each degree.
This proves existence, uniqueness and regularity for the map
$\mathcal F_\tau f=f_\tau$.

By flatness of the big connection each of its other operators
commutes with $z\partial_\tau+C_{\partial_\tau t}$ and with
$J_t$, hence with the evolution equation. This gives every
connection identity. For the last identity use
$J_t q=q(J_t+z)$ and
\[
    [H(J_t,z),q]=z(\log J_t)q .
\]
In the covariant derivative of $J_t^\tau q$ the exponent
contributes $z(\log J_t)J_t^\tau q$. This is exactly its
commutator with $H(J_t,z)$. Hence the two sides of the last
identity in \eqref{flow:alg} satisfy the same evolution equation
and initial condition.
\end{proof}

\subsubsection*{Identifying the transformed summand}
Fix a branch $\eta^m=-q$ in the final variable, now allowed
to vary. Write $V_Y^\eta$ for the part of the $Y$ connection
with this scalar eigenvalue of $J'$ at $Q=\theta=z=0$.
This is a well-defined summand over germs. Indeed at $z=0$
lift the projector from the vertical eigenvalues by their
coprime polynomials through the parameter ideals. At each
positive $z$ order the commutator of the leading multipliers on
off-diagonal Hom spaces is invertible. It determines the
off-diagonal change of frame eliminating that term of $J'$.
The derivative of the change has one further $z$. The remaining
operators respect the splitting by commutation, beginning with
the lowest possible off-diagonal coefficient. Equivalently
there is a unique horizontal projector lifting the spectral
one. This also proves that an intertwiner commutes with these
projectors.

At $\lambda=0$ the two maps from the surviving master module are
\[
  T_\eta=\operatorname{pr}_\eta T,\qquad
  U_\eta=\mathcal F_1\circ
        \big(\text{row of Proposition~\ref{wm:continued}}\big).
\]
Use the sheet of the initial cover through $y=-\eta^r$ with
$u=\eta$. Both maps are linear in the projected coefficients
and commute with the primary and projected operators. They
send $J$ to the target logarithmic operator and multiplication
by $y$ to that operator followed in the formula by multiplication
on the right by $q$, i.e.\ to $J' q$ and $J_t q$ respectively.

\begin{lemma}\label{flow:ident}
The two maps induce isomorphisms from the same summand over
the germ at $y=-\eta^r$ to their respective targets, with the
indicated actions of $y$. Their quotient is an ordinary, regular,
$q$-linear horizontal isomorphism.
\end{lemma}
\begin{proof}
For either target let $P$ denote its logarithmic operator.
Equip that space with the action $y=Pq$. At $z=Q=\theta=0$
the action is multiplication by $q\eta$ plus a nilpotent matrix.
The scalar function $q\eta$ has nonzero logarithmic derivative
$r/m$. Here the logarithmic derivative means that of its logarithm
with respect to $\log q$. Thus a series in $y+\eta_*^r$
at a chosen point $\eta_*$ acts continuously on the germ at
$q=-\eta_*^m$, by the same estimate as in Lemma~\ref{flow:lemma}.
The algebraic cap map extends to this germ. On a free source
frame send the coefficients to functions of $Pq$ applied to
the images of the frame vectors. All identities hold by
continuity, starting with Laurent polynomials and using the
commutator $[P,Pq]=zPq$. At the specialization $\lambda=0$
the localized vertical frame and each finite-order lifting can
indeed be taken over Laurent polynomials in $y$. The inverse
of the leading $J$ on that summand is polynomial in $J$ and
$y^{-1}$ by the companion relation, and all subsequent
corrections are finite at the chosen cutoffs.

Modulo $z,Q,\theta$, on both targets the nilpotent part of
$Pq$ raises ordinary base degree on $Z$. For $Y$ this follows
in the vertical cup frame of Section~\ref{splitsec}. Hence, as a
module over the $y$ germ, either target is free of rank
$\dim H(Z)$. Filter by ordinary degree and on the grades use
the invertible change $y=q\eta$. More explicitly, lifts of
a basis on the grades freely generate by triangularity.
The claim lifts through the $z,Q,\theta$ orders since the same
description holds on their successive quotients.

The initial scalar of $P$ in these coordinates is the root
$u=\eta$ of $u^r=-y$. Thus both maps kill every other source
summand. This follows first for the leading coefficients by
spectral separation, and then for each higher coefficient
by applying the intertwining equation on that summand.
On the selected one the $e_0$ columns are a basis at the
origin in the parameter ideals. Their images under $T_\eta$
are the projections of $x_0$, a basis by the vertical companion
calculation. For $U_\eta$ their images are a basis by
\eqref{wm:row} and the triangular evolution \eqref{flow:sections}.
This proves the isomorphisms over the $y$ germ. The induced map
$U_\eta T_\eta^{-1}$ intertwines $P$ and $y$. It intertwines
$q=P^{-1}y$ since $P$ is invertible by its leading multiplier
and completeness in $z$ and the parameters. It is therefore
linear over the original $q$ germ, as required.
\end{proof}

\subsubsection*{The initial data of the resulting row}
Restore $Q_X^\alpha=Q^\alpha q^{B\cdot\alpha}$. Indeed a monomial
$Q^\alpha q^a$ in the current convention is
$Q_X^\alpha q^{a-B\cdot\alpha}$ in the original one. At $\tau=1$
the divisor convention is
\begin{equation}\label{flow:char}
 Q^{i_*\beta}(-1)^{b\cdot\beta}\eta^{-\chi\cdot\beta}
               =Q_X^{i_*\beta}\eta^{-\rho\cdot\beta},
\end{equation}
since $\chi=\rho-mb$ and $\eta^m=-q$. Thus the character for
$\eta=\exp(-2\pi\mathrm i(j+1/2)/m)q^{1/m}$ is exactly the
constant divisor shift of \eqref{intro:nov}. The logarithmic
derivatives satisfy
\[
  (q\partial_q)|_{Q_X}=(q\partial_q)|_Q-E_B .
\]
We therefore subtract the full pulled-back base operator
$\nabla_B$ from $J'$. Its residue changes $B'$ to $-[F]$.
On the center the same subtraction changes $-\chi/m$ to
$-\chi/m-b=-\rho/m$. The derivatives of all varying primary
parameters transform by the same chain rule.

We compare with the initial vertical isometry of Section~\ref{splitsec}.
At zero projected and primary degree all matrices on the center
row act on the exceptional inputs by cup multipliers and on
pullbacks by restriction followed by cup multiplication. This
holds for \eqref{wm:row}, is preserved in \eqref{flow:sections}
and holds for \eqref{gcap:columns}. The scalar leading part on
$e_0$ at time zero is a nonzero constant times
$u^{1-(r+1)/2}$, by \eqref{wm:A} and \eqref{wm:wick}.
Along the characteristic $v$ the scalar factor in
\eqref{flow:sections} is
\[
                  v^{\tau/2}\sqrt{r/(r-\tau)}.
\]
Indeed the scalar zeroth order coefficient in the divided
evolution is $\frac12\log v+1/(2(r-\tau))$.
The leading term on $x_0$ in the final row is consequently
a nonzero constant times $\eta^{1-r/2}$. After removing
$v^{\tau/2}$ the higher terms preserve the initial Euler weight
when expressed as functions of $v$. To check this directly,
$\partial_x$ at fixed $\tau$ preserves $v$-weight and every
positive derivative of order $k\ge2$ of the principal symbol
has degree $1-k$. The only logarithms in the divided evolution
are the scalar transport and the scalar term just removed.
All other terms in $\log a_\tau-\log v$ are homogeneous of
degree zero. This proves the assertion successively in the
ordinary cup degrees and $z$.

Rescale by a constant so the leading scalar on $x_0$ is the
one in the chosen vertical isometry. In the ratio on the
center block the constant term is now the identity and all
other terms involve strictly negative powers of $\eta$.
The same holds for the difference of translations, by
\eqref{flow:crit} and \eqref{flow:char}. In taking the ratio one
may use the $x_0$ columns since they are invertible on this
block and their restrictions are cup multipliers. If the first
difference at $\eta^{-k}$ is a matrix $S_k$ and a translation
$\delta_k$, its $q$ equation is
\[
       (-kz/m+\ad L_{-\rho/m})S_k=(k/m)L_{\delta_k}.
\]
The scalar term $\eta$ cancels. The unique Laurent solution
is $-L_{\delta_k}/z$, since the commutator is nilpotent and
kills cup multipliers. Regularity gives $\delta_k=S_k=0$.
Induction proves agreement with the prescribed initial row.
This argument uses the pairing only for the initial vertical
isometry.

\section{Reconstruction in all curve classes}\label{sec:last}

We return to the coefficient convention \eqref{intro:nov}, so
$Q=Q_X$ again. We use $s$ for the marked parameter on $Y$,
denoted by $v$ in Section~\ref{sec:ob}. We verify that all the
rows constructed above satisfy Corollary~\ref{ob:slice} for
the \emph{same} vertical isometry $G$.

\subsection{The ambient slice}
Proposition~\ref{prop:boundary} identifies the marked $Y$
connection of Section~\ref{sec:amambient} with that of
Section~\ref{gcap:sec}. Their vertical gauges agree by the same
initial exceptional operator, choices of square roots and graded
lifting in Section~\ref{splitsec}.
In the notation of Corollary~\ref{ob:slice} take the parameter of the
raw slice in Proposition~\ref{am:prop} as $\tau$, and take
$v(Q,\tau)=s_Y(Q,q,\tau)$. The relative ambient parameter is
$t_X(Q,q,\tau)-t_X^\circ$. The initial row and initial parameter
agree with the vertical ones by the proposition. At $Q=0$ the slice
parameter on the ambient block must then coincide with
$u_X^0(q,v(0,\tau))$. Indeed a first differing $\tau$ coefficient
would give a nonzero simple pole in the comparison of the two rows,
as in Corollary~\ref{ob:slice}. The derivative is invertible by the
last assertion of Proposition~\ref{am:prop}.

\subsection{The center slices}
If the center is a point there is no center test, by
Proposition~\ref{ob:prop}. In that case one simply omits
the fixed-component and continuation arguments and uses the
ambient comparison above. Suppose now $\dim Z>0$.

For each sheet let $\theta$ have the components specified in
Section~\ref{sect:continue}. The cap gives a marked point
$s_Y(Q,q,\theta)$ of the $Y$ theory, with $s_Y(0,q,0)=0$.
At $Q=0$ its linear term in $\theta$ is invertible. Indeed
before inverting $q$ the constant term in $q$ of this derivative
is ordinary restriction to the graph $S$. This follows from
the free evaluation calculation at zero geometric loss in
Section~\ref{gcap:sec}. The calibration has identity derivative
there. The restrictions are $\pi^*H(X)$ and the columns
$x_0,\ldots,x_{m-1}$, a basis. A correction at $q^d$, $d>0$,
strictly lowers ordinary degree by $2md$. The derivative is
therefore triangular with invertible diagonal. The omission of
$e_m$ in the primary slice is important here.

By Lemma~\ref{flow:ident} the quotient of the two restrictions
composed with the horizontal projector on $Y$ is a regular row
to the center on this slice. Section~\ref{sect:flow} identifies
its initial row with $G_j$ and its initial parameter with
$t_j^\circ$, including the translation $h_j$ of \eqref{intro:nov}. The vertical
joint primary map is invertible. Thus its $j$th projection
composed with the derivative just calculated is surjective.

\subsection{Germs and formal coefficients}
For clarity we give the descent from the local calculation to
the Laurent completion. In the relative normalization of
Section~\ref{criterion} start with the vertical parameter
$u^0(q,s)$. At a first undetermined projected degree use
\begin{equation}\label{bir:joint}
   \Psi = M_\oplus(Q_X,u)^{-1}G M_Y(Q_X,s)
\end{equation}
and multiply the coefficient in question on the right by the
inverse vertical gauge. Choose the new parameter coefficient
so the residue on the unit is zero. Its change by $v$ subtracts
$z^{-1}L_v$ from this expression. By
Proposition~\ref{ob:prop} the possible polar part is now
diagonal by blocks, determined by the residue, and each
diagonal residue depends only on its own vertical primary
coordinates.

Each coefficient of this test at fixed projected class, primary
monomial, entry and $z$ power is a finite sum of powers of
$q^{1/(2m)}$. Indeed the original loop matrices have this property
by the degree formula
\[
 c_1(TY)\cdot\gamma=c_1(TX)\cdot\pi_*\gamma-m[F]\cdot\gamma .
\]
The same holds for the vertical initial gauges by homogeneity,
and for the center characters by bounded projected degree.
The constant translations of ordinary degree above two can be
inserted only finitely often at each such coefficient by degree.
Remove the scalar translation by the unit equation. The
recursions for relative solutions, inversion and normalization
preserve the assertion. In a product of series there is a
finite lower bound on the $z$ powers at each fixed monomial,
so this argument also applies to polar coefficients of products.
It follows that these tests can be made in a germ at nonzero
$q$ with a chosen root. Vanishing there implies vanishing in
the Laurent field. This argument applies to the normalized
tests, independently of convergence of auxiliary frames.

A regular row on a slice with the specified initial data kills
its block residue by Corollary~\ref{ob:slice}. Indeed uniqueness
of the base and primary solutions identifies the row with
the relative expression on that slice, with its own parameter.
A first parameter discrepancy contributes just the simple
cup pole above and must vanish by the normalization on the
unit. The slice detects the residue because the projected
vertical parameter is a submersion. Apply this first to the
ambient row and then in a germ to each of the center rows.
All residues vanish at the current degree. Induction in
projected ample degree proves that \eqref{bir:joint} is a regular
invertible gauge. Its parameter map $s\mapsto u(Q_X,s)$ has
invertible primary differential by its reduction to $u^0$.
In particular this argument constructs the formal gauge even
when the auxiliary comparison was made over a germ.

\section{The decomposition theorem and its quantum interpretation}\label{transfersec}

\begin{proof}[Proof of Theorem~\ref{main:split}]
The gauge \eqref{bir:joint} intertwines the primary and logarithmic
operators by the relative equations of Section~\ref{criterion}
and the chain rule. This includes the $q$ equation since $G$
intertwines its two initial operators. The same argument works
for each projected direction. Indeed the relative solution satisfies
the corresponding equation by flatness and uniqueness for one
ample class and all primary parameters. Together with $-[F]$ the
pullback classes span $H^2(Y)$.

\emph{Factorization and grading.}
We have obtained
\[
 G^{-1}M_\oplus G=M_Y\Psi^{-1}G .
\]
The two factors on the right are negative and regular in the
prescribed normalization. Since $[z^{-1}]M_Y1_Y=s$, uniqueness
of factorization gives \eqref{intro:matrix} and the parameter
change $t=t^\circ+u$ after inversion of $s=v(Q_X,u)$.
All operations in the normalized recursion preserve homogeneity.
The parameter maps have degree two, and the degrees of the rows
are those of $G$, namely $0$ on $X$ and $-r$ on each center.
To check the centered grading, combine the logarithmic operator
for $c_1(TX)$ with $m$ times the one for $q$. On $Y$ this is
the operator for $\pi^*c_1(TX)-m[F]=c_1(TY)$, and on each
center the class is $i^*c_1(TX)-\rho=c_1(TZ)$.
By \eqref{intro:nov} the same combination acts on the monomials
by their respective half-degrees. Including the weighted primary derivatives
gives the full Euler derivative by homogeneity of $t$. The shift
of ordinary degree by $-r$ exactly compensates the change in
dimension in $\mu$, so Remark~\ref{grade} gives the $z$ equation.

At fixed projected degree and primary monomial, increasing the
$z$ order decreases the power of $q$. This gives the Laurent
form stated with \eqref{intro:nov}. Changing the sign of a center
row leaves both the conjugated matrix and the primary map
unchanged. The ambient coefficients
of the parameter have integral $q$ powers, and the center
coefficients have powers of $q^{1/m}$. For instance continuation
around $q=0$ permutes the center data up to row signs, with
constant divisor translations interpreted by their characters.
Equivalently the recursion for the parameter uses the
conjugated solution, in which the row square roots cancel. The
initial center gauge divided by $c_j$ has integral powers of
$\eta_j$ by the homogeneous cup construction of
Section~\ref{splitsec}. Each cup coefficient on an exceptional
column has even base degree, and the same holds for the cup
coefficient following restriction on a pullback column. After
the scalar shift $-r$ is removed, the remaining degree is even,
so the exponent of $\eta_j$ is integral. The recursion therefore
leaves only the row factors $c_j$ in the larger extension. They
require $q^{1/m}$ for even $r$ and $q^{1/(2m)}$ for odd $r$.

\emph{The initial rows.}
Here is a verification of the leading constants. In the
vertical correspondence algebra the rows on center columns
are cup multipliers, and on pullbacks they are restrictions
followed by cup multipliers. The initial operator is
$-L_{[F]}+qj_*p^*p_*j^*$. On pullbacks its value is $-x_0 i^*$,
and on successive exceptional columns it advances the index
until the last column. The leading scalar of its center
eigenvalue is $\eta_j$. Thus if the scalar on pullbacks is
$c_j$ times restriction, the scalar on $x_0$ is $-c_j\eta_j$
at $z=0$, and successively that on $x_l$ is $-c_j\eta_j^{l+1}$.
A positive base degree lowers the power of $\eta_j$ by at least
one, as does a positive power of $z$. For the ambient row the
unit normalization and the regular expansion in $q^{-1}$
give the identity on pullbacks modulo $q^{-1}$. A map from
$x_lH(Z)$ to $H(X)$ uses $i_*$, raising ordinary degree by
$2(r-l-1)>0$ relative to that summand, so it vanishes modulo
$q^{-1}$. To compute the square
of $c_j$, use the inverse Poincar\'e matrix on exceptional
columns. Indeed
\[
 (x_k(v),x_l(w))_Y=-\int_Z v\cu w\cu p_*(\xi^{k+l+1}).
\]
The fibers have dimension $m$, so $p_*\xi^m=1$ and
$p_*\xi^a=0$ for $0\le a<m$. The scalar part of the inverse
matrix is therefore minus the inverse form on $Z$ on the
anti-diagonal $k+l=m-1$. Terms of positive Chern degree
do not affect the scalar. The scalar of the
product of row $j$ with its adjoint is therefore
$-m\eta_j^{m+1} c_j^2$. The pullback term involves the positive
class $i^*i_*1$ and contributes no scalar. The initial isometry
then gives
\[
                    c_j^2=-1/(m\eta_j^r).
\]
The signs may be chosen independently.

\emph{Products and pairings.}
The leading primary equation is
\[
   \Psi|_{z=0}\, C^Y_w=C^\oplus_{dt(w)}\,\Psi|_{z=0}.
\]
At the origin it gives the explicit Jacobian
$w\mapsto (G|_{z=0}1_Y)^{-1}\cu (G|_{z=0}w)$ componentwise.
The scalar in each denominator is nonzero, so this is
invertible. In all degrees faithfulness of the regular
representations proves the product and unit assertions.

Theorem~\ref{main:pair} gives
$M_\oplus(-z)^\dagger M_\oplus(z)=1$ by the relative equations.
Here the adjoint uses the Poincar\'e forms. The same is true
of $G$. The involution $P\mapsto(P(-z)^\dagger)^{-1}$ preserves
both factor groups, so uniqueness gives the identity on both
factors. This proves the isometry claim.

\emph{Hodge equivariance.}
By Proposition~\ref{hodge:raw} the raw incidence tensors are
morphisms of Hodge structures with the indicated Tate shifts.
The marked tensors are obtained by calibration and extraction
of coefficients, so they are equivariant modulo Tate twists.
The initial data are equivariant by Proposition~\ref{all} and
Theorem~\ref{split}, since the added divisor translations are
multiples of $c_1(N)$. The relative recursions and the factorization
\eqref{lin:birk} use only equivariant operations, including
projection to specified powers of $z$. Their uniqueness gives
equivariance of $B_\pm$, the parameter change and
$\Psi=GB_+^{-1}$. Thus the argument over a germ establishes
regularity without imposing any Hodge condition on the auxiliary
choices.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{transfer}]
Apply Theorem~\ref{thm} separately to $Y$, $X$ and $Z$,
using the ordinary theory for a point. In the cohomological
markings these identifications preserve the primary and
logarithmic operators, the centered grading and the pairing.
They commute with \eqref{intro:nov} because the comparisons are
coefficientwise in numerical classes. In particular the divisor
character on $Z$ is applied to each class before summing over
its image on $X$. By the finiteness and homogeneity arguments
of Sections~\ref{beyond} and~\ref{sec:last} the identified
operators extend to the same Laurent completion. Transporting
\eqref{intro:split} through these three identifications therefore
gives the asserted decomposition of quantum differential modules
with the same parameter maps and gauge. The induced product
map is the same primary differential, hence remains Hodge
equivariant modulo Tate twists.
\end{proof}

This recovers the numerical-curve version of
\cite[Theorem~5.18]{I}. The decomposition of the marked loop
connections was proved independently of this quantum comparison.

\begin{remark}[Exceptional phases]
For example, if $r=2$ there is one exceptional row. Its root is
$-q$, its leading primary translation is $-q\,1_Z+\pi\mathrm i\rho$,
and its curve character is $(-q)^{-\rho\cdot\beta}$. For a point
center all center characters are trivial, and each center
obstruction vanishes by Proposition~\ref{ob:prop}.
With all projected variables set to zero one recovers the
original vertical isometry.

To illustrate the order of the coefficient operations, take
$Z=\PP^1\times\PP^1$ embedded in $X=\PP^5$ by $\OO(1,2)$.
Then $r=3$ and $\rho=(4,10)$ by the tangent sequence. If
$\ell_1,\ell_2$ denote the two ruling classes in that order,
$2\ell_1$ and $\ell_2$ project to the same class of degree two.
Their center characters including the divisor translation are
$\eta_j^{-8}=q^{-4}$ and $\eta_j^{-10}=-q^{-5}$. Thus even
in this small example one cannot first merge the two coefficients
and then apply a character on the ambient monoid.
\end{remark}

\begin{remark}[A linear center]\label{lin:section}
Take $X=\PP^n$ and $Z=\PP^{n-r}$, and put $b=n+1-r$.
Let $h$ be the hyperplane class and $x=h-[F]$.
Write $t$ for the variable of the strict transform of a line
meeting $Z$ once, so the line variable on $X$ is $Q=qt$.
The blowup is toric Fano since $-K_Y=mx+(b+1)h$ and the maps
of $x,h$ give a closed embedding in a product. In the small
algebra with the toric boundary, use $x,h$ also for the ray
lifts. The $r$ rays of class $x$ sum to the exceptional ray,
whose sum with the other $b$ rays is zero. The winding relations
of \cite[\S16]{L} give
\begin{equation}\label{lin:ring}
                 x^r=q(h-x),\qquad h^b(h-x)=t .
\end{equation}
The ray lifts generate by classical reduction. Eliminating $h$
gives $x^{n+1}(1+x^m/q)^b=qt$, of degree $n+1+mb=\dim H(Y)$,
so this relation presents the algebra over $\mathbb K[[t]]$.
The coprime factors at $t=0$ lift uniquely. At $x=0$ use
$u=x(1+x^m/q)^{b/(n+1)}$ and at $x=\eta_j$ use
$v=h((h-x)/(-\eta_j))^{1/b}$, taking roots with constant term
one. The latter coordinate is invertible as a change of variable
since $h'(\eta_j)=1-r$. The two relations become
\[
            u^{n+1}=Q,\qquad v^b=-t/\eta_j=Q\eta_j^{-r}.
\]
For $b>1$ this last coefficient agrees with \eqref{intro:nov}
since $\rho=rh|_Z$. For $b=1$ the center factor has rank one.
\end{remark}

\clearpage
\part{Hodge structures and birational invariants}

\section{The generic Hodge algebra and Euler multiplication}\label{sec:generic}

We use the decomposition of the loop algebra twice. For fourfolds
we ask how many Hodge classes occur in a local factor carrying a
class of type $(3,1)$. After taking the product with a projective
line we will instead ask how many classes of a given type difference
occur in the factor, and to which rational Hodge structures they
belong. The same calculation with the Euler field applies to both
questions.

\subsection{The coefficient field}

For a smooth connected projective variety $V$ take a homogeneous
basis $(\phi_i)$ of $A_V$ consisting of rational Hodge classes and
put $s=\sum_i s^i\phi_i$. Write
\[
 R_V(s)=\C[[Q_V,s]]
   =\left\{\sum_{\gamma\in E(V)}Q_V^\gamma f_\gamma(s)
                         \ \middle|\ f_\gamma(s)\in\C[[s]]\right\}.
\]
We use the filtration by $H\cdot\gamma+|a|$ on $Q_V^\gamma s^a$
for an integral ample divisor $H$. There are only finitely many
effective numerical classes of bounded degree. Indeed, choose
divisors $D_i$ detecting numerical classes. Since $n_i H\pm D_i$
are ample for large $n_i$, the integral coordinates
$D_i\cdot\gamma$ are bounded in absolute value by $n_i H\cdot\gamma$.
Order monomials first by the filtration and then by a
translation-invariant order on the lattice of curve and parameter
exponents. The initial term of a product of two nonzero series is
the product of their initial terms. Thus $R_V(s)$ is a domain.
By the geometric generic point we mean scalar extension to
$\overline{\operatorname{Frac} R_V(s)}$.

\subsection{Rational constituents}

Theorem~\ref{main:pair} gives Hodge compatibility of the
multiplication tensors. After insertion of rational Hodge classes they are
morphisms of rational Hodge structures up to Tate twists, with
scalars extended to $\C$. We spell out why the same assertion
controls rational isotypic components even after passing to the
geometric generic point.

Use the Hodge group $\Hod$ of the direct sum of the rational
structures under consideration, including $T$ when necessary.
It is the smallest algebraic subgroup over $\Q$ containing the
Hodge circle in its real points. The circle acts in type $(p,q)$
with exponent $p-q$, unchanged by Tate twists.
For polarizable rational Hodge structures $U,U'$ of equal weight
and a field $F$ extending $\Q$, one has
\begin{equation}\label{app:isotypic}
 \Hom_{\Hod_F}(U_F,U'_F)
       =\Hom_{\HS}(U,U')\otimes_\Q F .
\end{equation}
Indeed, for a rational map the condition of commuting with the
circle implies equivariance, as its stabilizer is defined over
$\Q$. At equal weight the exponent determines the bidegree.
This gives the assertion over $\Q$. Equivariance is the kernel
condition for the difference of the two coaction maps on the space
of linear maps, and this kernel commutes with field extension.

On total cohomology the fixed space is $A_V$ after complexification,
and the exponent-$k$ space is $W_k(V)$. For a map on total cohomology
commuting with the group, project to each pair of degrees
$k+2i,k+2j$ and twist the two sides by $i,j$, respectively.
Both sides now have weight $k$. Semisimplicity over $\Q$ and
\eqref{app:isotypic} preclude components between distinct rational
isotypic summands. In particular the map carries $W_T$ to $W_T$,
even if $T$ is not absolutely simple. For an isomorphism apply
this also to the inverse. The argument works for direct sums
with Tate twists.

Consequently the loop product at $s$ makes $A_V$ a commutative
unital algebra and $W_k(V)$ and $W_T(V)$ finite free
$R_V(s)$-modules with an action of $A_V$. We use the same notation
for scalar extensions. All parameters and multipliers here are
even, also when $k$ is odd.

\subsection{The differential of an eigenvalue}

Put $A=A_V$ at the geometric generic point. Each primitive
idempotent $e$ gives a local factor $eA$ with residue character
$\chi_e:A\to\overline{\operatorname{Frac} R_V(s)}$. The radical
of $eA$ is nilpotent. Thus on any finite $A$-module $M$,
multiplication by $b$ on $eM$ is $\chi_e(b)$ times the identity
plus a nilpotent. Under any further extension of algebraically
closed fields, the extended radical is still nilpotent and the
quotient is the new ground field. No local factor splits.

\begin{lemma}\label{app:euler}
Let $\lambda_e=\chi_e(\mathcal E)$ for the Euler field
$\mathcal E=c_1(TV)+\sum_i(1-|\phi_i|/2)s^i\phi_i$.
For each constant Hodge vector $v$,
\[
                  \partial_v\lambda_e=\chi_e(v).
\]
In particular the $\lambda_e$ are pairwise distinct, and $eM$
is exactly the generalized $\lambda_e$-eigenspace of
$C_{\mathcal E}$ on $M$.
\end{lemma}

\begin{proof}
Extend $\partial_v$ from $R_V(s)$ to the fraction field and
then uniquely to its algebraic closure by separability. The
flatness equation for $\partial_v+z^{-1}C_v$ and
$z\partial_z+\mu_V-z^{-1}C_{\mathcal E}$ in \eqref{eq:loopconnection},
restricted to $A$, gives
\[
       \partial_v C_{\mathcal E}=C_v+[C_v,\mu_V],
          \qquad \mu_V|_{H^j}=(j-\dim V)/2 .
\]
Here the derivative includes the variation of the Euler field.
Let $P=C_e$ in the regular representation and $n_e=\dim eA$.
Take the derivative of
$\operatorname{tr}(P C_{\mathcal E})=n_e\lambda_e$.
Differentiating $P^2=P$ shows that both diagonal blocks of
$\partial_vP$ vanish for $A=eA\oplus(1-e)A$. Since
$C_{\mathcal E}$ is block diagonal, the trace of
$(\partial_vP)C_{\mathcal E}$ is zero. Moreover
$\operatorname{tr}(P[C_v,\mu_V])=0$ by cyclicity and $PC_v=C_vP$.
It follows that
\[
 n_e\partial_v\lambda_e=\operatorname{tr}(PC_v)=n_e\chi_e(v).
\]
If two eigenvalues agreed, their characters would agree on every
$\phi_i$ and hence on $A$. The assertion on modules follows from
nilpotence of the local radicals.
\end{proof}

\subsection{The spectral cover on a dense open}
There is an algebraic description of the ambiguity in labeling the
factors. Write $f$ for the characteristic polynomial of
$C_{\mathcal E}$ on the regular module and $g=f/\gcd(f,f')$
over the fraction field of $R_V(s)$. After inverting one nonzero
element of $R_V(s)$ we can form $g$ over this ring, invert its
discriminant and retain the divisibilities $g\mid f$ and
$f\mid g^{\dim A_V}$. The scheme ordering the roots of $g$ is
then finite \'etale over this open of $\operatorname{Spec} R_V(s)$.
On that scheme the ideals generated by the distinct
$(T-\lambda_i)^{\dim A_V}$ are pairwise comaximal. Their Chinese
remainder projectors evaluated at $C_{\mathcal E}$ split the
regular module and every module in \eqref{eq:mu}, by
Cayley--Hamilton on the regular representation and faithfulness
of that representation. At the geometric generic point these
projectors are precisely the primitive idempotents by
Lemma~\ref{app:euler}.

Their images on each module are locally free of locally constant
rank. On a connected component, permutations coming from
monodromy therefore preserve the corresponding lists of ranks.
The sums in \eqref{eq:mu} do not depend on an ordering.
This describes the part of the spectral construction of
\cite[\S5.4]{KKPY} used below. It requires neither convergence of
the primary series nor continuation of an individual projector
to the small point.

\section{Hodge multiplicities and specialization}\label{sec:mu}

For a finite commutative unital algebra over an algebraically
closed field of characteristic zero and finite modules $M,N$,
extend the notation of \eqref{eq:mu} by putting
\[
          \mu_d(A;M,N)=\sum_{\dim eM\le d}\dim eN
                      \qquad(d\ge0).
\]
The sum is over primitive idempotents. In particular a factor
with $eM=0$ contributes its full $eN$. The integer adds on direct
products of algebras with the corresponding direct sums of modules.
For $A_V$ we take $M,N$ among the modules of the previous section,
including the regular representation and direct sums. By
Lemma~\ref{app:euler} the dimensions in the sum can be read off
from the characteristic polynomials of Euler multiplication.
To bound this generic integer from below one can use a single
convenient multiplier at a special point.

\begin{lemma}[Rank and specialization]\label{ranklem}
Let $b$ have independent indeterminate coordinates in a basis of
$A$. Write $f_M(\lambda)=\det(\lambda-C_b|_M)$ and similarly
$f_N$. Put $B=F[\lambda]/(f_N)$ over the rational function field
$F$ in these coordinates. For $L\ge\max(1,\dim N)$ the rank of
\begin{equation}\label{app:rank}
 B^{d+1}\longrightarrow B,\qquad
 (x_0,\ldots,x_d)\longmapsto
     \sum_{i=0}^d \big(f_M^{(i)}\big)^L x_i
\end{equation}
equals $\mu_d(A;M,N)$. Here $f_M^{(0)}=f_M$ and the derivatives
are in $\lambda$. The same equality holds for any multiplier
separating the characters. If the algebra and modules are finite
free over a domain containing $\Q$, the rank at any field
specialization, even for a specified multiplier there, is at most
the geometric generic integer.
\end{lemma}

\begin{proof}
Two distinct characters differ on $b$ by a nonzero linear form.
Thus the generic $b$ separates the characters. For any separating
$b$, the multiplicities of $\chi_e(b)$ in $f_M,f_N$ are
$m_e=\dim eM$, $n_e=\dim eN$. When $n_e>0$, the corresponding
summand of $B$ has length $n_e$. If $m_e\le d$, then
$f_M^{(m_e)}$ is a unit on this summand. If $m_e>d$, all the
displayed derivatives vanish at the root and their $L$th powers
kill the summand. This proves the formula, including $f_M=1$
or $f_N=1$. Equivalently the rank is
\[
 \deg f_N-\deg\gcd\big(f_N,\gcd(f_M,f_M',\ldots,f_M^{(d)})^L\big).
\]
In the power basis modulo the monic polynomial $f_N$, the entries
in \eqref{app:rank} are polynomial in the entries of the actions
and the coordinates of $b$. All minors vanishing at the generic
point vanish after specialization. If the specialized multiplier
has coefficients in an extension of the residue field, the same
polynomial identities still apply.
\end{proof}

In particular \eqref{delta} is the case $M=A_V$, $N=W_2(V)$,
$d=2$. For \eqref{nu} take $M=W_k(V)$, $N=W_T(V)$, $d=1$.
Here $N\subset M$, so a contributing factor has
$\dim eM=\dim eN=1$. In this case $f_N$ divides $f_M$ and
multiplication by $(f_M')^L$ alone suffices. In both applications
the role of specialization is one-sided. For instance the two
characters of the geometric generic fiber of $\C[[u]][x]/(x^2-u)$
coalesce in the special fiber.

\section{Separation by divisors and exact blowup additivity}\label{sec:add}

Return to $i:Z\hookrightarrow X$ and $\pi:Y=\Bl_Z X\to X$
of Theorem~\ref{main:split}. It is essential here to compare
the generic ranks on the individual factors. Distinct numerical
curve classes on $Z$ may have the same pushforward to $X$ and the
same degree against $\rho$. We use independent divisor coordinates
to separate them, following the argument of
\cite[Lemmas~3.1 and~7.1]{Rudd}. See also \cite[Lemma~2.5]{GX}.

\subsection{The divisor variables on the center}

Write a Hodge parameter of $Z$ as $a_0 1+D+x$, with $D$ in degree
two and $x$ in degrees at least four. By the Lefschetz $(1,1)$
theorem the degree-two directions are spanned by divisors.
For a constant Hodge vector $v$ the loop equations give
\[
 \partial_1 C_v=\partial_v C_1=0,\qquad
 \partial_{D_1} C_v=\partial_v C_{D_1}
       =\partial_v(L_{D_1}+E_{D_1} U)=E_{D_1} C_v
\]
in any constant divisor direction $D_1$, by \eqref{eq:diff}.
At each curve coefficient these are constant-coefficient
equations in the divisor variables. Thus, writing $\mathsf U^\beta$
for independent center monomials, all multiplication entries
are obtained from the reduced ring $R_Z^{\mathrm{red}}=\C[[\mathsf U,x]]$
by
\begin{equation}\label{app:reduced}
          \mathsf U^\beta\longmapsto Q_Z^\beta\exp(D\cdot\beta),
                   \qquad x\longmapsto x .
\end{equation}
At a fixed $\beta$ the reduced entries are polynomials in $x$,
since the coordinates of $x$ have strictly negative degree and
homogeneity fixes the degree of each monomial. Setting $D=0$
proves injectivity of \eqref{app:reduced}. The same statements
apply to the minors of \eqref{app:rank}, with the coordinates
of $b$ adjoined as independent polynomial variables.

Put $m=r-1$, $u=q^{-1/(2m)}$, $K=\C((u))$ and $Q=Q_X$.
This field accommodates both ramifications in the splitting.

\begin{lemma}[Separation by divisors]\label{app:separation}
Let $\chi:E(Z)\to K^\times$ be a monoid homomorphism. Let $D'$
and $x'$ be independent lists of coordinates for the degree-two
and higher-degree Hodge parameters on $Z$, and let $\epsilon$
be a vector of the same length as $x'$ with entries in $u\C[[u]]$.
Then
\begin{equation}\label{app:inj}
\begin{aligned}
 R_Z^{\mathrm{red}}&\longrightarrow K[[Q,D',x']],\\
 \sum_\beta \mathsf U^\beta f_\beta(x)
 &\longmapsto
 \sum_\beta Q^{i_*\beta}\chi(\beta)
      \exp(D'\cdot\beta) f_\beta(x'+\epsilon)
\end{aligned}
\end{equation}
is an injective ring homomorphism.
\end{lemma}

\begin{proof}
First form each $f_\beta(x'+\epsilon)$ in $\C[[u,x']]$.
For each $\alpha\in E(X)$ the set
$B_\alpha=\{\beta\in E(Z):i_*\beta=\alpha\}$ is finite,
since $i^*H$ is ample and $i^*H\cdot\beta=H\cdot\alpha$.
Thus every coefficient of $Q^\alpha$ is a finite sum over
$B_\alpha$, with Laurent coefficients allowed to depend on $\alpha$.
This proves well-definedness. Multiplicativity follows from
additivity of the pushforward and the character identities.

Suppose the image is zero and fix a nonempty $B_\alpha$.
Divisors separate numerical curve classes, and their cohomology
classes are Hodge classes. Hence there is a divisor class $L$ for
which the numbers $c_\beta=L\cdot\beta$, $\beta\in B_\alpha$,
are pairwise distinct. It suffices to avoid finitely many proper
hyperplanes in the rational divisor space. Restrict the coefficient
of $Q^\alpha$ to the line $D'=sL$. We obtain
\[
 \sum_{\beta\in B_\alpha}
      \chi(\beta) f_\beta(x'+\epsilon)\exp(sc_\beta)=0 .
\]
The derivatives of orders $0,\ldots,|B_\alpha|-1$ at $s=0$
give a Vandermonde system over $K[[x']]$ with nonzero constant
determinant. As each $\chi(\beta)$ is invertible, every
$f_\beta(x'+\epsilon)$ is zero. These series belong to the subring
$\C[[u,x']]$, where reduction modulo $u$ gives $f_\beta(x')=0$.
This holds for every $\alpha$.
\end{proof}

\subsection{The joint change of parameters}

\begin{proof}[Proof of Theorem~\ref{multiplicities}]
Lemmas~\ref{app:euler} and~\ref{ranklem} give the claims about
Euler multiplication, generic ranks and specialization. To prove
exact additivity, use the notation of \eqref{intro:nov} and let
$s$ denote the Hodge parameters on $Y$. Write $J$ for the primary
differential of $(t_X,t_0,\ldots,t_{m-1})$ in
Theorem~\ref{main:split}. It gives an isomorphism of the loop
algebra on $Y$ with
\[
       (H(X),\circ_{t_X})\ \times\
       \prod_{j=0}^{m-1}(H(Z),\circ_{t_j})
\]
over $K[[Q,s]]$. The parameter map preserves Hodge parameters.
Equivariance of $J$ identifies the fixed algebras and, by
\eqref{app:isotypic}, all the modules under consideration with
their corresponding direct sums. In particular the two actions
in \eqref{app:rank} are compared on the same local factors.

\smallskip\noindent
\emph{The blowup.}
In the intrinsic ring $R_Y(s)$ restrict to finite sums of
homogeneous series for the grading
\[
   |Q_Y^\gamma|=2c_1(TY)\cdot\gamma,\qquad |s^i|=2-|\phi_i|.
\]
This subring contains every structure coefficient in homogeneous
bases, hence the coefficients of every rank minor as a polynomial
in $b$. On this subring the substitution
$Q_Y^\gamma\mapsto Q^{\pi_*\gamma}q^{-[F]\cdot\gamma}$ is defined
and injective. Indeed, at fixed projected class, primary monomial
and degree, the equality
\[
 c_1(TY)\cdot\gamma=c_1(TX)\cdot\pi_*\gamma-m[F]\cdot\gamma
\]
determines the exceptional exponent. The projected class and
this exponent determine $\gamma$ numerically, since pullbacks
and $[F]$ span the divisor classes. Thus each coefficient at a
fixed projected class and primary monomial is a Laurent polynomial,
with distinct terms remaining distinct. The rank on the left
remains the intrinsic generic rank. The restriction on the source
is important, since for an exceptional line $\ell$ the unrestricted
series $\sum_{a\ge0}Q_Y^{a\ell}$ would give $\sum_{a\ge0}q^a$,
which does not converge in $K$.

\smallskip\noindent
\emph{Independent parameters.}
Use a superscript $\circ$ for evaluation at $Q=s=0$ retaining $q$.
Put $w_X=t_X-t_X^\circ$ and $w_j=t_j-t_j^\circ$.
The joint change of Hodge parameters gives an isomorphism
\[
  B=K[[Q,w_X,w_0,\ldots,w_{m-1}]]
                  \xrightarrow{\ \sim\ } K[[Q,s]] .
\]
Indeed its initial forms for the filtration by ample degree plus
parameter order are an invertible linear change of $s$, possibly
translated by terms of ample degree one in $Q$. This change fixing
$Q$ is invertible on the associated graded ring. Successive
inversion in each filtration degree gives the asserted isomorphism.
The multiplier coordinates on all factors are also independent,
as $b\mapsto Jb$ is an invertible linear change over the common
fraction field.

\smallskip\noindent
\emph{The ambient factor.}
Theorem~\ref{main:split} gives
$t_X^\circ\in q^{-1}A_X[[q^{-1}]]$. Translate $w_X$ by
$t_X^\circ$ first in $\C[[u,Q,w_X]]$, completed also in $u$-order.
The opposite translation is its inverse. Embedding into $B$
after this operation proves injectivity on the intrinsic
coefficients of $X$. This avoids translating arbitrary
$K$-series by nonzero constants in $K$.

\smallskip\noindent
\emph{The center factors.}
By the initial values and homogeneity of Theorem~\ref{main:split},
\[
       t_j^\circ=m\eta_j1_Z+h_j+\epsilon_j ,
\]
where $\epsilon_j$ is in degrees at least four with coefficients
in $u\C[[u]]$. Write $w_j=v_j1_Z+D_j+x_j$ by cohomological
degree. The unit component drops out. The divisor component $h_j$
acts by its character before grouping the terms by pushforward.
In fact \eqref{app:reduced} and \eqref{intro:nov} give precisely
\eqref{app:inj} with
\[
  D'=D_j,\qquad x'=x_j,\qquad \epsilon=\epsilon_j,\qquad
  \chi(\beta)=u^{2\rho\cdot\beta}\exp(h_j\cdot\beta)
             =\eta_j^{-\rho\cdot\beta}.
\]
By Lemma~\ref{app:separation}, each such map to $B$ is injective.
Consequently every nonzero intrinsic rank minor on $Z$ remains
nonzero on the $j$th factor.

After passage to an algebraic closure of the fraction field of
$B$, we have therefore recovered the intrinsic integer of each
factor separately. Their shared Novikov variables cause no further
identifications, since the algebra is a direct product. Additivity
on products gives
\begin{equation}\label{app:add}
 \mu_d(Y;M,N)=\mu_d(X;M,N)+m\,\mu_d(Z;M,N),
\end{equation}
where $M,N$ denote the same choices of module on each variety.
Taking the two pairs specified after Lemma~\ref{ranklem} gives
\[
 \delta(Y)=\delta(X)+m\,\delta(Z),\qquad
 \nu_T(Y)=\nu_T(X)+m\,\nu_T(Z).
\]
\end{proof}

\begin{example}[Two rulings with the same pushforward]
Take a smooth quadric
$Z=\PP^1\times\PP^1\subset\PP^3\subset X=\PP^4$.
Its two ruling classes $\ell_1,\ell_2$ both push forward
to the class $\ell$ of a line. The normal bundle sequence gives
$\rho=3(H_1+H_2)$, where $H_i\cdot\ell_j=\delta_{ij}$ for the
two hyperplane pullbacks. Hence the monomials $Q_Z^{\ell_i}$
both map to $Q^\ell q^{-3}$ in \eqref{intro:nov}. With
$D_0=aH_1+bH_2$ the image of $\mathsf U^{\ell_1}-\mathsf U^{\ell_2}$ in
\eqref{app:inj} is
\[
                    -Q^\ell q^{-3}(e^a-e^b).
\]
The sign comes from $h_0=\pi\mathrm i\rho$. The difference
survives because $a,b$ are independent on the center.
\end{example}

\section{The fourfold criterion}\label{atoms}

The threshold in $\delta$ comes from the Hodge algebra of a
minimal surface with a holomorphic two-form. We first show that
every surface has zero contribution, reducing to minimal surfaces
by the blowup formula.

\begin{lemma}\label{centervanish}
For $\dim V\le2$ one has $\delta(V)=0$.
\end{lemma}
\begin{proof}
Points, curves and surfaces with $p_g=0$ have $W_2(V)=0$. Let $S$ be
a minimal surface with $p_g>0$. Its canonical class is nef. Indeed an
irreducible curve meeting an effective canonical divisor negatively
must be a component of negative self-intersection. Adjunction then
forces a smooth rational curve of self-intersection $-1$, contrary
to minimality.

Omit the unit parameter by $\partial_1C_v=0$.
All remaining Hodge parameters correspond to classes of degree
at least two. With $k$ such insertions $\alpha_j$ in class $\beta$,
homogeneity gives the output degree of the product of $v,w$ as
\[
    |v|+|w|+\sum_{j=1}^k(|\alpha_j|-2)-2c_1(TS)\cdot\beta
                               \ \ge\ |v|+|w|.
\]
The positive-degree subspace of the Hodge algebra is therefore a
nilpotent ideal of codimension one. The algebra is local of dimension
at least three, since it contains $1,h,h^2$ for an ample class $h$.
It contributes zero to \eqref{delta}. Point blowups preserve $\delta$
by Theorem~\ref{multiplicities}. Contracting exceptional curves to a minimal
model finishes the proof for every smooth projective surface.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{test}]
By weak factorization \cite[Theorem 0.1.1]{AKMW}, a birational map between smooth
projective fourfolds factors through smooth projective varieties
by blowups and blowdowns with smooth centers. We may separate
disjoint components of the centers and omit Cartier divisors.
The remaining centers have dimension at most two. Theorem~\ref{multiplicities}
and Lemma~\ref{centervanish} give invariance at every step, and
$\delta(\PP^4)=0$ since $W_2(\PP^4)=0$.

At $s=0$ let a root of multiplicity one or two in $f_{A_V}$
occur in $f_{W_2(V)}$. On the local quotient of the latter polynomial
at this root, the first or second derivative of $f_{A_V}$ is a
unit, respectively. Thus the specialized rank in \eqref{app:rank}
is positive. By Lemma~\ref{ranklem}
the generic rank is positive as well. Such a fourfold cannot be
birational to $\PP^4$.
\end{proof}

The same reasoning applies to a small Hodge idempotent $e$ with
$\dim eA_V\le2$ and $eW_2(V)\ne0$, by using $b=e$ and eigenvalue one.
The use of the full splitting is confined to birational
invariance. An inequality in one direction would not suffice,
since weak factorization allows both blowups and blowdowns.

\section{A single moving pole on a cubic fourfold}\label{sec:cubic}
For Corollary~\ref{cubicmain} the characteristic
polynomial needed in \cite[\S6.2]{KKPY} can be computed from the
incidence correspondence of pairs of points on a line. We first
recover the class of that correspondence, including its multiplicity,
from the principal formal-loop family.

\begin{proof}[Proof of Corollary~\ref{cubicmain}]
Let the boundary be a general hyperplane section of $V$ and let
$\ell$ be the class of a line. Write $I$ for the closure of the
locus of pairs of distinct points on a common line in $V$.

\emph{The support.}
By weak Lefschetz the hyperplane class $h$ detects numerical
degree. By adjunction $c(\ell)=3$. Write $q=Q^\ell$. First set the raw moving parameter to zero.
The incidence matrix in the principal frame has no $q^k$ term with $k\ge2$
by degree. The discrepancy correspondence in loss one is supported
on $I$ together with the diagonal. Indeed resolution
of a trait with loss one has a single nonconstant exceptional
component, of degree one, connecting the two records when they
are distinct. More precisely, retain the input in
$\J\Phi^z_0-\Phi^z_0L_h$ on constant columns as in
Section~\ref{vertsec}. The common-zero cap has positive loss
at the distinguished site. In total loss one no further
geometric loss is possible. Deleting that pole gives the
loss-zero evaluation with support in $I\cup\Delta_V$, the
first graded step in the proof of Theorem~\ref{chain:support}.
The coefficient of $z^b$ lies in
\[
   H^{2\dim V+2-2c(\ell)-2b}_{I\cup\Delta_V}(V^2)
                   =H^{4-2b}_{I\cup\Delta_V}(V^2).
\]
The variety of lines is smooth of dimension four. Indeed the
normal derivatives of the cubic restrict to a base point free system
of quadrics on the line by smoothness of $V$. Choose two with no
common zero. Their products with linear forms span all cubics on
the line, since any linear syzygy would contradict coprimality. This proves surjectivity of the
linearized equation in the Grassmannian. The incidence of distinct
ordered points therefore has dimension six, and the diagonal is smaller.
By duality with homology on the support only $b=0$ can contribute,
and the class is determined by the multiplicities on the
six-dimensional components.

\emph{The multiplicity.}
Here is a direct check of those multiplicities. Use a symmetric trilinear
form $P$ for the cubic, an affine record $Y=(1,y)$ and a cleared tuple
\[
              F(w)=wB(w)+\tau Y,\qquad B(w)=(1,b(w)).
\]
The pole is $-\tau$. Put $B_j=[w^j]B$. For $\tau\ne0$ the coefficients of
$P(F,F,F)=0$ through degree two reduce to
\[
 P(Y,Y,Y)=0,\quad P(Y,Y,B_0)=0,\quad
 P(Y,B_0,B_0)+\tau P(Y,Y,B_1)=0 .
\]
Keep all equations from degree three onward. At $\tau=0$ they include
$P(B_0,B_0,B_0)=0$ and the arc equations on $B$. When $Y\ne B_0$
the first four equations on the pair cut out the smooth incidence
of two distinct points on a line, with the line recovered from the
pair. To justify lifting all the remaining equations, choose
an affine coordinate in which the derivative of the cubic at
$B_0$ is nonzero. At $\tau=0$ the coefficient of $w^{3+j}$,
$j>0$, is $3P(B_0,B_0,B_j)$ plus a polynomial in lower jets.
All terms involving higher jets have a factor of $\tau$.
Solve first in order of $\tau$ and, at each order, first for
the smooth incidence equations and then in increasing $j$ for
the chosen coordinate of $B_j$. At fixed order and jet index
only finitely many earlier coefficients enter. This gives
compatible lifts on the completed chart, with the remaining
jet coordinates free. At a generic pair this free-coordinate
description gives a formally smooth, $\tau$-torsion-free
completed chart. In particular its defining ideal is already
saturated with respect to $\tau$. For $\tau\ne0$ we have
$F(-\tau)=\tau(Y-B(-\tau))\ne0$ on this open. Thus the
chart describes the closure, and $F(0)=\tau Y$ contributes $+1$.
This proves that the correction is the line correspondence $[I]$.
Since the raw matrix is independent of $z$, the positive-degree
recursion of \eqref{normal} uses only strictly negative powers
of $z$ and the regular factor is the identity. The correction
kills $1$ by degree. The residue equation gives $E_h(U1)=0$
there, hence $U1=0$ since it has zero constant term. Thus the
inverse mirror map selects $t=0$ at $s=0$, and
\eqref{eq:diff} identifies the resulting matrix with $C_h$.

\emph{The matrix.}
By the Hodge hypothesis $1,h,\ldots,h^4$ form a basis of $A_V$.
The correction preserves this space by Hodge compatibility.
We compute its entries by pairing with powers of $h$. Let
$a,b$ denote the Chern roots of the dual tautological bundle on
$\Gr(2,6)$ and $H_k(a,b)=\sum_{\ell=0}^k a^\ell b^{k-\ell}$.
The fiber product of two copies of the universal line over the
variety of lines maps to $I$ with degree one over the distinct
pairs. Its two projective bundle pushforwards send $h^j$ to
$H_{j-1}$ for $j\ge1$. The zero locus of the section of
the third symmetric power defining the lines has class
$9ab(2a^2+5ab+2b^2)$. Pair with $h^{6-j}$ and use $\int_V h^4=3$.
For a symmetric integrand of degree eight in $a,b$, integration on
$\Gr(2,6)$ extracts the coefficient of $a^5b^4$ after multiplication
by $a-b$. Indeed, in the Schur basis only the partition $(4,4)$ fits
in the $2$ by $4$ rectangle in this degree. It represents a point,
and the alternant formula extracts exactly its coefficient.
Consequently
\[
 \kappa_j=\tfrac13[a^5b^4](a-b)9ab(2a^2+5ab+2b^2)
                         H_{j-1}H_{5-j},\qquad
 (\kappa_2,\kappa_3,\kappa_4)=(6,15,6).
\]
Thus $C_h h^j=h^{j+1}+q\kappa_j h^{j-2}$ for $j=2,3,4$.
The first two columns are classical by degree. In the ordered
basis $1,h,h^2,h^3,h^4$ we obtain
\[
 C_h\big|_{A_V}=
 \begin{pmatrix}
 0&0&6q&0&0\\
 1&0&0&15q&0\\
 0&1&0&0&6q\\
 0&0&1&0&0\\
 0&0&0&1&0
 \end{pmatrix}.
\]
Its characteristic polynomial is $T^2(T^3-27q)$. By weak and hard
Lefschetz $H^{2,0}(V)=H^{4,2}(V)=0$, and $h^{3,1}(V)=1$
by the cubic Hodge numbers \cite[\S2.1]{Has}. On $H^{3,1}(V)$
the classical part therefore vanishes and the
line correspondence lowers both Hodge indices by two. Hence
$C_h$ vanishes on this line. The generalized zero eigenspace on
$A_V$ has dimension two. Since $W_2(V)=H^{3,1}(V)$ has dimension one,
the rank argument gives $\delta(V)=1$. Theorem~\ref{test} applies. The Hodge
hypothesis holds for very general cubics by the usual period
argument of \cite[\S2.2]{Has}, also recalled in
\cite[proof of Theorem~6.8]{KKPY}.
\end{proof}

\clearpage
\part{Irrationality after stabilization}

\section{Support of multiplication on holomorphic forms}\label{centers}

We begin the proof of Theorem~\ref{realization}. The use of
evaluation images to control top forms on a non-uniruled
threefold also occurs in \cite[Lemma~5.4]{CKK}. Here the forms
on a center may have degree one less than its dimension.
A proper evaluation image can then have the same dimension
as the degree of the form. We use the covering by rational
curves on this image to handle the equality case.

Fix $k\ge1$ and a simple effective polarizable rational Hodge
structure $T$ of weight $k$ with $h^{k,0}(T)=1$. Weak factorization
in dimension $k+3$ allows centers of dimension $k+1$. Such a
center may carry two copies of its holomorphic $k$-forms, just
as the product with a projective line does. To distinguish them
we need information about the action of all Hodge multipliers on
both copies.

The inputs about the product in this part are all obtained on
formal loops. Theorem~\ref{main:pair} gives the support used
below. The Hodge-equivariant primary differential of
Theorem~\ref{main:split} gives exact additivity via
Section~\ref{sec:add}. Lemma~\ref{loop:p1} computes the required
specialization directly on a pointed graph. In particular the
first stabilization uses neither the cubic calculation of
Section~\ref{sec:cubic} nor the identification in
Theorem~\ref{thm}.

Fix a geometric degree $\beta$ and a monomial $s^I$. For a Hodge
multiplier $v$ write $K=[Q^\beta s^I]C_v$ and regard its kernel as
a class on $V_o\times V_*$. If the kernel is supported on a closed
set $D\subset V^2$ in the sense of Theorem~\ref{chain:support},
choose a lift to cohomology with support. By duality this gives
a homology class $\Gamma_D$ on $D$, which is compact. Write
$p_1,p_2$ for the projections from $D$ to the output and input,
respectively. By the projection formula
\begin{equation}\label{app:pair}
     (Ka,b)_V=\langle p_2^*a\cu p_1^*b,\Gamma_D\rangle .
\end{equation}
We use the order of the inputs in this formula. The formula
holds for any such lift, also when $D$ is singular. In particular,
restriction of an input to zero on the support suffices for
vanishing of the pairing.

\begin{lemma}\label{app:hol}
For every coefficient $K$ as above the following statements hold.
\begin{enumerate}
\item If $V$ is non-uniruled, $\dim V\le k+1$ and $\beta\ne0$,
then $K$ kills the cup ideal generated by $H^{k,0}(V)$.
\item For a morphism $f:V\to S$ to a non-uniruled $k$-fold and
$f_*\beta\ne0$, the operator $K$ kills the cup ideal generated
by $f^*H^{k,0}(S)$, with no dimension assumption on $V$.
\end{enumerate}
\end{lemma}

\begin{proof}
Take $p:V\to B$ to be the identity in the first case and $f$ in
the second. In either case $p_*\beta\ne0$ and $B$ is non-uniruled.
Choose a projective embedding of $B$, let $b$ be the degree of
$p_*\beta$, and take $R=R_b(B)$ in Corollary~\ref{chain:project}.
The kernel has support in $p^{-1}(R)\times p^{-1}(R)$.

Each component of $R$ is a proper subvariety of $B$ covered
through a general point by rational curves. Indeed, for each
degree from one to $b$, the defining equations of $B$ cut out
the space of maps $\PP^1\to B$ in the open set of tuples of
homogeneous polynomials without a common zero. There are only
finitely many irreducible families. Each closure of a universal
evaluation image is swept out by nonconstant images, so none is
all of $B$.

For $\alpha\in H^{k,0}(B)$ the pullback to a resolution of every
component of $R$ is zero. This follows by dimension except possibly
for a component of dimension $k$ in the first case. Such a component
is uniruled. Its smooth projective model has no holomorphic top
form. Indeed, cut a covering family down to a generically finite
dominant rational map from the product of $\PP^1$ with a smooth
projective $(k-1)$-fold. Pullback is injective on top forms and
the product has none.
For the disjoint union $\widetilde R$ of the resolutions, Deligne's
equality of kernels \cite[Proposition~8.2.7]{Del} gives
\[
 \ker\big(H^k(B,\C)\to H^k(R,\C)\big)=
 \ker\big(H^k(B,\C)\to H^k(\widetilde R,\C)\big),
\]
since $B$ is smooth, $R$ is proper and $\widetilde R\to R$ is
proper and surjective. Hence $\alpha|_R=0$. In \eqref{app:pair}
the pullback of any cup multiple of $p^*\alpha$ on the input
factor is therefore zero. Nondegeneracy of the Poincar\'e form
proves the assertions.
\end{proof}

\section{The maximal rationally connected fibration of centers}\label{sec:mrc}

For a uniruled center we first put the maximal rationally
connected fibration on a model where the two projections of a
kernel can be compared over the base.
The blowup formula shows that this change of model preserves
the count for every $T$ under consideration.

\begin{lemma}[The base of the rationally connected fibration]\label{mrc}
Let $V$ be a connected uniruled $(k+1)$-fold with $H^{k,0}(V)\ne0$.
On a smooth projective birational model there is a surjective
morphism $f:V'\to S$ with connected fibers onto a smooth connected
non-uniruled projective $k$-fold. Its general fiber is a rational
curve and
\[
             H^{k,0}(V')=f^*H^{k,0}(S).
\]
Moreover $\nu_T(V')=\nu_T(V)$.
\end{lemma}

\begin{proof}
Take a smooth projective model $S$ of the base of the maximal
rationally connected fibration and resolve the rational map to $S$.
The base is non-uniruled by \cite[Corollary~1.4]{GHS}, and
$\dim S\le k$ since $V$ is uniruled. The general fiber is
rationally connected. Stein factorization and normality of $S$
give $f_*\OO_{V'}=\OO_S$.

Over an open subset $U\subset S$ where $f$ is smooth, the
filtration of $\Omega^k_{V'}$ by base degree has quotients
\[
       f^*\Omega_U^a\otimes\Omega_{V'/S}^{k-a}
                 \quad(0\le a\le k).
\]
For $a<k$ these have no nonzero sections on a general fiber, by
vanishing of positive-degree forms on smooth rationally connected
varieties \cite[Theorem~4.1]{Keb}. A section of any such quotient
that vanishes on general fibers is zero. Thus every holomorphic
$k$-form on $V'$ lies over $U$ in $f^*\Omega_U^k$ and descends to
$U$ by the projection formula. Since holomorphic forms are
birationally invariant, $H^{k,0}(V')\ne0$. This forces
$\dim S=k$, and the general fiber is a smooth rational curve.

The descended rational top form has no divisorial poles. Over
the generic point of a prime divisor of $S$ choose a component
of its inverse image dominating the divisor, with multiplicity
$a$. Locally along the generic point of that component a
transverse parameter pulls back to $v x^a$, with $v$ a unit.
The other $k-1$ base differentials remain independent on the
component by generic smoothness. Hence the pulled-back top
differential has a Jacobian factor of order exactly $a-1$.
A pole of order $b\ge1$ would give a pole of order
$ab-(a-1)>0$ upstairs. Regularity in codimension one suffices
for extension on the smooth base. This proves the asserted
equality of spaces of forms.

Finally, weak factorization \cite[Theorem~0.1.1]{AKMW} between
$V$ and $V'$ uses smooth projective intermediate models. We can
omit blowups of Cartier divisors, which are isomorphisms. The
remaining centers have dimension at most $k-1$, so their $W_k$
vanishes. Theorem~\ref{multiplicities} therefore proves the assertion
about $\nu_T$ without using any vanishing result in dimensions
$k$ or $k+1$.
\end{proof}

\section{Vertical curves and the realization criterion}\label{sec:vertical-center}

We finish the proof of Theorem~\ref{realization}. When the two
projections of the support agree on $S$, the only pairing of
forms that enters the computation is integration on $S$. This
determines the action on the two copies of $H^{k,0}(S)$ even
in the presence of singular fibers.

\begin{lemma}[The action of vertical curves]\label{app:vertical}
In the setting of Lemma~\ref{mrc}, put $P=H^{k,0}(S)$ and take an
integral ample class $L$ on $V'$. Under the identification
\[
 P\oplus P \longrightarrow W_k(V'),\qquad
 (\alpha,\beta)\longmapsto f^*\alpha+ L\cu f^*\beta ,
\]
every Hodge multiplier at Hodge parameters acts as
$M\otimes\id_P$ for a two-by-two matrix $M$ over the coefficient
ring.
\end{lemma}

\begin{proof}
The identification follows by hard Lefschetz, since the only
two bidegrees are $(k,0)$ and $(k+1,1)$. Pair the two entries
$L^i f^*\alpha$, $0\le i\le1$, with
$L^j f^*\overline\beta$, $0\le j\le1$.
Write $B(\alpha,\overline\beta)=\int_S\alpha\cu\overline\beta$.
The Poincar\'e matrix in these spaces is
\[
       \begin{pmatrix}0&d\\d&0\end{pmatrix}\otimes B,\qquad
       d=\int_{V'_s} L>0
\]
on a general fiber $V'_s$. In particular it is invertible.
Here the conjugate space denotes the fixed opposite Hodge
space, extended by the same coefficient field.

Fix a coefficient $K$ of a Hodge multiplier as in
\eqref{app:pair}, now in geometric degree $\gamma$.
By Lemma~\ref{app:hol}(2) it acts by zero on these inputs if
$f_*\gamma\ne0$. For the vertical coefficients we can first move
the form outside the operator. Indeed Proposition~\ref{prop:hol-cup}
gives
\[
          K(L^i\cu f^*\alpha)=K(L^i)\cu f^*\alpha .
\]
In this case Corollary~\ref{chain:project} also proves the
displayed identity directly, since the projections of $V'\times_S V'$ to $S$ coincide, so the two
pullbacks of $\alpha$ on the support are equal. Since $S$ is
connected,
$\alpha\cu\overline\beta=B(\alpha,\overline\beta)[\mathrm{pt}_S]$.
Consequently
\[
 (K(L^i\cu f^*\alpha),L^j\cu f^*\overline\beta)_{V'}
 =B(\alpha,\overline\beta)\int_{V'}K(L^i)\cu L^j\cu f^*[\mathrm{pt}_S].
\]
Only $L^j$ has been moved past $\alpha$, so this works for odd
$k$ as well. Even the coefficient at $\gamma=0$ has this form.
Inverting the Poincar\'e matrix gives the assertion coefficient
by coefficient.
\end{proof}

\begin{proposition}[Reduction to geometric genus one]\label{app:zero}
Let $\dim V\le k+1$. If $V$ is a non-uniruled $(k+1)$-fold,
then $\mu_1(V;W_k(V),W_k(V))=0$. In all dimensions under
consideration, if $\nu_T(V)>0$, there is a smooth projective
$k$-fold $S$ with $h^{k,0}(S)=1$ and a Hodge embedding
$T\hookrightarrow H^k(S,\Q)$.
\end{proposition}

\begin{proof}
If $W_k(V)=0$ both counts vanish. Otherwise $\dim V\ge k$.
We treat the possible dimensions and the two kinds of
$(k+1)$-folds separately.

\smallskip\noindent\emph{Dimension $k$.}
Here $W_k(V)=H^{k,0}(V)\ne0$, so $V$ is non-uniruled.
By Lemma~\ref{app:hol}(1) all positive-degree corrections act
trivially on this space. Cup multiplication by a Hodge class
acts through its scalar component since the holomorphic degree
is already maximal. Thus each primitive idempotent acts by
zero or the identity. If $\nu_T(V)>0$, then $h^{k,0}(V)=1$
and $W_T(V)\ne0$. The latter condition gives a copy of $T$
in $H^k(V,\Q)$, and we take $S=V$.

\smallskip\noindent\emph{Non-uniruled varieties of dimension $k+1$.}
For an ample class $L$ on $V$, hard Lefschetz gives
\[
 W_k(V)=H^{k,0}(V)\oplus L H^{k,0}(V).
\]
By Lemma~\ref{app:hol}(1) the whole action is again by cup
multiplication. On this decomposition every multiplier has
the form
\[
 \begin{pmatrix} a\,\id&0\\ B&a\,\id\end{pmatrix},
\]
where $a$ is its scalar component and $B$ comes from its
degree-two component. Indeed every higher component raises
the first Hodge index above $k+1$. This description persists
after extending scalars to the geometric generic point.
For an idempotent, $a^2=a$ and $(2a-1)B=0$. Hence every
nonzero image is all of $W_k(V)$ and has even dimension.
This proves the first assertion and excludes a contribution
to $\nu_T(V)$.

\smallskip\noindent\emph{Uniruled varieties of dimension $k+1$.}
Hard Lefschetz gives $H^{k,0}(V)\ne0$ as above. Lemma~\ref{mrc} gives a model $f:V'\to S$ with
$\nu_T(V')=\nu_T(V)$ and $H^{k,0}(V')=f^*H^{k,0}(S)$.
Fix an integral ample class $L$ on $V'$ and write $P=H^{k,0}(S)$.
By Lemma~\ref{app:vertical} each
primitive idempotent acts on $W_k(V')$ as $M_e\otimes\id_P$.
Consequently
\[
              \dim eW_k(V')=\rk(M_e)\,h^{k,0}(S).
\]
If $\nu_T(V)>0$, some such dimension is one and hence
$h^{k,0}(S)=1$. We also have $W_T(V')\ne0$. The only degrees
contributing to $W_k(V')$ are $k$ and $k+2$, and cup product
with $L$ identifies $H^k(V',\Q)$ with $H^{k+2}(V',\Q)(1)$.
There is therefore a Hodge embedding $T\hookrightarrow H^k(V',\Q)$.

With $d$ the degree of $L$ on the general fiber, the map
\[
 H^k(V',\Q)\longrightarrow H^k(S,\Q),\qquad
             v\longmapsto d^{-1}f_*(L\cu v)
\]
is a Hodge retraction of $f^*$ by the projection formula.
It is injective on $H^{k,0}(V')$, so the composite with the
embedding of $T$ is nonzero on its $(k,0)$ line. By simplicity
this composite is injective, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{realization}]
Proposition~\ref{app:zero} proves
\textup{(i)}$\Rightarrow$\textup{(ii)}.

Assume \textup{(ii)} and choose a nonzero Hodge morphism
$T\to H^k(S,\Q)$. Simplicity makes it injective. Its $(k,0)$
line fills $H^{k,0}(S)$, giving
\[
             W_T(S)=W_k(S)=H^{k,0}(S).
\]
The primitive idempotents are orthogonal and sum to the unit.
Exactly one acts as the identity on this line. Thus $\nu_T(S)=1$,
which also gives \textup{(i)}. To obtain \textup{(iii)}, put
$Y=S\times\PP^3$ and choose $p\in\PP^3$. The center
$S\times\{p\}$ has codimension three. By \eqref{app:add},
\[
 \nu_T\bigl(\Bl_{S\times\{p\}}Y\bigr)-\nu_T(Y)
                  =2\nu_T(S)=2 .
\]
These two smooth projective $(k+3)$-folds are birational.

Finally suppose \textup{(iii)} holds. Apply weak factorization
\cite[Theorem~0.1.1]{AKMW} to a pair of smooth projective
$(k+3)$-folds with different counts. All intermediate models
may be taken smooth and projective. Split disconnected centers
into their disjoint components and omit the blowups of Cartier
divisors. At least one step changes the count, so
\eqref{app:add} gives a smooth connected center $V$ with
$\nu_T(V)>0$. Its codimension is at least two, giving
$\dim V\le k+1$ and \textup{(i)}.
\end{proof}

\section{The first-stabilization theorem}\label{end}

On the product we need only the small point and a single
multiplier. We compute it on the face of the effective monoid
where projection to the first factor has degree zero.

\begin{lemma}[A line in the second factor]\label{loop:p1}
Let $X$ be a smooth connected projective variety, $Y=X\times\PP^1$,
$p:Y\to X$, and let $b$ be the pullback of the point class of
$\PP^1$. Set $s=0$ and retain just the classes $d\ell$ of fibers,
with $q=Q^\ell$. In the marking of Theorem~\ref{big},
\[
             C_b=L_b+q\,p^*p_* .
\]
Thus on $H(X)\otimes\langle1,b\rangle$ it has matrix
$\left(\begin{smallmatrix}0&q\\1&0\end{smallmatrix}\right)$
with scalar entries acting on $H(X)$.
\end{lemma}
\begin{proof}
We give the calculation on the principal graph, so no product
formula for quantum cohomology is needed. Put $n=\dim Y$, choose
a very ample divisor $H$ on $X$ and embed by the Segre system of
class $a=p^*[H]+b$. Use as first section a product of a general
section of $H$ and the first homogeneous coordinate of $\PP^1$.
For $X$ a point use the trivial section in the first factor.
The fiber has $a$-degree one and Chern number two.
Positive projected degree is preserved upon addition of effective
classes, so the face restriction commutes with all the recursions.

Work first at raw parameter zero. Retain the input $y$ in the
difference $\J\Phi_0^z-\Phi_0^z L_a$ on constant columns, as in
Section~\ref{vertsec}. The difference is the common-zero cap at
the root by \cite[\S8.2]{L}. It has positive loss and is supported
over $W=Y\times_XY$. Indeed the trees mediating every change of
center are vertical. On the loss-$d$ quotient, the coefficient of
$z^j$ belongs to
\[
                     H^{2n+2-4d-2j}_{W}(Y^2).
\]
Here the proof of Lemma~\ref{support} for $W$ applies verbatim
with shift $4d$, since it uses only constancy of the projection
on each tree and deletion of the common factor. Equivalently one
can restrict the supported evaluation frame of
Theorem~\ref{chain:support} to the fiber face.
The smooth connected variety $W$ has codimension $n-1$.
Purity therefore leaves just $(d,j)=(1,0)$ and the multiple
of $[W]$ there. Subtracting its translated evaluation leaves a
class in higher supported filtration, zero by the same vanishing
at every finite cutoff.

To determine the multiple, use affine coordinates on both factors
at a general pair of distinct points of one fiber. In the two rows
of the cleared Segre tuple the first column is
\[
                 D_0(w)=w+t,\qquad D_1(w)=wB(w)+t\,c .
\]
The pole is at $-t$, the affine fiber coordinate recorded at zero
is $c$, and $c-B(-t)$ is invertible. Write $F_{ij}$ for the
remaining entries, with $i=0,1$. The rank-one equations give
$D_1 F_{0j}=D_0 F_{1j}$. Evaluation at $-t$ and cancellation
of $t(c-B(-t))$ on the dense graph give $F_{0j}(-t)=0$ on its
reduced closure. Monic division yields
\[
                   F_{ij}=D_i U_j(w),\quad i=0,1.
\]
The $U_j$ give an arc in the affine chart of $X$, and its value
at zero is the base record, by the same density. Conversely an
arbitrary such arc, $B(w)$, $c$ and $t$ give the graph closure
on this open. In \'etale coordinates on $X$ the coefficients of
the base arc in the $w(w+t)$-adic presentation are free. Together
with $B,c,t$ they give a smooth chart over the $t$-line. Thus
$t\ne0$ is dense and the fiber at $t=0$ is reduced. There the
residual fiber coordinate is $B(0)$.
These identities hold on finite charts upon retaining one more
order for division. The vector at zero is $t$ times a frame with
first entry one. The cap has multiplicity one, and deletion of
the one common root identifies the residual data with the
weight-zero data with degree one. This proves that the coefficient
is $[W]$, acting by $p^*p_*$.

The raw matrix is consequently $L_a+q\,p^*p_*$, independent of $z$.
In \eqref{normal} the solution at every positive degree then has
strictly negative powers of $z$ by induction, so the regular factor
is the identity. Since $p_*1=0$, the residue equation gives
$E_a(U_0 1)=0$ and hence $U_0 1=0$ on this face. Thus this is the
calibrated frame at $s=0$. Finally $E_{p^*[H]}$ vanishes on the
face. Subtract $C_{p^*[H]}=L_{p^*[H]}$ from $C_a$ to conclude.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{stab}]
By Theorem~\ref{realization}, the vanishing in \eqref{condition}
makes $\nu_T$ birationally invariant in dimension $k+3$. It
vanishes on $\PP^{k+3}$ since $k>0$.

Put $Y=X\times\PP^1$ with $b$ as in Lemma~\ref{loop:p1}.
The rational K\"unneth decomposition and the twists in the
definition of $W_T$ give
\[
 W_T(Y)=W_k(Y)=W_k(X)\otimes\langle 1,b\rangle,\qquad
 \dim W_k(Y)=2 .
\]
Set the primary parameters to zero and kill all monomials of
nonzero projected degree. This is a ring specialization, since
degree against a pulled-back ample class on $X$ is nonnegative
on every effective curve and vanishes precisely on fiber classes.
Let $q$ be the monomial of one fiber. In the basis given by
a generator of $W_k(X)$ and its cup product with $b$,
Lemma~\ref{loop:p1} yields
\[
 C_b=\begin{pmatrix}0&q\\1&0\end{pmatrix},\qquad
              f_{W_T(Y)}=f_{W_k(Y)}=\lambda^2-q .
\]
For $L=2$ the rank in \eqref{app:rank} is that of multiplication
by $4\lambda^2\equiv4q$ modulo $\lambda^2-q$, hence is two
over $\C((q))$. Lemma~\ref{ranklem} gives $\nu_T(Y)\ge2$ and
$\dim W_k(Y)=2$ gives equality. This distinguishes $Y$ from
$\PP^{k+3}$.
\end{proof}

\section{Cubic fourfolds, Hodge conservation and limitations}\label{sec:limits}

First we determine the minimum in Corollary~\ref{cubic}.
We then compare the three examples of Table~\ref{tab:compare}
and use the same invariant, with $T$ held fixed, to distinguish
first stabilizations of different cubics.

\begin{proof}[Proof of Corollary~\ref{cubic}]
Take $k=2$ and $T=H^4_{\rm prim}(X,\Q)(1)$.
The Hodge numbers of $T$ are $(1,20,1)$, and for very general
$X$ the only rational Hodge classes in degree four are the
multiples of the square of the hyperplane class
\cite[\S\S2.1--2.2]{Has}. Hence $T$ contains no nonzero rational
$(1,1)$-class. It is simple. Indeed, polarizability implies that
a proper nonzero substructure would give a nontrivial rational
direct sum decomposition. Only one summand can contain the
$(2,0)$-line and its conjugate, so the other would have type
$(1,1)$ alone. By weak and hard Lefschetz,
$H^{2,0}(X)=H^{4,2}(X)=0$. Thus
$W_T(X)=W_2(X)=H^{3,1}(X)$ has dimension one.
Exactly one primitive idempotent acts as the identity on this
line, so $\nu_T(X)=1$.

For a surface $S$ with $p_g=1$ pass to its minimal model,
since point blowups add only Tate classes. On the minimal
model the canonical class is nef by the argument of
Lemma~\ref{centervanish}. Put $q_S=h^{1,0}(S)$. Noether's formula gives
\[
 12(2-q_S)=K_S^2+c_2(S)=K_S^2+2-4q_S+b_2(S),
 \qquad b_2(S)=22-8q_S-K_S^2\le22 .
\]
An ample divisor supplies at least one rational $(1,1)$-class.
Every Hodge morphism from $T$ to $H^2(S,\Q)$ has image in the orthogonal
complement of the divisor classes, since pairing with a divisor
would give a morphism to $\Q(-1)$. That complement has rank at
most $21$. A nonzero morphism would be injective by simplicity,
whereas $T$ has rank $22$. This proves \eqref{condition}.
By Theorem~\ref{realization}, $\nu_T$ vanishes on every variety
of dimension at most three. Since $\nu_T(X)=1$, the minimum is
four. Applying Theorem~\ref{stab} gives the remaining assertions.
\end{proof}

\begin{proof}[Verification of Table~\ref{tab:compare}]
The penultimate column equals $\mu_1(V;W_2(V),W_2(V))$.
It counts a local factor once when its summand in $W_2(V)$
is a line, regardless of the dimension of that factor on the
rest of cohomology.

\smallskip\noindent\emph{The hyperplane section of the variety of lines.}
Let $F=F(X)$ be the variety of lines on $X$. By Beauville and
Donagi \cite{BD}, $F$ is a holomorphic symplectic fourfold
with $K_F$ trivial. The incidence correspondence induces the
Hodge isomorphism
\[
       T=H^4_{\rm prim}(X,\Q)(1)
                   \xrightarrow{\ \sim\ } H^2_{\rm prim}(F,\Q)
\]
for the Pl\"ucker polarization, see also \cite[(2.1)]{Has}.
The polarization supplies the remaining one-dimensional
summand of $H^2(F,\Q)$, of type $(1,1)$. By weak Lefschetz the
restriction $H^2(F,\Q)\to H^2(D,\Q)$ is an isomorphism.
Thus $H^{2,0}(D)$ is a line belonging to $T$. Hard Lefschetz
on $D$ identifies $H^2(D,\Q)$ with $H^4(D,\Q)(1)$, so
\[
       W_T(D)=W_2(D)=H^{2,0}(D)\oplus H^{3,1}(D)
\]
has dimension two. Adjunction gives $K_D=\OO_D(D)$ ample,
so $D$ is non-uniruled. Proposition~\ref{app:zero} shows that
no primitive idempotent has a one-dimensional image on $W_2(D)$.
Both counts vanish.

\smallskip\noindent\emph{The blowup along a quartic surface.}
The surface $S$ has $p_g=1$, so $W_2(S)=H^{2,0}(S)$ is a line.
The surface bound in the proof of Corollary~\ref{cubic} gives
$W_T(S)=0$. Since the center has codimension three, the
classical blowup decomposition adds $H^*(S,\Q)(-1)$ and
$H^*(S,\Q)(-2)$ in the corresponding shifted degrees.
Tate twists preserve the type difference, and $\PP^5$ has
only diagonal Hodge types. Hence the two dimensions on
$\Bl_S\PP^5$ are $2$ and $0$. On the line $W_2(S)$ exactly
one primitive idempotent acts nontrivially. Applying
\eqref{app:add} with $M=N=W_2$ gives
\[
       \mu_1(\Bl_S\PP^5;W_2,W_2)
             =2\mu_1(S;W_2,W_2)=2 .
\]
The count for $T$ vanishes.

\smallskip\noindent\emph{The first stabilization.}
The two copies of $H^{3,1}(X)$ in $W_2(X\times\PP^1)$
both belong to $T$. Thus both dimensions equal two. In the
proof of Theorem~\ref{stab}, the characteristic polynomial
$\lambda^2-q$ on this space has two distinct roots. The
specialization inequality of Lemma~\ref{ranklem} then separates
the two lines at the geometric generic point. Since $W_T=W_2$
here, both counts equal two.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{conserve}]
Keep $T=H^4_{\rm prim}(X,\Q)(1)$ for the very general cubic $X$.
By Theorem~\ref{realization}, Corollary~\ref{cubic} and the
assumed birationality,
\[
            \nu_T(Y\times\PP^1)=\nu_T(X\times\PP^1)=2.
\]
In particular $W_T(Y\times\PP^1)\ne0$. K\"unneth gives
$W_T(Y\times\PP^1)=W_T(Y)\otimes\langle 1,b\rangle$.
For every smooth cubic fourfold $Y$, weak and hard Lefschetz
give $W_2(Y)=H^{3,1}(Y)$. Thus there is a nonzero morphism
$T\to H^4(Y,\Q)(1)$. Projection onto the hyperplane-square
summand gives zero, since $\Hom_{\HS}(T,\Q(-1))=0$.
The resulting map
\[
         T\longrightarrow H^4_{\rm prim}(Y,\Q)(1)
\]
is injective by simplicity and both sides have rank $22$.
Untwisting gives the required rational Hodge isomorphism.
The argument gives no identification of the integral structures
or the polarizations.
\end{proof}

\begin{remark}[The rank bound]
The surface calculation in the proof of Corollary~\ref{cubic}
verifies \eqref{condition} for every simple
$T$ of weight two as above with $\rk T\ge22$. At rank $21$ a
realizing minimal surface with $p_g=1$ would have
$q_S=K_S^2=0$ and Picard number one. The numerical bound alone
then gives no contradiction.
\end{remark}

\begin{example}[Failure of birational invariance in dimension six]
Let $X\subset\PP^5\subset\PP^6$ be a very general cubic fourfold
and take $T$ as in the proof of Corollary~\ref{cubic}.
The sixfold $Y=\Bl_X\PP^6$ is rational. Since the center has
codimension two, the classical blowup decomposition adds precisely
one copy of $H^*(X,\Q)$ with a Tate twist. Hence
$\dim W_T(Y)=\dim W_2(Y)=1$. A unital algebra acting on a line
acts through a single character. Thus
\[
                    \nu_T(Y)=1,\qquad \nu_T(\PP^6)=0 .
\]
Equivalently, the additional term in \eqref{app:add} is
$\nu_T(X)=1$. Already at the second stabilization the center $X$
has the allowed dimension. The argument proves irrationality after
one stabilization and leaves stable rationality open.
\end{example}

\subsection*{An independent verification by quantum cohomology}

The following argument isolates the geometric consequences
of the rank formula that can also be checked using the known
quantum decomposition. It is independent of the preceding
formal-loop proofs.

\begin{proposition}\label{app:indep}
In \eqref{eq:mu} use the ordinary big genus-zero quantum product
with numerical curve coefficients, retaining the same Hodge
spaces. Then Theorems~\ref{multiplicities}--\ref{stab} and
Corollaries~\ref{cubicmain}--\ref{conserve} hold for the resulting
multiplicities. This implication requires no Loop--Floer comparison.
\end{proposition}
\begin{proof}
We specify the independent inputs to the arguments of
Sections~\ref{sec:generic}--\ref{sec:limits}. The unit, divisor,
grading and flatness equations are those of genus-zero quantum
cohomology. For a blowup use \cite[(5.38)--(5.43), Theorem~5.18
and \S5.9]{I} and \cite[Lemma~7, Proposition~8 and Corollary~11]{IH}.
Write $t$ for the joint quantum parameter map and $\Psi_0$ for the
gauge at $z=0$. Multiplying the primary equation by $z$ and reducing
modulo $z$ gives
\[
             \Psi_0 C_v\Psi_0^{-1}=C_{d_s t(v)} .
\]
Composition and faithfulness of the regular representations make
$d_s t$ a unital algebra map. The initial Jacobian is invertible.
Equivariance of the parameter map for the whole Hodge group gives
equivariance of its differential at Hodge parameters. Thus
\eqref{app:isotypic} applies to $W_T$ as well as to $W_k$ and
the fixed algebra.

Grouping homology classes by numerical class preserves the
identities and inverses. Indeed, in dimension $n\ge2$ inverse
hard Lefschetz for an ample class identifies the dual of a curve
with a rational $(1,1)$-class. By the Hodge index theorem the
divisor pairings determine this class. The kernel on integral
curve classes is therefore finite torsion, and curves and points
are immediate. The exceptional exponent and the normal bundle
character factor through numerical equivalence. Use only finite
sums of homogeneous series on the blowup when making the Laurent
substitution, as in Section~\ref{sec:add}. The initial values of
\cite[Theorem~5.18(6)]{I}, with $\eta_j=-\lambda_j$ in that
notation, have the orders used there. The scalar translation
drops out, the divisor character is applied to each curve before
grouping by pushforward, and the higher translations have positive
$q^{-1/(2m)}$-order. The proof of Lemma~\ref{app:separation}
therefore retains every nonzero rank minor. This gives the quantum
version of \eqref{app:add}.

For positive degree cap the virtual class with all insertions
except the two kept evaluations. Their proper evaluation map
factors topologically through the support of \eqref{app:pair},
since the nonconstant components give a connected union of
rational curves with covering multiplicities and contracted
trees identify their attaching values. Pushing forward there
gives the required lift in homology. Degree zero gives cup
product. This proves the support input for
Lemmas~\ref{app:hol} and~\ref{app:vertical}.

There are two small specializations. On a cubic fourfold the
divisor equation reduces the degree-one correction to the cycle
of two points on a line. The surjective normal derivative in
Section~\ref{sec:cubic} gives the expected dimension on lines,
and a distinct pair on the line determines the map up to unique
isomorphism. Thus the multiplicity is one. The diagonal has
smaller dimension and higher degrees are excluded by grading.
On $X\times\PP^1$ the fiber face forces a map to be constant on
$X$. The space of maps is the product of $X$ with the corresponding
space for $\PP^1$, with no obstruction in the first factor since
$H^1(C,\OO_C)=0$ for a connected genus-zero domain. Three distinct
point conditions on a line give a unique degree-one map up to
isomorphism and dimension excludes higher degrees. This gives
the same matrix as Lemma~\ref{loop:p1}. With these inputs the
rank, center and surface arguments apply unchanged.
\end{proof}

\end{document}